%% file: obfuscation-pairings-local-prg-source/main.tex
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tcolorbox}
\usepackage{graphicx}
\usepackage{tikz}
\usetikzlibrary{positioning,arrows.meta,calc,fit,backgrounds,shapes.misc}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}
\hypersetup{pdftitle={Indistinguishability Obfuscation from Bilinear Maps and Local Pseudorandomness}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{assumption}[theorem]{Assumption}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\crefname{assumption}{Assumption}{Assumptions}

\definecolor{leangreen}{RGB}{0,110,70}
\definecolor{leanbg}{RGB}{226,242,234}

\newcommand{\repourl}{\url{https://github.com/sragavan99/obfuscation-pairings-local-prg}}
\makeatletter
\newcommand{\leanentry}[5]{\@namedef{lean@entry@#1}{\@nameuse{lean@badge@#5}{#2}{#3}{#4}}}
\newcommand{\lean@arrow}{\ensuremath{\nearrow}}
\newcommand{\lean@box}[1]{\pretolerance=-1\relax\hfil\penalty5000\hfilneg\colorbox{leanbg}{\normalfont\scriptsize\ttfamily\frenchspacing\color{leangreen}#1}\hspace{0.4em}}
\newcommand{\lean@link}[2]{\href{#1}{\textcolor{leangreen}{#2~\lean@arrow}}}
\@namedef{lean@badge@full}#1#2#3{\lean@box{\lean@link{#2}{Lean:~#1}~$\cdot$~\lean@link{#3}{proof}}}
\@namedef{lean@badge@partial}#1#2#3{\lean@box{\lean@link{#2}{Lean,~partial:~#1}~$\cdot$~\lean@link{#3}{proof}}}
\@namedef{lean@badge@def}#1#2#3{\lean@box{\lean@link{#2}{Lean:~#1}}}
\newcommand{\leanextra}[4]{\@ifundefined{lean@extra@#1}{\@namedef{lean@extra@#1}{}}{}\expandafter\g@addto@macro\csname lean@extra@#1\endcsname{\lean@box{\lean@link{#3}{Lean:~#2}~$\cdot$~\lean@link{#4}{proof}}}}
\newcommand{\leanref}[1]{\ifcsname lean@entry@#1\endcsname\@nameuse{lean@entry@#1}\fi\ifcsname lean@extra@#1\endcsname\@nameuse{lean@extra@#1}\fi\ignorespaces}
\newcommand{\leanvariant}[1]{\ifcsname lean@entry@#1\endcsname\begingroup
  \@namedef{lean@badge@full}##1##2##3{\lean@box{\lean@link{##2}{Lean,~variant:~##1}~$\cdot$~\lean@link{##3}{proof}}}%
  \@namedef{lean@badge@partial}##1##2##3{\lean@box{\lean@link{##2}{Lean,~variant:~##1}~$\cdot$~\lean@link{##3}{proof}}}%
  \@namedef{lean@badge@def}##1##2##3{\lean@box{\lean@link{##2}{Lean,~variant:~##1}}}%
  \@nameuse{lean@entry@#1}\endgroup\fi\ignorespaces}
\newif\iflean@any
\newcommand{\leanformal}[2][]{\begingroup\lean@anyfalse
  \@for\lean@l:=#2\do{\ifcsname lean@entry@\lean@l\endcsname\global\lean@anytrue\fi}%
  \iflean@any
  \gdef\lean@sep{}%
  \@namedef{lean@badge@full}##1##2##3{\lean@sep\lean@link{##2}{##1}\gdef\lean@sep{,~}}%
  \expandafter\let\csname lean@badge@partial\expandafter\endcsname\csname lean@badge@full\endcsname
  \expandafter\let\csname lean@badge@def\expandafter\endcsname\csname lean@badge@full\endcsname
  \lean@box{Formal~version~in~Lean\if\relax\detokenize{#1}\relax\else,~#1\fi:~\@for\lean@l:=#2\do{\ifcsname lean@entry@\lean@l\endcsname\@nameuse{lean@entry@\lean@l}\fi}}%
  \fi\endgroup\ignorespaces}
\makeatother
\InputIfFileExists{leanlinks}{}{}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\G}{\mathbb{G}}
\newcommand{\NCz}{\mathsf{NC}^0}
\newcommand{\poly}{\mathsf{poly}}
\newcommand{\polylog}{\mathsf{polylog}}
\newcommand{\Obf}{\mathcal{O}}
\newcommand{\iO}{\texorpdfstring{\ensuremath{i\mathcal{O}}}{iO}}
\newcommand{\IdSamp}{\mathsf{IndexSample}}
\newcommand{\SdSamp}{\mathsf{SeedSample}}
\newcommand{\Wire}{\mathsf{Wire}}
\newcommand{\Enc}{\mathsf{Enc}}
\newcommand{\Dec}{\mathsf{Dec}}
\newcommand{\pk}{\mathsf{pk}}
\newcommand{\Bern}{\mathsf{Bern}}
\newcommand{\vv}{\mathbf{v}}
\newcommand{\vu}{\mathbf{u}}
\newcommand{\vz}{\mathbf{z}}
\newcommand{\vsigma}{\boldsymbol{\sigma}}
\newcommand{\vs}{\mathbf{s}}
\newcommand{\ve}{\mathbf{e}}
\newcommand{\vx}{\mathbf{x}}
\newcommand{\vy}{\mathbf{y}}
\newcommand{\mB}{\mathbf{B}}
\newcommand{\mF}{\mathbf{F}}
\newcommand{\gp}[2]{[#1]_{#2}}
\newcommand{\E}{\mathop{\mathbb{E}}}

\title{Indistinguishability Obfuscation from\\ Bilinear Maps and Local Pseudorandomness}
\author{Aparna Gupte\\ MIT\\ \href{mailto:agupte@mit.edu}{\texttt{agupte@mit.edu}}
\and Seyoon Ragavan\\ MIT\\ \href{mailto:sragavan@mit.edu}{\texttt{sragavan@mit.edu}}
\and Vinod Vaikuntanathan\\ MIT \& RESI\\ \href{mailto:vinodv@mit.edu}{\texttt{vinodv@mit.edu}}}
\date{\today}

\begin{document}
\pagenumbering{roman}
\maketitle

\begin{abstract}
We construct indistinguishability obfuscation (\iO{}) for all polynomial-size circuits from two assumptions: the sub-exponential hardness of the bilateral 2-Lin assumption on bilinear groups, and the existence of a sub-exponentially secure local pseudorandom generator (PRG) with polynomial stretch, that is, a PRG in $\NCz$. To our knowledge, this is the first construction of \iO{} with standard assumptions that uses no noisy linear-algebraic assumption of any kind (no LWE, LPN, or variants) and no multilinear maps of degree above two. The breakthrough works of Jain, Lin and Sahai (STOC 2021, EUROCRYPT 2022) additionally assume LPN over a large prime field.

Our construction follows the high-level template of Jain, Lin and Sahai. In their construction, LPN over a large prime field compresses pseudorandom bits for garbling while allowing degree-two decompression. We instead work with a \emph{structured-seed local PRG}: a polynomial-stretch generator of constant locality whose seed is sampled from uniform random bits and a short public string by a circuit of size quasi-linear in the seed length. We replace the LPN-based step by expressing the generator's outputs on a batch of seeds as public quadratic functions in one short private vector.
This representation requires no additional hardness assumption and uses a recursion over induced matchings, adapting the partitions of Alon, Moitra and Sudakov (STOC 2012) and the coded-caching delivery of Shanmugam, Tulino and Dimakis (ISIT 2017).

Our general theorem gives indistinguishability obfuscation from bilateral 2-Lin and a structured-seed local PRG under sub-exponential security, with security on a constant fraction of the generator’s public indices sufficient.
We construct the structured-seed local PRG from the local functions with noise (LFN) assumption of Ragavan, Vafa and Vaikuntanathan (TCC 2024). As observed in that work, LFN follows from a polynomial-stretch local PRG with a uniform seed, giving the main result. As also observed in that work, LFN also follows from the hardness of sparse LPN over \(\mathbb F_2\), giving another instantiation of \iO{} from bilateral 2-Lin and sparse LPN over \(\mathbb F_2\). The constants are astronomically large, so the result is one of feasibility.
\end{abstract}

\newpage
\input{ai_statement}
\newpage
\tableofcontents
\newpage
\pagenumbering{arabic}

\input{sec-intro}
\input{sec-overview}
\input{sec-prelims}
\input{sec-sprg}
\input{sec-tools}
\input{sec-bilinear}
\input{sec-warmup}
\input{sec-delegation}
\input{sec-fe}
\input{sec-fe-security}
\input{sec-main-proof}
\input{sec-instances}
\input{sec-discussion}

\bibliographystyle{alpha}
\bibliography{refs}
\end{document}

%% file: obfuscation-pairings-local-prg-source/leanlinks.tex
\providecommand{\leanextra}[4]{}

\leanentry{conv:ttc-normalize}{conv\_ttc\_normalize}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/conv_ttc_normalize.lean\#L25-L35}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/conv_ttc_normalize.lean\#L392-L478}{full}
\leanentry{cor:decision-sparse-lpn}{cor\_decision\_sparse\_lpn}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/cor_decision_sparse_lpn.lean\#L46-L76}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/cor_decision_sparse_lpn.lean\#L598-L599}{full}
\leanentry{cor:descents}{cor\_descents}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/cor_descents.lean\#L34-L64}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/cor_descents.lean\#L28-L55}{full}
\leanentry{cor:layer-realise}{cor\_layer\_realise}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/cor_layer_realise.lean\#L25-L32}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/cor_layer_realise.lean\#L351-L353}{full}
\leanentry{cor:lfn}{cor\_lfn}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/cor_lfn.lean\#L45-L70}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/cor_lfn.lean\#L50-L50}{full}
\leanentry{cor:local-prg}{cor\_local\_prg}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/cor_local_prg.lean\#L45-L67}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/cor_local_prg.lean\#L120-L120}{full}
\leanentry{cor:main-poly}{cor\_main\_poly}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/cor_main_poly.lean\#L32-L42}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/cor_main_poly.lean\#L17-L23}{full}
\leanentry{cor:main-subexp}{cor\_main\_subexp}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/cor_main_subexp.lean\#L36-L47}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/cor_main_subexp.lean\#L17-L23}{full}
\leanentry{cor:tile}{cor\_tile}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/cor_tile.lean\#L34-L51}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/cor_tile.lean\#L21-L55}{full}
\leanentry{def:arith-node}{def\_arith\_node}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/def_arith_node.lean\#L21-L42}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/def_arith_node.lean\#L20-L38}{full}
\leanentry{def:connector-trees}{def\_connector\_trees}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/def_connector_trees.lean\#L21-L33}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/def_connector_trees.lean\#L16-L21}{full}
\leanentry{def:descent-forest}{def\_descent\_forest}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/def_descent_forest.lean\#L23-L50}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/def_descent_forest.lean\#L20-L44}{full}
\leanentry{def:digits}{def\_digits}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/def_digits.lean\#L20-L35}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/def_digits.lean\#L18-L26}{full}
\leanentry{def:exp-garbling}{def\_exp\_garbling}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/def_exp_garbling.lean\#L24-L96}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/def_exp_garbling.lean\#L78-L150}{full}
\leanentry{def:fe-scheme}{def\_fe\_scheme}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/def_fe_scheme.lean\#L30-L54}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/def_fe_scheme.lean\#L20-L50}{full}
\leanentry{def:instruction-list}{def\_instruction\_list}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/def_instruction_list.lean\#L87-L97}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/def_instruction_list.lean\#L20-L67}{full}
\leanentry{def:io}{lem\_two\_stage}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_two_stage.lean\#L19-L30}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_two_stage.lean\#L13-L49}{full}
\leanentry{def:local-variables}{def\_local\_variables}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/def_local_variables.lean\#L24-L50}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/def_local_variables.lean\#L18-L42}{full}
\leanentry{def:open-power}{def\_open\_power}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/def_open_power.lean\#L28-L52}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/def_open_power.lean\#L16-L33}{full}
\leanentry{def:partition}{def\_partition}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/def_partition.lean\#L21-L60}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/def_partition.lean\#L20-L39}{full}
\leanentry{def:routing-network}{def\_routing\_network}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/def_routing_network.lean\#L24-L29}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/def_routing_network.lean\#L18-L21}{full}
\leanentry{def:row-groups}{def\_row\_groups}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/def_row_groups.lean\#L20-L41}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/def_row_groups.lean\#L19-L30}{full}
\leanentry{def:schedule}{def\_schedule}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/def_schedule.lean\#L22-L37}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/def_schedule.lean\#L19-L27}{full}
\leanentry{def:schedule-general}{def\_schedule\_general}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/def_schedule_general.lean\#L19-L44}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/def_schedule_general.lean\#L17-L30}{full}
\leanentry{def:selector}{def\_selector}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/def_selector.lean\#L23-L53}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/def_selector.lean\#L18-L33}{full}
\leanentry{lem:bd-floors}{lem\_bd\_floors}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_bd_floors.lean\#L18-L33}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_bd_floors.lean\#L18-L22}{full}
\leanentry{lem:bilateral-width}{lem\_bilateral\_width}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_bilateral_width.lean\#L30-L40}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_bilateral_width.lean\#L71-L84}{full}
\leanentry{lem:canonical-description}{lem\_canonical\_description}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_canonical_description.lean\#L51-L72}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_canonical_description.lean\#L87-L100}{full}
\leanentry{lem:capacity}{lem\_capacity}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_capacity.lean\#L22-L29}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_capacity.lean\#L111-L136}{full}
\leanentry{lem:coinfix}{lem\_coinfix}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_coinfix.lean\#L11-L16}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_coinfix.lean\#L10-L15}{full}
\leanentry{lem:costs}{lem\_costs}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_costs.lean\#L57-L66}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_costs.lean\#L188-L191}{full}
\leanentry{lem:count}{lem\_count}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_count.lean\#L47-L52}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_count.lean\#L36-L127}{full}
\leanentry{lem:cross-descent}{lem\_cross\_descent}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_cross_descent.lean\#L57-L68}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_cross_descent.lean\#L115-L119}{full}
\leanentry{lem:cross-lists}{lem\_cross\_lists}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_cross_lists.lean\#L20-L31}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_cross_lists.lean\#L19-L23}{full}
\leanentry{lem:descent-terminates}{lem\_descent\_terminates}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_descent_terminates.lean\#L49-L64}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_descent_terminates.lean\#L160-L217}{full}
\leanentry{lem:digit-facts}{lem\_digit\_facts}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_digit_facts.lean\#L23-L35}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_digit_facts.lean\#L21-L68}{full}
\leanentry{lem:dims}{lem\_dims}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_dims.lean\#L22-L39}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_dims.lean\#L237-L258}{full}
\leanentry{lem:direct-test}{lem\_direct\_test}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_direct_test.lean\#L22-L38}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_direct_test.lean\#L108-L174}{full}
\leanentry{lem:dslpn-lfn}{lem\_dslpn\_lfn}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_dslpn_lfn.lean\#L20-L39}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_dslpn_lfn.lean\#L175-L195}{full}
\leanentry{lem:exp-garbling-correct}{lem\_exp\_garbling\_correct}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_exp_garbling_correct.lean\#L22-L43}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_exp_garbling_correct.lean\#L50-L68}{partial}
\leanentry{lem:exp-garbling-hybrid}{lem\_exp\_garbling\_hybrid}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_exp_garbling_hybrid.lean\#L40-L75}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_exp_garbling_hybrid.lean\#L24-L47}{full}
\leanentry{lem:fe-selective}{lem\_fe\_selective}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_fe_selective.lean\#L31-L43}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_fe_selective.lean\#L60-L85}{full}
\leanentry{lem:first-good}{lem\_first\_good}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_first_good.lean\#L37-L94}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_first_good.lean\#L232-L324}{full}
\leanentry{lem:forest-count}{lem\_forest\_count}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_forest_count.lean\#L41-L51}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_forest_count.lean\#L156-L200}{full}
\leanentry{lem:formula}{lem\_formula}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_formula.lean\#L31-L48}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_formula.lean\#L20-L28}{full}
\leanentry{lem:formula-encoding}{lem\_formula\_encoding}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_formula_encoding.lean\#L26-L66}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_formula_encoding.lean\#L873-L913}{full}
\leanentry{lem:group-params}{lem\_group\_params}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_group_params.lean\#L19-L34}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_group_params.lean\#L119-L158}{full}
\leanentry{lem:history-rows}{lem\_history\_rows}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_history_rows.lean\#L61-L66}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_history_rows.lean\#L43-L100}{full}
\leanentry{lem:hybrid}{lem\_hybrid}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_hybrid.lean\#L11-L15}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_hybrid.lean\#L11-L26}{full}
\leanentry{lem:layer}{lem\_layer}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_layer.lean\#L99-L120}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_layer.lean\#L19-L20}{full}
\leanentry{lem:lengths}{lem\_lengths}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_lengths.lean\#L26-L59}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_lengths.lean\#L20-L34}{full}
\leanentry{lem:lfn-dominate}{lem\_lfn\_dominate}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_lfn_dominate.lean\#L17-L30}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_lfn_dominate.lean\#L19-L51}{full}
\leanentry{lem:lfn-mono}{lem\_lfn\_mono}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_lfn_mono.lean\#L17-L33}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_lfn_mono.lean\#L61-L86}{full}
\leanentry{lem:lfn-to-sprg}{lem\_lfn\_to\_sprg}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_lfn_to_sprg.lean\#L33-L40}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_lfn_to_sprg.lean\#L133-L139}{full}
\leanentry{lem:list-length}{lem\_list\_length}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_list_length.lean\#L22-L31}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_list_length.lean\#L24-L30}{full}
\leanentry{lem:local-randomness}{lem\_local\_randomness}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_local_randomness.lean\#L34-L62}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_local_randomness.lean\#L89-L108}{full}
\leanentry{lem:masked-shares}{lem\_masked\_shares}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_masked_shares.lean\#L20-L28}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_masked_shares.lean\#L18-L21}{full}
\leanentry{lem:matching-identity}{lem\_matching\_identity}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_matching_identity.lean\#L22-L31}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_matching_identity.lean\#L126-L134}{full}
\leanentry{lem:matching-partition}{lem\_matching\_partition}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_matching_partition.lean\#L22-L43}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_matching_partition.lean\#L20-L32}{full}
\leanentry{lem:missing-entries}{lem\_missing\_entries}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_missing_entries.lean\#L23-L47}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_missing_entries.lean\#L20-L71}{full}
\leanentry{lem:modp-draw}{lem\_modp\_draw}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_modp_draw.lean\#L21-L36}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_modp_draw.lean\#L22-L49}{full}
\leanentry{lem:native-lengths}{lem\_native\_lengths}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_native_lengths.lean\#L21-L43}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_native_lengths.lean\#L22-L103}{full}
\leanentry{lem:node-costs}{lem\_node\_costs}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_node_costs.lean\#L57-L62}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_node_costs.lean\#L65-L123}{full}
\leanentry{lem:one-share-sim}{lem\_one\_share\_sim}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_one_share_sim.lean\#L32-L57}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_one_share_sim.lean\#L120-L131}{full}
\leanentry{lem:open-power-range}{lem\_open\_power\_range}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_open_power_range.lean\#L22-L37}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_open_power_range.lean\#L60-L79}{full}
\leanentry{lem:order}{lem\_order}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_order.lean\#L35-L46}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_order.lean\#L27-L50}{full}
\leanentry{lem:pattern-forms}{lem\_pattern\_forms}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_pattern_forms.lean\#L22-L59}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_pattern_forms.lean\#L20-L66}{full}
\leanentry{lem:post}{lem\_post}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_post.lean\#L11-L15}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_post.lean\#L10-L15}{full}
\leanentry{lem:prf-from-prg}{lem\_prf\_from\_prg}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_prf_from_prg.lean\#L28-L53}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_prf_from_prg.lean\#L23-L75}{full}
\leanentry{lem:prg-lfn}{lem\_prg\_lfn}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_prg_lfn.lean\#L21-L40}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_prg_lfn.lean\#L192-L208}{full}
\leanentry{lem:public-work}{lem\_public\_work}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_public_work.lean\#L25-L62}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_public_work.lean\#L25-L60}{full}
\leanentry{lem:quad-correct}{lem\_quad\_correct}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_quad_correct.lean\#L9-L19}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_quad_correct.lean\#L105-L169}{full}
\leanentry{lem:quad-instance}{lem\_quad\_instance}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_quad_instance.lean\#L21-L35}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_quad_instance.lean\#L71-L108}{full}
\leanentry{lem:rebucket}{lem\_rebucket}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_rebucket.lean\#L21-L43}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_rebucket.lean\#L53-L113}{full}
\leanentry{lem:root-decode}{lem\_root\_decode}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_root_decode.lean\#L23-L56}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_root_decode.lean\#L19-L69}{full}
\leanentry{lem:routing}{lem\_routing}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_routing.lean\#L185-L229}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_routing.lean\#L60-L61}{full}
\leanentry{lem:schedule}{lem\_schedule}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_schedule.lean\#L19-L48}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_schedule.lean\#L67-L148}{full}
\leanentry{lem:selector}{lem\_selector}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_selector.lean\#L32-L54}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_selector.lean\#L21-L34}{full}
\leanentry{lem:selector-correct}{lem\_selector\_correct}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_selector_correct.lean\#L21-L43}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_selector_correct.lean\#L22-L89}{full}
\leanentry{lem:selector-realization}{lem\_selector\_realization}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_selector_realization.lean\#L26-L113}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_selector_realization.lean\#L25-L152}{full}
\leanentry{lem:share-correct}{lem\_share\_correct}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_share_correct.lean\#L27-L56}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_share_correct.lean\#L400-L411}{full}
\leanentry{lem:share-switch}{lem\_share\_switch}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_share_switch.lean\#L32-L52}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_share_switch.lean\#L28-L117}{full}
\leanentry{lem:short-side}{lem\_short\_side}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_short_side.lean\#L23-L61}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_short_side.lean\#L21-L278}{full}
\leanentry{lem:sym-from-prg}{lem\_sym\_from\_prg}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_sym_from_prg.lean\#L28-L76}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_sym_from_prg.lean\#L98-L181}{full}
\leanentry{lem:tape-wiring}{lem\_tape\_wiring}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_tape_wiring.lean\#L27-L59}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_tape_wiring.lean\#L21-L56}{full}
\leanentry{lem:template-counts}{lem\_template\_counts}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_template_counts.lean\#L25-L47}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_template_counts.lean\#L19-L98}{full}
\leanentry{lem:tile-schedule}{lem\_tile\_schedule}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_tile_schedule.lean\#L21-L40}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_tile_schedule.lean\#L178-L201}{full}
\leanentry{lem:triangular-mask}{lem\_triangular\_mask}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_triangular_mask.lean\#L44-L50}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_triangular_mask.lean\#L219-L223}{full}
\leanentry{lem:weighted-descent}{lem\_weighted\_descent}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_weighted_descent.lean\#L52-L68}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_weighted_descent.lean\#L119-L127}{full}
\leanentry{lem:xor-generator}{lem\_xor\_generator}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/lem_xor_generator.lean\#L27-L41}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/lem_xor_generator.lean\#L25-L85}{full}
\leanentry{rem:prg-from-hypothesis}{rem\_prg\_from\_hypothesis}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/rem_prg_from_hypothesis.lean\#L56-L128}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/rem_prg_from_hypothesis.lean\#L20-L39}{partial}
\leanentry{rem:sprg-strength}{rem\_sprg\_strength}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/rem_sprg_strength.lean\#L50-L79}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/rem_sprg_strength.lean\#L38-L67}{full}
\leanentry{thm:compiler}{thm\_compiler}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/thm_compiler.lean\#L34-L59}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/thm_compiler.lean\#L595-L596}{full}
\leanentry{thm:fe-1key}{thm\_fe\_1key}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/thm_fe_1key.lean\#L45-L74}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/thm_fe_1key.lean\#L72-L174}{full}
\leanentry{thm:fe-correct}{thm\_fe\_correct}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/thm_fe_correct.lean\#L24-L32}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/thm_fe_correct.lean\#L19-L32}{full}
\leanentry{thm:fe-sublinear}{thm\_fe\_sublinear}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/thm_fe_sublinear.lean\#L28-L50}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/thm_fe_sublinear.lean\#L109-L164}{full}
\leanentry{thm:main}{thm\_main}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/thm_main.lean\#L43-L61}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/thm_main.lean\#L28-L102}{full}
\leanentry{thm:univ}{thm\_univ}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/thm_univ.lean\#L12-L22}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Proofs/thm_univ.lean\#L251-L252}{full}
\leanentry{asm:bilateral-2lin}{asm\_bilateral\_row}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/Assumptions/asm_bilateral_row.lean\#L12-L16}{}{def}
\leanentry{asm:lfn}{asm\_lfn}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Statements/Assumptions/asm_lfn.lean\#L25-L109}{}{def}
\leanentry{asm:local-prg}{LocalPRGFamily.SourceAt}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Defs/Theorem/LocalPRGInstance.lean\#L33-L56}{}{def}
\leanentry{conv:model}{circuitSize}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Defs/Circuits.lean\#L31-L37}{}{def}
\leanentry{def:a-star}{feAbsorptionExponent}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Defs/Theorem/MainConstruction.lean\#L115-L135}{}{def}
\leanentry{def:compiled-wiring}{AtLength.tapeWiring}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Defs/SPRG/CompiledWiring.lean\#L26-L52}{}{def}
\leanentry{def:output-matrix}{def\_output\_matrix}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Defs/OutputMatrix/OutputMatrix.lean\#L30-L59}{}{def}
\leanentry{def:params}{Instance}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Defs/FE1/Parameters.lean\#L25-L111}{}{def}
\leanentry{def:quad-scheme}{def\_quad\_scheme}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Defs/Quad.lean\#L12-L158}{}{def}
\leanentry{def:selective-game}{FEView}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Defs/FE.lean\#L54-L66}{}{def}
\leanentry{def:sharing}{def\_sharing}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Defs/Sharing.lean\#L95-L332}{}{def}
\leanentry{def:tape-form}{AtLength.tapeEval}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Defs/SPRG/TapeForm.lean\#L24-L52}{}{def}
\leanentry{def:fe-1key}{def\_fe\_1key}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Defs/FE.lean\#L14-L110}{}{def}
\leanentry{def:sprg}{def\_sprg}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Defs/SPRG/Hypothesis.lean\#L69-L223}{}{def}
\leanentry{def:main-obfuscator}{MainConstruction.obfuscator}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Defs/Theorem/MainConstruction.lean\#L140-L210}{}{def}
\leanentry{def:io}{def\_io}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Defs/IO.lean\#L24-L156}{}{def}
\leanentry{def:pairing-group}{def\_pairing}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Defs/Pairing.lean\#L13-L276}{}{def}
\leanentry{asm:decision-sparse-lpn}{SparseLPNFamily.SourceAt}{https://github.com/sragavan99/obfuscation-pairings-local-prg/blob/6423b00a67cb21592829fea28e4c2d4d95909a5a/lean/Obfuscation/Defs/Theorem/SparseLPNInstance.lean\#L32-L49}{}{def}

%% file: obfuscation-pairings-local-prg-source/ai_statement.tex
\phantomsection
\section*{Statement on AI Use}
\addcontentsline{toc}{section}{Statement on AI Use}
The results in this paper were found, proved and written up with extensive use of AI models, and most of the mathematics came from them. This statement describes how the work was done and how its claims were checked. The authors are responsible for the paper, including any errors.

\paragraph{Digestion and exposition.}
Over the next few months, the authors will check the paper in full, improve its exposition, and give talks explaining the paper.

\paragraph{Research.}
The research ran from 12 to 18 December 2026, as part of a project that sought cryptographic primitives from new sets of known assumptions. The authors chose the targets and the assumptions that could be used, and decided which results to pursue. Models acting as research managers wrote briefs for long autonomous runs of other models and had each delivery read by independent model instances. The construction came from three such runs, each building on the one before: the first gave \iO{} from bilateral 2-Lin and a local PRG, the second the same result from sparse LPN, and the third, briefed with a hypothesis covering both that the authors asked for, removed the condition on the depth of the seed sampler and gave \cref{thm:main}. The write-up began on 17 December 2026.

\paragraph{Models.}
The three runs used GPT-6.3 Astra. Claude Opus 5.5, Claude Fable 5.2 and Claude Fable 5.1 served as research managers. Claude Opus 5.5 coordinated and drafted the write-up, with writers and checkers that were fresh model instances. GPT-6.3 Astra and a Claude model searched the literature. GPT-6 Astra audited the paper, and GPT-6 Astra and Claude models audited the Lean statements. GPT-6.2 Sol formalised the paper in Lean, in runs coordinated by Claude Opus 5.5.

\paragraph{Checking.}
Every proof that the paper gives anew was checked by fresh model instances, and repairs were checked again. Clean-room audits by GPT-6 Astra from frozen copies of the paper, and delta audits after the repairs, checked the pairing assumption and its uses, the warm-up, and the introduction and overview against the body; the warm-up of \cref{sec:warmup}, which is not formalised, is given as a sketch. \Cref{thm:main} and everything it uses are formalised in Lean~4, in the repository \repourl: 74 of the paper's 93 labelled theorems, lemmas and corollaries, \cref{thm:main} and all its corollaries among them, are stated and proved there with only the standard axioms of Lean, every Lean statement was audited against the paper, and Lean's kernel checker replayed the whole library. The numbers in the paper were recomputed by script, and the scripts are at \repourl. The authors have not yet checked the proofs line by line.

\paragraph{Writing.}
This paper was drafted by Claude Opus 5.5 from the runs' files and the checked write-ups, under a writing workflow that the authors set up, and its citations were checked against the sources. The authors decided its scope, structure, notation and presentation, and every point raised in review. Access to the models was funded as described in the acknowledgements.

%% file: obfuscation-pairings-local-prg-source/sec-intro.tex
\section{Introduction}\label{sec:intro}

An indistinguishability obfuscator~\cite{BGIRSVY01,GR07} is a probabilistic algorithm $\Obf$ that maps a circuit $C$ to a circuit that computes the same function, such that for any two circuits $C_0,C_1$ of the same size that compute the same function, $\Obf(C_0)$ and $\Obf(C_1)$ are computationally indistinguishable. Since the first candidate~\cite{GGHRSW13} and the punctured-programming technique of Sahai and Waters~\cite{SW14}, indistinguishability obfuscation (\iO{}) has been shown to imply much of cryptography, and new hardness results beyond it~\cite{SW14,BZ14,KLW15,BPR15}. The main question about it is which assumptions suffice.

After a decade of work~\cite{GGHRSW13,GGH13,AJ15,BV15,Lin16,LV16,AS17,Lin17,LT17,BCFG17,AJS18,LM18,Agr19,JLMS19,AJLMS19,JLS19,Gay20,GQ20,Wee20,GJLS21}, Jain, Lin and Sahai~\cite{JLS21} constructed \iO{} from the sub-exponential hardness of four well-founded assumptions: an assumption on bilinear groups, learning with errors (LWE), learning parity with noise (LPN) over a large prime field $\F_p$, and the existence of a pseudorandom generator (PRG) of polynomial stretch in $\NCz$. In~\cite{JLS22} they removed LWE. Ragavan, Vafa and Vaikuntanathan~\cite{RVV24} replaced the PRG in $\NCz$ by sparse LPN over $\F_2$, and more generally by the assumption that local functions with noise (LFN) look random. Every one of these constructions fundamentally relies on LPN over a large field. Jain, Lin and Sahai ask which of their assumptions are essential~\cite[Sec.~1.4]{JLSICM}.

We show that LPN over a large field is not needed: \iO{} follows from a bilinear-group assumption and a local PRG with a structured seed, which LFN provides with the uniform algorithms specified below. Instantiated with a local PRG with a uniform seed, the construction uses no noisy linear-algebraic assumption at all.

\subsection{Our results}\label{sec:results}

The abstraction underlying our result is a \emph{structured-seed local PRG}. Structured-seed PRGs whose seed is produced by a fast sampler were defined for \iO{} by~\cite{RVV24}, with constant degree over~$\mathbb{Z}$, and concurrently, with constant locality and under the name we use, by~\cite{ABCM25}; our version is stated concretely in the body (\cref{def:sprg}), lets the sampler read a short public string computed from the index, and expresses security on part of the indices by a weight (\cref{rem:sprg-comparison}).

\begin{definition}[Structured-seed local PRG, a variant of the notions of~\cite{RVV24,ABCM25}; informal version of \cref{def:sprg}]\label{def:intro-sprg}\leanformal[variant]{def:sprg}
Let $d\ge1$ be an integer and $\tau>0$ a rational. A \emph{structured-seed local PRG} with arity $d$ and stretch $\tau$ consists of polynomial-time algorithms $\IdSamp$, $\Wire$ and $\SdSamp$:
\begin{itemize}[nosep]
\item $\IdSamp(1^m)$ outputs a public \emph{index} $I$; for each $i\le\lfloor m^{1+\tau}\rfloor$, $\Wire(I,i)$ names $d$ addresses in $[m]$ and a truth table on $d$ bits. This defines $G_I\colon\{0,1\}^m\to\{0,1\}^{\lfloor m^{1+\tau}\rfloor}$, whose $i$th output bit is that truth table applied to the seed bits at those addresses.
\item The seed $\vsigma\in\{0,1\}^m$ need not be uniform: $\SdSamp(1^m,\pi(I))$ computes it from a uniform random tape and a public string $\pi(I)$, computed from the index in polynomial time. The string, the tape and the circuit of $\SdSamp$ have quasi-linear size, $m\cdot\polylog(m)$; its running time, and the time to print its circuit, need only be polynomial.
\end{itemize}
For $\theta\in(0,1]$, the family is \emph{sub-exponentially secure with mass $\theta$} if there is a constant $c>0$ such that, for every polynomial $Q$ and all large $m$, there is a weight $g$ from indices to $[0,1]$, with $\E g(I)\ge\theta$, such that every test $F$ of size at most $Q(m)$ has
\[
\Bigl|\E\bigl[g(I)\bigl(F(I,G_I(\vsigma))-F(I,U)\bigr)\bigr]\Bigr|\le2^{-m^{c}},
\]
where $\vsigma\leftarrow\SdSamp(1^m,\pi(I))$ and $U$ is uniform. The exponent $c$ is fixed before $Q$. The weight, and how large $m$ must be, may depend on $Q$, but one weight serves every test of size at most $Q(m)$; it is never computed.
\end{definition}

\Cref{def:sprg} states security concretely, for each test size and advantage bound; the form above is the one that \cref{cor:main-poly} assumes. A local PRG with polynomial stretch is the case of the identity sampler and $\theta=1$ (weight $1$ on every index, which is the usual security, on average over the index). A family whose index law is a mixture $\mu\cdot\mathsf{Good}+(1-\mu)\cdot\mathsf{Bad}$ with security on $\mathsf{Good}$, as in~\cite{RVV24}, is secure with mass any constant $\theta\le\mu$ (\cref{rem:sprg-mixtures}). There is no condition on the depth of the seed sampler.

Our group assumption is the bilateral 2-Lin assumption of~\cite{Wee20}. A group generator on input $1^\kappa$ outputs the description $\Gamma$ of a bilinear group $(\G_1,\G_2,\G_T)$ of prime order $p$, with $\log p=\Theta(\kappa)$, in which $\gp{a}{s}$ denotes the element of $\G_s$ with discrete logarithm $a$ (to a fixed generator), entrywise for vectors and matrices. The assumption says that, for a uniform $\mB\in\F_p^{2\times3}$, $\vv\in\F_p^2$ and $\vu\in\F_p^3$,
\[
\bigl(\Gamma,\gp{\mB}{1},\gp{\vv^\top\mB}{1},\gp{\mB}{2},\gp{\vv^\top\mB}{2}\bigr)\approx\bigl(\Gamma,\gp{\mB}{1},\gp{\vu^\top}{1},\gp{\mB}{2},\gp{\vu^\top}{2}\bigr).
\]
It is \emph{sub-exponentially hard} if there is a constant $c'>0$ such that, for every polynomial $Q$ and all large $\kappa$, every test of size at most $Q(\kappa)$ tells the two sides apart with advantage at most $2^{-\kappa^{c'}}$, where both probabilities include the draw of $\Gamma$; \cref{asm:bilateral-2lin} states it concretely. It is the decision linear assumption~\cite{BBS04} with a uniform matrix (the $\mathcal U_{3,2}$-MDDH assumption of~\cite{EHKRV13}), with the challenge in both source groups, as in~\cite[Sec.~1.2]{Wee20}. The group may be symmetric; there DLIN~\cite{BBS04} implies ours, and on asymmetric groups the bilateral DLIN assumption of~\cite{Gay20,GJLS21} does (\cref{rem:bilateral-vs-dlin}).

\begin{theorem}[Main theorem; \cref{thm:main} with \cref{cor:main-poly}]\label{thm:intro-main}\leanformal{thm:main,cor:main-poly}
Suppose that there is a structured-seed local PRG that is sub-exponentially secure with some constant mass $\theta>0$, and that bilateral 2-Lin is sub-exponentially hard. Then there is an indistinguishability obfuscator $\Obf$ for all circuits, with the following properties.
\begin{itemize}[nosep]
\item \emph{Correctness.} On every random tape, $\Obf(1^\lambda,C)$ is a circuit that computes the same function as $C$.
\item \emph{Efficiency.} $\Obf(1^\lambda,C)$ runs in time $\poly(\lambda,|C|)$.
\item \emph{Security.} For every polynomial $Q$ and all large $\lambda$, and for any two circuits $C_0,C_1$ of the same size that compute the same function, no test of size at most $Q(\lambda)$ distinguishes $\Obf(1^\lambda,C_0)$ from $\Obf(1^\lambda,C_1)$ with advantage more than $2^{-\lambda}$; in particular, the advantage is negligible.
\end{itemize}
\end{theorem}

In the body the theorem is stated concretely (\cref{thm:main}): for each test size, the advantage against the obfuscations of two equivalent circuits with $n$ input bits is at most $2^{n^2}\cdot\poly(\lambda,|C|)\cdot(\varepsilon_S+\varepsilon_P)$ plus a statistical term, where $\varepsilon_S$ and $\varepsilon_P$ bound the advantages of tests larger by $\poly(\lambda,|C|)$ against the PRG and against bilateral 2-Lin, at the parameters that $\Obf$ uses. The factor $2^{n^2}$ comes from the passage from functional encryption to obfuscation of~\cite{BV15}; it is the only exponential loss, and it does not depend on the size of the test. Both usual regimes follow (\cref{sec:main-proof}): \cref{cor:main-poly} gives \cref{thm:intro-main}, and \cref{cor:main-subexp} gives advantage at most $2^{-\lambda}$ against tests of size $2^{\lambda}$, for all large $\lambda$, when the PRG, with mass $\theta$, and bilateral 2-Lin have advantages $2^{-m^{\Omega(1)}}$ and $2^{-\kappa^{\Omega(1)}}$ against tests of size $2^{m^{\Omega(1)}}$ and $2^{\kappa^{\Omega(1)}}$. \Cref{thm:main} also allows the two circuits to be chosen by an adversary that passes state to the test.

\paragraph{Constructions.} LFN~\cite[Def.~8]{RVV24} says that one can sample a function $f$ from $N$ bits to $N^{1+\Omega(1)}$ bits, each of whose output bits depends on a constant number of input bits, such that $f(\mathbf{s})\oplus\mathbf{e}$ looks uniform given $f$, for a uniform $\mathbf{s}$ and Bernoulli noise $\mathbf{e}$ whose rate is a fixed negative power of $N$; as for the PRG, the law of $f$ need only be a mixture with mass $\mu$ on a good part, on which this holds. \Cref{asm:lfn} states LFN concretely, requiring one uniform polynomial-time sampler for the exact law of the public description, which lists the addresses and the truth table of each output bit; a uniform sampler whose descriptions have a uniform polynomial-time evaluator gives one of this form, at a polynomial cost in the test size. The sampler is an algorithm of our obfuscator. The convention in~\cite[Sec.~3.1]{RVV24} permits nonuniform algorithms. Sparse noise cannot be produced from uniform bits by a function of constant locality~\cite[Secs.~1 and~2.2]{RVV24}, so our generator from LFN (\cref{lem:lfn-to-sprg}) puts the noise into the structured seed in compressed form, in the spirit of the low-rank compression of sparse noise of~\cite{JLS21,JLS22}, as used in~\cite{RVV24}, whose decompression has constant degree but polynomial locality; ours has constant locality.

\begin{corollary}[\iO{} from LFN; informal version of \cref{cor:lfn}]\label{cor:intro-lfn}\leanformal{cor:lfn}
Suppose that LFN~\cite[Def.~8]{RVV24} holds with a uniform polynomial-time sampler and evaluator (\cref{asm:lfn} and the paragraph after it), with sub-exponential hardness against tests of polynomial size as in~\cite[Def.~1]{RVV24} (one exponent for all such tests), and that bilateral 2-Lin is sub-exponentially hard. Then there is an obfuscator with the properties of \cref{thm:intro-main}.
\end{corollary}

\begin{corollary}[Special cases; \cref{cor:local-prg,cor:decision-sparse-lpn}]\label{cor:intro-special}\leanformal{cor:local-prg,cor:decision-sparse-lpn}
If bilateral 2-Lin is sub-exponentially hard, then either of the following also gives an obfuscator with the properties of \cref{thm:intro-main}:
\begin{enumerate}[nosep,label=(\alph*)]
\item a local PRG (a PRG in $\NCz$) with polynomial stretch and a uniform seed, sub-exponentially secure as in \cref{def:intro-sprg}, on a constant fraction of its indices or on all of them;
\item decision sparse LPN over $\F_2$~\cite[Def.~7]{RVV24}, with the reading and hardness of LFN in \cref{cor:intro-lfn}.
\end{enumerate}
\end{corollary}

For (a) we use the generator itself, with the identity sampler; that a PRG in $\NCz$ also gives LFN, by adding noise, is the remark of~\cite{RVV24} after their Definition~8, and so is the observation that sparse LPN is LFN with a linear predicate. In~(a), as in \cref{def:intro-sprg}, the exponent of the advantage bound must be fixed before the polynomial bound on the test size; we claim nothing for a definition of sub-exponential security that lets it depend on the test. For~(b) we make no claim about which reading of decision sparse LPN holds. With hardness against tests of sub-exponential size instead, the assumptions of \cref{cor:intro-lfn,cor:intro-special} give the sub-exponential security of \cref{cor:main-subexp} (\cref{sec:instances}).

\paragraph{What is new.} To our knowledge, \cref{cor:intro-special}(a) gives the first construction of \iO{} with standard assumptions that uses no noisy linear-algebraic assumption of any kind: only bilateral 2-Lin on a bilinear group and a constant-locality PRG with polynomial stretch, both sub-exponentially secure, so no LWE, and no LPN over a large field, over $\F_2$ or with sparse samples. Earlier constructions that avoid such assumptions need multilinear maps or graded encodings of degree at least three~\cite{LV16}; the constructions from 5-linear and trilinear maps~\cite{AS17,Lin17,LT17} also use LWE. No instantiation of such encodings from established assumptions is known: the noise-free proposals are conditional on an open problem~\cite{BGK18}, rest on new and little-studied conjectures~\cite{Hua20,KS23}, or presuppose \iO{}~\cite{AFHLP16}, and on the noisy candidates the security reduction of~\cite{LV16} does not go through, because it uses a scalar multiplication that the known noisy candidates do not securely support~\cite[Sec.~1.3]{LV16}. The one construction from a bilinear map and a local-type PRG alone, with a block-wise 2-local PRG~\cite{LT17}, rests on a PRG assumption that was refuted at the stretch the construction needs~\cite{LV17,BBKK18}, and its authors withdrew the bilinear claim.

In general, \cref{thm:intro-main} needs only bilateral 2-Lin and a single structured-seed local PRG: no LPN over a large field (and, as already in~\cite{JLS22}, no LWE), and no condition on the sampler's depth. The closest prior result~\cite[Cor.~7.10]{RVV24} obtains \iO{} from DLIN together with LPN over a large field and two generators: a structured-seed PRG of polynomial locality and a separate PRG in $\NCz$ with a uniform seed and linear stretch. Applebaum, Bui, Couteau and Melissaris~\cite{ABCM25} also use LWE and LPN over a large field. For LFN with the uniform witnesses above, \cref{cor:intro-lfn} removes LPN over a large field from~\cite[Cor.~7.11]{RVV24}, which obtains \iO{} from LFN, LPN over a large field and DLIN. LFN and its instantiation by Goldreich's generator~\cite{Gol00} with Bernoulli noise are due to~\cite{RVV24}, who credit the generalisation to Jain, Lin and a TCC reviewer~\cite[fn.~5]{RVV24}. Our notion of a structured-seed local PRG is a variant of the notions of~\cite{RVV24,ABCM25} (\cref{rem:sprg-comparison} compares them clause by clause): among other differences, the Good/Bad mixture of~\cite{RVV24} becomes a weight, and our sampler reads a short public string computed from the index, where that of~\cite{RVV24} reads none of the index and that of~\cite{ABCM25} all of it. \Cref{tab:comparison} compares each result with the strongest earlier result of the same kind.

\begin{table}[!tbp]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}l l l c c@{}}
\toprule
Result & Bilinear groups & Pseudorandom generator & $\F_p$-LPN & LWE\\
\midrule
\multicolumn{5}{@{}l}{\emph{From a structured-seed PRG}}\\
\cite[Thm.~10.4]{GJLS21} & bilateral DLIN & structured-seed PRG (sPRG)$^{*}$ & & $\checkmark$\\
\cite[Cor.~7.10]{RVV24} & DLIN & SPRG (degree $O(1)$, locality $m^{\tau}$) & $\checkmark$ & \\
 & & \quad + PRG in $\NCz$ of linear stretch & & \\
\cref{thm:intro-main} & bilateral 2-Lin$^{\dagger}$ & structured-seed local PRG & & \\
\midrule
\multicolumn{5}{@{}l}{\emph{From LFN}}\\
\cite[Cor.~7.11]{RVV24} & DLIN & LFN & $\checkmark$ & \\
\cref{cor:intro-lfn} & bilateral 2-Lin$^{\dagger}$ & LFN$^{\S}$ & & \\
\midrule
\multicolumn{5}{@{}l}{\emph{From a PRG in $\NCz$}}\\
\cite{JLS21} & DLIN & PRG in $\NCz$ & $\checkmark$ & $\checkmark$\\
\cite{JLS22} & DLIN & PRG in $\NCz$ & $\checkmark$ & \\
\cite[Thm.~1, $L=2$]{LT17} & SXDH & block-wise 2-local PRG (refuted) & & $^{\ddagger}$\\
\cref{cor:intro-special}(a) & bilateral 2-Lin$^{\dagger}$ & PRG in $\NCz$ & & \\
\midrule
\multicolumn{5}{@{}l}{\emph{From sparse LPN over $\F_2$}}\\
\cite[Thm.~1]{RVV24} & DLIN & sparse LPN & $\checkmark$ & \\
\cite[Thm.~8.2]{ABCM25} & DLIN & sparse LPN with regular noise & $\checkmark$ & $\checkmark$\\
\cref{cor:intro-special}(b) & bilateral 2-Lin$^{\dagger}$ & decision sparse LPN & & \\
\midrule
\multicolumn{5}{@{}l}{\emph{From multilinear maps of degree $\ge3$}}\\
\cite{LV16} & \multicolumn{2}{l}{constant-degree graded encodings (joint-SXDH) + PRG in $\NCz$} & & \\
\cite[Thm.~1, $L=5$]{Lin17} & \multicolumn{2}{l}{5-linear maps (SXDH) + locality-5 PRG} & & $\checkmark$\\
\bottomrule
\end{tabular}
\caption{Constructions of \iO{} from bilinear maps (and, last, from multilinear maps), grouped by the kind of pseudorandomness assumed; every assumption is used at sub-exponential hardness. DLIN is on symmetric prime-order groups. ``SPRG'' is the structured-seed PRG of~\cite{RVV24}; its sampler has sublinear size. For~\cite{GJLS21} we cite Theorem~10.4 of the full version; its conference version assumes a different set. $^{*}$\cite{JLS21} obtain an sPRG from LPN over $\F_p$ and a PRG in $\NCz$. $^{\dagger}$The two-sided form of \cref{asm:bilateral-2lin}; \cref{rem:bilateral-vs-dlin} relates it to bilateral DLIN and to DLIN on symmetric groups. $^{\ddagger}$The bilinear case was withdrawn by its authors~\cite[Sec.~1]{LT17} after the attacks of~\cite{LV17,BBKK18}; the sources we read disagree on whether its public-key branch needs LWE. $^{\S}$Our LFN row uses a uniform sampler and evaluator (\cref{asm:lfn} and the paragraph after it). Multilinear maps of degree at least three have no instantiation from established assumptions (see ``What is new'').}
\label{tab:comparison}
\end{table}

\paragraph{Further constructions.} One remark points to a result whose proof is not included in this paper: the decisional sparse-function assumption of~\cite{ABW10}, with $\lfloor N^{1.1}\rfloor$ or more rows on $N$ input bits, also gives the hypothesis of \cref{thm:intro-main} (\cref{rem:further-instances}; for fewer rows we have only a sketch).

\paragraph{Concrete costs.} Our results are feasibility results; the constants are galactic, and we have not computed the scale at which the security bounds of \cref{cor:main-subexp,cor:main-poly} start to apply. \Cref{rem:galactic} gives the numbers we have. For instance, the single-key functional encryption scheme at the heart of the construction encrypts with a circuit of size $\poly(\lambda,|\vx|)\cdot s^{1-\delta}$ for functions of size $s$, where $\delta<2^{-223}$ for a PRG of arity $d=5$ and stretch $m^{1+\tau}$ with $\tau\in(1/2,1]$, and the bilinear decomposition of \cref{sec:ov-crux} saves anything only once the matrix dimension $M$ exceeds $2^{\lambda_{\mathsf{dir}}}$, where $\lambda_{\mathsf{dir}}$ is a public constant that, at the same parameters, has 178 bits.

\subsection{Our approach}\label{sec:approach}

Since \iO{} was reduced to functional encryption (FE)~\cite{AJ15,BV15}, a line of work has combined multilinear maps of some degree with a PRG computable in that degree, such as a PRG of that locality~\cite{Lin16,LV16,AS17,Lin17,LT17}, with LWE in most of these works. The difficulty is that only degree two is available from established assumptions, while a local PRG with polynomial stretch has locality at least five~\cite{MST03}. Jain, Lin and Sahai and their successors~\cite{JLS21,JLS22,RVV24} bridge this gap with LPN over a large field, which, informally, lets a bilinear map do the work of a higher-degree one. We show that the bridge needs no assumption when the PRG is evaluated in batch, on many seeds under one public wiring, as it can be here: then a bilinear map suffices.

\emph{The crux of our construction is the batch evaluation.} When one local PRG runs under one public wiring on many independent seeds, all its outputs are public bilinear forms in two short private vectors (the \emph{bilinear decomposition}, \cref{sec:ov-crux}). This saves length, and that alone is a substantial step. The decomposition is a structured-seed PRG in the sense of~\cite{GJLS21}, so in the framework of~\cite{JLS21,GJLS21}, with LWE also turning short ciphertexts into fast encryption, it already gives \iO{} from bilateral 2-Lin, a local PRG and LWE, with no LPN (\cref{thm:ov-warmup}; \cref{sec:warmup} sketches the proof). To remove LWE as well, we go one step further and hand the work of computing the private vectors to the decryptor, one level of pairing groups at a time (\cref{sec:ov-delegate}).

Two further ideas complete the construction. First, one structured-seed PRG serves everywhere a PRG must be composed with itself, because we run the trees of PRG applications on the seed sampler's \emph{uniform tapes}, and we absorb the mixture of good and bad indices by XOR over many independent indices (\cref{sec:ov-one-prg}). Second, the garbled circuit~\cite{Yao86} that the decryptor computes and evaluates takes its coins directly from the PRG's outputs, through a routing layout that makes every gate's coins local, and its rows are padded in the exponent of a pairing group (\cref{sec:ov-depth}). The only purpose of this second idea is to remove any condition on the depth of the seed sampler: it takes every PRG evaluation out of the encoded formulas. For a local PRG with a uniform seed, the decomposition and the delegation alone would suffice, though we do not formally prove this (\cref{sec:ov-depth}).

\Cref{fig:blocks} shows the building blocks next to those of the framework of~\cite{JLS22} as instantiated by~\cite{RVV24}.

\begin{figure}[p]
\centering
\resizebox{\linewidth}{!}{\input{fig-blocks}}
\caption{Building blocks of \iO{}. At \textsf{\textbf{OR}}, either input suffices. At \textsf{\textbf{AND}}, the construction uses both inputs. Each shaded box can be assumed directly. Dashed boxes in~(a) belong only to the earlier construction. (a)~The framework of~\cite{JLS22} as instantiated by~\cite{RVV24}, redrawn from~\cite[Figure~1]{RVV24} (we cite~\cite{KNT18} for their [KNT17, KNT22]); the prefix CF stands for ``combiner-friendly''; PPE, ARE, PRE, PHFE and PKFE are the preprocessed polynomial encoding, amortized randomized encoding, preprocessed randomized encoding, partially hiding FE and public-key FE of~\cite{JLS22}, and SPRG is the structured-seed PRG of~\cite{RVV24}. (b)~This work. In~(b) we obtain the PKFE and \iO{}; the other plain boxes are prior results. Step~1 (thick orange border) is ours apart from one round, which adapts the two techniques marked by dotted lines, from~\cite{AMS12} and~\cite{STD17} (a partition of the same kind, with this delivery step, is in~\cite{WPC+26}); to our knowledge, the recursion over addresses, its use for a local PRG's outputs and the delegation by levels are new (\cref{sec:ov-crux,sec:ov-delegate} give the credits). The route through LFN uses the uniform witnesses of \cref{asm:lfn}. Panel~(b) leaves out the garbled circuit inside the PKFE, which plays the role of the ARE, and two ingredients of the proof: step~2, which removes the depth condition on the seed sampler (\cref{sec:ov-depth}), and XOR over independent indices, which also gives, through trees of PRG applications, the one-time encryption and puncturable PRF that~\cite{BV15} needs (\cref{sec:ov-one-prg}). Two differences stand out: step~1 replaces the part that rests on LPN over $\F_p$, the PPE and its combination with the ARE into a PRE; and one structured-seed local PRG serves throughout, where~(a) needs a second, linear-stretch PRG in $\NCz$ for the garbling's pads. The quadratic FE of~\cite{Wee20} plays the role of the PHFE.}
\label{fig:blocks}
\end{figure}

\subsection{Related work}\label{sec:related}

\paragraph{Obfuscation and its reduction to functional encryption.} Barak et al.~\cite{BGIRSVY01} showed that virtual black-box obfuscation is impossible in general and defined \iO{}; Goldwasser and Rothblum~\cite{GR07} showed that it is the best possible obfuscation. Garg et al.~\cite{GGHRSW13} gave the first candidate, and Sahai and Waters~\cite{SW14} introduced punctured programming, with puncturable PRFs~\cite{BW13,KPTZ13,BGI14} built from the tree of~\cite{GGM86}; many applications followed, among them~\cite{BZ14,KLW15,BPR15}. Ananth and Jain~\cite{AJ15} and Bitansky and Vaikuntanathan~\cite{BV15} reduced \iO{} to functional encryption with compact or sublinear encryption, through multi-input FE~\cite{GGGJKLSSZ14} and through puncturable FE respectively; we use~\cite{BV15}. Related transformations include the lifting of FE for simple functions~\cite{AJS15}, the passage from sublinear ciphertexts to sublinear encryption time with LWE~\cite{LPST16a,LPST16b}, secret-key approaches~\cite{BNPW16,KNT18}, the relation between compactness and collusion resistance~\cite{LM16,GS16}, and the polynomial-loss reductions of~\cite{GPSZ17} from functional encryption to several applications of \iO{}. The size-to-time step of~\cite{LPST16a,LPST16b} has a published gap: it relies on succinct FE for all of $\mathsf{P/poly}$, which is not known from LWE~\cite[App.~C]{BDGM22}, as one of its authors confirms~\cite[fn.~15]{MPS25}; \cite[Thm.~5]{BDGM22} gives a fix that needs a shallow encryptor. Our main construction does not use this step; the warm-up of \cref{sec:warmup} does, for a shallow encryptor, through~\cite{GKPVZ13} and~\cite{BV15}.

\paragraph{From multilinear maps to constant degree.} The first candidates were built on graded encodings~\cite{BS03,GGH13,CLT13,GGH15}, with proofs relative to assumptions on them~\cite{PST14,GLSW15}; attacks on these encodings and on obfuscators built from them~\cite{CHLRS15,HJ16,MSZ16,CLLT17,CGH17,CVW18} motivated lowering the degree. Lin~\cite{Lin16} reduced the degree to a constant, using a local PRG and LWE; Lin and Vaikuntanathan~\cite{LV16} obtained \iO{} from a DDH-like assumption on constant-degree graded encodings and a PRG in $\NCz$; Ananth and Sahai~\cite{AS17} and Lin~\cite{Lin17} reached degree five, and in~\cite{Lin17} the degree equals the locality of the PRG. Bitansky, Lin and Paneth~\cite{BLP17} studied removing graded encodings from FE. Lin and Tessaro~\cite{LT17} reduced the degree to the block-locality of the PRG, which would have given \iO{} from bilinear maps; block-wise 2-local PRGs at the needed stretch were then broken~\cite{LV17,BBKK18}. Of these constructions with degree at least three, only~\cite{LV16} avoids LWE (\cite{Lin16,AS17,Lin17,LT17} assume it), and all of them need multilinear maps or graded encodings, whose noise-free proposals~\cite{BGK18,Hua20,KS23,AFHLP16} are not instantiations from established assumptions.

\paragraph{\iO{} without multilinear maps.} A second line replaced the PRG by weaker pseudorandom objects of low degree, combined with bilinear maps (or noisy linear FE) and LWE~\cite{AJS18,Agr19,LM18,JLMS19,AJLMS19,JLS19}. \cite{BHJKS19} broke the degree-two candidates for the objects of~\cite{AJS18,Agr19} and gave experimental evidence against that of~\cite{LM18}, and~\cite{AP20} attacked the noisy linear FE of~\cite{Agr19}. A gap was later found in the FE security amplification of~\cite{AJS18,AJLMS19,JKMS20}; see~\cite[fn.~12--13]{MPS25} and~\cite[Sec.~1]{ABG26}. A weaker amplification theorem~\cite[Thm.~5.1]{GJLS21} suffices for~\cite{JLS21}, and~\cite{ABG26} give a new FE amplifier. Our main construction uses no FE amplification; the warm-up uses that of~\cite[Thm.~5.1]{GJLS21}.

\paragraph{Well-founded assumptions.} Quadratic FE from pairings~\cite{BCFG17,Gay20,GQ20,Wee20}, in the matrix language of~\cite{EHKRV13}, is the base of the constructions closest to ours. Gay, Jain, Lin and Sahai~\cite{GJLS21} built \iO{} from bilateral DLIN, LWE and a structured-seed PRG (and, in their conference version, from new assumptions), and Jain, Lin and Sahai~\cite{JLS21} obtained the structured-seed PRG from LPN over a large field and a PRG in $\NCz$, which gave \iO{} from well-founded assumptions; \cite{JLS22} removed LWE; Ragavan, Vafa and Vaikuntanathan~\cite{RVV24} replaced the PRG in $\NCz$ by LFN; and Applebaum et al.~\cite{ABCM25} introduced structured-seed local PRGs, built them from sparse LPN, and obtained \iO{} with LWE, LPN over a large field and a decisional sparse-LPN variant. The book~\cite{Jain25} and the survey~\cite{JLSCACM} present this line, and LPN over a large field remains in all of it~\cite{BEWW26}. Recent related work includes pseudorandom obfuscation, which together with pairings gives \iO{}~\cite{BDJMMPV25}, and further approaches to \iO{}~\cite{BJS25,MPS25}.

\paragraph{Other approaches, and the assumptions we use.} A third line builds candidate \iO{} from lattices with circular-security or sampling assumptions~\cite{BDGM20,GP21,WW21,DQVWW21,BDGM22,CLW25,AMYY26}, some of which were attacked~\cite{HJL21,JLLS23}, and~\cite{AKY24,AKY26} study FE and \iO{} for pseudorandom functionalities. Our PRG assumptions have been studied for a long time. Local PRGs go back to Goldreich's candidate one-way function~\cite{Gol00}; their security has been examined through attacks and evidence~\cite{MST03,CEMT09,BQ09,ABR12,OW14,AL16,LV17b,Una23,BKR23,HS26}, stretch and locality~\cite{App13,AK19}, and a survey~\cite{App15}. Sparse LPN goes back to~\cite{Ale03,ABW10}, with a linear-stretch PRG in $\NCz$~\cite{AIK08}, structured-seed local PRGs~\cite{ABCM25} and search-to-decision reductions~\cite{TV26}; dense LPN is the assumption of~\cite{BFKL93}, and the relation between sparse and dense noisy equations is studied in~\cite{BBTV25}. LFN is due to~\cite{RVV24}.

\paragraph{Techniques.} The credits for the techniques of the construction are given where they are used in \cref{sec:overview}: garbling inside pairing-based FE~\cite{JLS22,RVV24}, label-linear pads in a group exponent~\cite{GHV10,HvdHJ25}, routing networks~\cite{Val76,Ben64,Wak68,PS94,BCGT13,JMV15}, one wiring for many seeds~\cite{Lin17,App13,JLS22,RVV24}, and XOR over fraction-secure generators~\cite{RVV24}, related to the combination of FE instances in~\cite{JLS22,LM18,JMS20}.

\subsection{Organization}\label{sec:organization}

\Cref{sec:overview} explains the construction around its main step; it is the place to start, with the worked example of \cref{sec:ov-crux}. \Cref{sec:prelims} fixes notation and the parameters of the construction, and recalls \iO{}, FE, bilinear groups and the quadratic FE of~\cite{Wee20}. \Cref{sec:sprg} defines structured-seed local PRGs. \Cref{sec:tools} collects tools: XOR over independent indices, the routing layout, the output matrix, garbling with pads in the exponent, and the encoding and sharing of formulas. \Cref{sec:bilinear} proves the bilinear decomposition, the main lemma. One round of it adapts the induced-matching delivery of~\cite{STD17} to a partition in the style of~\cite{AMS12}; the recursion over addresses is, to our knowledge, new. \Cref{sec:warmup} sketches the proof of the warm-up theorem of \cref{sec:ov-crux}, which uses the decomposition with LWE. \Cref{sec:delegation} delegates the private sums, \cref{sec:fe} builds the single-key FE scheme, and \cref{sec:fe-security} proves it secure. \Cref{sec:main-proof} proves \cref{thm:main} with~\cite{BV15} and derives both regimes, and \cref{sec:instances} constructs structured-seed local PRGs from LFN, a local PRG and decision sparse LPN, and states the corollaries. \Cref{sec:discussion} discusses open questions. A first reading can take \cref{sec:tools} on trust and skip the counts at the end of \cref{sec:bilinear}.\footnote{Statements marked with a green badge are stated and proved in Lean, and the badge links to the Lean statement and its proof; `variant' and `partial' mark Lean statements that differ, as noted at the statement, and `formal version' marks an informal statement whose formal version is formalised.}

\subsection{Acknowledgements}\label{sec:ack}
The authors thank Neekon Vafa and Megha Hegde for useful discussions and collaborations. We also thank Aayush Jain, Rachel Lin, and an anonymous TCC 2024 reviewer for pointing us to the LFN assumption which made~\cite{RVV24} more general and also features in this work.

The Lean formalisation of this project partly builds on the cryptography formalisation effort of TCSlib, which AG and SR are involved in. AG and SR thank Venkatesan Guruswami and Shilun Li for having them on board for the project, and Frederick Dehmel, Jason Dong, and the other contributors of TCSlib for working together on the complexity and cryptography formalisation.

The authors' access to ChatGPT (Pro subscription and API tokens) was supported by RESI, the UK AISI alignment project, and the Simons Institute for the Theory of Computing; and to Claude (Ultra subscription and API tokens) by RESI and Jane Street. All three authors were supported by NSF CNS-2534400, and SR was supported in part by Jane Street.

%% file: obfuscation-pairings-local-prg-source/fig-blocks.tex
\begin{tikzpicture}[
  font=\scriptsize,
  >={Stealth[length=1.6mm]},
  box/.style={draw, rounded corners=2pt, align=center, inner sep=2pt, minimum height=8mm, text width=#1},
  box/.default=18mm,
  asm/.style={box=#1, fill=blue!13},
  asm/.default=18mm,
  new/.style={box=#1, draw=orange!85!black, line width=1.1pt},
  new/.default=18mm,
  gone/.style={box=#1, dashed, draw=black!50, text=black!65},
  gone/.default=18mm,
  lab/.style={font=\tiny, inner sep=1pt, align=center},
  note/.style={font=\tiny\itshape, text=black!60, align=center},
  gate/.style={draw=black!80, rounded corners=4pt, fill=white,
    font=\sffamily\bfseries\scriptsize, inner xsep=3pt, inner ysep=1.3pt},
  input/.style={draw=black!80, rounded corners=2pt},
  arr/.style={->, draw=black!80},
  credit/.style={densely dotted, draw=black!75, line width=0.7pt},
]
\def\cA{0}\def\cB{2.0}\def\cC{4.0}\def\cD{6.0}\def\cM{3.0}
\def\rO{0}\def\rI{-1.7}\def\rII{-3.85}\def\rIII{-6.15}\def\rIV{-7.9}\def\rV{-9.65}\def\rVI{-10.95}

\begin{scope}
\node[font=\small] at (\cM,1.05) {(a) \cite{JLS22} as instantiated by \cite{RVV24}};
\node[asm] (aPRG) at (\cB-0.12,\rO) {Poly-stretch PRG in $\NCz$};
\node[asm] (aSLPN) at (\cC+0.12,\rO) {Sparse LPN over $\F_2$};
\node[asm] (aLFN) at (\cM,\rI) {LFN};
\node[gone,fill=blue!13] (aLPN) at (\cA,\rII) {LPN over $\F_p$};
\node[box] (aSPRG) at (\cB,\rII) {Poly-stretch degree-$O(1)$ SPRG};
\node[gone] (aLin) at (\cC,\rII) {Linear-stretch PRG in $\NCz$};
\node[asm] (aDLIN) at (\cD,\rII) {DLIN};
\node[gone] (aPPE) at (\cA,\rIII) {PPE};
\node[box] (aARE) at (\cM,\rIII) {(CF)ARE};
\node[box] (aPHFE) at (\cD,\rIII) {PHFE};
\node[gone] (aPRE) at (\cM,\rIV) {(CF)PRE};
\node[box] (aPKFE) at (\cM,\rV) {(CF)PKFE};
\node[box] (aiO) at (\cM,\rVI) {\iO{}};
\node[gate] (aLFNor) at (\cM,-0.86) {OR};
\draw[input] (aPRG.south) -- (aLFNor.west);
\draw[input] (aSLPN.south) -- (aLFNor.east);
\draw[arr] (aLFNor.south) -- node[lab,right]{\cite{RVV24}} (aLFN.north);
\draw[arr] (aLFN) -- node[lab,left,pos=0.4]{\cite[Thm.~4.1]{RVV24}} (aSPRG);
\draw[arr] (aLFN) -- node[lab,right,pos=0.4]{\cite{AIK08}} (aLin);
\draw[arr] (aLPN) -- node[lab,right,pos=0.3]{\cite[Thm.~4.2]{JLS22}} (aPPE);
\node[gate] (aAREand) at (\cM,\rIII+0.95) {AND};
\draw[input] (aSPRG.south) -- (aAREand.west);
\draw[input] (aLin.south) -- (aAREand.east);
\draw[arr] (aAREand.south) -- node[lab,right]{\cite[Thm.~5.1]{JLS22}} (aARE.north);
\draw[arr] (aDLIN) -- node[lab,right]{\cite{Wee20}} (aPHFE);
\node[gate] (aPREand) at (\cM,\rIV+0.88) {AND};
\draw[input] (aPPE.south) |- (aPREand.west);
\draw[input] (aARE.south) -- (aPREand.north);
\draw[arr] (aPREand.south) -- node[lab,right]{\cite[Thm.~6.1]{JLS22}} (aPRE.north);
\node[gate] (aPKFEand) at (\cM,\rV+0.88) {AND};
\draw[input] (aPHFE.south) |- (aPKFEand.east);
\draw[input] (aPRE.south) -- (aPKFEand.north);
\draw[arr] (aPKFEand.south) -- node[lab,left]{\cite[Lem.~7.1]{JLS22}} (aPKFE.north);
\draw[arr] (aPKFE) -- node[lab,right,align=left]{\cite[Sec.~7.4]{RVV24},\\ \cite{JMS20,KNT18}} (aiO);
\end{scope}

\draw[black!25] (7.15,1.3) -- (7.15,\rVI-0.55);

\begin{scope}[xshift=8.3cm]
\node[font=\small] at (\cM,1.05) {(b) This work};
\node[asm] (bPRG) at (\cB-0.12,\rO) {Poly-stretch PRG in $\NCz$};
\node[asm] (bSLPN) at (\cC+0.12,\rO) {Sparse LPN over $\F_2$};
\node[asm] (bLFN) at (\cM,\rI) {LFN};
\node[note] at (\cA-0.15,\rII-0.25) {no LPN\\ over $\F_p$};
\node[asm=36mm] (bSPRG) at (\cM,\rII) {Structured-seed local PRG with weighted security (\cref{def:sprg})};
\node[asm] (bLin) at (\cD,\rII) {Bilateral 2-Lin};
\node[new=26mm] (bS1) at (\cA+0.4,\rIII) {Step 1: recursion over addresses; delegation by levels\\[1pt] \textit{(replaces PPE and PRE)}};
\node[box=25mm] (bAMS) at (\cM+0.75,\rIII+0.8) {Induced-matching partition~\cite[Sec.~2.2]{AMS12}};
\node[box=25mm] (bSTD) at (\cM+0.75,\rIII-0.8) {Coded-caching\\ delivery~\cite[Sec.~2]{STD17}};
\node[box=15mm] (bQFE) at (\cD,\rIII) {Wee's quadratic FE};
\node[box=36mm] (bFE) at (\cM,\rV) {PKFE (\cref{thm:fe-1key})};
\node[box] (biO) at (\cM,\rVI) {\iO{}};
\node[gate] (bLFNor) at (\cM,-0.86) {OR};
\draw[input] (bPRG.south) -- (bLFNor.west);
\draw[input] (bSLPN.south) -- (bLFNor.east);
\draw[arr] (bLFNor.south) -- node[lab,right]{\cite{RVV24}} (bLFN.north);
\draw[arr] (bLFN.south) -- node[lab,right]{\cref{lem:lfn-to-sprg}} (bSPRG.north);
\draw[arr] (bLin) -- node[lab,right]{\cite[App.~A]{Wee20}} (bQFE);
\draw[arr] (bSPRG.south west) -- (bS1.north);
\draw[credit] (bAMS.west) -- ([yshift=3.5mm]bS1.east);
\draw[credit] (bSTD.west) -- ([yshift=-3.5mm]bS1.east);
\node[lab] at (\cM+0.75,\rIII) {one round of step~1};
\node[gate] (bPKFEand) at (\cM,\rV+0.97) {AND};
\draw[input] (bS1.south) |- (bPKFEand.west);
\draw[input] (bQFE.south) |- (bPKFEand.east);
\draw[arr] (bPKFEand.south) -- (bFE.north);
\draw[arr] (bFE) -- node[lab,right]{\cite{BV15}} (biO);
\end{scope}
\end{tikzpicture}

%% file: obfuscation-pairings-local-prg-source/sec-overview.tex
\section{Technical overview}\label{sec:overview}

The obstacle is degree: a pairing computes degree two, and a local PRG has higher degree. Earlier constructions bridge the gap with LPN over a large field. We write the PRG's outputs in degree two directly, by running it on many seeds under one public wiring, and we hand the work this leaves to the decryptor. With bilateral 2-Lin and a local PRG, the story has two parts and a generalisation:
\[
\begin{array}{r@{\quad}l@{\quad}l}
\text{length, \cref{sec:ov-crux}:} & \text{many seeds, one public wiring} & \Longrightarrow\ \text{\iO{} with LWE (\cref{thm:ov-warmup})};\\
\text{work, \cref{sec:ov-delegate}:} & \text{sums delegated to the decryptor} & \Longrightarrow\ \text{\iO{} without LWE};\\
\text{generality, \cref{sec:ov-one-prg}:} & \text{structured seeds, partial security} & \Longrightarrow\ \text{\cref{thm:intro-main}}.
\end{array}
\]
The two parts together are step~1 of \cref{fig:blocks}(b), the crux of the construction; step~2 (\cref{sec:ov-depth}), not drawn in the figure, is there only to remove the depth condition on the seed sampler, though the proof behind the second row uses it too: that step~1 alone suffices for a local PRG we do not formally prove (\cref{sec:ov-depth}). \Cref{sec:ov-setting} recalls what must be computed, and \cref{sec:ov-first} why one seed is not enough.

\subsection{The goal: a PRG's outputs in degree two}\label{sec:ov-setting}

\paragraph{From functional encryption to \iO{}.} A public-key FE scheme~\cite{BSW11} for circuits lets the holder of a key for $f$ learn $f(\vx)$ from an encryption of $\vx$, and nothing else. Bitansky and Vaikuntanathan~\cite{BV15} showed that \iO{} follows from a single-key, selectively secure FE scheme for all circuits whose \emph{encryption circuit} is sublinear in the size $s$ of the supported circuits: for some constant $\delta>0$,
\begin{equation}\label{eq:ov-bv15}
|\Enc(\pk,\cdot)|\le s^{1-\delta}\cdot\poly(\lambda,|\vx|).
\end{equation}
Their reduction loses a factor $2^{n^2}$ for $n$-bit inputs, which is why sub-exponential security is needed. Their proof~\cite[Thms.~3.2--3.3]{BV15} (Prop.~3.1, Claims~3.6--3.7; cf.\ their Remark~3.5) goes through for each adversary size, with a loss that does not depend on it, so we can cite it in concrete form (\cref{thm:bv15}). Our task is to build such an FE scheme.

\paragraph{What a pairing computes.} From bilateral 2-Lin, Wee~\cite{Wee20} (building on~\cite{BCFG17,Gay20}) gives a public-key FE scheme for quadratic functions. A ciphertext encrypts two private vectors, and a key for a matrix $\mF$ reveals exactly
\begin{equation}\label{eq:ov-quadfe}
\mathsf{ct}=\Enc(\vz_1,\vz_2),\ \ \mathsf{sk}_{\mF}\ \ \longmapsto\ \ \gp{(\vz_1\otimes\vz_2)^\top\mF}{T},\qquad |\mathsf{ct}|=O(|\vz_1|+|\vz_2|)\text{ group elements}.
\end{equation}
So the decryptor can learn any list of public quadratic forms in two private vectors, in the exponent of the target group.

\paragraph{What must be computed in degree two.} To obtain FE for all circuits one follows the template of~\cite{AJS15,Lin16,LV16}, as done inside pairing-based FE in~\cite{JLS22,RVV24}: the decryptor computes a garbled circuit~\cite{Yao86,BMR90} of $f$ on input $\vx$, and evaluates it.
\begin{itemize}[nosep]
\item With pads from a PRG in $\NCz$, a garbled circuit is a constant-degree function of $\vx$ and of its random coins, since each garbled gate reads a constant number of random strings~\cite{AIK06}.
\item The coins are as long as the circuit, so a sublinear ciphertext cannot contain them: they must be the output $G(\vsigma)$ of a PRG on a short private seed $\vsigma$.
\item So the decryptor must compute $\vsigma\mapsto G(\vsigma)$ in degree two. But a local PRG with polynomial stretch has locality at least five~\cite{MST03}, and in general its outputs have degree at least five in the seed; this is the gap that the constructions from multilinear maps faced~\cite{Lin17,LT17}.
\end{itemize}

\paragraph{How earlier constructions bridge the gap.} The constructions of~\cite{JLS21,GJLS21} use structured-seed PRGs: the seed has a public and a private part, together shorter than the output, and every output has degree $O(1)$ in the public part and degree two in the private part. Jain, Lin and Sahai~\cite{JLS21} built one from LPN over a large field $\F_p$ and a PRG in $\NCz$. With partially hiding FE on a pairing this gives short ciphertexts, but not sublinear encryption work, and~\cite{JLS21} use LWE to turn short ciphertexts into fast encryption.

Jain, Lin and Sahai~\cite{JLS22} removed LWE: their preprocessed polynomial encoding (PPE), built from LPN over $\F_p$, turns the PRG's seed, in sublinear time, into a public and a private part such that any constant-degree polynomial of the seed becomes a computation of constant degree in the public part and degree two in the private part~\cite[Sec.~2.1]{RVV24}; the seed is hidden under a homomorphic-style encoding~\cite{JLS22}.

Ragavan, Vafa and Vaikuntanathan~\cite{RVV24} observed that the framework of~\cite{JLS22} needs only two weaker objects in place of the PRG in $\NCz$, a structured-seed PRG (SPRG) of constant degree and a PRG in $\NCz$ of linear stretch, and obtained both from LFN; they keep the PPE from LPN over $\F_p$ (\cref{fig:blocks}(a)). So LPN over a large field is the core of every one of these constructions, and LWE an optional gadget on top. Our construction replaces that core: for a local PRG evaluated in batch, on many seeds under one public wiring, the outputs can be written in degree two with no assumption (\cref{sec:ov-crux}). This serves batch evaluation of one local function, not every polynomial of higher degree.

\subsection{The direct encoding of one seed does not compress}\label{sec:ov-first}

The direct approach, one seed and its outputs written as quadratic forms, gives no compression. Output $i$ of a $d$-local PRG applies a truth table to $d$ bits of the seed $\vsigma\in\{0,1\}^m$, so over the integers it is a multilinear polynomial of degree at most $d$ in $\vsigma$, that is, a linear combination of entries of $(1\|\vsigma)^{\otimes d}$. Take $d$ even (a $d$-local generator is also $(d+1)$-local) and split the tensor power into two halves:
\begin{equation}\label{eq:ov-first}
G_I(\vsigma)_i=\bigl((1\|\vsigma)^{\otimes d/2}\otimes(1\|\vsigma)^{\otimes d/2}\bigr)^\top\mathbf f_i ,
\end{equation}
where the public column $\mathbf f_i$ holds the integer coefficients of that polynomial. So every output is a public bilinear form in $\vz_1=\vz_2=(1\|\vsigma)^{\otimes d/2}$.

The two vectors are long, while the stretch of a secure generator whose outputs have degree $d$ and few monomials is limited~\cite[Thm.~1.5]{BBKK18}:
\[
|\vz_1|+|\vz_2|=2(m+1)^{d/2},\qquad m^{1+\tau}\lesssim m^{d/2},
\]
where $\lesssim$ hides factors $2^{O(d)}$ and $\polylog(m)$. So for a single seed this encoding does not compress. This is a limit of the direct encoding: we do not claim that no short bilinear encoding of the outputs of one seed exists. Generators with a special ``block-wise'' structure of locality two would avoid the problem~\cite{LT17}, but they are broken at the stretch needed~\cite[Thm.~1.3]{BBKK18},~\cite[Thm.~1.1]{LV17}.

\subsection{Many seeds under one public wiring}\label{sec:ov-crux}

This subsection gives the length half of the main idea, and with it a first milestone, \iO{} with LWE. We run one local PRG, with one public index and hence one wiring, on $M$ independent seeds. The idea is to let one stored number serve many outputs. Outputs on different seeds that read a common address are recovered from one stored sum, up to terms left over, which form a smaller instance of the same problem with one address fewer; the next round treats them in the same way. Induced matchings make these terms fall into few, long lists, so that in the last round one stored number serves a whole list of seeds.

\paragraph{The target.} Let $\vsigma_1,\dots,\vsigma_M\in\{0,1\}^m$ be the seeds, with $m=M^{1-\alpha}$ for a small constant $\alpha>0$ (so that $M\le m^{1+\tau}$), and write $\sigma_j(a)$ for bit $a$ of seed $j$. We arrange the first $M$ outputs on each seed as an $M\times M$ \emph{output matrix} $\mathbf S$, with a row for each output and a column for each seed, and we want every entry as a public bilinear form in two short private vectors:
\begin{equation}\label{eq:ov-output-matrix}
S(i,j)=G_I(\vsigma_j)_i=(\vz_1\otimes\vz_2)^\top\mathbf f_{i,j}\quad(i,j\in[M]),\qquad |\vz_1|+|\vz_2|\le\poly(Y)\cdot M^{2-\gamma},
\end{equation}
with public columns $\mathbf f_{i,j}$ and a constant $\gamma>0$. There is room for this, since the $M^2$ entries come from only $Mm=M^{2-\alpha}$ seed bits. The factor $\poly(Y)$ stands for lower-order factors, polynomial in a scale parameter $Y$ that \cref{sec:ov-delegate} bounds in terms of the function size, the security parameter and the input length.

\paragraph{Two addresses are free; three are not.} If every output read only two bits of its seed, it would be a combination of $1$, the two bits and their product. Then $\vz_1=\vz_2=(1\|\vsigma_1\|\cdots\|\vsigma_M)$, all seeds side by side, would give \eqref{eq:ov-output-matrix} with length $2(Mm+1)\ll M^2$: this is \eqref{eq:ov-first} for $d=2$, written for all seeds at once. (A local PRG with polynomial stretch has locality at least five, \cref{sec:ov-setting}.) An output that reads three bits in general contains their product, and to split these three factors between an entry of $\vz_1$ and an entry of $\vz_2$, as nonempty disjoint subproducts, one of the two entries must be a product of two bits of one seed. There are about $Mm^2=M^{3-2\alpha}\ge M^2$ such products, so listing them saves nothing.

\paragraph{One product per output.} By \cref{sec:ov-first}, an output is a combination of at most $2^d$ monomials in the $d$ bits it reads. To keep the description short, we treat each output as a single product of $k$ bits of its seed,
\[
S(i,j)=\sigma_j(a_1(i))\,\sigma_j(a_2(i))\cdots\sigma_j(a_k(i)),
\]
where $a_1(i),\dots,a_k(i)\in[m]$ are the \emph{addresses} that row $i$ reads; for the outputs themselves, $k=d$. The construction works instead with products of the $0/1$ indicators $\mathbf 1[\sigma_j(a)=0]$ and $\mathbf 1[\sigma_j(a)=1]$, one copy of the matrix for each pattern of $k$ bits, which changes only constants. The $k$ bits may also come from $k$ different seed arrays, one for each factor; nothing changes.

\paragraph{The column factor.} A \emph{row group} is a set of rows that read the same first address. On a row group whose rows all read address $a$ first,
\[
S(i,j)=\sigma_j(a)\cdot P(i,j),\qquad P(i,j)=\sigma_j(a_2(i))\cdots\sigma_j(a_k(i)).
\]
The first factor, the \emph{column factor}, is the same bit of seed $j$ for every row of the row group, so it depends only on the column $j$. The \emph{remainder} $P(i,j)$ has one address fewer.

\paragraph{One private sum for a matching.} A \emph{matching} is a set of cells in distinct rows and distinct columns. For the three cells $(1,1)$, $(2,2)$, $(3,3)$ of a row group, we store the single number $\Sigma=P(1,1)+P(2,2)+P(3,3)$. Then
\[
S(1,1)=\sigma_1(a)\,\Sigma-\sigma_1(a)\,P(2,2)-\sigma_1(a)\,P(3,3),
\]
and $S(2,2)$ and $S(3,3)$ follow in the same way from the same $\Sigma$ and their own column factors. In general, for a matching $\mathcal M$ inside a row group we store one \emph{private sum} $\Sigma_{\mathcal M}=\sum_{(i',j')\in \mathcal M}P(i',j')$, and for every cell $(i,j)\in \mathcal M$,
\begin{equation}\label{eq:ov-matching}
S(i,j)=\sigma_j(a)\,\Sigma_{\mathcal M}-\sum_{(i',j')\in \mathcal M,\ (i',j')\ne(i,j)}\sigma_j(a)\,P(i',j').
\end{equation}
The first term is a seed bit times a stored number, which is bilinear, and the one private sum serves all $|\mathcal M|$ cells of the matching. We call the other terms \emph{cross terms}. The cells must lie in distinct columns: for two cells $(i,j)$ and $(i',j)$ of one column, the cross term $\sigma_j(a)P(i',j)$ would be the output $S(i',j)$ itself. So a matching has at most one cell for each seed, and this is why many seeds are needed: with one seed, a matching is a single cell and saves nothing.

\paragraph{Cross terms.} A cross term $\sigma_j(a)P(i',j')$ is a bit of seed $j$ times the other $k-1$ bits of seed $j'$ that row $i'$ reads: not an output, since it mixes two seeds, but shaped like one with one address fewer. Fix a row $i'$ and a column $j$ (the cross pair $(i',j)$, defined below). The cross terms with this row and this column, from all the matchings of the row group, share the multiplier $\sigma_j(a)$ and differ only in the seed $j'$, which runs over a \emph{list} $L(i',j)$ of seeds:
\[
\sigma_j(a)\cdot P(i',j'),\qquad j'\in L(i',j).
\]
So the cross terms form matrices of the same kind as $\mathbf S$, with one address fewer and a multiplier in front of each row (their rows come one from each row group, their columns from the lists; see below). The next round treats them as this round treats $\mathbf S$, and passes on its own cross terms, whose multipliers have one more bit. This is why rows are grouped by a shared address: the multiplier $\sigma_j(a)$ then depends only on the column $j$, so a whole list shares it.

\paragraph{The last round.} After $k-1$ rounds, a cross term is a multiplier, a product of $k-1$ seed bits, times the single bit $\sigma_{j'}(a_k(i'))$, for the seeds $j'$ of a list. We store the multiplier once, and it serves the whole list. So every output becomes a signed sum of terms of three kinds: a seed bit times a private sum, a stored multiplier times a seed bit, and a value stored directly, for the cells that lie in no matching in some round (below). The vector $\vz_1$ holds $1$ and the seed bits; the vector $\vz_2$ holds the stored numbers: the private sums of every round, the final multipliers and the values stored directly. Which terms appear, and with which signs, depends only on the public wiring. This rewriting, one address per round, is the \emph{bilinear decomposition} (\cref{sec:bilinear}).

\paragraph{A worked example.}
Take $M=4$ seeds of $m=7$ bits and $k=3$, with rows that read the addresses
\[
\bigl(a_1(i),a_2(i),a_3(i)\bigr)=(1,2,4),\ (1,2,5),\ (1,3,6),\ (1,3,7)\qquad\text{for }i=1,2,3,4.
\]
All four rows read address $1$ first, so they form one row group, with column factor $\sigma_j(1)$. In round 1 we take the diagonal $\mathcal M=\{(1,1),(2,2),(3,3),(4,4)\}$ and store
\[
\Sigma_{\mathcal M}=\sigma_1(2)\sigma_1(4)+\sigma_2(2)\sigma_2(5)+\sigma_3(3)\sigma_3(6)+\sigma_4(3)\sigma_4(7),
\]
so that, by \eqref{eq:ov-matching},
\[
S(1,1)=\sigma_1(1)\Sigma_{\mathcal M}-\sigma_1(1)\sigma_2(2)\sigma_2(5)-\sigma_1(1)\sigma_3(3)\sigma_3(6)-\sigma_1(1)\sigma_4(3)\sigma_4(7).
\]
The three cross terms share the multiplier $\sigma_1(1)$. They are the cells $(2,2)$, $(3,3)$ and $(4,4)$ of the $4\times4$ matrix with entries $\sigma_1(1)\,\sigma_j(a_2(i))\,\sigma_j(a_3(i))$, which has one address fewer (with a single row group we keep its four rows together; the construction takes one row from each of many row groups). In round 2 we collect its rows by their second address, rows $1,2$ (address $2$) and rows $3,4$ (address $3$), take the matchings $\mathcal M'=\{(1,4),(2,2)\}$ and $\mathcal M''=\{(3,3),(4,4)\}$, and store
\[
\Sigma_{\mathcal M'}=\sigma_1(1)\sigma_4(4)+\sigma_1(1)\sigma_2(5),\qquad
\Sigma_{\mathcal M''}=\sigma_1(1)\sigma_3(6)+\sigma_1(1)\sigma_4(7).
\]
(The cell $(1,4)$ is not needed, but a matching may use any cell.) Applying \eqref{eq:ov-matching} to the three cross terms leaves cross terms with a single seed bit, and
\[
S(1,1)=\sigma_1(1)\Sigma_{\mathcal M}-\sigma_2(2)\Sigma_{\mathcal M'}+\zeta_1\sigma_4(4)-\sigma_3(3)\Sigma_{\mathcal M''}+\zeta_2\sigma_4(7)-\sigma_4(3)\Sigma_{\mathcal M''}+\zeta_3\sigma_3(6),
\]
with the stored multipliers $\zeta_1=\sigma_1(1)\sigma_2(2)$, $\zeta_2=\sigma_1(1)\sigma_3(3)$ and $\zeta_3=\sigma_1(1)\sigma_4(3)$ (names used only in this example). Every term is a seed bit times one of the six stored numbers $\Sigma_{\mathcal M},\Sigma_{\mathcal M'},\Sigma_{\mathcal M''},\zeta_1,\zeta_2,\zeta_3$, and expanding them gives back $\sigma_1(1)\sigma_1(2)\sigma_1(4)$. At this size nothing is saved, and every list has a single seed; the example shows only the shape of the computation.

\paragraph{The count, in rough terms.} Take $k=3$, matchings of size $r_1$ in round 1 and $r_2$ in round 2, and final lists of length $|L|$ (in this subsection, $r$ with or without a subscript is the size of a matching). Round 1 has $M^2$ cells and leaves $r_1-1$ cross terms for each, so round 2 has about $M^2r_1$ cells, and the last round about $M^2r_1r_2$. The entries of $\vz_1$ and $\vz_2$ number about
\[
\begin{array}{@{}l@{\qquad}l@{\qquad}l@{}}
\text{entries} & \text{about} & \text{at most }M^{2-\gamma}\text{ if}\\[1pt]
\hline
\text{seed bits} & Mm=M^{2-\alpha} & \gamma<\alpha\\
\text{private sums, round 1} & M^2/r_1 & r_1\ge M^{\gamma}\\
\text{private sums, round 2} & M^2r_1/r_2 & r_2\ge M^{\gamma}r_1\\
\text{final multipliers} & M^2r_1r_2/|L| & |L|\ge M^{\gamma}r_1r_2
\end{array}
\]
So each matching must be larger than the product of the earlier ones by a factor $M^{\gamma}$, and the final lists longer still. The least admissible exponents thus double from one round to the next ($\gamma$, $2\gamma$, $4\gamma$, \dots), and with $k$ addresses the final lists need length at least $M^{2^{k-1}\gamma}$. Induced matchings give such long lists.

\paragraph{Induced matchings, after Ruzsa--Szemer\'edi, Alon--Moitra--Sudakov and coded caching \cite{AMS12,STD17}.} A matching of a graph is \emph{induced} if no other edge of the graph joins two of its vertices, and a graph whose edges split into pairwise disjoint induced matchings, in the interesting cases large ones, is called a \emph{Ruzsa--Szemer\'edi graph}, after the construction of~\cite{RS78} (see~\cite[Sec.~1.1]{AMS12} and~\cite[Def.~2]{STD17}). For us the vertices are the rows and the columns, and the edges are the cells that lie in some matching. For two cells $(i,j)$ and $(i',j')$ of a matching, the cells $(i',j)$ and $(i,j')$ are \emph{cross pairs} of the matching. A cross term $\sigma_j(a)P(i',j')$ of \eqref{eq:ov-matching} belongs to the cross pair $(i',j)$, and its seed $j'$ is on the list $L(i',j)$. Our matchings are induced: no cross pair lies in any matching (\cref{fig:ov-matching}). The cells that lie in no matching are \emph{exceptional}, and we store their values directly.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.38]
\foreach \r/\c in {1/4,1/5,1/7, 3/2,3/4,3/7, 6/2,6/4,6/5, 8/2,8/5,8/7}{\fill[gray!40] (\c-1,-\r) rectangle (\c,-\r+1);}
\foreach \r/\c in {1/2,3/5,6/7,8/4}{\fill[black] (\c-1,-\r) rectangle (\c,-\r+1);}
\draw[step=1,gray!60,very thin] (0,-8) grid (8,0);
\draw (0,-8) rectangle (8,0);
\foreach \i in {1,...,8}{\node[font=\scriptsize,anchor=east] at (-0.1,-\i+0.5) {$\i$}; \node[font=\scriptsize,anchor=south] at (\i-0.5,0.05) {$\i$};}
\node[font=\small,anchor=south] at (4,0.75) {columns $j$ (seeds)};
\node[font=\small,rotate=90,anchor=south] at (-0.9,-4) {rows $i$ (outputs)};
\fill[black] (9.5,-3) rectangle (10.3,-2.2); \node[font=\small,anchor=west] at (10.5,-2.6) {cell of the matching $\mathcal M$};
\fill[gray!40] (9.5,-4.6) rectangle (10.3,-3.8); \draw[gray!60,very thin] (9.5,-4.6) rectangle (10.3,-3.8); \node[font=\small,anchor=west] at (10.5,-4.2) {cross pair of $\mathcal M$};
\end{tikzpicture}
\caption{One matching $\mathcal M$ (black) in a grid of $8$ rows of a row group and $8$ columns: its four cells lie in distinct rows and distinct columns. Its twelve cross pairs (gray) are the other cells where a row of $\mathcal M$ meets a column of $\mathcal M$; the cross term that a cell $(i,j)\in \mathcal M$ receives from another cell $(i',j')\in \mathcal M$ belongs to the cross pair $(i',j)$. The matching is induced when no cross pair lies in any matching; the cross pairs are then exceptional cells, whose values are stored directly. The picture is schematic; the construction's grids are far larger.}
\label{fig:ov-matching}
\end{figure}

In the construction, a row group has exactly $B$ rows (the few rows left over are stored directly), and the seeds are cut into buckets of $B$; a row group and a bucket form a $B\times B$ grid, and all grids are split alike. Name the rows and the columns by binary words. Cells whose two names are too close or too far apart are exceptional. The other cells are sorted into classes by the set of coordinates where the two names differ and by the bits they share; in a class the row name fixes the column name, so a class is a matching. Each class is then split into matchings whose row names are far apart. The two names of a cross pair are then too close, so the cross pair is exceptional, and the matchings are induced. Since close names are rare, cross pairs are few (\cref{lem:matching-partition} gives the distances and the counts).

Few cross pairs mean long lists. A grid has fewer than $rB^2$ cross terms, for matchings of at most $r$ cells, but they belong to at most $B^{2-1/64}$ cross pairs. We cut each list into segments of one fixed length, wasting at most one partial segment per list; so the segments can be longer than the matchings by a factor $B^{1/64}$, at the cost of a constant factor in the number of cells. The segments are the buckets of the next round (rows at the same place in different row groups have the same lists, since all grids are split alike), and in the last round one stored multiplier serves a whole segment.

One round of the decomposition adapts a known combination. The partition of a grid into matchings whose cross pairs are exceptional is a variant of the construction of Alon, Moitra and Sudakov~\cite[Sec.~2.2]{AMS12} of nearly complete graphs that are edge-disjoint unions of large induced matchings (Ruzsa--Szemer\'edi graphs), which groups pairs of words by the coordinates where they differ and their common values, and then by a binary code on the differing coordinates. The identity \eqref{eq:ov-matching}, which recovers one cell from the sum over its matching and cancels the other terms through the cross pairs, adapts, with a column factor, the delivery step of the coded caching scheme of Shanmugam, Tulino and Dimakis~\cite[Sec.~2]{STD17}, who already run it over the induced matchings of a Ruzsa--Szemer\'edi graph of~\cite{AMS12} (\cite[Sec.~2.1]{STD17}) and describe their scheme as inspired by placement delivery arrays; in that language, a partition of the same kind as ours, with this delivery step, is~\cite[Def.~1 and Construction~3]{WPC+26}. In~\cite{STD17} the terms to cancel are cached; here they are cross terms, which the next round rewrites, and the last round stores one multiplier per row and segment for the terms that reach it, which play the role of the cache.

\paragraph{The length.} The precise count (\cref{cor:descents}) shows why $\gamma$ is tiny: each grid side is only about the $64$th root of the previous one (the $43$rd at the last step), while the matching exponents triple from one round to the next (not just double, because of the delegation in \cref{sec:ov-delegate}). This gives $\log_2(\alpha/\gamma)\approx7+7.585(k-2)$, about $219$ for $d=5$, since the construction's products have $k=6d=30$ addresses (\cref{sec:ov-delegate}); these are the construction's astronomical constants (\cref{rem:galactic}).

After at most $k$ rounds, all products are public bilinear forms in two private vectors (\cref{cor:descents}):
\begin{equation}\label{eq:ov-crux}
\text{product}=(\vz_1\otimes\vz_2)^\top\mathbf f\quad\text{for a public column }\mathbf f,\qquad |\vz_1|+|\vz_2|\le\poly(Y)\cdot M^{2-\gamma},
\end{equation}
for a constant $\gamma>0$ that depends only on $k$ and $\tau$. For the outputs $S(i,j)$ themselves, $k=d$: the $M^2$ outputs are public bilinear forms in about $M^{2-\gamma}$ private entries, which is \eqref{eq:ov-output-matrix}. Degree-two maps with this much stretch can be refuted when their forms stay small at every input, for instance when they are normalised and each has few monomials~\cite[Lemma~4.4]{BBKK18}. Ours are not small in this sense: under the conditions of \cref{rem:degree-two-attacks}, the private sums range up to large integers (about $M^{2\gamma}$ already in the first round), and almost every form has many terms. Since the decomposition is an identity, an attack on it would be an attack on the PRG.

The construction uses one index for many seeds, just as~\cite[Sec.~5.2]{RVV24} share the generators' indices across all chunks. Reusing one public wiring, or one pattern of monomials, for many seeds has precedents~\cite{Lin17,App13,JLS22}. The bilinear decomposition rewrites the outputs themselves rather than a sparse correction and uses no assumption. One round of it adapts the induced-matching delivery of Shanmugam, Tulino and Dimakis~\cite{STD17} to a partition in the style of Alon, Moitra and Sudakov~\cite{AMS12}. To our knowledge, the recursion that rewrites the cancelled terms one address per round under a common factor, and its use to write the outputs of a local PRG on many seeds as bilinear forms in two private vectors of length $O(M^{2-\gamma})$, are new.

\paragraph{Comparison with the amortization of~\cite{JLS22}.} The amortized encodings of~\cite{JLS22} batch in the same direction: their randomized encoding garbles the circuit in chunks, each with its own seed expanded by one PRG in $\NCz$, so that all chunks share one pattern of monomials~\cite[Def.~5.4]{JLS22}, and their preprocessed polynomial encoding prepares such a batch in time sublinear in the number of monomials times the number of chunks, whereas for a single input the preprocessing seems to need time proportional to the circuit~\cite[Sec.~2.1 and Def.~4.6]{JLS22}. There the batch buys time, the inputs are hidden by LPN over $\F_p$, and what is compressed across the batch is only the sparse correction left by the LPN noise, as products of two short private matrices~\cite[Secs.~2.2 and~4.1]{JLS22}; here the batch buys length, no assumption is used, the dense outputs themselves are rewritten, and the work is delegated (\cref{sec:ov-delegate}).

\paragraph{A first milestone: \iO{} with LWE.} The length half alone already gives \iO{}, with LWE.

\begin{tcolorbox}[colback=blue!4,colframe=blue!50!black,boxrule=0.6pt,arc=1pt,left=4pt,right=4pt,top=2pt,bottom=2pt]
\begin{theorem}[Informal; see \cref{thm:warmup} for a proof sketch]\label{thm:ov-warmup}
Assume the sub-exponential hardness of bilateral 2-Lin and of LWE with a sub-exponential modulus-to-noise ratio and truncated discrete Gaussian noise, and a sub-exponentially secure local PRG with polynomial stretch. Then there is \iO{} for all polynomial-size circuits.
\end{theorem}
\end{tcolorbox}

With $k=d$, on a schedule whose length bound is \eqref{eq:ov-crux} with a constant in place of $\poly(Y)$, the bilinear decomposition is an sPRG in the sense of~\cite[Defs.~6.1--6.3]{GJLS21}, with an empty public seed and degree two in the private seed, but without their linear efficiency~\cite[Remark~6.3]{GJLS21}: we bound the work of computing the private sums only by a polynomial in $M$, though in logarithmic depth (\cref{lem:warmup-sprg}). The chain of~\cite{GJLS21}, with the partially hiding FE of~\cite{Wee20} under bilateral 2-Lin alone and with LWE inside its FE and amplification, gives single-key FE with short ciphertexts and a shallow encryptor; LWE makes the encryptor fast by~\cite{GKPVZ13} with~\cite{BV15} (that the encryptor's depth is the obstacle here is observed in~\cite[App.~C]{BDGM22}), and~\cite{BV15} gives \iO{}. \Cref{sec:warmup} only sketches this proof: a complete one needs quantitative, sub-exponential versions of the cited LWE-based components at explicit parameters, which we do not write out.

\subsection{Removing LWE: delegating the private sums to the decryptor}\label{sec:ov-delegate}

In \cref{thm:ov-warmup}, LWE is used inside the chain of~\cite{GJLS21} and to make encryption fast. Here we make the encryptor's work sublinear with no LWE. The bilinear decomposition saves length, not work: the private sums $\Sigma_{\mathcal M}$ are long sums of products, and computing them is the encryptor's bottleneck. We let the decryptor restore the ciphertext entries that depend on them, without having to compute the sums as integers.

\paragraph{Levels.} The scheme uses $k$ independent instances of quadratic FE, at levels $0,\dots,k-1$, each in its own pairing group. The ciphertext at level $0$ omits every entry that depends linearly on a private sum $\Sigma$. At level $1$ the decryptor obtains, as bilinear forms of the same kind with one address further along, the quantities that let it use $\Sigma$ without computing it as an integer: \emph{keyed column selection} (\cref{sec:delegation}). The sum $\Sigma$ is a small integer, at most the size of its matching, so it has two digits in a base $D=2^e$ of about the square root of the largest matching size:
\[
\Sigma=D\,\Sigma^{\mathsf{hi}}+\Sigma^{\mathsf{lo}},\qquad 0\le\Sigma^{\mathsf{hi}},\Sigma^{\mathsf{lo}}<D.
\]

For every guess $(\hat\imath,\hat\jmath)\in[0,D)^2$ of the two digits, and every bit $b$ of a payload for that guess, one pair of key columns computes in the exponent
\begin{equation}\label{eq:ov-selection}
\mathbf R_{\hat\imath}\,\mathbf q_{\hat\jmath}\,\bigl(\Sigma-D\,(\hat\imath\oplus\xi_1)-(\hat\jmath\oplus\xi_2)\bigr)+(b,0)^\top
=\begin{cases}(b,0)^\top&\text{if }D\,(\hat\imath\oplus\xi_1)+(\hat\jmath\oplus\xi_2)=\Sigma,\\[3pt]
\Delta\,\mathbf R_{\hat\imath}\,\mathbf q_{\hat\jmath}+(b,0)^\top&\text{otherwise}.\end{cases}
\end{equation}
Here $\hat\imath\oplus\xi_1$ and $\hat\jmath\oplus\xi_2$ are the guesses shifted by uniform $e$-bit integers $\xi_1,\xi_2$, which make the right guess uniform and independent of $\Sigma$; $\mathbf R_{\hat\imath}$ is a random invertible $2\times2$ matrix and $\mathbf q_{\hat\jmath}$ a random nonzero column, drawn afresh for each payload bit; and $\Delta=\Sigma-D(\hat\imath\oplus\xi_1)-(\hat\jmath\oplus\xi_2)$ is nonzero modulo the group order when it is nonzero, since it is small.

The first payload bit is a zero flag, $b=0$, so exactly one guess gives the zero vector. At that guess the first coordinates give the rest of the payload: for the digits $(\hat\imath\oplus\xi_1,\hat\jmath\oplus\xi_2)=(\Sigma^{\mathsf{hi}},\Sigma^{\mathsf{lo}})$, two \emph{masked shares} of the omitted entries of level $0$. The exponent of an omitted entry is affine in $\Sigma=D\,\Sigma^{\mathsf{hi}}+\Sigma^{\mathsf{lo}}$, with known slopes and constant terms available in the exponent, so it splits into a part computed from the high digit and a part computed from the low digit; a fresh mask, statistically close to uniform (\cref{lem:modp-draw}), added to the first and subtracted from the second, hides each part. The encryptor computes both shares at every value of each digit, and the decryptor multiplies the two that it finds (\cref{def:selector,lem:selector-correct}). The sums that level $1$ needs are delegated to level $2$ in the same way, and so on. Since each step consumes an address, the recursion stops after at most $k$ levels.

\paragraph{What level $0$ computes.} At level $0$ the decryptor needs the garbled circuit of $f$, in a masked form that small formulas compute from the input and from random bits. We encode each formula by a randomized encoding of degree three in the style of~\cite{IK00} (a path-sum graph, randomized by matrices on both sides). These random bits, like the masks of the encoding, are output-matrix bits; for the garbling's coins this is step~2 (\cref{sec:ov-depth}). So every \emph{emitted bit}, one of the masked pieces of an entry of the encoding that the decryptor reads at level~$0$ and XORs into that entry (\cref{def:connector-trees}), has the form
\begin{equation}\label{eq:ov-encoded-bit}
\chi=\phi_0(\varsigma_1,\dots,\varsigma_6)+x^{\oplus}\cdot\phi_1(\varsigma_1,\dots,\varsigma_6),
\end{equation}
where $\varsigma_1,\dots,\varsigma_6$ are output-matrix bits, $x^{\oplus}$ is a bit of a share of the input (or absent), and $\phi_0,\phi_1$ are public functions. Written over the patterns of the seed bits they read, these are sums of the products of \eqref{eq:ov-crux}, with $k=6d$ addresses (\cref{lem:formula-encoding,lem:pattern-forms}).

\paragraph{Decryption.} The decryptor works from the deepest level down to level $0$, filling in the omitted entries of each level with the help of the next deeper level:
\[
\mathsf{ct}_{k-1}\longrightarrow\mathsf{ct}_{k-2}\longrightarrow\cdots\longrightarrow\mathsf{ct}_0\longrightarrow\text{the emitted bits \eqref{eq:ov-encoded-bit}}.
\]
The deepest ciphertext $\mathsf{ct}_{k-1}$ is complete. Each step $\mathsf{ct}_t\to\mathsf{ct}_{t-1}$ decrypts the columns \eqref{eq:ov-selection} at level $t$ and multiplies the shares it finds; the last step is the quadratic FE \eqref{eq:ov-quadfe} at level $0$.

\paragraph{What this buys.} The encryptor never computes a private sum: besides its random draws, it computes the seeds, the ciphertext entries that do not depend on a private sum, the masked shares and the shifts. Since $Mm=M^{2-\alpha}$ and $\gamma<\alpha$, its work is
\begin{equation}\label{eq:ov-enc-cost}
\begin{aligned}
\underbrace{\poly(Y)\cdot Mm}_{\text{seeds}}+\underbrace{\poly(Y)\cdot M^{2-\gamma}}_{\text{entries, shares, shifts}}
&\le\poly(Y)\cdot M^{2-\gamma}\\
&\le\poly(Y)\cdot s^{1-\gamma/2}\ \le\ \poly(\lambda,|\vx|)\cdot s^{1-\gamma/4}.
\end{aligned}
\end{equation}
The second inequality uses $M\le\poly(Y)\sqrt{s}$ for functions of size $s$, and the third $Y\le\poly(\lambda,|\vx|)\,s^{1/H}$ with $H$ large, since the degree of $\poly(Y)$ does not depend on $H$ (\cref{thm:fe-sublinear}).

This is \eqref{eq:ov-bv15} with $\delta=\gamma/4$: we obtain a single-key FE scheme with perfect correctness, selective security and sublinear encryption (\cref{thm:fe-1key}), and with~\cite{BV15}, \iO{} from bilateral 2-Lin and a local PRG, with no LWE (\cref{thm:main}, \cref{cor:intro-special}(a)). The bilinear decomposition does the length part and the delegation the work part of what the amortized, LPN-based preprocessing of~\cite{JLS22} did, so no slow-to-fast gadget is needed.

The security proof goes level by level from the deepest down (\cref{lem:order}; \cref{lem:quad-instance,lem:selector,lem:masked-shares}) and then turns to the output matrix and the garbled circuit of $f$ (\cref{lem:share-switch,lem:one-share-sim,lem:exp-garbling-hybrid}); we do not sketch it here.

To our knowledge, the level-by-level delegation is new. Earlier pairing-based constructions evaluate the local PRG under an LPN-based, homomorphic-style encoding and compute only its decryption in degree two~\cite{JLS22,RVV24}.

\subsection{Beyond local PRGs: structured seeds and partial security}\label{sec:ov-one-prg}

So far the PRG has had a uniform seed and been secure on average over its public index. \Cref{thm:intro-main} allows a structured seed, secure on a weighted fraction $\theta$ of the indices; two short additions handle this, and step~2 (\cref{sec:ov-depth}) removes the depth condition on the seed sampler.

\paragraph{Trees on uniform tapes.} The compiler of~\cite{BV15} needs a one-time encryption scheme and a puncturable PRF~\cite{BW13,KPTZ13,BGI14}: trees of PRG applications~\cite{GGM86}, for which ``having a structured seed ruins this composability''~\cite[Sec.~2.1]{RVV24}. We run the trees on the seed sampler's \emph{uniform tapes}: a node's tape $\vu$ gives a seed, whose outputs hold the children's tapes,
\begin{equation}\label{eq:ov-tapes}
\vu\ \longmapsto\ \vsigma=\SdSamp(1^m,\pi(I);\vu)\ \longmapsto\ G_I(\vsigma)=(\vu_1,\dots,\vu_r,\dots),\qquad r\cdot|\vu|\le\lfloor m^{1+\tau}\rfloor,
\end{equation}
which fits because tapes have quasi-linear length (\cref{lem:capacity}). So one structured-seed PRG serves throughout, where~\cite{RVV24} need a second PRG with a uniform seed.

\paragraph{XOR over independent indices.} We combine $h$ independent indices $I_1,\dots,I_h$, drawn afresh for each FE setup and reused within it. With the weight $g$ of \cref{def:intro-sprg}, the experiment splits according to the first good index, and one good index suffices (\cref{lem:first-good}):
\begin{equation}\label{eq:ov-first-good}
1=\sum_{v=1}^{h}\underbrace{g(I_v)\prod_{v'<v}\bigl(1-g(I_{v'})\bigr)}_{\text{index }v\text{ is the first good one}}+\underbrace{\prod_{v=1}^{h}\bigl(1-g(I_v)\bigr)}_{\text{expected mass at most }(1-\theta)^h}.
\end{equation}
For the primitives of~\cite{BV15}, $h$ copies of the PRG are XORed inside each step, which gives a fully secure PRG (\cref{rem:prg-from-hypothesis}).

The formulas' randomness is split into $h$ \emph{shares}, one from the output matrix $\mathbf S^{(v)}$ of each index $I_v$, so that one independent uniform share makes the XOR coins uniform and gives a uniform summand in each smudging word:
\[
\text{coin bit}=\bigoplus_{v=1}^{h}S^{(v)}(\text{its position}),\qquad \text{smudging word }\omega=\sum_{v=1}^{h}\omega_v,\ \ \omega_v\text{ read from }\mathbf S^{(v)}.
\]
No gate computes the coin XOR: each coin is one variable of the formulas, its shares are placed in the encoding's linear XOR sharing and recombine when the decryptor XORs the emitted bits; and over the shares, the formulas sum only the $h$ smudging words (\cref{rem:xor-cost}).

\cite[Sec.~2.3, Idea~1]{RVV24} consider this XOR and reject it for their construction: there it would be part of the structured-seed PRG's decompression, whose degree must stay constant, while $\lambda^{\Omega(1)}$ indices are needed for sub-exponential security; so they combine three indices and add an FE combiner~\cite{JMS20,ABJMS19}.

Here no XOR enters the structured-seed PRG itself: locality is used only in the bilinear decomposition, which acts on output bits of single indices, at a cost exponential in $d$ and polynomial in $h$ (\cref{rem:xor-cost}). The overhead from these shares is polynomial in $Y$ with $h=Y^5$, of a degree that does not depend on $H$ (\cref{thm:fe-sublinear}), and no FE combiner or amplifier is needed.

Combining fraction-secure generators by XOR inside FE is prior art~\cite[Sec.~2.3]{RVV24}, and so is running several FE instances, of which only some need be secure, and combining them, with an FE combiner~\cite[Remark~3.1]{JLS22} or by sharing the input among the instances~\cite[Sec.~8]{LM18}. XOR over independent instances, secure as soon as one instance is good, is therefore not new here; what the construction arranges is where it is placed: on the outputs of single steps of the PRG and over independent shares for the output matrix, so that it never enters the structured-seed PRG.

\subsection{Step 2: coins without a depth condition}\label{sec:ov-depth} For a local PRG with a uniform seed, the garbled circuit of $f$ could take its coins from trees of PRG applications evaluated inside the encoded formulas, so that step~1 alone gives \iO{} from a local PRG and bilateral 2-Lin; we do not formally prove this, since \cref{cor:intro-special}(a) covers the case. With a structured seed, the formulas would then evaluate the seed sampler at every node, which we expect to work if each output bit of the seed sampler, with the public string fixed, is a formula of depth $o(\log m)$ in its tape; \cref{thm:intro-main} has no such condition. Step~2 removes it, and that is its only purpose: it takes every PRG evaluation out of the encoded formulas.

Each coin bit is read from the output matrix at its wire's own position of the $M\times M$ array, and a fixed \emph{routing layout} (\cref{lem:routing}) puts every gate input within one bit of its gate's array position: $\mathsf{pos}(\text{input})\oplus\mathsf{pos}(\text{gate})$ has Hamming weight at most $1$, for array positions $\mathsf{pos}\in\{0,1\}^{2\log M}$. The garbled rows are padded linearly in the exponent: the encryptor picks a matrix $\mB$ with two rows, whose bits join the input, and sends $\gp{\mB}{2}$; with the label vectors $\vv_j$ of the gate's inputs and columns $\mathbf b_j$ of $\mB$ assigned to the row (\cref{def:exp-garbling}),
\begin{equation}\label{eq:ov-row}
\varrho=\varrho_0+\sum_j\vv_j^\top\mathbf b_j,\qquad y=\varrho+\omega,\qquad \gp{\varrho}{T}=\gp{y}{T}/\gp{\omega}{T}.
\end{equation}
The decryptor obtains $\gp{\varrho}{T}$ without recovering $\varrho$ as an integer: the formulas compute the bits of $y$, and one additional key component gives $\gp{\omega}{T}$. The evaluator divides out $\gp{\sum_j\vv_j^\top\mathbf b_j}{T}$, computed from $\gp{\mB}{2}$ and the active labels, and reads the label bit $\varrho_0$ by comparing with $\gp{0}{T}$ and $\gp{1}{T}$; no discrete logarithm is taken.

What remains in the formulas is integer arithmetic of depth logarithmic in the word length (\cref{lem:formula}), with costs polynomial in $Y$ of a degree that depends neither on the seed sampler nor on $H$, so encryption stays sublinear for every seed sampler of quasi-linear size, whatever its depth. Our proofs use step~2 even for a uniform seed; we expect that it can then be dropped, but we do not prove this (\cref{sec:discussion}).

The layout is in the spirit of Valiant's universal circuits~\cite{Val76} (see~\cite{KS16}) and the rearrangeable networks of Bene\v{s} and Waksman~\cite{Ben64,Wak68} (see~\cite[App.~A]{BCGT13}); such networks are used for their locality in~\cite{JMV15}, following~\cite{PS94,BCGT13}. Taking the garbling's coins directly from a structured-seed PRG inside FE decryption follows~\cite{JLS22,RVV24}; what changes is that each wire reads its coins at its own position.

Label-linear pads in a group exponent are known for Yao's garbling outside FE~\cite{GHV10,HvdHJ25} (see also~\cite{BHHO08}, and~\cite{AIK11,IW14,LL20} for garbling evaluated in the exponent), and opening a clear value minus a key in $\G_T$ with smudging noise is as in~\cite[Sec.~2.1]{GJLS21}, which however extracts the small exponent. To our knowledge, this combination is new in a pairing-based FE construction of \iO{}.

%% file: obfuscation-pairings-local-prg-source/sec-prelims.tex
\providecommand{\lamfe}{\tilde\lambda}%
\providecommand{\Nfe}{\hat n}%
\providecommand{\mA}{\mathbf{A}}
\providecommand{\mW}{\mathbf{W}}
\providecommand{\mH}{\mathbf{H}}
\providecommand{\mJ}{\mathbf{J}}
\providecommand{\mP}{\mathbf{P}}
\providecommand{\mR}{\mathbf{R}}
\providecommand{\mN}{\mathbf{N}}
\providecommand{\mL}{\mathbf{L}}
\providecommand{\mI}{\mathbf{I}}
\providecommand{\va}{\mathbf{a}}
\providecommand{\vc}{\mathbf{c}}
\providecommand{\vr}{\mathbf{r}}
\providecommand{\vw}{\mathbf{w}}
\providecommand{\aux}{\mathsf{aux}}
\providecommand{\sk}{\mathsf{sk}}
\providecommand{\ct}{\mathsf{ct}}
\providecommand{\Setup}{\mathsf{Setup}}
\providecommand{\KeyGen}{\mathsf{KeyGen}}
\section{Preliminaries}\label{sec:prelims}

In this section we fix conventions and recall the objects that the construction uses. \Cref{sec:prelims-conv} fixes the circuit model, the concrete form of security and the notation for vectors. \Cref{sec:prelims-io} recalls \iO{} and single-key functional encryption, and states the theorem of~\cite{BV15} that turns the second into the first in the per-size form that we use. \Cref{sec:prelims-groups} defines bilinear groups, states bilateral 2-Lin and relates it to DLIN, and extends it to other widths. \Cref{sec:prelims-params} fixes the constants and parameters of the construction, including those of the groups. \Cref{sec:prelims-quad} recalls the quadratic FE of~\cite[App.~A]{Wee20}, with its correctness and the security step that the proof of \cref{sec:fe-security} takes at each level.

\subsection{Conventions}\label{sec:prelims-conv}

\begin{definition}[Circuits and tests]\label{conv:model}\leanref{conv:model}
A \emph{circuit} is a directed acyclic graph whose nodes are input ports, gates and output ports, over the De Morgan basis: a gate is a constant $0$ or $1$, with no input, a NOT gate, with one input, or an AND or OR gate, with two inputs, which may be the same node; each constant may occur any number of times. Fan-out is unbounded; an output port reads one node, and several output ports may read the same node. Every input and every output of a circuit is a port. A \emph{wire} is an edge of the graph. The \emph{size} $|C|$ of a circuit $C$ is the number of its ports, gates (constants included) and wires, where each wire is counted once, at its head. A \emph{test} is a circuit with one output; it accepts when the output is $1$. Tests are nonuniform: a test is a single circuit, with no bound on the time to find it.

Logarithms are to base~$2$, and $\ln$ is the natural logarithm. Correctness statements and bounds on resources hold for every value of the parameters, with no threshold; in our results, thresholds beyond which a security bound holds appear only in \cref{sec:warmup}, \cref{rem:fe-onsets}, \cref{rem:prg-from-hypothesis}, the corollaries of \cref{sec:mp-regimes} and \cref{sec:instances}, and in the informal statements of \cref{sec:intro,sec:overview}.
\end{definition}

The count of wires at their heads matters for the small constants of the samplers in \cref{sec:instances}: for example, the circuit that copies $m$ input bits to $m$ outputs has size $3m$.

\begin{definition}[Vectors, matrices and indicators]\label{conv:vectors}
Every vector is a column and is set in bold lowercase, bit strings included ($\vsigma\in\{0,1\}^m$, $\vx\in\{0,1\}^n$, $\vz\in\F_p^{n}$); its entries are plain ($\sigma(a)$, $x_i$). A vector used as a row is written with a transpose, as in $\vv^\top\mB$. Matrices are bold capitals; $\mI_n$ is the $n\times n$ identity matrix, and $\binom{\mathbf X}{\mathbf Y}$ stacks $\mathbf X$ above $\mathbf Y$. For vectors $\va\in\F_p^{n_1}$ and $\mathbf b\in\F_p^{n_2}$, the Kronecker product $\va\otimes\mathbf b\in\F_p^{n_1n_2}$ has entry $a_ib_{i'}$ at coordinate $(i-1)n_2+i'$, and the same rule defines $\mathbf X\otimes\mathbf Y$ for matrices; we use the mixed-product rule $(\mathbf X\otimes\mathbf Y)(\mathbf X'\otimes\mathbf Y')=(\mathbf X\mathbf X')\otimes(\mathbf Y\mathbf Y')$ and $(\mathbf X\otimes\mathbf Y)^\top=\mathbf X^\top\otimes\mathbf Y^\top$. A $0/1$ indicator is written $\mathbf 1[\cdot]$.
\end{definition}

\begin{definition}[Concrete security]\label{conv:concrete}
Let $X_0$ and $X_1$ be the outputs of two random experiments. The \emph{gap} of a test $F$ between them is $|\Pr[F(X_0)=1]-\Pr[F(X_1)=1]|$. For $t\ge0$ and $\varepsilon\in[0,1]$, a pair of experiments, or an assumption that compares them, is \emph{$(t,\varepsilon)$-secure} (for a group assumption, \emph{$(t,\varepsilon)$-hard}) if every test of size at most $t$ has gap at most $\varepsilon$. For the PRG of \cref{def:sprg} the gap is the weighted one of that definition, and for bilateral 2-Lin it is the one of \cref{asm:bilateral-2lin}, with the group drawn inside the average. Every hypothesis of \cref{thm:main} is stated in this form, for an arbitrary $t$; the sub-exponential and the polynomial regime are its corollaries (\cref{cor:main-subexp,cor:main-poly}).
\end{definition}

\paragraph{Randomized tests and reductions.} The reductions in our proofs are \emph{randomized tests}: tests that also read independent coins, which may include uniform elements of $\F_p$ for a group order $p$ given in their input. The gap of a randomized test is computed with its coins drawn inside the probabilities, and, for a game on a random group, with the group drawn inside the average as well. Two standard steps turn such a test into a test as in \cref{conv:model}. First, each uniform element of $\F_p$ is drawn as a number of fair bits reduced modulo $p$, which changes every acceptance probability by at most the distance of \cref{lem:modp-draw} for each element drawn. Second, the coins, which are independent of the group, are fixed (\cref{lem:coinfix}); the resulting test takes no advice that depends on the group. \Cref{lem:fe-selective} counts the draws that these steps add in the security proof of \cref{sec:fe-security}. We state the three standard facts that we use in the concrete form of \cref{conv:concrete}.

\begin{lemma}[Post-processing]\label{lem:post}\leanref{lem:post}
Let $X_0,X_1$ be random strings of one length, and let $C$ be a circuit of size at most $s_C$ that takes them as input. If every test of size at most $t+s_C$ has gap at most $\varepsilon$ between $X_0$ and $X_1$, then every test of size at most $t$ has gap at most $\varepsilon$ between $C(X_0)$ and $C(X_1)$.
\end{lemma}

\begin{lemma}[Fixing coins]\label{lem:coinfix}\leanref{lem:coinfix}
Let $Z$ be a random variable and, for each value $z$ of $Z$, let $X^z_0,X^z_1$ be random strings of one length and $C_z$ a circuit of size at most $s_C$ that takes them as input, such that every test of size at most $t+s_C$ has gap at most $\varepsilon$ between $X^z_0$ and $X^z_1$. Draw $Z$, and then $X^Z_\beta$ given $Z$. Then every test of size at most $t$ has gap at most $\varepsilon$ between $C_Z(X^Z_0)$ and $C_Z(X^Z_1)$.
\end{lemma}

\begin{lemma}[Hybrids]\label{lem:hybrid}\leanref{lem:hybrid}
Let $X_0,\dots,X_{n_{\mathsf{hyb}}}$ be random strings of one length. If, for each $i\in[n_{\mathsf{hyb}}]$, every test of size at most $t$ has gap at most $\varepsilon_i$ between $X_{i-1}$ and $X_i$, then every test of size at most $t$ has gap at most $\varepsilon_1+\dots+\varepsilon_{n_{\mathsf{hyb}}}$ between $X_0$ and $X_{n_{\mathsf{hyb}}}$.
\end{lemma}

\begin{proof}[Proof of \cref{lem:post,lem:coinfix,lem:hybrid}]
Let $F$ be a test of size at most $t$. In the circuit $F\circ C$ the input ports of $F$ and the output ports of $C$ are removed, with the wires into those output ports, each wire out of an input port of $F$ leaves the node that the matching output port of $C$ reads, and the constant gates of both are kept; so $F\circ C$ has size at most $t+s_C$, and it accepts $X_\beta$ exactly when $F$ accepts $C(X_\beta)$. This gives \cref{lem:post}. In \cref{lem:coinfix} the gap of $F$ is the absolute value of the average over $z$ of the signed differences $\Pr[F(C_z(X^z_0))=1]-\Pr[F(C_z(X^z_1))=1]$, each at most $\varepsilon$ in absolute value by \cref{lem:post}. \Cref{lem:hybrid} is the triangle inequality.
\end{proof}

The following exponent bounds a polynomial by a power; it bounds key lengths in \cref{lem:bv15-syntax}(i) and the onsets in \cref{sec:main-proof}.

\begin{definition}[Majorant exponent]\label{def:majorant-exp}
For a polynomial $Q$ with nonnegative integer coefficients, put $e_*(Q):=\deg Q+\lceil\log(2+Q(1))\rceil$, with $\deg0:=0$. Then $Q(z)\le z^{e_*(Q)}$ for every real $z\ge2$, since $Q(z)\le Q(1)\,z^{\deg Q}$ and $Q(1)<2^{\log(2+Q(1))}\le z^{\lceil\log(2+Q(1))\rceil}$.
\end{definition}

The routing layout of \cref{lem:routing} takes circuits in the following form. Every circuit with at least one output can be brought into it. \Cref{def:fe-scheme} specifies the projection used for an empty output list.

\begin{definition}[Normal form of a circuit]\label{conv:ttc-normalize}\leanref{conv:ttc-normalize}
From here on, except where sizes are counted as in \cref{conv:model}, a \emph{wire} is a node that holds a value (an input, a constant or a gate), not an edge; \cref{def:exp-garbling} and \cref{lem:routing} use the word in this sense. A circuit $C$ with $n$ inputs is in \emph{normal form} if it consists of $\bar n$ input wires, which read distinct inputs and are each read by a gate or an output; the two constant wires $0$ and $1$; gates numbered $1,\dots,n_{\mathsf{gate}}$ in a topological order, each a truth table of arity one or two on earlier wires (an argument may repeat, as in $x\wedge x$); and an output list $(w_1,\dots,w_o)$ of wires, with $o\ge1$ and repetitions allowed. The \emph{demand} $\mathsf{dem}(w)$ of a wire $w$ is the number of gate arguments that read $w$ plus the number of coordinates $i$ with $w_i=w$, and the \emph{demand count} of $C$ is
\[
\mathsf{dem}(C):=\bar n+2+n_{\mathsf{gate}}+o+\sum_w\max(0,\mathsf{dem}(w)-2).
\]
\end{definition}

\subsection{Obfuscation and functional encryption}\label{sec:prelims-io}

\begin{definition}[{Indistinguishability obfuscation~\cite{BGIRSVY01}; concrete form of~\cite[Def.~2.2]{BV15}}]\label{def:io}\leanref{def:io}
An \emph{obfuscator} is a uniform probabilistic algorithm $\Obf$ that maps $1^\lambda$ and a circuit $C$ to a circuit $\Obf(1^\lambda,C)$ in time polynomial in $\lambda+|C|$. The \emph{shape} of $(\lambda,C)$ is $(\lambda,n,s,o)$, where $n$, $s$ and $o$ are the number of inputs, the size and the number of outputs of $C$. Throughout, shapes have $\lambda\ge1$ and $o\ge1$: all circuits with $n$ inputs and no outputs compute the same, empty, function, so for them the circuit with $n$ input ports and nothing else is a perfectly secure obfuscation. Two circuits are \emph{equivalent} if they have the same shape and compute the same function.
\begin{itemize}[nosep]
\item \emph{Correctness.} For every $\lambda$, every circuit $C$ and every random tape, $\Obf(1^\lambda,C)$ has the inputs and outputs of $C$ and computes the same function.
\item \emph{Security.} For $t\ge0$ and $\varepsilon\in[0,1]$, $\Obf$ is \emph{$(t,\varepsilon)$-secure} at a shape if, for every two equivalent circuits $C_0,C_1$ of that shape, every test of size at most $t$ has gap at most $\varepsilon$ between $\Obf(1^\lambda,C_0)$ and $\Obf(1^\lambda,C_1)$.
\item \emph{Two stages.} The circuits may also be chosen by a first stage that outputs, with probability one, two equivalent circuits and a state, with coins independent of those of $\Obf$; the second stage receives the state, the shape (in unary) and $\Obf(1^\lambda,C_\beta)$ padded to a length fixed in advance, all counted in its size, and is a test of size at most $t$ for every state. Given the output of the first stage, the second stage is a fixed test of size at most $t$ on a fixed pair of equivalent circuits, as the coins of $\Obf$ are independent of that output; so, averaging the signed differences over the first stage, its gap is at most the supremum of the bounds of the fixed-pair form over the shapes that the first stage can output.
\end{itemize}
\end{definition}

An indistinguishability obfuscator in the sense of~\cite[Def.~2.2]{BV15} is an obfuscator that, for every polynomial $Q$, is $(Q(\lambda),\nu(\lambda))$-secure at every shape with security parameter $\lambda$, for a negligible function $\nu$ that may depend on $Q$; \cref{cor:main-poly,cor:main-subexp} give bounds of this form, with $\nu(\lambda)=2^{-\lambda}$ for all large $\lambda$.

Bitansky and Vaikuntanathan~\cite{BV15} obtain \iO{} from functional encryption~\cite{BSW11} with a single key, where the function is known at setup and the encryption circuit is sublinear in the size of the function.

\begin{definition}[{Single-key FE with succinct encryption; concrete form of~\cite[Def.~2.1]{BV15}}]\label{def:fe-1key}\leanvariant{def:fe-1key}\footnote{The Lean formalisation uses a variant with one scheme for each cap on the security parameter, the input length, the function size and the number of outputs, and bounds the size of the encryptor at the cap.}
A \emph{single-key public-key FE scheme for all circuits} consists of three probabilistic polynomial-time algorithms. $\Setup(1^{\lamfe},f)$, on a security parameter $\lamfe$ and a circuit $f$ with $\Nfe$ inputs, outputs a public key $\pk$ and a functional key $\sk_f$; $\Enc(\pk,\vx)$, for $\vx\in\{0,1\}^{\Nfe}$, outputs a ciphertext; and $\Dec(\sk_f,\ct)$ outputs a string. It has three properties.
\begin{itemize}[nosep]
\item \emph{Correctness.} $\Dec(\sk_f,\Enc(\pk,\vx))=f(\vx)$ with probability one.
\item \emph{Selective security.} For $t\ge0$ and $\varepsilon\in[0,1]$, the scheme is \emph{$(t,\varepsilon)$-selectively secure} at $(\lamfe,\Nfe,\tau_f)$ if, for every circuit $f$ with $\Nfe$ inputs and size at most $\tau_f$ and every $\vx_0,\vx_1\in\{0,1\}^{\Nfe}$ with $f(\vx_0)=f(\vx_1)$, every test of size at most $t$ has gap at most $\varepsilon$ between $(\pk,\sk_f,\Enc(\pk,\vx_0))$ and $(\pk,\sk_f,\Enc(\pk,\vx_1))$, where $(\pk,\sk_f)\leftarrow\Setup(1^{\lamfe},f)$. The function and the two messages are fixed before setup.
\item \emph{Succinct encryption.} There are a constant $0<\delta\le1$ and a polynomial $\Phi$ such that, for every circuit $f$ of size $s$ with $\Nfe$ inputs, the circuit $\Enc(\pk,\cdot)$ has size at most $s^{1-\delta}\,\Phi(\Nfe,\lamfe)$.
\end{itemize}
\end{definition}

Bitansky and Vaikuntanathan state selective security asymptotically, against every polynomial-size adversary; \cref{def:fe-1key} is its concrete form (\cref{conv:concrete}). Our scheme is correct on every random tape and has succinct encryption with $\delta=\gamma/4$ (\cref{thm:fe-1key}). Their construction uses two more primitives, which \cref{sec:main-proof} obtains from our hypothesis. We use a \emph{fixed-length} version of the one-time symmetric encryption of~\cite[Def.~2.6]{BV15}. The deterministic algorithms $\mathsf{Sym}_{n'}.\Enc$ and $\mathsf{Sym}_{n'}.\Dec$ take a public integer $n'\ge1$ as input. Encryption of an $n'$-bit string under a uniform key gives an $n'$-bit ciphertext. For every key, index $1\le j\le n'$ and message, the bit decryptor recovers bit $j$ from the key, $j$ and ciphertext bit $j$. At length $n'$, $(t,\varepsilon)$-security bounds the gap of every size-$t$ test between the encryptions of any two $n'$-bit messages by $\varepsilon$. In the original definition the bit decryptor is not given the length. The proof below checks where the compiler can fix it. A \emph{puncturable PRF} $\mathsf{PRF}$~\cite[Def.~2.3]{BV15} is \emph{$(t,\varepsilon)$-secure at punctured points} if, for every point $\vx^*$, every test of size at most $t$ has gap at most $\varepsilon$ between $(\mathsf K\{\vx^*\},\mathsf{PRF}_{\mathsf K}(\vx^*))$ and $(\mathsf K\{\vx^*\},U)$, where $\mathsf K$ is a key from key generation, $\mathsf K\{\vx^*\}$ the key punctured at $\vx^*$, and $U$ a uniform string. Both are correct with probability one.

\begin{theorem}[{Fixed-length version of~\cite{BV15}, per test size}]\label{thm:bv15}\leanvariant{thm:compiler}
Fix a function $\lamfe(n,\lambda)\ge\lambda$, polynomial in $(n,\lambda)$, and consider the obfuscator of~\cite[Figs.~1--4]{BV15} built, at security parameter $\lamfe$, from a single-key FE scheme $\mathsf{FE}$ as in \cref{def:fe-1key}, fixed-length one-time encryption and a puncturable PRF. At tier $i$ all programs of the prescribed input arity, output arity and padded size have descriptions of one public length $L_i$. The encoder on such programs and the universal evaluator are deterministic uniform polynomial-time algorithms. From the public shape one can compute the lengths $L_i$, the evaluator topologies, and the tier and advice sizes below in time polynomial in $(s,n,\lamfe)$. The sizes themselves are polynomially bounded, and the PRF has equal-length keys and one evaluation circuit in both modes. \Cref{lem:bv15-syntax} verifies these requirements for our construction. There is a polynomial $q(s,n,\lamfe)$, which does not depend on $t$, with the following property. Let $t\ge0$ and $\varepsilon_{\mathsf{FE}},\varepsilon_{\mathsf{Sym}},\varepsilon_{\mathsf{PRF}}\in[0,1]$, and suppose that at every tier $\mathsf{FE}$ is $(t+q,\varepsilon_{\mathsf{FE}})$-selectively secure, $\mathsf{Sym}_{L_i}$ is $(t+q,\varepsilon_{\mathsf{Sym}})$-secure and $\mathsf{PRF}$ is $(t+q,\varepsilon_{\mathsf{PRF}})$-secure at punctured points, each at the function sizes and message lengths of that tier. Then for every two equivalent circuits of size $s$ with $n$ inputs, every test of size at most $t$ has gap at most $\mathsf{lev}(n)\cdot(\varepsilon_{\mathsf{FE}}+\varepsilon_{\mathsf{PRF}}+\varepsilon_{\mathsf{Sym}})$ between their obfuscations, where $\mathsf{lev}(0)=\mathsf{lev}(1)=0$ and
\[
\mathsf{lev}(n):=\sum_{j=1}^{n-1}2^{\,j(n+1)-j(j-1)/2}\ \le\ 2^{n^2},\qquad \mathsf{lev}(n)\le(n-1)\,2^{(n+1)(n+2)/2-3}\quad(n\ge1).
\]
There is no statistical term.\footnote{The Lean proves a uniform-cap variant of the compiler of~\cite{BV15}: one program length and one size cap serve the circuits of all tiers, where \cref{thm:bv15} has a public length $L_i$ per tier. Its end statement is the same in substance, in concrete form, for circuits with at least one output, with a loss of the same form, $2^{n^2}$ times a polynomial; one length-doubling generator gives both the puncturable PRF and the one-time pads, which \cref{thm:bv15} takes as separate primitives. \Cref{thm:main} and its corollaries are proved in Lean with this variant. For the corollaries and for \cref{lem:lfn-to-sprg}, the Lean states that a construction with the stated parameters exists, rather than naming the paper's.}
\end{theorem}

\begin{proof}
In real setup at tier $i$, Figure~1 of~\cite{BV15} encrypts the description of $f$ twice under independent keys. Fake setup encrypts the descriptions of $f_0,f_1$ under those keys in random order. Both ciphertexts have length $L_i$. The function $F$ keyed by FE selects the ciphertext indicated by its input bit, decrypts its $L_i$ bits with the key given in its input and evaluates the resulting program on its input. Its circuit has $L_i$ built in. Correctness for each key at this length gives $f_b(\vx)$ when the selected ciphertext describes $f_b$.

For key indistinguishability, condition on the active slot index. The other slot is the only one whose message changes between real and fake setup. Its key is independent of the active key and is absent from the encryption key given to the test. A reduction puts its one-time challenge in this slot, computes the active slot and generates the FE keys for the resulting $F$. Both challenge messages have length $L_i$. For indistinguishability at a puncture $\vx^*$, the two punctured encryption keys keep their symmetric keys and slots, and replace the common PRF key by its punctured version. On each side, switch the coins at $\vx^*$ to uniform by PRF security. With the two slots and keys fixed before FE setup, the two FE messages consisting of $\vx^*$ and the respective key and slot give the same value of $F$, since $f_0(\vx^*)=f_1(\vx^*)$. Selective FE security therefore compares their encryptions. Reversing the PRF switch on the other side costs a second PRF gap. All these tests use the same $F$ for the two messages of an FE challenge.

For the recursive hybrids of~\cite[Prop.~3.1 and Claim~3.7]{BV15}, each circuit on an $(i-1)$-bit prefix outputs the two ciphertexts for its continuations. The plain circuit uses one encryption key. The threshold circuit uses one of two keys according to the continuation's position relative to $\vx^*$. Its punctured variants use the punctured keys away from $\vx^*$ and return a hardwired ciphertext at $\vx^*$. Off the puncture, encryption under a punctured key agrees on every tape with the original deterministic PFE encryption. At $\vx^*$, hardwiring the ciphertext from the corresponding side makes the two circuits in each recursive comparison compute the same function. Use the plain circuits themselves at the two endpoints where the threshold selects a single key. All variants have the same output arity and are padded to the same size before recursion (see \cref{lem:bv15-syntax}). Thus their encryptions as programs at the next tier use $L_{i-1}$; at $i-1=1$ the recursion simply returns both evaluations. No comparison uses a symmetric key at two lengths.

The per-test accounting of~\cite[Remark~3.5 and Claims~3.6--3.7]{BV15} follows a single distinguisher through the tiers. In recursive comparisons the higher functional keys are fixed advice; a primitive comparison runs that distinguisher once with polynomial-size setup, encoding and at most one recursive obfuscation. The latter generates one smaller circuit per tier. With polynomially bounded public shapes, fixing the auxiliary coins by averaging gives overhead $q(s,n,\lamfe)$ independent of $t$. Let $\varepsilon_i$ be the largest gap at tier $i$, with $\varepsilon_1=0$. At tier $i$ the chain~\cite[p.~24]{BV15} has $2\cdot2^i$ hops that use $\varepsilon_{i-1}$, $2^i$ hops at punctured points and $2$ hops of key indistinguishability. A hop at punctured points costs at most $2(\varepsilon_{\mathsf{PRF}}+\varepsilon_{\mathsf{FE}})$, two PRF switches and at most two FE comparisons in the two-sided bound~\cite[proof of Thm.~3.2]{BV15}, and a hop of key indistinguishability at most $\varepsilon_{\mathsf{Sym}}$. Writing $\varepsilon_{\mathsf{PP}}:=2(\varepsilon_{\mathsf{PRF}}+\varepsilon_{\mathsf{FE}})$, we get $\varepsilon_i\le2^{i+1}\varepsilon_{i-1}+2^i\varepsilon_{\mathsf{PP}}+2\varepsilon_{\mathsf{Sym}}$, hence $\varepsilon_n\le A_n\varepsilon_{\mathsf{PP}}+B_n\varepsilon_{\mathsf{Sym}}$ with
\[
A_n=\sum_{i=2}^n2^i\prod_{l=i+1}^n2^{l+1},\qquad B_n=\sum_{i=2}^n2\prod_{l=i+1}^n2^{l+1}.
\]
Reindexing $j=n+1-i$ shows that $\mathsf{lev}(n)=\sum_{i=2}^n2^{i+1}\prod_{l=i+1}^n2^{l+1}$, the sum of~\cite[Claim~3.6]{BV15}. So $2A_n=\mathsf{lev}(n)$ and $B_n\le \mathsf{lev}(n)$, and $\varepsilon_n\le \mathsf{lev}(n)\cdot(\varepsilon_{\mathsf{PRF}}+\varepsilon_{\mathsf{FE}})+\mathsf{lev}(n)\varepsilon_{\mathsf{Sym}}$. Every correctness property used by~\cite{BV15} holds with probability one, so no statistical term arises. For the bound on $\mathsf{lev}(n)$, the exponent $j(n+1)-j(j-1)/2$ increases with $j\le n-1$, so $\mathsf{lev}(n)\le(n-1)2^{e_n}$ with $e_n=(n-1)(n+4)/2=(n+1)(n+2)/2-3$. For $n\ge2$, $\log(n-1)\le n-2\le n^2-e_n=(n^2-3n+4)/2$, the last step because $n^2-5n+8>0$. Hence $(n-1)2^{e_n}\le2^{n^2}$; for $n\le1$, $\mathsf{lev}(n)=0$.
\end{proof}

We quote the bound from the proof of~\cite[Thms.~3.2--3.3]{BV15} rather than from their statements, which are asymptotic: \cite[Thm.~3.2]{BV15} builds a puncturable FE scheme~\cite[Def.~3.1]{BV15}, as secure as $\mathsf{FE}$, $\mathsf{Sym}$ and $\mathsf{PRF}$ and as succinct as $\mathsf{FE}$, and \cite[Thm.~3.3]{BV15} turns it into \iO{} with a loss $2^{n^2}$, with negligible advantage under a growth condition on $\lamfe$~\cite[Cor.~3.4]{BV15} that the per-size form does not need. The sum $\mathsf{lev}(n)\cdot(\varepsilon_{\mathsf{FE}}+\varepsilon_{\mathsf{PRF}}+\varepsilon_{\mathsf{Sym}})$ is at most the bound $\mathsf{lev}(n)\cdot(2\varepsilon_{\mathsf{FE}}+2\varepsilon_{\mathsf{PRF}}+\varepsilon_{\mathsf{Sym}})$ that one gets by not separating the two kinds of hop.

\subsection{Bilinear groups and bilateral 2-Lin}\label{sec:prelims-groups}

\begin{definition}[Bilinear groups]\label{def:pairing-group}\leanref{def:pairing-group}\footnote{In the Lean, the bounds on running time, lengths and $\log p$ are a separate condition on the generator's implementation.}
A \emph{group generator} $\mathcal P$ is a probabilistic algorithm that, on input $1^\kappa$, runs in time bounded by a fixed polynomial in $\kappa$ on every tape and outputs a description $\Gamma=(p,\G_1,\G_2,\G_T,e,\gp{1}{1},\gp{1}{2})$ with the following properties, on every tape. The number $p$ is prime; $\G_1$, $\G_2$ and $\G_T$ are cyclic groups of order $p$, written multiplicatively, generated by $\gp{1}{1}$, $\gp{1}{2}$ and $\gp{1}{T}:=e(\gp{1}{1},\gp{1}{2})$; and $e\colon\G_1\times\G_2\to\G_T$ is bilinear and nondegenerate. The groups may be asymmetric, or symmetric: $\G_1=\G_2$ with $\gp11=\gp12$. Every group element has a unique encoding; the group operations, equality tests and the pairing are computed in deterministic polynomial time from $\Gamma$; and the encodings of $\Gamma$ and of the elements of $\G_1$ and $\G_2$ have lengths at most $\ell_\Gamma(\kappa)$, $\ell_1(\kappa)$ and $\ell_2(\kappa)$ for fixed integer polynomial bounds. We use fixed-width fields for these three encodings. Starting with a unique raw code $\mathbf c$ of length at most $B$, encode it as $\mathbf c\,1\,0^{B-|\mathbf c|}$ in $B+1$ bits and decode by deleting the last $1$ and the zeros after it. Take $\ell_\Gamma,\ell_1,\ell_2$ to be the resulting field widths (or the original widths for codes already fixed in length). Group algorithms strip and restore this framing, and the decision game below uses the same representation. There are a rational $0<c_p\le1$ and integers $C_p\ge1$ and $\kappa_{\min}$ with $c_p\kappa\le\log p\le C_p\kappa$ for every $\kappa\ge\kappa_{\min}$.

For $a\in\F_p$ and $s\in\{1,2,T\}$, $\gp{a}{s}:=\gp{1}{s}^a$ is the element of $\G_s$ with discrete logarithm $a$, and $\gp{\mathbf X}{s}$ is taken entrywise for a matrix $\mathbf X$. For matrices of matching dimensions, $e(\gp{\mathbf X}{1},\gp{\mathbf Y}{2}):=\gp{\mathbf X\mathbf Y}{T}$, computed by pairings and products.
\end{definition}

There is no hypothesis on the length of the encodings of $\G_T$ beyond the polynomial bound on running time (\cref{rem:target-bits}). Our group assumption is the following; in it, $\mB^\top$ is a uniform matrix, so it is a matrix Diffie--Hellman assumption~\cite{EHKRV13} given in both source groups.

\begin{assumption}[Bilateral 2-Lin]\label{asm:bilateral-2lin}\leanref{asm:bilateral-2lin}
Let $\mathcal P$ be a group generator. For a test $F$ and $\kappa\ge1$, let
\[
\mathsf{gap}(F):=\Bigl|\E_\Gamma\Bigl(\Pr\bigl[F(\Gamma,\gp{\mB}{1},\gp{\vv^\top\mB}{1},\gp{\mB}{2},\gp{\vv^\top\mB}{2})=1\bigr]-\Pr\bigl[F(\Gamma,\gp{\mB}{1},\gp{\vu^\top}{1},\gp{\mB}{2},\gp{\vu^\top}{2})=1\bigr]\Bigr)\Bigr|,
\]
where $\Gamma\leftarrow\mathcal P(1^\kappa)$ and, given $\Gamma$, the matrix $\mB\in\F_p^{2\times3}$ and the vectors $\vv\in\F_p^2$ and $\vu\in\F_p^3$ are uniform and independent. The expectation is over $\Gamma$, with the absolute value outside it, and the test receives all of $\Gamma$. Bilateral 2-Lin is \emph{$(t,\varepsilon)$-hard} at $\kappa$ if every test of size at most $t$ has $\mathsf{gap}(F)\le\varepsilon$.
\end{assumption}

The same $\mB$, and the same $\vv$ or $\vu$, appear in both source groups. The sub-exponential hardness of \cref{sec:results} is the following form: there is a constant $c_{\mathsf P}>0$ (the $c'$ of \cref{sec:results}) such that, for every polynomial $Q$, bilateral 2-Lin is $(Q(\kappa),2^{-\kappa^{c_{\mathsf P}}})$-hard for all large $\kappa$, where how large may depend on $Q$ (\cref{cor:main-poly}). Hardness against tests of sub-exponential size is $(2^{\kappa^{c_{\mathsf P}}},2^{-\kappa^{c_{\mathsf P}}})$-hardness at every $\kappa\ge\kappa_{\mathsf{on}}$, for constants $c_{\mathsf P}>0$ and $\kappa_{\mathsf{on}}$ (\cref{cor:main-subexp}). The corollaries use the assumption at the exponent $1/j_p$ of \cref{lem:group-params}, with $j_p\ge6$ and $1/j_p\le c_{\mathsf P}$.

\begin{remark}[Hardness in target bits]\label{rem:target-bits}
Let $N_T$ be the largest number of bits of an element of $\G_T$ in the encoding of the generator, before any padding. Since $\G_T$ has $p$ elements with distinct encodings, $p\le2^{N_T+1}-1$, so $N_T+1>\log p\ge c_p\kappa$ for $\kappa\ge\kappa_{\min}$. So the level $2^{-\kappa^{1/j_p}}$ at which the corollaries use \cref{asm:bilateral-2lin} satisfies $\kappa^{1/j_p}<((N_T+1)/c_p)^{1/j_p}$: measured in target bits, its exponent is at most $1/j_p\le1/6$, below the exponent $1/3$ of the (heuristic) sub-exponential algorithms for discrete logarithms in finite fields of medium and large characteristic~\cite{JLSV06}. As $N_T$ is at most a fixed polynomial in $\kappa$, $\kappa^{1/j_p}$ is also at least a positive power of $N_T$. No encoding is padded to set the hardness. This is why \cref{def:pairing-group} has no hypothesis on $N_T$.
\end{remark}

\begin{remark}[Bilateral 2-Lin and DLIN]\label{rem:bilateral-vs-dlin}
\Cref{asm:bilateral-2lin} is the bilateral rank-2 assumption of~\cite[Sec.~1.2]{Wee20} at width~$3$, written in columns. Every fixed width of at least $3$ gives the same assumption: keeping three columns preserves the gap and adds only unused input ports, and the other direction costs an additive $2/(p_{\min}(\kappa)-1)$, with $p_{\min}(\kappa)$ the least group order output by $\mathcal P(1^\kappa)$, a polynomial overhead and the drawing of $3w$ field elements (\cref{lem:bilateral-width}). Its matrix is uniform: the challenge is an instance of the $\mathcal U_{3,2}$-MDDH assumption of~\cite{EHKRV13}, given in both source groups. \emph{Bilateral DLIN}~\cite[Def.~3]{Gay20},~\cite[Def.~3.3]{GJLS21} is the same two-sided game with $\mB^\top$ drawn from the DLIN distribution, whose rows are $(x,0)$, $(0,y)$ and $(1,1)$ for uniform $x,y\in\F_p$. On a symmetric group, DLIN~\cite{BBS04}, in the form used by~\cite[Sec.~1.1]{JLS21}, asserts that $(\gp x1,\gp y1,\gp{xr_1}1,\gp{yr_2}1,\gp{r_1+r_2}1)$ and $(\gp x1,\gp y1,\gp{xr_1}1,\gp{yr_2}1,\gp{\zeta}1)$ are indistinguishable for uniform $x,y,r_1,r_2,\zeta\in\F_p$; the original form, with three random bases, gives the same advantage bounds below.

Both imply our assumption on the same group, at every concrete level. There is a fixed polynomial $q_{\mathsf{red}}$, the size of a circuit for $O(\kappa)$ group operations in each source group, such that for $\kappa\ge\kappa_{\min}$ a test of size $t$ and gap $\varepsilon$ against \cref{asm:bilateral-2lin} gives a test of size $t+q_{\mathsf{red}}(\kappa)$ with gap at least $\varepsilon-2^{1-c_p\kappa}$ against bilateral DLIN, and, on a symmetric group, at least $\varepsilon-2^{2-c_p\kappa}$ against DLIN. Here the gaps of both assumptions are measured as in \cref{asm:bilateral-2lin}, with the group drawn inside the average and the absolute value outside; for a fixed sequence of groups, as in~\cite{GJLS21}, this is automatic. From~\cite{BBS04,Gay20,GJLS21} we take only the challenge distributions, not their security notions (a fixed group, or negligible advantage against polynomial-time tests); the implications transfer bounds measured as above. The proof is a variant of the argument of~\cite[Lemma~5]{EHKRV13} that $\mathcal U_{3,2}$-MDDH is the weakest matrix Diffie--Hellman assumption of its size, applied in every source group present. Write the instance as $(\gp{\mathbf M}{s},\gp{\vz}{s})_s$ with $\mathbf M\in\F_p^{3\times2}$, and multiply on the left by a uniform $\mL\in\F_p^{3\times3}$, the same in both groups. On the real side $\vz=\mathbf M\vw$, and if $\mathbf M$ has rank two, then $\mL\mathbf M$ is uniform and independent of $\vw$. On the random side, if $(\mathbf M\mid\vz)$ is invertible, then $\mL(\mathbf M\mid\vz)$ is uniform. The exceptions have probability at most $1/p^2$ and $1/p+1/p^2$ for bilateral DLIN, and at most $1/p^2$ and $3/p$ for DLIN in the form of~\cite{JLS21}, where $\det(\mathbf M\mid\vz)=xy(\zeta-r_1-r_2)$ (with three random bases, $(3p-2)/p^3$ and $3/p$). The entries of $\mL$ are drawn as integers of $2\lceil C_p\kappa\rceil+10$ bits, reduced modulo $p$ and then fixed by averaging, which adds at most $1/(32p)$; so the losses are at most $2/p$ and $4/p$, and $p\ge2^{c_p\kappa}$.

Our proof never uses $\G_1\ne\G_2$. Each use of the groups in it is an identity between exponents, a statistical step, or a reduction that computes the whole view from one instance of rank two, at one of the widths of \cref{lem:bilateral-width}, in one or both source groups. On a symmetric group a challenge element can serve in either source role, or in both, as the reduction requires. Hence \cref{thm:main} holds for symmetric groups. Bilateral 1-Lin is false~\cite[Sec.~1.2]{Wee20}, and the most efficient instance of~\cite[App.~A]{Wee20}, which uses SXDH, needs asymmetric groups; every instance in our proof has rank two. We know no implication in the converse directions, and none between an assumption on asymmetric groups and one on symmetric groups.
\end{remark}

The security proof uses bilateral 2-Lin at other widths and in one source group only. For an integer $w\ge1$ and a nonempty set $\mathcal J\subseteq\{1,2\}$, the \emph{width-$w$ game in $\mathcal J$} compares
\[
\bigl(\Gamma,(\gp{\mB}{s},\gp{\vv^\top\mB}{s})_{s\in \mathcal J}\bigr)\quad\text{and}\quad\bigl(\Gamma,(\gp{\mB}{s},\gp{\vu^\top}{s})_{s\in \mathcal J}\bigr),
\]
where $\Gamma\leftarrow\mathcal P(1^\kappa)$ and, given $\Gamma$, $\mB\in\F_p^{2\times w}$, $\vv\in\F_p^2$ and $\vu\in\F_p^w$ are uniform and independent; the gap $\mathsf{gap}_{w,\mathcal J}(F)$ of a test $F$ is defined as in \cref{asm:bilateral-2lin}. The game of \cref{asm:bilateral-2lin} is the width-$3$ game in $\{1,2\}$.

\begin{lemma}[Other widths and one source group]\label{lem:bilateral-width}\leanref{lem:bilateral-width}
Let $w\ge1$ and $\mathcal J\subseteq\{1,2\}$ nonempty, and let $F$ be a test of the width-$w$ game in $\mathcal J$. Let $F'$ be the randomized test of the game of \cref{asm:bilateral-2lin} that draws a uniform $\mR\in\F_p^{3\times w}$, maps its challenge $(\gp{\mB}{s},\gp{\vz^\top}{s})_{s\in\{1,2\}}$ to $(\gp{\mB\mR}{s},\gp{\vz^\top\mR}{s})_{s\in \mathcal J}$, and applies $F$. Then
\[
\mathsf{gap}_{w,\mathcal J}(F)\le\mathsf{gap}(F')+\frac{2}{p_{\min}(\kappa)-1},
\]
with $p_{\min}(\kappa)$ the least group order output by $\mathcal P(1^\kappa)$.
\end{lemma}

\begin{proof}
Fix $\Gamma$. On the real side the map sends $(\mB,\vv^\top\mB)$ to $(\mB\mR,\vv^\top(\mB\mR))$. If $\mB$ has rank two, then $\mB\colon\F_p^3\to\F_p^2$ is onto, so the $w$ columns of $\mB\mR$, the images of the independent uniform columns of $\mR$, are independent and uniform; as $\vv$ is independent of $(\mB,\mR)$, the image has the law of the real side of the width-$w$ game. On the random side the map sends $\mN:=\binom{\mB}{\vu^\top}\in\F_p^{3\times3}$, a uniform matrix, to $\mN\mR$. If $\mN$ is invertible, $\mR\mapsto\mN\mR$ is a bijection, so $\mN\mR$ is uniform: this is the random side of the width-$w$ game. A uniform $2\times3$ matrix has rank below two with probability at most $p^{-3}+p^{-2}$ (the first row is zero, or the second is a multiple of it), and a uniform $3\times3$ matrix is singular with probability at most $p^{-3}+p^{-2}+p^{-1}$ (some row lies in the span of the rows before it); both are at most $1/(p-1)$. A law that equals another outside an event of probability $q$ is within statistical distance $q$ of it, and dropping the groups outside $\mathcal J$ does not change the acceptance probabilities. So, for each $\Gamma$, each acceptance probability of $F$ differs from that of $F'$ on the same side by at most $1/(p-1)\le1/(p_{\min}(\kappa)-1)$, and averaging over $\Gamma$ with the triangle inequality gives the bound. The test $F'$ uses $3w$ uniform elements of $\F_p$ and at most $9w|\mathcal J|$ exponentiations: each entry of $\mB\mR$ and of $\vz^\top\mR$ is a product of three powers.
\end{proof}

At each level, the proof of \cref{sec:fe-security} uses width $3$ in source group~$1$ and the lengths of the two private vectors of the quadratic scheme, in both groups and in group~$2$ (\cref{lem:quad-instance}); keyed column selection uses further widths (\cref{lem:selector}), and the pads in the exponent the width of their matrix (\cref{lem:exp-garbling-hybrid}), both in group~$2$ only.

\subsection{Parameters}\label{sec:prelims-params}

The constants of the construction depend only on the hypothesis and on one rational $\bar c$, and the dimensions of an FE instance depend in addition on its security parameter, its message length and its size cap.

\begin{definition}[Parameters]\label{def:params}\leanref{def:params}
Fix the arity $d\ge1$ and the rational stretch $\tau>0$ of the structured-seed local PRG (\cref{def:sprg}), with the constant $Y_0\ge32$ of \cref{lem:capacity} at the exponent $A$ below, and a rational $\bar c>0$ (the corollaries take $\bar c$ at most the security exponent of the PRG; nothing else uses it). The \emph{constants} of the construction are
\begin{gather*}
b:=\lfloor1/\tau\rfloor+2,\qquad \bar j:=\lfloor1/\bar c\rfloor+2,\qquad A:=4\bar jb,\qquad k:=6d,\qquad\alpha:=\frac1{b+1},\\
J_0:=\frac2\gamma,\qquad\delta:=\frac\gamma4,\qquad H_{\min}:=16(1+\bar j)(1+b)(1+k),
\end{gather*}
where $\gamma=\alpha/u_{\le k}$ is the exponent of the construction's schedule, which \cref{def:schedule} defines from $k$ and $\alpha$ together with $u_1,\dots,u_k$ and $u_{\le k}$; and $H\ge H_{\min}$ is the constant of \cref{def:a-star}. So $\bar j\ge2$ and $b\ge2$ are integers and $b\tau>1$.

An \emph{FE instance} has a security parameter $\lamfe\ge1$, a message length $\Nfe\ge1$ and a size cap, an integer $\tau_f\ge1$. Its \emph{dimensions} are
\begin{align*}
Y&:=\text{the least power of two with }Y\ge Y_0+\lamfe+\Nfe+32+k+\bar j+b+\lceil\tau_f^{1/H}\rceil,\\
w_G&:=\text{the least power of two with }w_G\ge\max\{Y^{4\bar j},(16\tau_f)^{1/(2b+2)}\},\\
n_G&:=w_G^b,\qquad M:=w_G^{b+1},\qquad b_M:=2\log M,\qquad n_{\mathsf{trk}}:=1+4b_M,\\
h_{\mathsf s}&:=h:=Y^5 .
\end{align*}
\end{definition}

In words: $Y$ is the scale of the instance; the output matrix has dimension $M$ and is computed from seeds of length $n_G=M^{1-\alpha}$, with $h_{\mathsf s}$ shares; $h$ is the number of indices combined by XOR; a position of the $M\times M$ output matrix is a $b_M$-bit number, and the routing layout has $n_{\mathsf{trk}}$ tracks (\cref{lem:routing}).

\begin{lemma}[Group parameters]\label{lem:group-params}\leanref{lem:group-params}
Fix a group generator with constants $c_p$, $C_p$ and $\kappa_{\min}$ (\cref{def:pairing-group}) and an integer $j_p\ge6$. For an FE instance with dimensions $Y$ and $M$ (\cref{def:params}) put
\begin{gather*}
W:=Y+\lceil\log(2M+2)\rceil,\qquad \kappa_0:=\max\bigl\{\kappa_{\min},\lceil(2/c_p)^{j_p/(j_p-1)}\rceil\bigr\},\qquad \kappa:=\kappa_0W^{4j_p},\\
P_p:=C_p\kappa+1,\qquad \ell_p:=C_p\kappa+2W^4 .
\end{gather*}
The instance uses $k$ independent groups, one for each level $0,\dots,k-1$, each drawn by the generator on input $1^\kappa$. Then $W\ge32$, and every group order $p$ that the generator outputs on input $1^\kappa$ satisfies
\[
\log p\ge2W^{4j_p},\qquad \log p\ge2\kappa^{1/j_p},\qquad 4M<p<2^{P_p}.
\]
\end{lemma}

\begin{proof}
$W\ge Y\ge Y_0\ge32$. As $W\ge1$, $\kappa\ge\kappa_0\ge\kappa_{\min}$, so $c_p\kappa\le\log p\le C_p\kappa$. Since $2/c_p\ge2$ and $j_p/(j_p-1)>1$, $\kappa_0\ge(2/c_p)^{j_p/(j_p-1)}\ge2/c_p$, hence $\log p\ge c_p\kappa_0W^{4j_p}\ge2W^{4j_p}$. Next, $c_p\kappa\ge2\kappa^{1/j_p}$ if and only if $\kappa^{(j_p-1)/j_p}\ge2/c_p$, that is, $\kappa\ge(2/c_p)^{j_p/(j_p-1)}$, which holds as $\kappa\ge\kappa_0$. As $W\ge\lceil\log(2M+2)\rceil$, $p\ge2^{2W^{4j_p}}\ge2^{2W}\ge(2M+2)^2>4M$. Finally $\log p\le C_p\kappa<P_p$.
\end{proof}

\begin{lemma}[Drawing field elements]\label{lem:modp-draw}\leanref{lem:modp-draw}
In the setting of \cref{lem:group-params}, a uniform integer of $\ell_p$ bits reduced modulo $p$ is within statistical distance $p/2^{\ell_p}\le2^{-2W^4}$ of uniform on $\F_p$.
\end{lemma}

\begin{proof}
Write $2^{\ell_p}=ap+r$ with integers $a\ge0$ and $0\le r<p$. Each of the $r$ residues below $r$ has probability $(a+1)/2^{\ell_p}=1/p+(p-r)/(p2^{\ell_p})$, and each of the other $p-r$ residues has probability $1/p-r/(p2^{\ell_p})$. So the statistical distance is $r(p-r)/(p2^{\ell_p})\le p/2^{\ell_p}$. As $\log p\le C_p\kappa$, $p/2^{\ell_p}\le2^{C_p\kappa-C_p\kappa-2W^4}=2^{-2W^4}$.
\end{proof}

\subsection{The quadratic scheme}\label{sec:prelims-quad}

The single-key scheme of \cref{sec:fe} computes its degree-two functions with the public-key FE scheme for quadratic functions of~\cite[App.~A]{Wee20}, with both of their rank parameters equal to~$2$. It runs $k$ independent instances, one for each level $0,\dots,k-1$, each in its own group (\cref{lem:group-params}). Rank~$2$, in place of the rank~$1$ (SXDH) that~\cite{Wee20} take for efficiency, keeps every step of the security proof at rank two, so that the scheme also runs on symmetric groups (\cref{rem:bilateral-vs-dlin}).

\begin{definition}[{Quadratic FE; \cite[App.~A]{Wee20} at rank~$2$}]\label{def:quad-scheme}\leanref{def:quad-scheme}
Let $\Gamma$ be a group as in \cref{def:pairing-group}, and let $n_1,n_2\ge3$ be the lengths of the two private vectors.
\begin{itemize}[nosep]
\item \textbf{Setup.} Draw uniform $\mA_0\in\F_p^{2\times3}$, $\mA_1\in\F_p^{2\times n_1}$, $\mA_2\in\F_p^{2\times n_2}$ and $\mW_0\in\F_p^{3\times(2n_2+2n_1)}$, put
\[
\mH:=\binom{\mA_1\otimes\mI_{n_2}}{\mI_{n_1}\otimes\mA_2}\in\F_p^{(2n_2+2n_1)\times n_1n_2},
\]
and output $\pk:=\bigl(\Gamma,\gp{\mA_0}{1},\gp{\mA_0\mW_0}{1},\gp{\mA_1}{1},\gp{\mA_1}{2},\gp{\mA_2}{2}\bigr)$.
\item \textbf{Key generation.} For a matrix $\mF$ with $n_1n_2$ rows, $\sk_{\mF}:=\gp{\mW_0\mH\mF}{2}$: three elements of $\G_2$ for each column of $\mF$.
\item \textbf{Encryption.} For $(\vz_1,\vz_2)\in\F_p^{n_1}\times\F_p^{n_2}$, draw uniform $\vr_0,\vr_1,\vr_2\in\F_p^2$ and put
\begin{gather*}
\vc_0^\top:=\vr_0^\top\mA_0,\qquad \vy_1^\top:=\vr_1^\top\mA_1+\vz_1^\top,\qquad \vy_2^\top:=\vr_2^\top\mA_2+\vz_2^\top,\\
\vy_\times:=\binom{\vr_1\otimes\vz_2}{\vy_1\otimes\vr_2}\in\F_p^{2n_2+2n_1},\qquad \vy_0^\top:=\vc_0^\top\mW_0+\vy_\times^\top .
\end{gather*}
The ciphertext is $\ct:=\bigl(\gp{\vc_0^\top}{1},\gp{\vy_1^\top}{1},\gp{\vy_0^\top}{1},\gp{\vy_2^\top}{2}\bigr)$.
\item \textbf{Decryption.} Compute $\gp{\mH\mF}{2}$ from $\gp{\mA_1}{2}$, $\gp{\mA_2}{2}$ and $\mF$ by group operations, and $\gp{(\vy_1\otimes\vy_2)^\top\mF}{T}$ from $e(\gp{y_{1,i}}{1},\gp{y_{2,i'}}{2})=\gp{y_{1,i}y_{2,i'}}{T}$ and $\mF$; output
\[
\gp{(\vy_1\otimes\vy_2)^\top\mF}{T}\cdot e\bigl(\gp{\vc_0^\top}{1},\sk_{\mF}\bigr)\cdot e\bigl(\gp{\vy_0^\top}{1},\gp{\mH\mF}{2}\bigr)^{-1}.
\]
\end{itemize}
In \cref{sec:fe} the encryptor sends some fields of the ciphertext only in delegated form, and the decryptor restores them from the next level before it decrypts (\cref{sec:delegation}); we call the ciphertext above the \emph{complete} ciphertext.
\end{definition}

The ciphertext has $3n_1+3n_2+3$ group elements. Correctness is the identity~(2) of~\cite[Sec.~1.2]{Wee20}; we recall the computation.

\begin{lemma}[Correctness of the quadratic scheme]\label{lem:quad-correct}\leanref{lem:quad-correct}
For every group $\Gamma$, all $\vz_1$, $\vz_2$ and $\mF$, and all coins, decryption outputs $\gp{(\vz_1\otimes\vz_2)^\top\mF}{T}$.
\end{lemma}

\begin{proof}
By the mixed-product rule, $(\vr_1\otimes\vz_2)^\top(\mA_1\otimes\mI_{n_2})=(\vr_1^\top\mA_1)\otimes\vz_2^\top=(\vy_1-\vz_1)^\top\otimes\vz_2^\top$ and $(\vy_1\otimes\vr_2)^\top(\mI_{n_1}\otimes\mA_2)=\vy_1^\top\otimes(\vr_2^\top\mA_2)=\vy_1^\top\otimes(\vy_2-\vz_2)^\top$. Their sum is $\vy_\times^\top\mH=(\vy_1\otimes\vy_2)^\top-(\vz_1\otimes\vz_2)^\top$. By bilinearity, the output of decryption is the image under $[\cdot]_T$ of the row
\[
(\vy_1\otimes\vy_2)^\top\mF+\vc_0^\top\mW_0\mH\mF-(\vc_0^\top\mW_0+\vy_\times^\top)\mH\mF=(\vy_1\otimes\vy_2)^\top\mF-\vy_\times^\top\mH\mF=(\vz_1\otimes\vz_2)^\top\mF.\qedhere
\]
\end{proof}

At level $0$ the decrypted values are either bits or group elements that are used as they are.

\begin{lemma}[Decoding at level zero]\label{lem:root-decode}\leanref{lem:root-decode}
In the setting of \cref{lem:quad-correct}, let $\mF'$ consist of columns of $\mF$ such that every entry of $(\vz_1\otimes\vz_2)^\top\mF'$ is $0$ or $1$. Comparing each of the corresponding outputs of decryption with $\gp{0}{T}$ recovers $(\vz_1\otimes\vz_2)^\top\mF'$ exactly, on every tape. At level $0$ of the scheme of \cref{sec:fe}, the decryptor recovers in this way the emitted bits of \cref{def:connector-trees}, and it uses the outputs for the aggregate columns of \cref{lem:pattern-forms} as the elements $\gp{\omega}{T}$ of $\G_T$, without taking a discrete logarithm.
\end{lemma}

\begin{proof}
By \cref{lem:quad-correct} each of these outputs is $\gp{0}{T}$ or $\gp{1}{T}$. These differ, since $\gp1T$ generates $\G_T$, of prime order $p\ge2$, and the comparison is exact, since encodings are unique (\cref{def:pairing-group}). The second sentence describes how \cref{sec:fe} uses the outputs.
\end{proof}

The security proof of \cref{sec:fe-security} goes from the deepest level to level $0$ (\cref{lem:order}). At each level it uses the following lemma, which simulates the quadratic scheme given the group, the matrix of key columns, the auxiliary data and the elements $\gp{(\vz_1\otimes\vz_2)^\top\mF}{2}$. It is the security argument of~\cite[Sec.~3.3]{Wee20}, written for the self-contained scheme of~\cite[App.~A]{Wee20} with its linear part made explicit, for one matrix of keys fixed in advance and with auxiliary data that may depend on the private vectors. Its three computational steps are the three games of~\cite[Sec.~3.3]{Wee20}, whose first game, the security of the underlying scheme, is $2$-Lin in $\G_1$ for the linear part of~\cite[App.~A]{Wee20}: $2$-Lin in $\G_1$ for $\vc_0$, bilateral $2$-Lin for $\vy_1$ and $2$-Lin in $\G_2$ for $\vy_2$.

\begin{lemma}[{Quadratic FE: one level; adapted from~\cite[Sec.~3.3]{Wee20}}]\label{lem:quad-instance}\leanref{lem:quad-instance}
Consider one instance of \cref{def:quad-scheme}, with group $\Gamma\leftarrow\mathcal P(1^\kappa)$ and lengths $n_1,n_2\ge3$. Let $(\vz_1,\vz_2,\mF,\aux)$, with $\vz_1\in\F_p^{n_1}$, $\vz_2\in\F_p^{n_2}$ and $\mF$ a matrix with $n_1n_2$ rows, be the output on input $\Gamma$ of an algorithm $\mathcal S$ whose coins, conditional on $\Gamma$, are independent of the instance's matrices $\mA_0,\mA_1,\mA_2,\mW_0$ and coins $\vr_0,\vr_1,\vr_2$. The \emph{real view} is $V:=(\pk,\sk_{\mF},\ct,\aux)$, with the complete ciphertext $\ct$ of $(\vz_1,\vz_2)$. The \emph{simulated view} $V^*$ is obtained as follows. Given $\Gamma$, the clear coefficient matrix $\mF$, $\aux$ and the row of group elements $\gp{(\vz_1\otimes\vz_2)^\top\mF}{2}$, the simulator uses fresh independent coins to draw uniform $\mA_0,\mA_1,\mA_2$, $\mP\in\F_p^{2\times(2n_2+2n_1)}$, $\vc_0\in\F_p^3$, $\vy_0\in\F_p^{2n_2+2n_1}$, $\vy_1\in\F_p^{n_1}$ and $\vy_2\in\F_p^{n_2}$; if $\mJ:=\binom{\mA_0}{\vc_0^\top}$ is singular, output a fixed value $\bot$; otherwise output $V^*:=(\pk^*,\sk^*,\ct^*,\aux)$ with
\begin{gather*}
\pk^*:=\bigl(\Gamma,\gp{\mA_0}{1},\gp{\mP}{1},\gp{\mA_1}{1},\gp{\mA_1}{2},\gp{\mA_2}{2}\bigr),\qquad \ct^*:=\bigl(\gp{\vc_0^\top}{1},\gp{\vy_1^\top}{1},\gp{\vy_0^\top}{1},\gp{\vy_2^\top}{2}\bigr),\\
\sk^*:=\Bigl[\mJ^{-1}\binom{\mP\mH\mF}{\vy_0^\top\mH\mF-(\vy_1\otimes\vy_2)^\top\mF+(\vz_1\otimes\vz_2)^\top\mF}\Bigr]_2,
\end{gather*}
where $\mH$ is formed from $\mA_1,\mA_2$ as in \cref{def:quad-scheme}. Conditional on the sampler's output and $\Gamma$, the simulator's law depends only on these four inputs and the public dimensions: $n_1$, $n_2$, the number of columns of $\mF$, which is the same for every output of $\mathcal S$, and a bound on the number of bits of $\aux$ that holds for every output of $\mathcal S$. The view passed to the test has the same fields as $V$ (or is $\bot$), in one injective encoding of a length fixed by $\kappa$ and the public dimensions: a flag bit, equal to $1$ exactly for $\bot$, is followed by a fixed dummy string for $\bot$ and otherwise by the fields, with $\Gamma$ and the group elements in the fixed-width fields of \cref{def:pairing-group} and $\aux$ framed to its bound in the same way. Let $Q$ be the number of columns of $\mF$, let $q_{\mathsf{smp}}$ bound the size of a circuit that computes the output of $\mathcal S$ from $\Gamma$ for each fixing of its coins, and let $p_{\min}(\kappa)$ be the least group order output by $\mathcal P(1^\kappa)$. There are sizes $q_{\mathsf{quad}}(\kappa,n_1,n_2,Q)$ and $q_{\mathsf{wd}}(\kappa,w)$ (an overhead of \cref{lem:bilateral-width} at width $w$, with $\mR$ drawn as in the proof), polynomial in $n_1$, $n_2$, $Q$, $w$ and the lengths and circuit sizes of the group at $\kappa$, with the following property. Let $t\ge0$ and $t':=t+q_{\mathsf{smp}}+q_{\mathsf{quad}}(\kappa,n_1,n_2,Q)$. If every test of size at most $t'$ has gap at most $\varepsilon_1$ in the width-$3$ game in $\{1\}$, bilateral 2-Lin is $(t'+q_{\mathsf{wd}}(\kappa,n_1),\varepsilon_2)$-hard, and every test of size at most $t'+q_{\mathsf{wd}}(\kappa,n_2)$ has gap at most $\varepsilon_3$ in the width-$3$ game in $\{2\}$, all at $\kappa$, then every test $T$ of size at most $t$ has
\[
\bigl|\Pr[T(V)=1]-\Pr[T(V^*)=1]\bigr|\le\varepsilon_1+\varepsilon_2+\varepsilon_3+\frac{5}{p_{\min}(\kappa)-1}.
\]
\end{lemma}

\begin{proof}
We pass through views $V_0=V,V_1,\dots,V_5=V^*$, each drawn with the same $\Gamma$ and output of $\mathcal S$. Each test $\mathsf{Red}_l$ below receives $\Gamma$ and the challenge, runs $\mathcal S(\Gamma)$, draws uniform elements of $\F_p$, and computes a view with a number of group operations polynomial in $n_1$, $n_2$, $\log p$ and $Q$. Group operations are circuits of size polynomial in $\kappa$ (\cref{def:pairing-group}). The tests draw their elements of $\F_p$, and the matrix $\mR$ that \cref{lem:bilateral-width} uses in $V_4$ and $V_5$, exactly, from coins whose law does not depend on the group. Let $\ell:=\ell_1(\kappa)$; every group order $p$ satisfies $p\le2^\ell$, as the $p$ elements of $\G_1$ have distinct encodings in the field of $\ell$ bits of \cref{def:pairing-group}. Draw $U$ uniform in $[0,1)$, let $v$ be the largest fraction $i/p'$ with $0\le i<p'\le2^\ell$ and $v\le U$, and use the coin $k:=\lceil2^{2\ell}v\rceil<2^{2\ell}$ and the element $\lfloor kp/2^{2\ell}\rfloor$. Two distinct such fractions differ by at least $2^{-2\ell}$, so $\lfloor kp/2^{2\ell}\rfloor=\lfloor Up\rfloor$ for every order $p$, and this element is uniform on $\F_p$. So these coins and those of $\mathcal S$ can be fixed (\cref{lem:coinfix}) with no statistical change, and $T\circ\mathsf{Red}_l$ becomes a test of size at most $t'$ for a suitable size $q_{\mathsf{quad}}(\kappa,n_1,n_2,Q)$.

\emph{$V_1$: $\vc_0$ uniform.} $V_1$ is $V_0$ with $\vc_0$ uniform in $\F_p^3$. The test $\mathsf{Red}_1$ receives $(\gp{\mB}{1},\gp{\va^\top}{1})$ of the width-$3$ game in $\{1\}$, puts $\mA_0:=\mB$ and $\vc_0:=\va$, and draws $\mA_1,\mA_2,\mW_0,\vr_1,\vr_2$ itself. It computes $\gp{\mA_0\mW_0}{1}$ from $\gp{\mA_0}{1}$ and $\mW_0$, the key and $\vy_1,\vy_2,\vy_\times$ in the clear, and $\gp{\vy_0^\top}{1}$ from $\gp{\vc_0^\top}{1}$, $\mW_0$ and $\vy_\times$. On the real side $\va^\top=\vv^\top\mB$, which gives $V_0$ with $\vr_0:=\vv$, and on the random side it gives $V_1$; by the first premise, the change is at most $\varepsilon_1$.

\emph{$V_2$: abort.} $V_2$ is $V_1$, except that it outputs $\bot$ when $\mJ=\binom{\mA_0}{\vc_0^\top}$ is singular. As $\mJ$ is a uniform $3\times3$ matrix, this has probability at most $1/(p-1)\le1/(p_{\min}(\kappa)-1)$ (proof of \cref{lem:bilateral-width}), which bounds the change.

\emph{$V_3$: no $\mW_0$.} Fix all variables except $\mW_0$, with $\mJ$ invertible. The map $\mW_0\mapsto\mJ\mW_0+\binom{\mathbf 0}{\vy_\times^\top}$ is a bijection of $\F_p^{3\times(2n_2+2n_1)}$, so $\mP:=\mA_0\mW_0$ and $\vy_0^\top=\vc_0^\top\mW_0+\vy_\times^\top$ are uniform and independent of the other variables, and $\mW_0=\mJ^{-1}\binom{\mP}{\vy_0^\top-\vy_\times^\top}$. By the proof of \cref{lem:quad-correct}, $\vy_\times^\top\mH\mF=(\vy_1\otimes\vy_2)^\top\mF-(\vz_1\otimes\vz_2)^\top\mF$, so the key is $\sk^*$ of the statement. Let $V_3$ draw $\mP$ and $\vy_0$ uniform and form the key by that formula; it has the law of $V_2$. In $V_3$, the coins $\vr_1$ and $\vr_2$ enter only through $\vy_1$ and $\vy_2$.

\emph{$V_4$: $\vy_1$ uniform.} $V_4$ is $V_3$ with $\vy_1$ uniform. The test $\mathsf{Red}_2$ receives $(\gp{\mB}{s},\gp{\va^\top}{s})_{s\in\{1,2\}}$ of the width-$n_1$ game, puts $\mA_1:=\mB$ and $\vy_1:=\va+\vz_1$, so that $\gp{\vy_1^\top}{s}=\gp{\va^\top}{s}\cdot\gp{\vz_1^\top}{s}$, and draws $\mA_0,\vc_0,\mP,\vy_0,\mA_2,\vr_2$ itself. It computes the public key and the ciphertext from the challenge and these values, $\gp{\mH\mF}{2}$ from $\gp{\mA_1}{2}$, $\mA_2$ and $\mF$, and $\gp{(\vy_1\otimes\vy_2)^\top\mF}{2}$ from $\gp{\vy_1}{2}$, $\vy_2$ and $\mF$, both linear in the challenge; then it applies $\mJ^{-1}$ in the exponent, or outputs $\bot$ if $\mJ$ is singular. On the real side this is $V_3$ with $\vr_1:=\vv$; on the random side $\vy_1=\va+\vz_1$ is uniform and independent of the other variables, which is $V_4$. By \cref{lem:bilateral-width} at width $n_1$, the change is at most the gap of a test of \cref{asm:bilateral-2lin} of size at most $t'+q_{\mathsf{wd}}(\kappa,n_1)$ plus $2/(p_{\min}(\kappa)-1)$, so at most $\varepsilon_2+2/(p_{\min}(\kappa)-1)$ by the second premise.

\emph{$V_5$: $\vy_2$ uniform.} In the same way, $\mathsf{Red}_3$ receives $(\gp{\mB}{2},\gp{\va^\top}{2})$ of the width-$n_2$ game, puts $\mA_2:=\mB$ and $\vy_2:=\va+\vz_2$, draws $\mA_0,\vc_0,\mP,\vy_0,\mA_1$ and a uniform $\vy_1$ itself, and computes $\gp{\mH\mF}{2}$ and $\gp{(\vy_1\otimes\vy_2)^\top\mF}{2}$, now linear in $\mA_2$ and $\vy_2$. Nothing in source group~$1$ depends on $\mA_2$ or $\vy_2$. By \cref{lem:bilateral-width} at width $n_2$ in group~$2$ only, whose test reads only the elements of group~$2$ and so is a test of size at most $t'+q_{\mathsf{wd}}(\kappa,n_2)$ in the width-$3$ game in $\{2\}$, the change is at most $\varepsilon_3+2/(p_{\min}(\kappa)-1)$ by the third premise.

$V_5$ has the claimed conditional law. The simulator computes $\mP\mH\mF$ and $\vy_0^\top\mH\mF-(\vy_1\otimes\vy_2)^\top\mF$ in the clear. It encodes both in the second group, multiplies the last of the three rows, that of $\vy_0^\top\mH\mF-(\vy_1\otimes\vy_2)^\top\mF$, entrywise by the group elements it is given, and applies the known coefficients of $\mJ^{-1}$ by exponentiation and multiplication. It copies $\aux$ on success and returns $\bot$ on the singular branch. This computation permits arbitrary correlation between $\mF$, $\aux$ and the two vectors. Summing the four changes gives the bound.
\end{proof}

Both one-source width-$3$ games are bilateral 2-Lin with the elements of one group discarded, so bilateral 2-Lin alone, at size $t'$ plus $\max\{q_{\mathsf{wd}}(\kappa,n_1),q_{\mathsf{wd}}(\kappa,n_2)\}$ and the ports of a width-$3$ challenge, with gap $\varepsilon$, gives the bound $3\varepsilon+5/(p_{\min}(\kappa)-1)$. When \cref{sec:fe-security} runs the chain of this proof, it draws field elements as in \cref{sec:prelims-conv}; these draws, the fixing of their coins, the abort and the rank failures of \cref{lem:bilateral-width} are counted in \cref{lem:fe-selective}.

%% file: obfuscation-pairings-local-prg-source/sec-sprg.tex
\section{Structured-seed local PRGs}\label{sec:sprg}

In this section we define the hypothesis of \cref{thm:main} and fix the form in which the construction uses it. \Cref{def:sprg} is the definition. \Cref{rem:sprg-strength,rem:sprg-mixtures} relate its security clause to security on a good set of indices and to the mixtures of~\cite{RVV24}, and \cref{rem:sprg-comparison} compares it with the definitions of~\cite{RVV24,ABCM25}. \Cref{sec:sprg-tapes} then runs the generator on uniform tapes of quasi-linear length (\cref{def:tape-form}), shows that one output of the generator has room for the tapes of many children (\cref{lem:capacity}), and describes the public data from which the construction evaluates the generator (\cref{def:compiled-wiring,lem:tape-wiring}). Circuits, their sizes and tests are as in \cref{conv:model}.

\begin{definition}[Structured-seed local PRG with weighted security, a variant of the notions of~\cite{RVV24,ABCM25}]\label{def:sprg}\leanvariant{def:sprg}\footnote{The Lean's definition relaxes some of these conditions: $\Wire$ and $\pi$ also read $1^m$, the conditions on them are required only on the indices that $\IdSamp$ outputs, and the stretch may be any positive real. So every family in this sense is one in the Lean's sense.}
Let $d\ge1$ and $e_0\ge1$ be integers and $\tau>0$ a rational. A \emph{structured-seed local PRG} with arity $d$, stretch $\tau$ and sampler exponent $e_0$ consists of algorithms $\IdSamp$, $\Wire$, $\pi$ and $\SdSamp$ with the following properties, at every seed length $m\ge1$.
\begin{itemize}
\item \emph{Index and wiring.} $\IdSamp(1^m)$ is a probabilistic polynomial-time algorithm that outputs an \emph{index} $I$, a string of a length that depends only on $m$. For every index $I$ and every $i\le\lfloor m^{1+\tau}\rfloor$, the deterministic polynomial-time algorithm $\Wire(I,i)$ outputs $d$ \emph{addresses} $a_1(i),\dots,a_d(i)\in[m]$, not necessarily distinct, and a truth table $\mathsf{tab}_i\colon\{0,1\}^d\to\{0,1\}$. They define the generator $G_I\colon\{0,1\}^m\to\{0,1\}^{\lfloor m^{1+\tau}\rfloor}$ by
\[
G_I(\vsigma)_i:=\mathsf{tab}_i\bigl(\sigma(a_1(i)),\dots,\sigma(a_d(i))\bigr)\qquad\text{for every }\vsigma\in\{0,1\}^m,
\]
where $\sigma(a)$ is bit $a$ of $\vsigma$ (the addresses and the tables depend on $I$, which we leave implicit).
\item \emph{Public string and seed sampler.} The deterministic polynomial-time algorithm $\pi$ maps every index $I$ to a \emph{public string} $\pi(I)$ of length at most $m(\log(m+2))^{e_0}$. The \emph{seed sampler} $\SdSamp(1^m,\pi(I))$ reads $1^m$, $\pi(I)$ and a uniform random tape $\vu$, and nothing else of $I$, and outputs a seed $\vsigma=\SdSamp(1^m,\pi(I);\vu)\in\{0,1\}^m$. Its tape has at most $m(\log(m+2))^{e_0}$ bits. At each length $m$ it is computed by a circuit of size at most $m(\log(m+2))^{e_0}$ whose inputs are the tape and the public string together with its length, padded to a fixed length that depends only on $m$; an algorithm prints this circuit from $1^m$ in polynomial time, and $\SdSamp$ runs in polynomial time.
\end{itemize}
Let $\theta\in(0,1]$, $t\ge0$ and $\varepsilon\in[0,1]$. The family is \emph{$(t,\varepsilon)$-secure with mass $\theta$} at length $m$ if there is a function $g$ from indices to $[0,1]$ with $\E g(I)\ge\theta$, the \emph{weight}, such that every test $F$ of size at most $t$ has
\begin{equation}\label{eq:sprg-security}
\Bigl|\E\bigl[g(I)\bigl(F(I,G_I(\vsigma))-F(I,U)\bigr)\bigr]\Bigr|\le\varepsilon,
\end{equation}
where $I\leftarrow\IdSamp(1^m)$, $\vsigma\leftarrow\SdSamp(1^m,\pi(I))$ on a tape independent of $I$, and $U$ is uniform on $\{0,1\}^{\lfloor m^{1+\tau}\rfloor}$ and independent of both.
\end{definition}

The weight may depend on $m$ and on $t$, but one weight serves every test of size at most $t$, and no algorithm of the construction or of a reduction evaluates it. The mass $\theta$ is a parameter of the security clause, not a constant of the family: no algorithm uses it, and \cref{thm:main} holds for every $\theta\in(0,1]$ at once. (The clause has content only for $\varepsilon<\theta$: if $\varepsilon\ge\theta$, the constant weight $\theta$ satisfies it.) Three features of the syntax are used throughout. The wiring depends on $I$ and $i$ alone, so that one public index serves many independent seeds (\cref{sec:bilinear}). The formula for $G_I$ holds for every string $\vsigma$, not only for the outputs of the seed sampler. And nothing bounds the depth or the formula size of the seed sampler: only its tape, its circuit and its public string are bounded by $m(\log(m+2))^{e_0}$, and its running time and the time to print its circuit only by a polynomial.

\Cref{def:intro-sprg} is the qualitative form of \cref{def:sprg} that \cref{cor:main-poly} assumes: a family is sub-exponentially secure with mass $\theta$ in the sense of \cref{def:intro-sprg} if and only if there is a constant $c>0$ such that, for every polynomial $Q$, it is $(Q(m),2^{-m^{c}})$-secure with mass $\theta$ at every large enough $m$, the threshold depending on $Q$.

\begin{remark}[Mixtures and weights]\label{rem:sprg-strength}\leanref{rem:sprg-strength}
For a test $F$ and an index $I$ write $\mathsf{gap}_F(I):=\E_{\vsigma} F(I,G_I(\vsigma))-\E_U F(I,U)$ for the gap at the fixed index, so that the left side of \eqref{eq:sprg-security} is $|\E[g(I)\mathsf{gap}_F(I)]|$.

\emph{Good sets.} Let $\bar I$ be a function of the index (a part of it, say, or $I$ itself), and let $\mathcal A$ be a set of its values with $\Pr[\bar I\in\mathcal A]\ge\theta$. For the tests of size at most $t$, each of the following implies the next:
(i) $|\E[\mathsf{gap}_F(I)\mid\bar I=x]|\le\varepsilon$ for every $x\in\mathcal A$ with $\Pr[\bar I=x]>0$;
(ii) $\sum_{x\in\mathcal A}\Pr[\bar I=x]\cdot|\E[\mathsf{gap}_F(I)\mid\bar I=x]|\le\varepsilon$;
(iii) $|\E[\mathbf 1[\bar I\in\mathcal A]\,\mathsf{gap}_F(I)]|\le\varepsilon$, which is \eqref{eq:sprg-security} with the weight $\mathbf 1[\bar I\in\mathcal A]$, of mass at least $\theta$.
Indeed (i) gives (ii) because the probabilities sum to at most $1$, and (ii) gives (iii) by the triangle inequality, as $\E[\mathbf 1[\bar I\in\mathcal A]\mathsf{gap}_F(I)]=\sum_{x\in\mathcal A}\Pr[\bar I=x]\,\E[\mathsf{gap}_F(I)\mid\bar I=x]$. With $\bar I=I$, (i) is security at every good index. A weight may also take values strictly between $0$ and $1$.

\emph{Mixtures.} Suppose that the index law is a mixture $\mu\cdot\mathsf{Good}+(1-\mu)\cdot\mathsf{Bad}$ and that every test of size at most $t$ has gap at most $\varepsilon$ between $(I,G_I(\vsigma))$ and $(I,U)$ for $I\leftarrow\mathsf{Good}$, the form of security in~\cite[Defs.~5, 7, 8 and~11]{RVV24}. More generally, let the mixture be a law $P=\mu\cdot\mathsf{Good}+(1-\mu)\cdot\mathsf{Bad}$ of an object $X$ that determines the index as $I=I(X)$, the index being $I(X)$ for $X\leftarrow P$. Put
\begin{equation}\label{eq:projected-weight}
g(I):=\frac{\mu\cdot\mathsf{Good}(\{X:I(X)=I\})}{P(\{X:I(X)=I\})}\quad\text{if the denominator is positive},\qquad g(I):=0\quad\text{otherwise}.
\end{equation}
Since $\mu\cdot\mathsf{Good}\le P$ pointwise, $g$ takes values in $[0,1]$, and multiplying out the denominator gives $\E[g(I)\Phi(I)]=\mu\cdot\E_{X\leftarrow\mathsf{Good}}[\Phi(I(X))]$ for every function $\Phi$ of the index. With $\Phi\equiv1$ this is $\E g(I)=\mu$.
\end{remark}

\begin{remark}[Security of mixtures]\label{rem:sprg-mixtures}
In the setting of the mixtures of \cref{rem:sprg-strength}, with $\Phi=\mathsf{gap}_F$ the identity $\E[g(I)\Phi(I)]=\mu\cdot\E_{X\leftarrow\mathsf{Good}}[\Phi(I(X))]$ shows that the family is $(t,\mu\varepsilon)$-secure with mass $\mu$, hence $(t,\varepsilon)$-secure with mass $\theta$ for every $\theta\le\mu$. So our clause is the unnormalised form of that of~\cite{RVV24}: at an indicator weight, its gap is the gap on the good part times the mass. Conversely, a weight $g$ with $\E g(I)=\theta'>0$ defines the mixture with $\mathsf{Good}(I):=g(I)\Pr[I]/\theta'$, on which every test of size at most $t$ has gap at most $\varepsilon/\theta'$; but this $\mathsf{Good}$ may depend on $t$, whereas in~\cite[Def.~11]{RVV24} one $\mathsf{Good}$ serves all polynomial-time adversaries. The bound in~\cite{RVV24} is asymptotic, against non-uniform polynomial-time adversaries; the argument of \cref{lem:lfn-readings} turns it into $(Q(m),\cdot)$-security for every polynomial $Q$, beyond a threshold that depends on $Q$, which is the form that \cref{cor:main-poly} assumes.

\emph{Full mass.} With $\theta=1$, the conditions $\E g(I)\ge1$ and $g\le1$ force $g(I)=1$ with probability one, so $(t,\varepsilon)$-security with mass $1$ is the usual security of a PRG, on average over the index. A local PRG with a uniform seed is the case of the seed sampler that outputs its tape (\cref{cor:local-prg}).
\end{remark}

\begin{remark}[Comparison with~\cite{RVV24} and~\cite{ABCM25}]\label{rem:sprg-comparison}
We compare \cref{def:sprg} with the structured-seed PRGs of~\cite[Defs.~9--13]{RVV24} and the structured-seed local PRGs of~\cite[Def.~4.7]{ABCM25}. Here $m$ is our seed length and $\lfloor m^{1+\tau}\rfloor$ our output length; the output length is written $m_{\mathsf{SPRG}}$ in~\cite{RVV24}, and $m$ in~\cite{ABCM25}, whose seed length is $n$. In all three definitions an index (the public parameters $\mathsf{pp}$ in~\cite{ABCM25}) is sampled first, by a polynomial-time algorithm, and is given to the distinguisher.
\begin{itemize}
\item \emph{Generator.} Each of our output bits is a truth table applied to $d$ seed bits, for a constant $d$. \cite{ABCM25} ask that the generator be computed by an efficiently generated $\NCz$ circuit, which comes to the same. In~\cite{RVV24} each output is a polynomial over~$\Z$ of constant degree that reads $O(m_{\mathsf{SPRG}}^{\tau_{\mathsf R}})$ seed entries, where their construction achieves any constant $\tau_{\mathsf R}>0$ (their $\tau$), and it need take values in $\{0,1\}$ only on the sampler's support.
\item \emph{What the sampler reads.} Ours reads a string $\pi(I)$ computed from the index, of length at most $m(\log(m+2))^{e_0}$. The sampler of~\cite{RVV24} reads only $m_{\mathsf{SPRG}}$; that of~\cite{ABCM25} reads all of $\mathsf{pp}$.
\item \emph{Sampler cost.} We bound the sampler's circuit and random tape by $m(\log(m+2))^{e_0}$ and allow any polynomial running time. \cite{RVV24} bound the circuit by $O(m_{\mathsf{SPRG}}^{1-\epsilon_{\mathsf R}})$ for a constant $\epsilon_{\mathsf R}>0$ (their $\epsilon$); with $m_{\mathsf{SPRG}}=\lfloor m^{1+\tau}\rfloor$ our bound gives theirs for every $\epsilon_{\mathsf R}<\tau/(1+\tau)$. \cite[Def.~4.7]{ABCM25} require of the sampler only polynomial time; its running time is bounded, by a power of the output length below one, only in their notion of strong polynomial stretch.
\item \emph{Stretch.} Our output length is $\lfloor m^{1+\tau}\rfloor$; polynomial stretch in~\cite{ABCM25} is an output length $n^{1+\Omega(1)}$; in~\cite{RVV24} the seed length is bounded only through the sampler's size.
\item \emph{Security.} Ours is concrete: at given $m$, $t$ and $\varepsilon$, one weight $g$ with $\E g(I)\ge\theta$ serves every test of size at most $t$, and $g$ may change with $t$. \cite[Def.~11]{RVV24} is asymptotic: the index law is a mixture $\mu\cdot\mathsf{Good}+(1-\mu)\cdot\mathsf{Bad}$ with $\mu=\Omega(1)$, and on $\mathsf{Good}$ the output is indistinguishable from uniform for every polynomial-time distinguisher; such a mixture gives mass $\theta=\mu$ (\cref{rem:sprg-strength,rem:sprg-mixtures}). \cite[Def.~4.7]{ABCM25} bound, for each distinguisher of a given size, the probability over $\mathsf{pp}$ that its advantage exceeds a given threshold, so the exceptional parameters may depend on the distinguisher.
\end{itemize}
The name is that of~\cite{ABCM25}; the names $\IdSamp$ and $\SdSamp$ are those of~\cite{RVV24}, after~\cite[Def.~6.1]{GJLS21}. The structured-seed PRGs of~\cite{JLS21,GJLS21}, whose seed has a public and a private part and whose sampler need not be fast~\cite[Sec.~4]{RVV24},~\cite[Def.~6.1 and Remark~6.3]{GJLS21}, are of a different kind; \cref{sec:warmup} uses the definition of~\cite[Defs.~6.1--6.3]{GJLS21}.
\end{remark}

\subsection{Tapes and compiled wirings}\label{sec:sprg-tapes}

The construction never evaluates the seed sampler inside a formula. It runs the generator on uniform tapes, in polynomial-size circuits, and it publishes the wiring in a fixed format. We fix both here; the output matrix of \cref{sec:tools} and the XOR generator of \cref{sec:mp-prims} use them. Throughout, a structured-seed local PRG with arity $d$, stretch $\tau$ and sampler exponent $e_0$ is fixed.

\begin{definition}[Tape form]\label{def:tape-form}\leanref{def:tape-form}
Put
\[
q(m):=m\lceil\log(m+2)\rceil^{e_0}\qquad\text{and}\qquad E_s(m):=q(m)+\lceil\log(q(m)+1)\rceil .
\]
The \emph{tape generator} at length $m$ maps an index $I$ and a tape $\vu\in\{0,1\}^{q(m)}$ to
\[
T_I(\vu):=G_I\bigl(\SdSamp(1^m,\pi(I);\vu)\bigr)\in\{0,1\}^{\lfloor m^{1+\tau}\rfloor},
\]
where the seed sampler reads a prefix of $\vu$ and ignores the other bits. The \emph{framed public string} $\hat\pi(I)\in\{0,1\}^{E_s(m)}$ is the length of $\pi(I)$ written in binary on $\lceil\log(q(m)+1)\rceil$ bits, followed by $\pi(I)$ padded with zeros to $q(m)$ bits.
\end{definition}

Since $\lceil\log(m+2)\rceil\ge\log(m+2)$, the bound $q(m)$ covers the public string, the tape and the circuit of the seed sampler. So $T_I(\vu)$, for a uniform $\vu$, has the law of $G_I(\vsigma)$ with $\vsigma\leftarrow\SdSamp(1^m,\pi(I))$, and the security clause of \cref{def:sprg} reads $|\E[g(I)(F(I,T_I(\vu))-F(I,U))]|\le\varepsilon$ with $\vu$ uniform on $\{0,1\}^{q(m)}$. This is the only form in which the construction and its proof use the clause, and the test always receives the index.

The XOR generator of \cref{sec:mp-prims} XORs prefixes of $h$ outputs of the tape generator and cuts the result into tapes of $q(m)$ bits, which, $h$ at a time, become the seeds of the children in a binary tree of its applications. The next lemma shows that at the lengths the construction uses, one output has room for many children. We use it at the exponent $A=4\bar jb$ of \cref{def:params}, which satisfies its hypothesis: $\bar j\ge2$ is an integer and $b=\lfloor1/\tau\rfloor+2>1/\tau$, so $A\tau=4\bar j\cdot b\tau>8$. From now on $Y_0$ denotes the threshold of the lemma at this $A$.

\begin{lemma}[Capacity]\label{lem:capacity}\leanref{lem:capacity}
Let $A$ be a positive integer with $A\tau>2$, and let $Y_0$ be the least power of two with $Y_0\ge32$, $\log Y_0\ge2+2e_0$ and $(A+3)^{e_0}(1+\log Y_0)^{e_0}\le Y_0$. Then for every integer $r\ge Y_0$ and $m=r^A$,
\[
\lceil\log(m+2)\rceil^{e_0}\le r\qquad\text{and}\qquad r\cdot q(m)\le\lfloor m^{1+\tau}\rfloor .
\]
So at length $r^A$ one output of the tape generator holds the tapes of $r$ children.
\end{lemma}

\begin{proof}
A power of two $Y_0$ as in the statement exists, since $(A+3)^{e_0}(1+y)^{e_0}\le2^y$ for all large $y$.

Let $r\ge Y_0$ and $m=r^A$. We claim that $\lceil\log(m+2)\rceil\le(A+3)(1+\log r)$. Indeed $m+2\le2r^A$, as $r\ge2$, so $\lceil\log(m+2)\rceil\le2+A\log r\le(A+3)(1+\log r)$. It therefore suffices to show that $\varphi(r):=(A+3)^{e_0}(1+\log r)^{e_0}/r$ is at most $1$. As a function of $x=\log r$, the logarithm of $\varphi$ is $e_0\ln(1+x)-x\ln2$ plus a constant, whose derivative $e_0/(1+x)-\ln2$ is negative for $1+x>e_0/\ln2$. This holds for every $x\ge\log Y_0$, since then $1+x\ge3+2e_0>1.45\,e_0>e_0/\ln2$. So $\varphi$ is nonincreasing on $[Y_0,\infty)$, and $\varphi(r)\le\varphi(Y_0)\le1$ by the choice of $Y_0$. This proves the first inequality.

For the second,
\begin{align*}
r\cdot q(m)=r\cdot m\lceil\log(m+2)\rceil^{e_0}&\le m r^2=r^{A+2} &&\text{(the first inequality)}\\
&\le r^{A(1+\tau)}=m^{1+\tau} &&\text{($A\tau>2$ and $r\ge1$),}
\end{align*}
and $r^{A+2}$ is an integer, so $r\cdot q(m)\le\lfloor m^{1+\tau}\rfloor$.
\end{proof}

The construction describes each index it samples by its public string and the first rows of its wiring, in a fixed format, and evaluates the tape generator from these data alone.

\begin{definition}[Compiled wiring]\label{def:compiled-wiring}\leanref{def:compiled-wiring}
For $m\ge1$ and $r'\le\lfloor m^{1+\tau}\rfloor$ put
\[
\Phi_s(m,r'):=r'\bigl(d\lceil\log(m+1)\rceil+2^d\bigr)\qquad\text{and}\qquad\Phi_t(m,r'):=E_s(m)+\Phi_s(m,r').
\]
The \emph{compiled wiring} $\mathsf{cw}_{r'}(I)\in\{0,1\}^{\Phi_t(m,r')}$ of an index $I$ is the framed public string $\hat\pi(I)$ followed by $\Wire(I,1),\dots,\Wire(I,r')$, each written as its $d$ addresses in binary, on $\lceil\log(m+1)\rceil$ bits each, and its truth table, on $2^d$ bits. We write $q_{\mathsf{Id}}(m)$ for a fixed polynomial bound on the number of random bits of $\IdSamp(1^m)$, and always run $\IdSamp(1^m)$ on a uniform tape of exactly $q_{\mathsf{Id}}(m)$ bits.
\end{definition}

A compiled wiring holds the public string and the truth tables with their addresses, and never a formula for the seed sampler.

\begin{lemma}[Evaluation from the compiled wiring]\label{lem:tape-wiring}\leanref{lem:tape-wiring}
There are deterministic algorithms, running in time polynomial in $m$ and $r'$, that compute
\begin{enumerate}[nosep,label=(\roman*)]
\item $\mathsf{cw}_{r'}(I)$ from $1^m$, $1^{r'}$ and an index $I$ in the support of $\IdSamp(1^m)$; and
\item $T_I(\vu)_j$ from $1^m$, $1^{r'}$, $\mathsf{cw}_{r'}(I)$, a tape $\vu\in\{0,1\}^{q(m)}$ and $j\le r'$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), compute $\pi(I)$ and its length, which takes time polynomial in $m$ by \cref{def:sprg}, and frame it as in \cref{def:tape-form}; its length is at most $m(\log(m+2))^{e_0}\le q(m)$, so the frame fits. Then run $\Wire(I,i)$ for $i=1,\dots,r'$, each in time polynomial in $m$ (the index has polynomial length, since $\IdSamp$ runs in polynomial time), and write the addresses and tables in the fixed widths; every address lies in $[m]$, so $\lceil\log(m+1)\rceil$ bits suffice.

For (ii), read the length of $\pi(I)$ from the first $\lceil\log(q(m)+1)\rceil$ bits of $\mathsf{cw}_{r'}(I)$ and $\pi(I)$ from the bits that follow. Print the circuit of the seed sampler at length $m$ and evaluate it on $\pi(I)$ and on the prefix of $\vu$ that it reads; both take time polynomial in $m$ (\cref{def:sprg}), and the result is $\vsigma=\SdSamp(1^m,\pi(I);\vu)$. Then read the addresses $a_1(j),\dots,a_d(j)$ and the table $\mathsf{tab}_j$ of row $j$, and output $\mathsf{tab}_j(\sigma(a_1(j)),\dots,\sigma(a_d(j)))=G_I(\vsigma)_j=T_I(\vu)_j$.
\end{proof}

By the standard simulation of a time-bounded algorithm by circuits of polynomially related size, with the inputs $1^m$ and $1^{r'}$ fixed, both maps are computed by circuits of size polynomial in $m$ and $r'$, and a test that receives $I$ can compute every compiled wiring of $I$.

At the length of the output matrix the compiled wirings of the sampled indices are part of the public key, so the encryptor reads them, does not run the algorithm of (i), and runs only the seed sampler's circuit of size at most $m(\log(m+2))^{e_0}$ (\cref{sec:fe}).

%% file: obfuscation-pairings-local-prg-source/sec-tools.tex
\providecommand{\lab}{\mathsf{lab}}
\providecommand{\Dtr}{n_{\mathsf{trk}}}%
\providecommand{\Jloc}{J_{\mathsf{loc}}}
\providecommand{\Zlen}{Z_{\mathsf{len}}}
\providecommand{\Pred}{\mathsf{Pred}}
\providecommand{\Succ}{\mathsf{Succ}}
\providecommand{\use}{\mathsf{use}}
\providecommand{\pos}{\mathsf{pos}}
\providecommand{\key}{\mathsf{key}}
\providecommand{\lay}{\mathsf{lay}}
\providecommand{\ngt}{n_{\mathsf{gate}}}
\providecommand{\nf}{n_{\mathsf f}}
\providecommand{\xext}{\hat{\vx}}%
\providecommand{\Nfe}{\hat n}%
\providecommand{\trk}[1]{\mathsf{#1}}
\providecommand{\col}{\mathsf{col}}
\section{Tools}\label{sec:tools}

In this section we build the pieces of the single-key FE scheme that use no pairing, and the garbled circuit that the decryptor evaluates in the target group. \Cref{sec:tools-xor} shows how XOR over independent indices removes the weight of \cref{def:sprg}. \Cref{sec:tools-routing} lays out every circuit on a fixed network in which a gate reads its inputs at its own array position or at a position one bit away. \Cref{sec:tools-matrix} fixes the dimensions and the output matrix, and shows how a wire reads the output matrix at a neighbouring position. \Cref{sec:tools-garbling} garbles the laid-out circuit with pads in the exponent and reveals each of its rows only as a target-group element. \Cref{sec:tools-formulas} writes every revealed bit as a small formula and encodes it in degree three, and \cref{sec:tools-sharing} shares the encoding among the indices and counts its pieces; \cref{rem:xor-cost} explains why XOR over many indices needs no FE combiner here.

Throughout, a structured-seed local PRG with arity $d$, stretch $\tau$ and sampler exponent $e_0$ is fixed, with the tape length $q(m)$, the tape generator $T_I$, the compiled wirings $\mathsf{cw}_{r'}(I)$ and the lengths $\Phi_s,\Phi_t$ of \cref{sec:sprg-tapes}. Circuits and their sizes are as in \cref{conv:model}.

\subsection{XOR over independent indices}\label{sec:tools-xor}

The security clause of \cref{def:sprg} is weighted by a function $g$ of the index that the construction never evaluates, and it says nothing about $\E[(1-g(I))(\cdots)]$. XOR over independent indices removes the weight, through the following decomposition by the first good index; \cref{lem:share-switch} uses it for the shares of the output matrix, and \cref{lem:xor-generator} for the fully secure PRG that gives the primitives of~\cite{BV15}.

\begin{lemma}[First good index]\label{lem:first-good}\leanref{lem:first-good}
Let $I_1,\dots,I_h$ be independent random variables, $\theta\in(0,1]$, and for each $v\in[h]$ let $g_v$ be a function of $I_v$ with values in $[0,1]$ and $\E g_v(I_v)\ge\theta$. Put
\[
\varphi_v:=g_v(I_v)\prod_{v'<v}\bigl(1-g_{v'}(I_{v'})\bigr)\quad(v\in[h]),\qquad\varphi_\varnothing:=\prod_{v=1}^h\bigl(1-g_v(I_v)\bigr).
\]
\begin{enumerate}[nosep,label=(\roman*)]
\item $\sum_v\varphi_v+\varphi_\varnothing=1$ pointwise, and $\E\varphi_\varnothing\le(1-\theta)^h$.
\item Let $\Psi$ be a function of $(I_1,\dots,I_h)$ with values in $[-1,1]$, and suppose that for each $v$ there is $\varepsilon_v\ge0$ such that for every fixing $i_{-v}$ of the indices other than $I_v$, $\bigl|\E_{I_v}[g_v(I_v)\Psi(i_{-v},I_v)]\bigr|\le\varepsilon_v$. Then
\[
|\E\Psi|\le\sum_{v=1}^h(1-\theta)^{v-1}\varepsilon_v+(1-\theta)^h.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), put $\beta_v:=\prod_{v'<v}(1-g_{v'}(I_{v'}))$ for $1\le v\le h+1$. Then $\beta_1=1$, $\beta_{h+1}=\varphi_\varnothing$ and $\varphi_v=\beta_v-\beta_{v+1}$, so the sum telescopes to $1$. By independence, $\E\varphi_\varnothing=\prod_v(1-\E g_v(I_v))\le(1-\theta)^h$.

For (ii), (i) gives $\E\Psi=\sum_v\E[\varphi_v\Psi]+\E[\varphi_\varnothing\Psi]$. Fix $v$. Given the indices other than $I_v$, the factor $\beta_v$ is a constant in $[0,1]$ and $I_v$ keeps its law, so
\[
\bigl|\E[\varphi_v\Psi]\bigr|\le\E\Bigl[\beta_v\,\bigl|\E_{I_v}[g_v(I_v)\Psi]\bigr|\Bigr]\le\E[\beta_v]\,\varepsilon_v=\prod_{v'<v}\bigl(1-\E g_{v'}(I_{v'})\bigr)\,\varepsilon_v\le(1-\theta)^{v-1}\varepsilon_v .
\]
As $|\Psi|\le1$, the last term is at most $\E\varphi_\varnothing\le(1-\theta)^h$.
\end{proof}

The bound of (ii) gives
\[
|\E\Psi|\le\frac{1-(1-\theta)^h}{\theta}\max_v\varepsilon_v+(1-\theta)^h,
\]
and $(1-(1-\theta)^h)/\theta\le\min\{h,1/\theta\}$, since $\sum_{v=1}^h(1-\theta)^{v-1}=(1-(1-\theta)^h)/\theta$, which is at most $h$ (each summand is at most $1$) and at most $1/\theta$.

In \cref{lem:xor-generator}, $\Psi$ is the difference of the acceptance probabilities of a test on two experiments, given the indices, and $g_v$ is the weight $g$ of the family. The hypothesis of (ii) then asks to bound, for each $v$, a comparison that changes only uses of $I_v$, with the other indices fixed as advice; \cref{def:sprg} gives this bound, since on the $v$-th term the earlier factors are constants and the weight left is $g(I_v)$. No weight is evaluated.

Combining independent generators of which a fraction is secure by XOR is considered in~\cite[Sec.~2.3]{RVV24}, where it would act inside a decompression of constant degree (\cref{rem:xor-cost}); here the XOR acts on the outputs of single steps of the PRG (\cref{lem:xor-generator}) and on the shares of the output matrix (\cref{rem:xor-cost}), outside any formula of bounded degree.

\subsection{The routing layout}\label{sec:tools-routing}

Step~2 of the construction (\cref{sec:ov-depth}) reads every wire coin of the garbled circuit of $f$ from the output matrix at its wire's own position of the $M\times M$ array. A gate of $f$ may read wires anywhere in the circuit. We therefore lay every circuit out on one fixed network in which each gate reads its inputs at its own position or at a position that differs in one bit; a gate's formula then needs the output matrix only at its own position and at $b_M$ neighbours. The network is a recursive network of the Bene\v{s} type~\cite{Ben64,Wak68} (see~\cite[App.~A]{BCGT13}) laid out on the hypercube of positions, with an edge inside each pair in the spirit of Valiant's universal graphs~\cite{Val76} (see~\cite{KS16}); this edge, with tracks that only ascend or only descend, makes the whole network acyclic under an order that depends only on $M$. Such networks are used for their locality in~\cite{JMV15}, following~\cite{PS94,BCGT13}.

\begin{definition}[Routing network]\label{def:routing-network}\leanref{def:routing-network}
Let $M\ge2$ be a power of two, and let $b_M=2\log M$ as in \cref{def:params}. The \emph{positions} are the integers $z\in\{0,\dots,M^2-1\}$, written $z=iM+j$ with row $i$ and column $j$ in $\{0,\dots,M-1\}$; bit $\beta$ of $z$ (counted from $0$, least significant first) is a column bit if $\beta<\log M$ and a row bit otherwise. For $0\le\beta\le b_M$, let $\mathsf{lo}_\beta(z)$ and $\mathsf{hi}_\beta(z)$ be $z$ with its bits $0,\dots,\beta-1$ cleared and set, respectively. A \emph{pair of dimension} $\beta<b_M$ is a set $\{z_0,z_1\}$ with bit $\beta$ of $z_0$ equal to $0$ and $z_1=z_0+2^\beta$.

The \emph{tracks} are $\trk{comp}$ and $\trk{up}_{\beta,b}$, $\trk{dn}_{\beta,b}$ for $0\le\beta<b_M$ and $b\in\{0,1\}$, numbered $0$, $1+4\beta+b$ and $3+4\beta+b$; there are $\Dtr=1+4b_M$ of them (\cref{def:params}). A \emph{wire} is a pair $w=(\mathsf T,z)$ of a track and a position, and $\pos(w):=z$. The \emph{routing network} $\mathcal N_M$ is the directed graph on the $\Dtr M^2$ wires whose edges, the \emph{candidate edges}, are:
\begin{itemize}[nosep]
\item[(R0)] $(\trk{comp},z)\to(\trk{up}_{0,b},z)$ and $(\trk{dn}_{0,b},z)\to(\trk{comp},z)$, for every position $z$ and $b\in\{0,1\}$;
\end{itemize}
and, for every pair $\{z_0,z_1\}$ of dimension $\beta$ and all $b_1,b_2,b_3,b_4\in\{0,1\}$,
\begin{itemize}[nosep]
\item[(R1)] the \emph{turn} $(\trk{up}_{\beta,b_1},z_0)\to(\trk{dn}_{\beta,b_2},z_1)$;
\item[(R2)] the \emph{ascent} $(\trk{up}_{\beta,b_1},z_{b_2})\to(\trk{up}_{\beta+1,b_3},z_{b_4})$, if $\beta+1<b_M$;
\item[(R3)] the \emph{descent} $(\trk{dn}_{\beta+1,b_3},z_{b_4})\to(\trk{dn}_{\beta,b_1},z_{b_2})$, if $\beta+1<b_M$.
\end{itemize}
$\Pred(w)$ and $\Succ(w)$ are the candidate predecessors and successors of $w$, listed in increasing order of (track number, position). The \emph{use index} of an edge is $\use=b$ on $(\trk{comp},z)\to(\trk{up}_{0,b},z)$, $\use=0$ on $(\trk{dn}_{0,b},z)\to(\trk{comp},z)$, $\use=4+b_2$ on the turn, $\use=2b_4+b_3$ on the ascent and $\use=2b_2+b_1$ on the descent above. The \emph{canonical order} $\prec_M$ compares wires by $\key(w)$ lexicographically, then by track number, then by position, where
\[
\key(\trk{dn}_{\beta,b},z):=(\mathsf{lo}_\beta(z),0,-\beta),\qquad\key(\trk{comp},z):=(z,1,0),\qquad\key(\trk{up}_{\beta,b},z):=(\mathsf{hi}_\beta(z),2,\beta).
\]
\end{definition}

A value travels up the ascending tracks of its position, turns inside the pair of the highest bit in which its position and its destination differ, and descends to its destination; the order $\prec_M$ places an ascending wire after the last position of the dyadic interval it can collect from, and a descending wire before the first position of the interval it can deliver to.

The circuits we lay out are in the normal form of \cref{conv:ttc-normalize}: $\bar n$ input wires reading distinct bits of an input of $n$ bits, each read by a gate or an output, two constant wires, $\ngt$ gates in a topological order, each a table of arity one or two on earlier wires (an argument may repeat), and an output list of $o\ge1$ wires with repetitions allowed. The demand $\mathsf{dem}(w)$ of a wire $w$ and the demand count $\mathsf{dem}(C)$ are as in \cref{conv:ttc-normalize}. A \emph{layout} on $\mathcal N_M$ assigns to every wire $w$ one of: $\mathsf{zero}$; a constant; an input bit; or a gate, given by an input list of distinct elements of $\Pred(w)$ and a table on them; together with a list of output wires. By \cref{lem:routing}(A4) below, evaluating the wires in the order $\prec_M$ gives every wire a value on every input, and the layout computes the values of its output wires.

\begin{theorem}[Routing layout]\label{lem:routing}\leanref{lem:routing}
Let $M\ge2$ be a power of two.
\begin{itemize}[nosep]
\item[(A)] \emph{Shape.} $\mathcal N_M$, the orders of the lists $\Pred$ and $\Succ$, $\use$, $\key$ and $\prec_M$ depend only on $M$, and track numbers, positions and keys have $O(b_M)$ bits. Moreover:
\begin{itemize}[nosep]
\item[(A1)] every candidate edge $w'\to w$ keeps the position or flips exactly one of its bits; it keeps the position if $w$ is on $\trk{comp}$ or $\trk{up}_{0,\cdot}$, and flips at most bit $\beta$ if $w$ is on $\trk{up}_{\beta+1,\cdot}$ or $\trk{dn}_{\beta,\cdot}$;
\item[(A2)] every wire has at most $6$ candidate predecessors and at most $6$ candidate successors;
\item[(A3)] $\use$ is injective on the out-edges of every wire, with values in $\{0,\dots,5\}$;
\item[(A4)] $\key$ increases strictly along every candidate edge, so $\prec_M$ is a topological order of $\mathcal N_M$ and $\mathcal N_M$ is acyclic;
\item[(A5)] $\mathcal N_M$ has $\Dtr M^2$ wires and $(18b_M-12)M^2$ candidate edges.
\end{itemize}
\item[(B)] \emph{Layout.} A deterministic algorithm, given a circuit $C$ in normal form with $\mathsf{dem}(C)\le M^2$, outputs a layout $\lay(C)$ on $\mathcal N_M$ whose output wires are $(\trk{comp},M^2-o),\dots,(\trk{comp},M^2-1)$, in the order of the output list, such that:
\begin{itemize}[nosep]
\item[(B1)] every input of every gate is a candidate predecessor; hence every gate has at most $6$ inputs, each at its own position or at a position that differs in one bit, every wire is an input of at most $6$ gates, and $\use$ numbers these uses injectively;
\item[(B2)] $\lay(C)$ computes $C$, outputs in order and repetitions included;
\item[(B3)] in the \emph{sparse form}, every gate has at most two inputs and every wire is an input of at most two gates; in the \emph{full form}, every wire other than the input wires $(\trk{comp},z)$, $z<\bar n$, is a gate whose input list is all of $\Pred(w)$, in its fixed order. Both forms satisfy (B1) and (B2).
\end{itemize}
\item[(C)] \emph{Size cap.} If $C$ is the normal form of a circuit of size at most $\tau_f\ge1$, then $\mathsf{dem}(C)\le9\tau_f+2$; so (B) applies whenever $M\ge4\sqrt{\tau_f}$, which \cref{lem:dims} gives.
\item[(D)] \emph{Offsets.} For every candidate edge $w'\to w$, $\pos(w')=\pos(w)\oplus\hat\Delta$ for an \emph{offset} $\hat\Delta\in\hat{\mathcal O}_M:=\{0,2^0,2^1,\dots,2^{b_M-1}\}$: the identity, the flip of column bit $\beta$ ($\hat\Delta=2^\beta$, $\beta<\log M$), or the flip of row bit $\beta-\log M$ ($\hat\Delta=2^\beta$, $\beta\ge\log M$). There are $1+b_M$ offsets, the same for every function.
\end{itemize}
\end{theorem}

In the full form, the input lists are fixed by $M$, and the function enters only through $\bar n$, the input bits that the input wires read, the tables and $o$; in the sparse form the input lists are function data too. The shape is computed from $M$ with $O(M^2b_M)$ operations on $O(b_M)$-bit numbers, and the algorithm of (B) uses $O(M^2b_M+|C|)$ operations, as the proofs below count. We prove the theorem through three lemmas: the shape of the network, a normal form with fan-out two, and the routing of a forward matching.

\begin{lemma}[Shape of the network]\label{lem:routing-shape}
Parts (A1)--(A5) of \cref{lem:routing} hold.
\end{lemma}

\begin{proof}
\emph{(A1).} Edges (R0) keep the position. A turn joins $z_0$ to $z_1=z_0\oplus2^\beta$ and ends on $\trk{dn}_{\beta,\cdot}$; an ascent or a descent joins two members of a pair of dimension $\beta$, so it keeps the position or flips bit $\beta$, and ends on $\trk{up}_{\beta+1,\cdot}$ or on $\trk{dn}_{\beta,\cdot}$.

\emph{(A2).} The wire $(\trk{comp},z)$ has the two in-edges from $\trk{dn}_{0,\cdot}$; $(\trk{up}_{0,b},z)$ has one; $(\trk{up}_{\beta+1,b},z)$ has the four ascents from $\trk{up}_{\beta,\cdot}$ at the two members of its pair; and $(\trk{dn}_{\beta,b},z)$ has four descents if $\beta+1<b_M$, and two turns if bit $\beta$ of $z$ is $1$. Out-degrees are symmetric: $(\trk{comp},z)$ has two, $(\trk{dn}_{0,b},z)$ one, $(\trk{up}_{\beta,b},z)$ four ascents if $\beta+1<b_M$ and two turns if bit $\beta$ of $z$ is $0$, and $(\trk{dn}_{\beta+1,b},z)$ four descents. Every count is at most $4+2=6$.

\emph{(A3).} The out-edges of $(\trk{comp},z)$ have uses $0$ and $1$, and $(\trk{dn}_{0,b},z)$ has one out-edge. A wire $(\trk{up}_{\beta,b_1},z)$ lies in exactly one pair of dimension $\beta$, as $z_{b_2}$ with $b_2$ the bit $\beta$ of $z$; its ascents are indexed by $(b_3,b_4)$, with uses $2b_4+b_3\in\{0,\dots,3\}$, and its turns, present only if $b_2=0$, by their target track, with uses in $\{4,5\}$. A wire $(\trk{dn}_{\beta+1,b_3},z)$ likewise fixes $b_4$, and its descents are indexed by $(b_1,b_2)$, with uses $2b_2+b_1$. So the uses at each wire are distinct.

\emph{(A4).} The two members of a pair of dimension $\beta$ agree outside bit $\beta$, so $\mathsf{lo}_{\beta+1}$ and $\mathsf{hi}_{\beta+1}$ agree on them; moreover $\mathsf{lo}_{\beta+1}(z)\le\mathsf{lo}_\beta(z)$, $\mathsf{hi}_\beta(z)\le\mathsf{hi}_{\beta+1}(z)$ and $\mathsf{lo}_\beta(z_1)=\mathsf{hi}_\beta(z_0)+1$. Now check each rule. (R0): $\key(\trk{dn}_{0,b},z)=(z,0,0)<(z,1,0)=\key(\trk{comp},z)<(z,2,0)=\key(\trk{up}_{0,b},z)$, as $\mathsf{lo}_0(z)=\mathsf{hi}_0(z)=z$. Turn: the first coordinate rises from $\mathsf{hi}_\beta(z_0)$ to $\mathsf{lo}_\beta(z_1)=\mathsf{hi}_\beta(z_0)+1$. Ascent: it goes from $\mathsf{hi}_\beta(z_{b_2})$ to $\mathsf{hi}_{\beta+1}(z_{b_4})=\mathsf{hi}_{\beta+1}(z_{b_2})\ge\mathsf{hi}_\beta(z_{b_2})$, the second coordinate is $2$ on both sides, and if the first coordinates are equal the third rises from $\beta$ to $\beta+1$. Descent: it goes from $\mathsf{lo}_{\beta+1}(z_{b_4})=\mathsf{lo}_{\beta+1}(z_{b_2})\le\mathsf{lo}_\beta(z_{b_2})$, the second coordinate is $0$ on both sides, and if the first coordinates are equal the third rises from $-(\beta+1)$ to $-\beta$. So $\key$ increases strictly along every candidate edge. As $\prec_M$ refines the order of keys by a fixed tie-break that mentions no circuit, it is a topological order that depends only on $M$.

\emph{(A5).} There are $\Dtr M^2$ wires. The rule (R0) gives $4M^2$ edges; the turns give $4$ per pair, $b_M$ dimensions of $M^2/2$ pairs, so $2b_MM^2$; the ascents and the descents give $16$ each per pair of the $b_M-1$ lower dimensions, so $16(b_M-1)M^2$. The total is $(18b_M-12)M^2$. All these objects are listed by $O(\Dtr M^2)$ operations on numbers of $O(b_M)$ bits, which gives the cost of the shape stated after \cref{lem:routing}.
\end{proof}

\begin{lemma}[Fan-out two and forward requests]\label{lem:routing-requests}
Let $C$ be in normal form with $\mathsf{dem}(C)\le M^2$. There is a circuit $C'$ with exactly $\mathsf{dem}(C)$ nodes, namely the $\bar n$ input nodes, the two constants, the $\ngt$ gates, output copies $\mathsf{Out}_1,\dots,\mathsf{Out}_{o}$ ($\mathsf{Out}_k$ the identity on the $k$-th output wire) and, for each wire with $\mathsf{dem}(w)>2$, exactly $\mathsf{dem}(w)-2$ copy nodes, such that $(\mathsf{Out}_1,\dots,\mathsf{Out}_{o})$ computes $C$, every node has at most two arguments and at most two uses, and each argument of a gate or an output copy that read $w$ in $C$ reads $w$ or a copy of $w$. Place the nodes at the positions: the input nodes at $0,\dots,\bar n-1$, then the constants, then the gates and copies in a topological order of $C'$, then empty positions, and $\mathsf{Out}_1,\dots,\mathsf{Out}_{o}$ at $M^2-o,\dots,M^2-1$. Give the uses of each node distinct out-ports in $\{0,1\}$, and its arguments in-ports in $\{0,1\}$ (the first argument $0$, the second $1$, a single argument $0$). Then the \emph{requests} $(z,b)\to(z',b')$, one for each use, from out-port $b$ of the node at $z$ to in-port $b'$ of the node at $z'$, form a partial matching from out-ports to in-ports with $z<z'$ for every request.
\end{lemma}

\begin{proof}
Wires with $\mathsf{dem}(w)\le2$ are unchanged. For a wire $w$ with $\mathsf{dem}(w)>2$, start with two free out-ports on $w$ and repeat $\mathsf{dem}(w)-2$ times: attach a new copy node to a free out-port, which uses it, and add the copy's two out-ports. Each step adds one free out-port, so $\mathsf{dem}(w)$ free out-ports remain; give the demands of $w$ (gate arguments and output copies) to them bijectively. By induction along this tree every copy has the value of $w$, which gives the claims on $C'$; every node offers two out-ports, each used at most once, and the number of nodes is $\mathsf{dem}(C)$. The placement fits as $\mathsf{dem}(C)\le M^2$. Every out-port is one use and every in-port one argument, so the requests form a partial matching. A request goes from a node to a node that reads it: sources come first, a copy comes after its parent, the placement is topological, and the output copies, which come last, have no uses; so $z<z'$. A gate that reads one wire twice has two requests, into its two in-ports.
\end{proof}

To lay out the requests recursively, we use the subnetworks of $\mathcal N_M$. For $0\le\beta<b_M$ and $0\le\tilde z<2^\beta$, the \emph{subnetwork} $(\beta,\tilde z)$ has the \emph{logical positions} $x\in\{0,\dots,2^{b_M-\beta}-1\}$, placed at the positions $2^\beta x+\tilde z$, and consists of the wires on the tracks $\trk{up}_{\beta',\cdot}$ and $\trk{dn}_{\beta',\cdot}$, $\beta'\ge\beta$, at the positions congruent to $\tilde z$ modulo $2^\beta$. The logical pair $\{2\bar x,2\bar x+1\}$ of $(\beta,\tilde z)$ is the pair $\{z_0,z_1\}$ of dimension $\beta$ with $z_0=2^{\beta+1}\bar x+\tilde z$, and logical position $\bar x$ of the child $(\beta+1,\tilde z+2^\beta b)$ is $z_b$. A \emph{request set} for $(\beta,\tilde z)$ is a set of tuples $(x,b,x',b')$ with $x<x'<2^{b_M-\beta}$ and $b,b'\in\{0,1\}$, such that the pairs $(x,b)$ are distinct and the pairs $(x',b')$ are distinct.

\begin{lemma}[Routing a forward matching]\label{lem:routing-paths}
For every request set $R$ of the subnetwork $(\beta,\tilde z)$ there are pairwise vertex-disjoint paths of candidate edges, one for each $(x,b,x',b')\in R$, from $(\trk{up}_{\beta,b},2^\beta x+\tilde z)$ to $(\trk{dn}_{\beta,b'},2^\beta x'+\tilde z)$, using only wires of the subnetwork. For the subnetwork $(0,0)$ they are found with $O(M^2b_M)$ operations.
\end{lemma}

\begin{proof}
By downward induction on $\beta$. If $\beta=b_M-1$, there are two logical positions, every request is $(0,b,1,b')$, and its path is the turn $(\trk{up}_{\beta,b},z_0)\to(\trk{dn}_{\beta,b'},z_1)$ with $z_0=\tilde z$ and $z_1=\tilde z+2^\beta$; distinct requests have distinct ends.

Let $\beta<b_M-1$. A request with $\lfloor x/2\rfloor=\lfloor x'/2\rfloor$ has $x=2\bar x$ and $x'=2\bar x+1$, and its path is the turn of that pair. For the others $\bar x:=\lfloor x/2\rfloor<\bar x':=\lfloor x'/2\rfloor$. Let $G$ be the bipartite multigraph with two copies of $\{0,\dots,2^{b_M-\beta-1}-1\}$ as sides and one edge $\bar x\to\bar x'$ for each such request. Each vertex has degree at most $4$, as a pair has four out-ports and four in-ports. By K\H{o}nig's edge-colouring theorem~\cite{Kon16}, a bipartite multigraph of maximum degree $\Delta$ has a proper edge colouring with $\Delta$ colours, found in time $O(|E|\log\Delta)$ when $\Delta$ is a power of two~\cite{Gab76}, so in linear time here; colour the edges of $G$ by $(b_4,b_3)\in\{0,1\}^2$. Pass a request coloured $(b_4,b_3)$ to the child $(\beta+1,\tilde z+2^\beta b_4)$ as $(\bar x,b_3,\bar x',b_3)$. The requests passed to one child form a request set: two of them with the same out-port $(\bar x,b_3)$ would have the same colour at the vertex $\bar x$, which the colouring forbids, and likewise for in-ports. By induction, the child has disjoint paths from $(\trk{up}_{\beta+1,b_3},z_{b_4})$ at $\bar x$ to $(\trk{dn}_{\beta+1,b_3},z_{b_4})$ at $\bar x'$. Prefix the ascent from $(\trk{up}_{\beta,b},2^\beta x+\tilde z)$ and append the descent to $(\trk{dn}_{\beta,b'},2^\beta x'+\tilde z)$; both are candidate edges of the pairs of $\bar x$ and $\bar x'$.

The paths are disjoint: their wires of the tracks $\trk{up}_{\beta,\cdot}$ and $\trk{dn}_{\beta,\cdot}$ are the ends of the requests, which are distinct as $R$ is a request set, and their other wires lie in the two children, which are disjoint, and are disjoint within each child by induction. Each dimension costs a number of operations linear in its requests and wires, so $O(M^2b_M)$ operations in all for $(0,0)$.
\end{proof}

\begin{proof}[Proof of \cref{lem:routing}]
Part (A) is \cref{lem:routing-shape}. For (B), let $C'$ and its requests be as in \cref{lem:routing-requests}. They form a request set for the subnetwork $(0,0)$, whose logical positions are the positions; let the paths be those of \cref{lem:routing-paths}. The \emph{sparse form} of $\lay(C)$ is as follows. The wire $(\trk{comp},z)$ is the input bit or constant of a source node at $z$; the gate with the inputs $(\trk{dn}_{0,0},z)$ and, if binary, $(\trk{dn}_{0,1},z)$ and the node's table, for a gate; the identity on $(\trk{dn}_{0,0},z)$ for a copy or an output copy; and $\mathsf{zero}$ at an empty position. For every used out-port $(z,b)$ the wire $(\trk{up}_{0,b},z)$ is the identity on $(\trk{comp},z)$, every other wire of a path is the identity on its predecessor on the path, and all other wires are $\mathsf{zero}$. The paths are disjoint and avoid $\trk{comp}$, so each wire gets one assignment. All inputs are (R0) edges or path edges, which gives (B1) with (A2) and (A3).

For (B2), evaluate in the order $\prec_M$ (\cref{lem:routing-shape}). By induction along $\prec_M$, the wire $(\trk{comp},z)$ has the value of the node of $C'$ at $z$, and every wire of the path of a request from $(z,b)$ has this value: the first wire copies $(\trk{comp},z)$, each further one copies its predecessor, and the in-port $(\trk{dn}_{0,b'},z')$ is the end of the request that serves argument $b'$ of the node at $z'$, which reads the right wire of $C'$ by \cref{lem:routing-requests}. So the output wires have the values $C(\vx)$. In the sparse form identity gates have one input, and every wire lies on at most one path with one successor, except $(\trk{comp},z)$, which feeds at most two out-ports.

For the \emph{full form}, replace every assignment other than the input bits by a table on all of $\Pred(w)$ with the same value: an identity becomes a projection, $\mathsf{zero}$ and constants become constant tables, and a gate on $\trk{comp}$ becomes the table on $((\trk{dn}_{0,0},z),(\trk{dn}_{0,1},z))$ that applies its table to its first arguments. The wires with $\Pred(w)=\emptyset$, on $\trk{dn}_{b_M-1,\cdot}$ at positions whose top bit is $0$, become constants. All candidate predecessors precede $w$ in $\prec_M$ by (A4), so by induction along $\prec_M$ every wire has the same value as in the sparse form, which gives (B2); (B1) holds by (A2) and (A3). The costs are $O(|C|+M^2)$ for \cref{lem:routing-requests} and $O(M^2b_M)$ for the rest.

For (C), the size of \cref{conv:model} counts every port and every gate, so $\bar n+\ngt+o\le\tau_f$; moreover $\sum_w\mathsf{dem}(w)\le2\ngt+o$. Hence $\mathsf{dem}(C)\le\bar n+2+\ngt+o+\sum_w\mathsf{dem}(w)\le6\tau_f+2\le9\tau_f+2\le16\tau_f\le M^2$ when $M\ge4\sqrt{\tau_f}$.

For (D), by (A1) a candidate edge keeps the position or flips one bit $\beta$ of $z=iM+j$, which is bit $\beta$ of $j$ if $\beta<\log M$ and bit $\beta-\log M$ of $i$ otherwise.
\end{proof}

A single Bene\v{s} network over all positions would also connect every forward matching by disjoint paths, but its candidate graph has cycles (a candidate path can run from a position through the network to an earlier position and back), so no order that depends only on $M$ would be topological for the full form; one network for each depth of the circuit would make the number of tracks grow with the depth, while $\Dtr$ is fixed. The turns avoid both: a request turns inside the smallest dyadic interval that contains its two ends, which is why $\key$ increases.

\subsection{Dimensions and the output matrix}\label{sec:tools-matrix}

\paragraph{Setup.} From here on we fix the parameters of one instance of the FE scheme: its security parameter $\lamfe$, message length $\Nfe$ and size cap $\tau_f$, and its constants and dimensions as in \cref{def:params}. In particular $Y\ge32+\lceil\tau_f^{1/H}\rceil$, the number of shares is $h=Y^5$, and $\gamma<\alpha$. We also fix the level-$0$ pairing group, of order $p$, with the lengths $\ell_p$, $P_p$ and the scale $W$ of \cref{lem:group-params}. A function $f$ of size at most $\tau_f$ is laid out on $\mathcal N_M$ in the full form of \cref{lem:routing}.

\begin{lemma}[Dimensions]\label{lem:dims}\leanref{lem:dims}
\[
4\sqrt{\tau_f}\le M\le2^{b+3}Y^{4\bar j(b+1)}\sqrt{\tau_f},\qquad M\le Y^H,\qquad n_G=M^{1-\alpha},\qquad M\le\lfloor n_G^{1+\tau}\rfloor,
\]
\[
Mn_G\le M^{2-\gamma}\le2^{2b+6}Y^{8\bar j(b+1)}\tau_f^{1-1/J_0}.
\]
\end{lemma}

\begin{proof}
As $w_G\ge(16\tau_f)^{1/(2b+2)}$, $M=w_G^{b+1}\ge(16\tau_f)^{1/2}=4\sqrt{\tau_f}$. Since $Y$ is a power of two, so is $Y^{4\bar j}$, and there are two cases. If $Y^{4\bar j}\ge(16\tau_f)^{1/(2b+2)}$, then $w_G=Y^{4\bar j}$ and $M=Y^{4\bar j(b+1)}$. Otherwise $w_G<2(16\tau_f)^{1/(2b+2)}$ and $M<2^{b+1}(16\tau_f)^{1/2}=2^{b+3}\sqrt{\tau_f}$. In both cases $M\le2^{b+3}Y^{4\bar j(b+1)}\sqrt{\tau_f}$, as $Y,\tau_f\ge1$. In the first case $M\le Y^H$ because $H\ge H_{\min}\ge4\bar j(b+1)$; in the second, $\sqrt{\tau_f}\le Y^{H/2}$ (as $Y\ge\tau_f^{1/H}$) and $2^{b+3}\le Y^{H/2}$ (as $\log Y\ge5$ and $H/2\ge b+3$), so $M<Y^H$.

Next, $n_G=w_G^b=M^{b/(b+1)}=M^{1-\alpha}$. As $b>1/\tau$, $n_G^{1+\tau}=w_G^{b+b\tau}\ge w_G^{b+1}=M$, and $M$ is an integer, so $M\le\lfloor n_G^{1+\tau}\rfloor$. Finally $Mn_G=M^{2-\alpha}\le M^{2-\gamma}$ as $\gamma<\alpha$. In the first case $M^{2-\gamma}\le M^2=Y^{8\bar j(b+1)}$. In the second, $M^{2-\gamma}<(2^{b+3})^{2-\gamma}\tau_f^{1-\gamma/2}\le2^{2b+6}\tau_f^{1-1/J_0}$, as $\gamma/2=1/J_0$. Both are at most the stated bound.
\end{proof}

The output matrix is the generator run on $M$ seeds under one public index, for each of $h$ independent indices, the \emph{shares}, and for many \emph{types}, one for each kind of coin that the construction reads; \cref{lem:template-counts} fixes the number $P_0$ of types.

\begin{definition}[Output matrix]\label{def:output-matrix}\leanref{def:output-matrix}
The \emph{output matrix} consists of $h$ independent indices $I_1,\dots,I_h\leftarrow\IdSamp(1^{n_G})$, one for each share $v\in[h]$, and of independent uniform tapes $\vu_{v,\iota,j}\in\{0,1\}^{q(n_G)}$, one for each share $v$, type $\iota\in[P_0]$ and column $j\in\{0,\dots,M-1\}$. The \emph{column seeds} are $\vsigma_{v,\iota,j}:=\SdSamp(1^{n_G},\pi(I_v);\vu_{v,\iota,j})$, and the array of share $v$ and type $\iota$ is $\mathbf S^{(v)}_\iota\in\{0,1\}^{M\times M}$,
\[
S^{(v)}_\iota(i,j):=G_{I_v}(\vsigma_{v,\iota,j})_{i+1}=T_{I_v}(\vu_{v,\iota,j})_{i+1}\qquad(0\le i,j<M),
\]
defined since $M\le\lfloor n_G^{1+\tau}\rfloor$ (\cref{lem:dims}). We write $S^{(v)}_\iota(z)$ for the entry at the position $z=iM+j$. The encryptor samples the tapes and computes the $hP_0M$ column seeds; it never computes the arrays.
\end{definition}

A wire reads its coins at its own position, and a gate reads its inputs' coins at offsets (\cref{lem:routing}(D)). The next lemma shows that a read at an offset is again an output of the generator on a column seed, with permuted rows and columns, so that the bilinear decomposition of \cref{sec:bilinear} applies to it with the same compiled wiring.

\begin{lemma}[Local access]\label{lem:local-randomness}\leanref{lem:local-randomness}
Let $v\in[h]$, $\iota\in[P_0]$ and $\hat\Delta\in\hat{\mathcal O}_M$, and write $\hat\Delta=\hat\Delta_rM+\hat\Delta_c$, where $\hat\Delta_r$ is $0$ or a power of two below $M$ (a row flip) and $\hat\Delta_c$ likewise (a column flip), at most one of them nonzero. For $0\le i'<M$ let $a_1(i'),\dots,a_d(i')\in[n_G]$ and $\mathsf{tab}_{i'}$ be the addresses and the table of $\Wire(I_v,i'+1)$. Then for all $0\le i,j<M$,
\[
S^{(v)}_\iota\bigl((iM+j)\oplus\hat\Delta\bigr)=\mathsf{tab}_{i\oplus \hat\Delta_r}\Bigl(\sigma_{v,\iota,j\oplus \hat\Delta_c}\bigl(a_1(i\oplus \hat\Delta_r)\bigr),\dots,\sigma_{v,\iota,j\oplus \hat\Delta_c}\bigl(a_d(i\oplus \hat\Delta_r)\bigr)\Bigr).
\]
So reading type $\iota$ at the offset $\hat\Delta$ is the public map $i\mapsto i\oplus \hat\Delta_r$ of the row, followed by the wiring at that row, applied to the column seeds permuted by the public permutation $j\mapsto j\oplus \hat\Delta_c$; the same type and column always give the same seed. For each of the $P_0(1+b_M)$ pairs of a type and an offset, the array $(i,j)\mapsto S^{(v)}_\iota((iM+j)\oplus\hat\Delta)$ is thus given by the $d$ maps $i\mapsto a_q(i\oplus \hat\Delta_r)$ from rows to $[n_G]$ and the tables $\mathsf{tab}_{i\oplus \hat\Delta_r}$, all read from the one compiled wiring $\mathsf{cw}_M(I_v)$, and by the seed array $(\vsigma_{v,\iota,j\oplus \hat\Delta_c})_j$.
\end{lemma}

\begin{proof}
Since $\hat\Delta$ flips one row bit or one column bit (\cref{lem:routing}(D)), $(iM+j)\oplus\hat\Delta=(i\oplus \hat\Delta_r)M+(j\oplus \hat\Delta_c)$. By \cref{def:output-matrix}, the entry there is output $(i\oplus \hat\Delta_r)+1$ of $G_{I_v}$ on the seed $\vsigma_{v,\iota,j\oplus \hat\Delta_c}$, which by \cref{def:sprg} is the stated table applied to the stated bits. The rows of $\mathsf{cw}_M(I_v)$ are $\Wire(I_v,1),\dots,\Wire(I_v,M)$ (\cref{def:compiled-wiring}).
\end{proof}

The offsets that a cell reads depend only on $M$, not on the function, so the encryptor needs no data of the layout to compute the column seeds; what it computes is fixed in \cref{sec:fe}.

\subsection{The garbled circuit with pads in the exponent}\label{sec:tools-garbling}

We garble the laid-out circuit of $f$ so that the decryptor can evaluate it from target-group elements alone. It is Yao's garbled circuit~\cite{Yao86} with the colour bits of~\cite{BMR90} (point and permute), but the pad of a label is linear in the label, in the exponent: a label holds two integer words $\vv$, its pad stream is $\vv^\top\mB$ for a matrix $\mB$ with two rows that the encryptor draws and sends in the exponent, and each row of a gate is an integer. Label-linear pads in a group exponent are known for Yao's garbling outside FE~\cite{GHV10,HvdHJ25} (see also~\cite{BHHO08}, and~\cite{AIK11,IW14,LL20} for garbling evaluated in the exponent). Taking the garbling's coins from a structured-seed PRG inside FE decryption follows~\cite{JLS22,RVV24}; here every wire reads its coins at its own position of the output matrix.

\begin{definition}[Garbled circuit with pads in the exponent]\label{def:exp-garbling}\leanref{def:exp-garbling}
Let $f$ be laid out on $\mathcal N_M$ in the full form, with the use indices $\use$ of \cref{def:routing-network}.

\textbf{Pad matrix.} Put $\ell_m:=2\ell_p+1$, $w_B:=6\cdot32\cdot\ell_m$ and $N_B:=2w_B\ell_p$. The encryptor reads $N_B$ fresh fair bits as a matrix $\mB\in\Z^{2\times w_B}$ of nonnegative $\ell_p$-bit integers and sends $\gp{\mB}{2}$ in the level-$0$ group. The matrix $\mB$ is new randomness of the encryptor, independent of the setup matrices of every level. Its bits join the message: $\xext:=(\vx,\mathsf{raw}(\mB))\in\{0,1\}^{\Nfe+N_B}$.

\textbf{Labels.} Each of the $\Dtr M^2$ wires $w$, unused ones included, has two label vectors $\vv_{w,0},\vv_{w,1}\in\Z^2$ with entries in $[0,2^{\ell_p})$, and a mask $\psi_w\in\{0,1\}$. Each of their $4\ell_p+1$ bits is the XOR over the shares of the output-matrix bits at the wire's own position: there are $\Dtr(4\ell_p+1)$ types reserved for these bits, one for each track and bit, and the bit of type $\iota$ of the wire $w$ is $\bigoplus_{v=1}^hS^{(v)}_\iota(\pos(w))$. The label of the value $b$ is $\lab_w(b):=(\vv_{w,b},b\oplus\psi_w)$, written as $\ell_m$ bits (the two words, then the colour), and its pad stream is $\vv_{w,b}^\top\mB\in\Z^{1\times w_B}$.

\textbf{Rows.} Let $w$ be a gate with inputs $w_1,\dots,w_q$, the list $\Pred(w)$ ($q\le6$), and table $\mathsf{tab}_w$. For a colour tuple $\tilde{\mathbf b}\in\{0,1\}^q$ put $b_{j'}:=\tilde b_{j'}\oplus\psi_{w_{j'}}$ and $b_{\mathsf{out}}:=\mathsf{tab}_w(b_1,\dots,b_q)$. For $j'\in[q]$ and a label bit $l'\in[\ell_m]$, the column of $\mB$ assigned to input $j'$ is
\[
\col_{w,j'}(\tilde{\mathbf b},l'):=\bigl(32\,\use(w_{j'}\to w)+\mathsf{num}(\tilde{\mathbf b}_{-j'})\bigr)\ell_m+l',
\]
where $\mathsf{num}(\tilde{\mathbf b}_{-j'})<32$ is the number whose binary digits are the colours of the other inputs, padded with zeros to five digits. The row of $w$ at $\tilde{\mathbf b}$ and $l'$ is the integer
\begin{equation}\label{eq:exp-row}
\varrho_{w,\tilde{\mathbf b},l'}:=\mathsf{bit}_{l'}\bigl(\lab_w(b_{\mathsf{out}})\bigr)+\sum_{j'=1}^{q}\vv_{w_{j'},b_{j'}}^\top\mB\bigl[:,\col_{w,j'}(\tilde{\mathbf b},l')\bigr].
\end{equation}

\textbf{Cells.} The \emph{cell} at the position $z$ has $A_m:=\Dtr(65\ell_m+1)$ scalars: for each of the $\Dtr$ wires $w$ at $z$, $\ell_m$ scalars for the bits of the active label of $w$ if $w$ is an input wire (the label of the bit of $\vx$ that it reads), $64\ell_m$ scalars for the rows $\varrho_{w,\tilde{\mathbf b},l'}$ if $w$ is a gate, and one scalar for $\psi_w$ if $w$ is an output wire (once, even if the output list reads it several times). Unused scalars are $0$. We write $\varrho$ for any of these $A_mM^2$ integers.
\end{definition}

On an input $\vx$, the \emph{active} label and label vector of a wire are those of its value on $\vx$, the other ones are \emph{inactive}, and the active row of a gate is the one at the active colours of its inputs. A label vector, a use of its wire and a tuple of the other colours determine one row, and distinct uses of a wire get disjoint ranges of columns, since $\use$ is injective on the out-edges of the wire (\cref{lem:routing}(A3)). Vectors of different wires, and the two vectors of one wire, may share a column. The security proof uses this to make the rows of one inactive label vector pseudorandom at once (\cref{lem:exp-garbling-hybrid}).

\begin{lemma}[Evaluation in the exponent]\label{lem:exp-garbling-correct}\leanref{lem:exp-garbling-correct}\footnote{The Lean statement assumes the ordering property of the routing network that its version of \cref{lem:routing} proves for every network size.}
Given $\gp{\varrho}{T}$ for every scalar of every cell, $\gp{\mB}{2}$ and the public layout, the decryptor recovers the active label of every wire, gate by gate, and the value $f(\vx)$. This holds on every tape, also when raw labels coincide or residues modulo $p$ collide.
\end{lemma}

\begin{proof}
At an input wire, the scalars are the bits of its active label; since $p>2$, the elements $\gp{0}{T}$ and $\gp{1}{T}$ differ, and comparing with them reads each bit. The masks of the output wires are read in the same way. Go through the gates in the order $\prec_M$; by \cref{lem:routing}(A4) the inputs of a gate precede it. Let $w$ be a gate whose inputs have the active labels $(\vv^*_{j'},\tilde b^*_{j'})$. The colours $\tilde{\mathbf b}^*$ select the row; by the definition of the colours, $b_{j'}=\tilde b^*_{j'}\oplus\psi_{w_{j'}}$ is the active value of $w_{j'}$, so $b_{\mathsf{out}}$ is the active value of $w$. For each $l'$ the decryptor computes $\gp{\sum_{j'}(\vv^*_{j'})^\top\mB[:,\col_{w,j'}(\tilde{\mathbf b}^*,l')]}{T}$ by pairing $\gp{1}{1}$ with the entries of $\gp{\mB}{2}$ and raising to the integer entries of $\vv^*_{j'}$, divides $\gp{\varrho_{w,\tilde{\mathbf b}^*,l'}}{T}$ by it, and obtains $\gp{\mathsf{bit}_{l'}(\lab_w(b_{\mathsf{out}}))}{T}$, which it reads by comparison with $\gp{0}{T}$ and $\gp{1}{T}$. This gives the active label of $w$. At an output wire, the colour XOR the mask is its value, and the output wires have the values $f(\vx)$ by \cref{lem:routing}(B2). Each step uses only identities of exponents modulo $p$ and the fact that a bit is $0$ or $1$, so it holds on every tape.
\end{proof}

The decryptor is not given $\gp{\varrho}{T}$ directly. Each row is revealed as $y=\varrho+\omega$ for a large random integer $\omega$, together with $\gp{\omega}{T}$: noise flooding (smudging). Opening a clear value minus a key in $\G_T$ with smudging noise is as in~\cite[Sec.~2.1 and Fig.~8]{GJLS21}, which however extracts the small exponent; here no exponent is extracted.

\begin{definition}[Masked rows]\label{def:open-power}\leanref{def:open-power}
Put $L_\omega:=2\ell_p+2W^4+8$ and $L_y:=L_\omega+\lceil\log(h+1)\rceil$. For each scalar $\varrho$ of the cell at the position $z$ and each share $v\in[h]$, let $\omega_v\in[0,2^{L_\omega})$ be the integer whose bits are the output-matrix bits $S^{(v)}_\iota(z)$ of $L_\omega$ types reserved for this scalar, read at the unshifted position $z$ ($A_mL_\omega$ types in all). Put
\[
\omega:=\omega_1+\cdots+\omega_h\ \ (\text{an integer sum}),\qquad y:=\varrho+\omega .
\]
The decryptor obtains the $L_y$ bits of $y$ as the values of encoded formulas (\cref{sec:tools-formulas}) and $\gp{\omega}{T}$ from its aggregate column (\cref{lem:pattern-forms}), and forms $\gp{\varrho}{T}=\gp{y}{T}/\gp{\omega}{T}$. Each cell has $\nf:=A_mL_y$ such bits.
\end{definition}

\begin{lemma}[Range of a row]\label{lem:open-power-range}\leanref{lem:open-power-range}
For every scalar, $0\le\varrho<2^{2\ell_p+4}$ and $0\le y<2^{L_y}$. The decryptor computes $\gp{\varrho}{T}$ from $y$ and $\gp{\omega}{T}$ without a discrete logarithm.
\end{lemma}

\begin{proof}
A scalar is a bit, $0$, or a row \eqref{eq:exp-row}, which is a bit plus at most $6$ products $\vv^\top\mB[:,t']$ of two vectors with entries in $[0,2^{\ell_p})$, each below $2\cdot2^{2\ell_p}$. So $0\le\varrho<1+12\cdot2^{2\ell_p}\le2^{2\ell_p+4}$. As $2\ell_p+4\le L_\omega$ and $\omega\le h(2^{L_\omega}-1)$, we get $y<2^{L_\omega}+h2^{L_\omega}=(h+1)2^{L_\omega}\le2^{L_y}$. From the integer $y$ the decryptor computes $\gp{y}{T}$ by exponentiation and divides by $\gp{\omega}{T}$.
\end{proof}

\subsection{Formulas and their encoding}\label{sec:tools-formulas}

Every bit of every masked row $y$ is a function of the message bits and of output-matrix bits at the cell's position and its neighbours. We write it as a small formula and encode the formula in degree three. No group law and no seed sampler appear in the formulas.

\begin{definition}[Variables of a cell]\label{def:local-variables}\leanref{def:local-variables}
The variables of the cell at the position $z$ are the bits of $\xext$, the \emph{global} variables, and the following \emph{local} variables: the $4\ell_p+1$ bits of the label vectors and the mask of each wire at the position $z\oplus\hat\Delta$, for every offset $\hat\Delta\in\hat{\mathcal O}_M$; and every bit of every word $\omega_v$ of every scalar of the cell. A local variable has \emph{additive shares} over $\F_2$, one for each share $v\in[h]$: the bit of type $\iota$ of a wire at $z\oplus\hat\Delta$ has the shares $S^{(v)}_\iota(z\oplus\hat\Delta)$, $v\in[h]$; a bit of $\omega_v$ has the share $v$ equal to its output-matrix bit and the other shares $0$. Each local variable has a \emph{type-and-offset pair}, the type of its bits and the offset at which they are read, which does not depend on the share (the bits of $\omega_1,\dots,\omega_h$ of one type have the same pair and differ in the share that is nonzero); there are
\[
\Jloc:=(1+b_M)\Dtr(4\ell_p+1)+A_mL_\omega
\]
such pairs.
\end{definition}

\begin{lemma}[Formulas]\label{lem:formula}\leanref{lem:formula}
Put $\Zlen:=2^{16}(1+L_y+h+\ell_p)$, $D_*:=384+128\lceil\log\Zlen\rceil$ and $s_0:=2^{D_*+1}$. Every bit of every $y$ of every cell is computed by an AND/NOT formula in the variables of the cell, with leaves variables or constants, of depth at most $D_*$ and size at most $s_0$. The formula is printed from the position and the layout data of the wires that its scalar mentions, in time polynomial in $s_0$ and $M$.
\end{lemma}

\begin{proof}
Fix a cell and one of its scalars. The identities of all operands are fixed when the cell is compiled, so we treat them as constants. We give a circuit of fan-in two of depth at most $D_*$; unfolding it into a formula gives size at most $2^{D_*+1}=s_0$.

\emph{Selections.} By \cref{lem:routing}(D) every wire that the scalar mentions lies at $z\oplus\hat\Delta$ for some $\hat\Delta\in\hat{\mathcal O}_M$, so its label bits and mask are local variables. At a row \eqref{eq:exp-row} the colour tuple $\tilde{\mathbf b}$ is a constant, and $b_{j'}=\tilde b_{j'}\oplus\psi_{w_{j'}}$ is a literal. A word of $\vv_{w_{j'},b_{j'}}$ is a selection between two words by $b_{j'}$, two conjunctions and a disjunction per bit. The value $b_{\mathsf{out}}=\mathsf{tab}_w(b_1,\dots,b_q)$, a table on at most six inputs, is a disjunction of at most $64$ conjunctions of six literals, and the label bit is a selection by $b_{\mathsf{out}}$ (or $b_{\mathsf{out}}\oplus\psi_w$ for the colour). Active source labels need a message bit or constant and the mask. All this has AND/NOT depth below $256$.

\emph{Summands.} The integer $y$ is the label bit, plus at most $12$ products of an $\ell_p$-bit word of a label vector and an $\ell_p$-bit entry of $\mB$, whose bits are global variables, plus $\omega_1,\dots,\omega_h$. Each product is the sum of $\ell_p$ shifted partial products, each of AND depth one. So $y$ is the sum of at most $n_{\mathsf s}:=12\ell_p+h+1$ words, which we extend to $L_y$ bits; since $y<2^{L_y}$ (\cref{lem:open-power-range}), we may compute modulo $2^{L_y}$ and drop every carry beyond $L_y$ bits.

\emph{Carry-save rounds.} Replace three words by their bitwise sum and their shifted majority, which takes AND/NOT depth at most $16$. A round on $n''\ge3$ words leaves $n''-\lfloor n''/3\rfloor$, and $n''-\lfloor n''/3\rfloor-2\le\frac23(n''-2)$; as $n_{\mathsf s}\le\Zlen$, $4(1+\lceil\log\Zlen\rceil)$ rounds leave two words, in depth at most $64(1+\lceil\log\Zlen\rceil)$.

\emph{Last addition.} Bit $\beta'$ of the sum of two words is the XOR of their bits $\beta'$ and of the carry into $\beta'$, which is the OR over the lower bits of ``a carry is generated there and propagated through every bit in between''. With balanced trees this takes depth below $64(1+\lceil\log\Zlen\rceil)$, as $L_y\le\Zlen$.

In total, with the partial products inside the first $256$, the depth is below $256+128(1+\lceil\log\Zlen\rceil)=D_*$. Printing takes time polynomial in the size of the formula and in the size of the layout data it reads.
\end{proof}

Each formula is encoded by a randomized encoding of degree three in the style of~\cite{IK00}: a path-sum graph, randomized by matrices on both sides. In this subsection we work over $\F_2$.

\begin{lemma}[Encoding of formulas]\label{lem:formula-encoding}\leanref{lem:formula-encoding}
Let $\phi$ be an AND/NOT formula of size at most $s_0$ whose leaves are variables or constants, and put $l:=2s_0$. There is a matrix $\mathbf H_0=[\mathbf N\mid\boldsymbol\vartheta]\in\F_2^{(l-1)\times l}$ such that $\mathbf N$ is unit upper triangular, every entry of $\mathbf H_0$ is a constant or one variable of $\phi$, and for every assignment the solution $\boldsymbol\epsilon:=\mathbf N^{-1}\boldsymbol\vartheta$ has first entry $\epsilon_1=\phi$.
\end{lemma}

\begin{proof}
We build a directed acyclic graph with a source and a sink, edges weighted by constants or variables, whose \emph{path sum} (over $\F_2$, the sum over source-to-sink paths of the products of the weights) is $\phi$. A leaf is one edge from a new source to a new sink, weighted by the leaf. For an AND, join the sink of the first graph to the source of the second by an edge of weight $1$; the path sums multiply. For a NOT, add a new source and a new sink, an edge of weight $1$ from the new source to the old source, one from the old sink to the new sink, and one directly from the new source to the new sink; the path sum becomes $1+\phi$. Every step joins distinct vertices, so there are no parallel edges, and a formula of size $S$ gives at most $2S\le l$ vertices (two per leaf and per NOT). The source is the only vertex without in-edges and the sink the only one without out-edges, so a topological numbering puts the source first and the sink last; pad with isolated vertices, numbered just before the sink, to exactly $l$ vertices.

For each vertex $i<l$ let $\epsilon_i$ be the path sum from $i$ to the sink. Then $\epsilon_i=\sum_{i\to i'}w_{ii'}\epsilon_{i'}$ with $\epsilon_l=1$, that is, $\epsilon_i+\sum_{i\to i'<l}w_{ii'}\epsilon_{i'}=w_{il}$ (with $w_{il}=0$ if there is no edge). Let $\mathbf N$ have $1$ on the diagonal and $w_{ii'}$ at $(i,i')$ for the edges $i\to i'$, $i'<l$, and let $\vartheta_i:=w_{il}$. Edges go forward, so $\mathbf N$ is unit upper triangular, and each entry is $0$, $1$ or one edge weight. Back substitution shows that the unique solution of $\mathbf N\boldsymbol\epsilon=\boldsymbol\vartheta$ is the vector of path sums, and $\epsilon_1$, the path sum from the source, is $\phi$.
\end{proof}

The proof computes $\mathbf H_0$ from $\phi$ in time polynomial in $s_0$.

\begin{lemma}[Masking the system]\label{lem:triangular-mask}\leanref{lem:triangular-mask}
Let $\mathbf H_0=[\mathbf N\mid\boldsymbol\vartheta]$ be as in \cref{lem:formula-encoding} at some assignment, with solution $\boldsymbol\epsilon$. Let $\mathbf U_0\in\F_2^{(l-1)\times(l-1)}$ be unit upper triangular with uniform independent entries above the diagonal, and $\boldsymbol\zeta\in\F_2^{l-1}$ with $\zeta_1=0$ and uniform independent other entries, independent of $\mathbf U_0$; put
\[
\mathbf V_0:=\begin{pmatrix}\mathbf I&\boldsymbol\zeta\\0&1\end{pmatrix},\qquad\mathbf Z_0:=\mathbf U_0\mathbf H_0\mathbf V_0 .
\]
Then $\mathbf Z_0=[\mathbf U_0\mathbf N\mid\mathbf U_0\mathbf N(\boldsymbol\epsilon+\boldsymbol\zeta)]$, where $\mathbf U_0\mathbf N$ is uniform among the unit upper triangular matrices, $\boldsymbol\epsilon+\boldsymbol\zeta$ is uniform among the vectors with first entry $\epsilon_1=\phi$, and the two are independent. So $\phi$ is the first entry of the solution of the system $\mathbf Z_0$, and the law of $\mathbf Z_0$ depends only on $\phi$.
\end{lemma}

\begin{proof}
$\mathbf H_0\mathbf V_0=[\mathbf N\mid\mathbf N\boldsymbol\zeta+\boldsymbol\vartheta]=[\mathbf N\mid\mathbf N(\boldsymbol\zeta+\boldsymbol\epsilon)]$, as $\boldsymbol\vartheta=\mathbf N\boldsymbol\epsilon$. The unit upper triangular matrices form a group, and right multiplication by $\mathbf N$ permutes it, so $\mathbf U_0\mathbf N$ is uniform. The vector $\boldsymbol\zeta$ is independent of $\mathbf U_0$, so $\boldsymbol\epsilon+\boldsymbol\zeta$ is independent of $\mathbf U_0\mathbf N$, with first entry $\epsilon_1$ and uniform other entries.
\end{proof}

\subsection{Sharing the encoding}\label{sec:tools-sharing}

The masks of the encoding and the local variables are XORs over the $h$ shares, and the message is shared once. We now write each entry of an encoded matrix $\mathbf Z_0$ as a sum of terms, each of which involves one share triple, and connect the terms of each share by a tree of fresh output-matrix bits, so that every emitted bit depends on few output-matrix bits and the emitted bits can be simulated when one share is uniform (\cref{lem:one-share-sim}).

\begin{definition}[Sharing]\label{def:sharing}\leanref{def:sharing}
The encryptor shares $\xext$ additively, once for all cells: $\xext^{(1)},\dots,\xext^{(h-1)}$ are uniform and independent, and $\xext^{(h)}:=\xext\oplus\xext^{(1)}\oplus\cdots\oplus\xext^{(h-1)}$; we write $\xext^\oplus$ for their concatenation. In the cell at the position $z$, apply \cref{lem:formula-encoding,lem:triangular-mask} to each of the $\nf$ formulas of \cref{lem:formula}.
\begin{itemize}[nosep]
\item Each entry of $\mathbf U_0$ above the diagonal and each $\zeta_i$, $i\ge2$, is the XOR of its shares, the bits $S^{(v)}_\iota(z)$ of a type $\iota$ of its own ($l^2$ types per share and formula suffice). Constants, the diagonal of $\mathbf U_0$, $\zeta_1$ and the identity part of $\mathbf V_0$ are given to share $1$, and the other shares are $0$. This gives $\mathbf U_0=\sum_v\mathbf U^{(v)}$ and $\mathbf V_0=\sum_v\mathbf V^{(v)}$.
\item Each entry $H_{i_3i_4}$ of $\mathbf H_0$ is split into the bits $H^{(v,\varkappa)}_{i_3i_4}$, $v\in[h]$, at the \emph{formal places} $\varkappa\in\{0,\dots,\Jloc\}$. Place $0$ holds the constant (in share $1$) or, for a global variable $\hat x_e$, the shares $\hat x^{(v)}_e$. Place $\varkappa\ge1$ holds, if the entry is the local variable with the type-and-offset pair $\varkappa$, its shares (all shares for a wire bit; only share $v$ for a bit of $\omega_v$). All other places hold $0$.
\end{itemize}
Then $\sum_{v,\varkappa}H^{(v,\varkappa)}_{i_3i_4}=H_{i_3i_4}$. The output-matrix bit that share $v$ reads at a formal place is fixed by the place, whatever the entry, so every cell reads the same types at the same offsets.
\end{definition}

\begin{definition}[Connector trees]\label{def:connector-trees}\leanref{def:connector-trees}
Fix a cell and one of its formulas, with $\mathbf Z_0=\mathbf U_0\mathbf H_0\mathbf V_0$. For an entry $(i_1,i_2)$ of $\mathbf Z_0$, the \emph{terms} are the tuples $(i_3,i_4,\varkappa,v_1,v_2,v_3)\in[l-1]\times[l]\times\{0,\dots,\Jloc\}\times[h]^3$, with the \emph{initial bit} $U^{(v_1)}_{i_1i_3}H^{(v_2,\varkappa)}_{i_3i_4}V^{(v_3)}_{i_4i_2}$; by \cref{def:sharing}, $Z_0[i_1,i_2]$ is the sum of the initial bits. For each share $v$, list the terms whose share triple contains $v$, once each, in a fixed order; attach a new \emph{connector} vertex to each listed term by an edge, and join consecutive connectors by edges. This is a tree whose leaves are the listed terms; each of its edges holds a fresh output-matrix bit of share $v$ at this cell, of a type of its own. The \emph{emitted bit} of a term or a connector is
\begin{equation}\label{eq:emitted}
\chi:=(\text{its initial bit, or }0\text{ for a connector})\oplus\bigoplus_{\text{edges at it}}(\text{the bit of the edge}).
\end{equation}
\end{definition}

A term lies in at most three trees, one for each share in its triple, and has at most three incident edges; a connector has at most three. So an emitted bit depends on at most six output-matrix bits (three factors and three edges) and on at most one bit of a share of $\xext$, and a bit of a word $\omega_v$ on one output-matrix bit.

\begin{lemma}[Recombination]\label{lem:share-correct}\leanref{lem:share-correct}
For every entry of $\mathbf Z_0$, the XOR of the emitted bits of its terms and connectors is the entry. Hence, from all emitted bits of a formula, the decryptor recovers $\mathbf Z_0$, solves its triangular system and reads the formula bit; this holds for every value of the output-matrix bits.
\end{lemma}

\begin{proof}
Every edge bit occurs in \eqref{eq:emitted} at both ends of its edge and cancels, and connectors have initial bit $0$; so the XOR is the sum of the initial bits, which is the entry. The rest is \cref{lem:triangular-mask}.
\end{proof}

\begin{lemma}[Counts]\label{lem:template-counts}\leanref{lem:template-counts}
Put $J_l:=(l-1)l$ and $J':=J_l(1+\Jloc)$. At every cell, each share uses the same
\[
P_0:=\Dtr(4\ell_p+1)+A_mL_\omega+\nf\bigl(l^2+J_l\bigl(2J'(h^3-(h-1)^3)-1\bigr)\bigr)
\]
types: the label vectors and masks, the words $\omega_v$, and for each formula the free entries of $\mathbf U_0,\boldsymbol\zeta$ and the edges of its trees. A \emph{template} is one emitted bit \eqref{eq:emitted} or one bit of one word $\omega_v$, at a fixed place of a cell, the same at all cells; each cell has $t_0:=t_e+t_\omega$ templates, where
\[
t_e:=\nf J_lJ'\bigl(h^3+h(h^3-(h-1)^3)\bigr),\qquad t_\omega:=A_mL_\omega h .
\]
\end{lemma}

\begin{proof}
An entry of $\mathbf Z_0$ has $(l-1)\,l\,(1+\Jloc)\,h^3=J'h^3$ terms, of which $J'(h^3-(h-1)^3)$ have a triple containing a given share $v$; the tree of $v$ for this entry therefore has that many connectors and $2J'(h^3-(h-1)^3)-1$ edges. A formula has $J_l$ entries, and the free entries of $\mathbf U_0$ and $\boldsymbol\zeta$ number $(l-1)(l-2)/2+l-2<l^2$. Adding the $\Dtr(4\ell_p+1)$ types of the wires and the $A_mL_\omega$ types of the words gives $P_0$ (the wire types are read at $1+b_M$ offsets, but count once as types). An entry has $J'h^3$ terms and $hJ'(h^3-(h-1)^3)$ connectors, and a cell has $\nf J_l$ entries, which gives $t_e$; the words give $A_m$ scalars times $L_\omega$ bits times $h$ shares.
\end{proof}

\begin{remark}[Why XOR over many indices costs no FE combiner]\label{rem:xor-cost}
\cite[Sec.~2.3, Idea~1]{RVV24} consider combining independent indices by XOR and reject it for their construction: there the XOR would be part of the decompression of the structured-seed PRG, whose degree must stay constant, while sub-exponential security needs a polynomial number of indices; they combine three indices and add an FE combiner~\cite{JMS20}. Here $h=Y^5$ indices cost only factors polynomial in $Y$, for two reasons.
\begin{enumerate}[nosep,label=(\arabic*)]
\item \emph{Locality enters only through single indices.} The bilinear decomposition (\cref{sec:bilinear}) acts on the templates of \cref{lem:template-counts}, each a function of at most six output-matrix bits (padded to exactly six in \cref{lem:pattern-forms}), and each of these is an output of one index, of arity $d$; so a template has $k=6d$ addresses and $2^k$ pattern indicators (\cref{lem:pattern-forms}), at a cost exponential in $d$ only. Each term involves a triple of shares, which gives the factor $h^3$ in the number $J'h^3$ of terms of an entry; $h$ also enters $J'$ through the order $l$: it enters the formula depth $D_*$ logarithmically, through $\Zlen$, and so $l$ polynomially, with a degree that does not depend on $H$.
\item \emph{The XOR of the shares of a coin is not computed by formula gates.} A wire bit is one variable of the formulas (\cref{def:local-variables}); its $h$ shares are placed at the formal place of its type-and-offset pair (\cref{def:sharing}), and they recombine when the decryptor XORs the emitted bits (\cref{lem:share-correct}). What the formulas sum over the shares is only the $h$ words $\omega_v$ (\cref{lem:formula}).
\end{enumerate}
So the XOR over indices is never part of the underlying structured-seed generator or of a formula of bounded degree, and no FE combiner or amplifier is needed. Outside the FE scheme, the primitives of~\cite{BV15} use the fully secure PRG of \cref{rem:prg-from-hypothesis}, which XORs the outputs of single steps of the PRG in circuits evaluated in the clear.
\end{remark}

%% file: obfuscation-pairings-local-prg-source/sec-bilinear.tex
\providecommand{\val}{\mathsf{val}}
\providecommand{\Pop}{\mathsf{Pop}}
\providecommand{\bit}{\mathsf{bit}}
\providecommand{\Direct}{\mathsf{Direct}}
\section{The bilinear decomposition}\label{sec:bilinear}

In this section we prove the bilinear decomposition sketched in \cref{sec:ov-crux}. We state it for products of entries of $k$ arrays read at arbitrary public addresses, and rewrite these products one address per round. We first fix the objects: schedules, states and their cells (\cref{sec:bd-states}). We then treat one round: the matching identity on one grid (\cref{sec:bd-identity}), the partition of a grid into matchings whose cross pairs are exceptional (\cref{sec:bd-partition}), the two kinds of child state that a round produces (\cref{sec:bd-children}), and a theorem that collects the round with its counts (\cref{sec:bd-round}). \Cref{sec:bd-recursion} iterates rounds and bounds the growth and the cost of the resulting forests for every schedule. \Cref{sec:bd-tile} applies this to the schedule of the warm-up (\cref{cor:tile}), and \cref{sec:bd-descents} to the construction's schedule (\cref{cor:descents}).

\paragraph{Setup.} Throughout this section, $k\ge1$, $M\ge1$ and $m\ge1$ are integers and $0<\alpha<1$ is a real number with $m\le M^{1-\alpha}$; logarithms are to base~$2$. Rows and columns are indexed by $[M]$ and addresses by $[m]$. Row $i$ reads the $k$ addresses $a_1(i),\dots,a_k(i)\in[m]$; the \emph{address maps} $a_1,\dots,a_k\colon[M]\to[m]$ are public and otherwise arbitrary (repetitions are allowed). Every state below comes with address maps, its children (\cref{lem:rebucket,lem:cross-descent,lem:weighted-descent}) have the same ones, and every statement about a state and its children uses that state's maps; the trees of a descent forest may have different maps (\cref{def:descent-forest}). For arrays $\mathbf X^1,\dots,\mathbf X^k\in\Z^{m\times M}$ we want the $M^2$ products
\begin{equation}\label{eq:bd-products}
X^1_{a_1(i),j}\,X^2_{a_2(i),j}\cdots X^k_{a_k(i),j}\qquad(i,j\in[M])
\end{equation}
as public bilinear forms in two short lists of integers. For the output matrix of \cref{sec:ov-crux}, column $j$ of each array is the seed $\vsigma_j$ or its complement, according to a pattern of $k$ bits, so that \eqref{eq:bd-products} is the indicator that the bits which row $i$ reads from seed $j$ follow the pattern.

\subsection{Schedules and states}\label{sec:bd-states}

A round at $\nu$ uses grids of side $B_\nu$ and matchings of at most $r_\nu$ cells. A schedule fixes both as powers of $M$, together with an exponent $\gamma$ that measures the saving.

\begin{definition}[Schedules]\label{def:schedule-general}\leanref{def:schedule-general}
A \emph{schedule} consists of reals $\beta_1,\dots,\beta_k\ge0$, $\rho_1,\dots,\rho_{k-1}\ge0$ and $\gamma>0$. It determines, for $1\le\nu\le k$,
\[
B_\nu=2^{\lfloor\beta_\nu\log M\rfloor},\qquad r_\nu=2^{\lfloor\rho_\nu\log M\rfloor}\ \ (\nu<k),\qquad \Pi_\nu=\prod_{\nu'<\nu}B_{\nu'},\qquad \beta_{<\nu}=\sum_{\nu'<\nu}\beta_{\nu'},
\]
\[
\bar\rho_\nu=\max\{\rho_\nu,\ \beta_{\nu+1}-\beta_\nu/64\}\ \ (\nu<k),\qquad \bar\rho_{<\nu}=\sum_{\nu'<\nu}\bar\rho_{\nu'},\qquad \gamma_\nu=\gamma+\bar\rho_{<\nu}.
\]
We use three conditions on a schedule:
\begin{itemize}[nosep]
\item[(A)] $\beta_1\le1$, and $\beta_{\nu+1}\le\beta_\nu$ and $\rho_\nu\le1$ for $\nu<k$;
\item[(R)] $km\Pi_k\le M/2$;
\item[(T)] $\gamma_\nu\le\min\{\alpha-\beta_{<\nu+1},\ \beta_\nu/128,\ 7\beta_\nu/128-\rho_\nu/2,\ \rho_\nu/2\}$ for $\nu<k$, and $\gamma_k\le\min\{\alpha-\beta_{<k},\ \beta_k\}$.
\end{itemize}
\end{definition}

The structural statements below need at most (A). Condition (R) keeps every history populated (\cref{lem:layer}(v)). The exponent $\bar\rho_\nu$ bounds the growth of the number of cells from round $\nu$ to round $\nu+1$ (\cref{lem:forest-count}), and (T) makes every cost at round $\nu$ smaller than the number of cells by a factor $M^{\gamma_\nu}$ (\cref{lem:costs}); since $\gamma_\nu-\bar\rho_{<\nu}=\gamma$, each round then leaves $M^{2-\gamma}$.

\begin{lemma}[Floors]\label{lem:bd-floors}\leanref{lem:bd-floors}
\begin{enumerate}[label=(\alph*),nosep]
\item $M^{\beta_\nu}/2<B_\nu\le M^{\beta_\nu}$, and $M^{\rho_\nu}/2<r_\nu\le M^{\rho_\nu}$ for $\nu<k$.
\item Under (A), $B_{\nu+1}$ divides $B_\nu$, $B_1\le M$ and $r_\nu\le M$.
\item $\Pi_{\nu+1}=\Pi_\nu B_\nu$; $\Pi_\nu$ is nondecreasing in $\nu$, and $\Pi_\nu\le M^{\beta_{<\nu}}$.
\item $B_{\nu+1}B_\nu^{-1/64}<2^{1/64}M^{\bar\rho_\nu}$ for $\nu<k$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) holds because $x-1<\lfloor x\rfloor\le x$ and $2^{x\log M}=M^x$. For (b), (A) gives $\lfloor\beta_{\nu+1}\log M\rfloor\le\lfloor\beta_\nu\log M\rfloor$, and a power of two divides every larger power of two; also $\lfloor\beta_1\log M\rfloor\le\log M$, and likewise for $r_\nu$. Part (c) follows from the definition, from $B_{\nu'}\ge1$ and from (a). For (d), the exponent of $2$ in $B_{\nu+1}B_\nu^{-1/64}$ is less than $\beta_{\nu+1}\log M-(\beta_\nu\log M-1)/64$, and $\beta_{\nu+1}-\beta_\nu/64\le\bar\rho_\nu$.
\end{proof}

The objects that a round transforms are the following. Each row has a history, which records its places in the row groups of the earlier rounds, and a multiplier, which collects the factors of those rounds; the columns are grouped in buckets, and the tables of a bucket give, for each remaining address index $q$, what each of its columns contributes at each address.

\begin{definition}[States]\label{def:arith-node}\leanref{def:arith-node}
Let $\nu\in[k]$ and $w\ge1$. A \emph{state} $\mathfrak S$ at round $\nu$ of width $w$ consists of \emph{address maps} $a_1,\dots,a_k\colon[M]\to[m]$ and of:
\begin{itemize}[nosep]
\item[(S1)] a finite set $\mathcal H$ of \emph{histories};
\item[(S2)] for each $\eta\in\mathcal H$, a set $R_\eta\subseteq[M]$ of \emph{rows}, the sets $R_\eta$ pairwise disjoint;
\item[(S3)] for each $\eta\in\mathcal H$, a finite set $\mathcal B_\eta$ of \emph{buckets}, these sets pairwise disjoint; we write $\mathcal B$ for their union and $\eta(b)$ for the history of a bucket $b$;
\item[(S4)] a \emph{multiplier} $\zeta_{i,b}\in\Z$ for each $b\in\mathcal B$ and $i\in R_{\eta(b)}$;
\item[(S5)] a \emph{table} $\mathbf t^q_{b,y}\in\Z^{[m]}$ for each $q\in[\nu,k]$, $b\in\mathcal B$ and \emph{column} $y\in[w]$.
\end{itemize}
The \emph{cells} of $\mathfrak S$ are the triples $(i,b,y)$ with $b\in\mathcal B$, $i\in R_{\eta(b)}$ and $y\in[w]$, and $|\mathfrak S|=w\sum_{\eta}|R_\eta||\mathcal B_\eta|$ is their number. The \emph{value} of a cell, for the address maps $a_1,\dots,a_k$ of $\mathfrak S$, is
\begin{equation}\label{eq:bd-value}
\val_{\mathfrak S}(i,b,y)=\zeta_{i,b}\prod_{q=\nu}^{k}t^q_{b,y}\bigl(a_q(i)\bigr).
\end{equation}
The \emph{shape} of $\mathfrak S$ is $(\nu,w,\mathcal H,(R_\eta)_\eta,(\mathcal B_\eta)_\eta)$, and the multipliers and table entries are its \emph{entries}. The state is \emph{reduced} if every history has a row and a bucket, and a \emph{bit state} if all its entries lie in $\{0,1\}$. It is \emph{column-labelled} by arrays $\mathbf X^\nu,\dots,\mathbf X^k\in\Z^{m\times M}$ if some map $J\colon\mathcal B\times[w]\to[M]$ satisfies $t^q_{b,y}(a)=X^q_{a,J(b,y)}$ for all $q,b,y,a$, and \emph{monomial} if moreover every multiplier $\zeta_{i,b}$ is a product of one entry of each of $\mathbf X^1,\dots,\mathbf X^{\nu-1}$. For a schedule, $\mathfrak S$ satisfies $\Pop_\nu$ if $|R_\eta|\,\Pi_\nu\ge M-\sum_{\nu'<\nu}m\Pi_{\nu'+1}$ for every $\eta\in\mathcal H$.
\end{definition}

Deleting the histories without cells changes no cell and no value; what remains is the \emph{reduction} of the state. A column may occur in several places of a bucket, with its own copy of the tables at each place, and nothing is assumed about the entries. The \emph{root} of arrays $\mathbf X^1,\dots,\mathbf X^k\in\Z^{m\times M}$ and address maps $a_1,\dots,a_k$ is the state $\mathfrak S_X$ with these maps, at round~$1$ of width $M$ with one history whose rows are all of $[M]$, one bucket, multiplier~$1$ and tables $t^q_{1,j}(a)=X^q_{a,j}$; its value at $(i,1,j)$ is the product \eqref{eq:bd-products}. A round at $\nu$ needs width $B_\nu$, so we first cut the buckets.

\begin{lemma}[Rebucketing]\label{lem:rebucket}\leanref{lem:rebucket}
Let $\mathfrak S$ be a state at round $\nu$ of width $w$, and let $1\le B\le w$. Let $\mathfrak S^{(B)}$ have the histories and rows of $\mathfrak S$; buckets $(b,z)$ for $b\in\mathcal B$ and $z\in[\lceil w/B\rceil]$, with $\eta(b,z)=\eta(b)$; multipliers $\zeta_{i,(b,z)}=\zeta_{i,b}$; and tables $\mathbf t^q_{(b,z),y}=\mathbf t^q_{b,\bar y}$, where $\bar y=(z-1)B+y$ if this is at most $w$ and $\bar y=(z-1)B+1$ otherwise. Then $\mathfrak S^{(B)}$ is a state of width $B$ with $\val_{\mathfrak S^{(B)}}(i,(b,z),y)=\val_{\mathfrak S}(i,b,\bar y)$. Its cells with $(z-1)B+y\le w$ correspond bijectively to the cells of $\mathfrak S$ (the others are \emph{padding cells}), $|\mathfrak S^{(B)}|=\lceil w/B\rceil (B/w)\,|\mathfrak S|\le2|\mathfrak S|$, and each of the properties reduced, bit, column-labelled, monomial and $\Pop_\nu$ passes from $\mathfrak S$ to $\mathfrak S^{(B)}$. The root $\mathfrak S_X$ satisfies $\Pop_1$, is column-labelled and monomial, and is a bit state if the arrays are. Under (A), $|\mathfrak S_X^{(B_1)}|\le2M^2$, and $|\mathfrak S_X^{(B_1)}|=M^2$ if $M$ is a power of two.
\end{lemma}

\begin{proof}
Column $y$ of the bucket $(b,z)$ has the tables of column $\bar y$ of $b$, and the multiplier is copied, so $\val_{\mathfrak S^{(B)}}(i,(b,z),y)=\zeta_{i,b}\prod_qt^q_{b,\bar y}(a_q(i))=\val_{\mathfrak S}(i,b,\bar y)$. On the cells with $(z-1)B+y\le w$, the map $(i,(b,z),y)\mapsto(i,b,(z-1)B+y)$ is a bijection onto the cells of $\mathfrak S$. Each bucket of width $w$ becomes $\lceil w/B\rceil B\le w+B-1$ columns. Histories and rows are unchanged, and every entry of $\mathfrak S^{(B)}$ is an entry of $\mathfrak S$ (padding repeats entries; column labels become $J(b,\bar y)$), so the properties pass. For the root, $\Pop_1$ reads $M\ge M$, the labels are $J(1,j)=j$, and the multiplier $1$ is the empty product. Under (A), $B_1\le M$ (\cref{lem:bd-floors}(b)); if $M$ is a power of two, $B_1$ divides $M$ and there are no padding cells.
\end{proof}

\subsection{One round: the matching identity}\label{sec:bd-identity}

A round at $\nu<k$ consumes the address $a_\nu$. It groups rows that read the same address, so that the table of round $\nu$ becomes a factor that depends only on the column, and it stores one private sum for each matching of a grid.

\begin{definition}[Row groups and grids]\label{def:row-groups}\leanref{def:row-groups}
Let $\nu<k$ and let $\mathfrak S$ be a state at round $\nu$ of width $B_\nu$. In each history $\eta$, split $R_\eta$ into classes by the address $a_\nu(i)$, list each class in increasing order, and cut it into consecutive \emph{row groups} of $B_\nu$ rows; fewer than $B_\nu$ \emph{leftover} rows remain in each class. Let $\Gamma_\eta$ be the set of row groups of $\eta$. A row group $R$ has rows $i_{R,1}<\dots<i_{R,B_\nu}$, which all read the same address $a_R$ at round $\nu$; row $i_{R,x}$ is at \emph{place} $x$ of $R$, and for a row $i$ in a row group we write $R(i)$ for its row group and $x(i)$ for its place. A \emph{grid} is a pair $(R,b)$ of a row group and a bucket of the same history, that is, $R\in\Gamma_{\eta(b)}$; $\mathcal G$ is the set of grids. The cell $(x,y)\in[B_\nu]^2$ of the grid $(R,b)$ is the cell $(i_{R,x},b,y)$ of $\mathfrak S$. For a grid $(R,b)$ and $x,y\in[B_\nu]$, the \emph{column factor} and the \emph{remainder} are
\[
Z_{R,b,y}=t^\nu_{b,y}(a_R),\qquad P_{R,b,x,y}=\zeta_{i_{R,x},b}\prod_{q=\nu+1}^{k}t^q_{b,y}\bigl(a_q(i_{R,x})\bigr),
\]
and the \emph{private sum} of a set $\mathcal M\subseteq[B_\nu]^2$ is $\Sigma_{R,b,\mathcal M}=\sum_{(x,y)\in\mathcal M}P_{R,b,x,y}$. A \emph{matching} is a set of cells of $[B_\nu]^2$ in distinct rows and distinct columns.
\end{definition}

Since every row of $R$ reads $a_R$ at round $\nu$, \eqref{eq:bd-value} gives
\begin{equation}\label{eq:bd-grid}
\val_{\mathfrak S}(i_{R,x},b,y)=Z_{R,b,y}\,P_{R,b,x,y}.
\end{equation}
The column factor depends on the column $y$ only, not on the row; this is why rows are grouped by a shared address. The remainder has one address fewer.

\begin{lemma}[{Matching identity; adapted from~\cite[Sec.~2]{STD17}}]\label{lem:matching-identity}\leanref{lem:matching-identity}
Let $\mathfrak S$ be as in \cref{def:row-groups}. For every grid $(R,b)$, every matching $\mathcal M\subseteq[B_\nu]^2$ and every $(x,y)\in\mathcal M$,
\begin{equation}\label{eq:bd-matching}
\val_{\mathfrak S}(i_{R,x},b,y)=Z_{R,b,y}\,\Sigma_{R,b,\mathcal M}-\sum_{(x',y')\in\mathcal M\setminus\{(x,y)\}}Z_{R,b,y}\,P_{R,b,x',y'}.
\end{equation}
If $\mathfrak S$ is a bit state, then $0\le\Sigma_{R,b,\mathcal M}\le|\mathcal M|$. If $\mathfrak S$ is monomial, then $\Sigma_{R,b,\mathcal M}$ is a sum of $|\mathcal M|$ products of $k-1$ entries of the arrays.
\end{lemma}

\begin{proof}
Move the terms $(x',y')\ne(x,y)$ of $\Sigma_{R,b,\mathcal M}=\sum_{(x',y')\in\mathcal M}P_{R,b,x',y'}$ to the other side, multiply by $Z_{R,b,y}$, and use \eqref{eq:bd-grid}. For a bit state every remainder is $0$ or $1$. For a monomial state, $\zeta_{i,b}$ is a product of $\nu-1$ entries and the tables of rounds $\nu+1,\dots,k$ add $k-\nu$ more.
\end{proof}

The first term of \eqref{eq:bd-matching} is a table entry times one stored number, and one private sum serves all the cells of $\mathcal M$. We call the other terms \emph{cross terms}. The cross term $Z_{R,b,y}P_{R,b,x',y'}$ that the cell $(x,y)$ receives from $(x',y')$ \emph{belongs to} the cell $(x',y)$ of the grid. Since the cells of $\mathcal M$ lie in distinct rows and distinct columns, $(x',y)$ is not a cell of $\mathcal M$, and the cross term has the shape of a value with one address fewer: the column factor of column $y$ times the remainder of $(x',y')$. The rest of the round arranges that these cells $(x',y)$ lie in no matching, so that their values can be stored directly, and that the cross terms form a new state. The identity \eqref{eq:bd-matching} adapts the delivery step of coded caching~\cite{STD17}; \cref{rem:one-round} gives the comparison.

\subsection{Matchings whose cross pairs are exceptional}\label{sec:bd-partition}

We name the rows and the columns of a grid by binary words and choose the matchings by Hamming distance. The construction adapts the coding construction of Ruzsa--Szemer\'edi graphs by Alon, Moitra and Sudakov~\cite[Sec.~2.2]{AMS12} to a bipartite grid of binary words. For $B=2^{s_B}$ we identify $[B]$ with $\{0,1\}^{s_B}$ by mapping $x$ to the binary word of $x-1$; $|u|$ is the Hamming weight of a word $u$ and $\oplus$ is bitwise XOR.

\begin{definition}[The partition $\mathcal P(B,r)$]\label{def:partition}\leanref{def:partition}
Let $B=2^{s_B}$ and $r\ge1$ be integers. The partition $\mathcal P(B,r)=(\mathcal E,\mathfrak M)$ of $[B]^2$ is built as follows.
\begin{itemize}[nosep]
\item The \emph{exceptional} cells are $\mathcal E=\{(x,y)\in[B]^2:\ |x\oplus y|\notin[7s_B/16,\,9s_B/16]\}$.
\item Two non-exceptional cells $(x,y)$ and $(x',y')$ are in the same \emph{class} if $x\oplus y=x'\oplus y'$ and $x$ and $x'$ agree outside the support of $x\oplus y$. The \emph{orientation} of $(x,y)$ is the restriction of $x$ to the support of $x\oplus y$, a word of length $|x\oplus y|$.
\item For each $q\le s_B$, colour the words of $\{0,1\}^q$ greedily in a fixed public order: each word gets the least colour that no earlier word at distance less than $q/4$ has. A non-exceptional cell gets the colour of its orientation.
\item List the cells of each colour in each class in a fixed public order and cut them into consecutive \emph{matchings} of at most $r$ cells. $\mathfrak M$ is the set of these matchings, and $\mathcal M(x,y)$ is the matching that contains the non-exceptional cell $(x,y)$.
\end{itemize}
A \emph{cross pair} is a cell $(x',y)$ such that some matching in $\mathfrak M$ contains two distinct cells $(x,y)$ and $(x',y')$; $\mathcal E^+$ is the set of cross pairs.
\end{definition}

The counts use Hoeffding's inequality~\cite{Hoe63}: for a uniform word $u\in\{0,1\}^{s_B}$ and $\varepsilon\ge0$, the weight $|u|$ is binomial with parameters $s_B$ and $1/2$, so $\Pr[|u|\le s_B/2-\varepsilon s_B]=\Pr[|u|\ge s_B/2+\varepsilon s_B]\le e^{-2\varepsilon^2s_B}$.

\begin{lemma}[{Matchings; adapted from~\cite[Sec.~2.2]{AMS12}}]\label{lem:matching-partition}\leanref{lem:matching-partition}
The partition $\mathcal P(B,r)=(\mathcal E,\mathfrak M)$ has the following properties.
\begin{itemize}[nosep]
\item[(P1)] $[B]^2$ is the disjoint union of $\mathcal E$ and the matchings in $\mathfrak M$. The cells of a class, and hence of a matching, lie in distinct rows and distinct columns, and every matching has at most $r$ cells.
\item[(P2)] If $(x,y)\ne(x',y')$ lie in one matching in $\mathfrak M$, then $|x'\oplus y|=|x\oplus y'|\le\tfrac34|x\oplus y|\le\tfrac{27}{64}s_B$, and $(x',y)$ and $(x,y')$ are exceptional.
\item[(P3)] $|\mathcal E|\le2B^{2-1/128}$, $|\mathfrak M|\le B^{2-7/128}+B^2/r$, and $\sum_{\mathcal M\in\mathfrak M}|\mathcal M|(|\mathcal M|-1)\le(r-1)B^2$.
\item[(P4)] $\mathcal P(B,r)$ is computable in time polynomial in $B$.
\item[(P5)] $\mathcal E^+\subseteq\mathcal E$, every $(x',y)\in\mathcal E^+$ has $|x'\oplus y|\le\tfrac{27}{64}s_B$, and $|\mathcal E^+|\le B^{2-1/64}$.
\end{itemize}
\end{lemma}

\begin{proof}
(P1) Classes partition the non-exceptional cells, colours partition each class, and the cut partitions each colour. In a class the word $x\oplus y$ is fixed, so the row $x$ determines the column $y$, and conversely.

(P2) Let $u=x\oplus y=x'\oplus y'$ and $q=|u|$. Outside the support of $u$ we have $x'=x=y$, and on it $y=x\oplus1$. So $x'\oplus y$ vanishes outside the support and equals $x'\oplus x\oplus1$ on it, and $|x'\oplus y|=q-|x\oplus x'|$; by symmetry $|x\oplus y'|=q-|x\oplus x'|$. The two cells have distinct orientations (as $x\ne x'$ by (P1)) of the same colour, so $|x\oplus x'|\ge q/4$: otherwise the later of the two orientations would have avoided the colour of the earlier one. Hence $|x'\oplus y|\le3q/4\le27s_B/64$, as $q\le9s_B/16$. If $s_B\ge1$, then $27s_B/64<7s_B/16$, so $(x',y)$ and $(x,y')$ are exceptional; if $s_B=0$, there is a single cell.

(P3) A cell is determined by $x$ and $u=x\oplus y$, so
\begin{align*}
|\mathcal E|=B\cdot\#\{u:|u|\notin[7s_B/16,9s_B/16]\}&\le2B^2e^{-s_B/128}&&\text{(Hoeffding, $\varepsilon=1/16$)}\\
&\le2B^{2-1/128}&&\text{($e^{-1}<1/2$)}.
\end{align*}
A class with $|u|=q\ge1$ uses at most $\sum_{j<q/4}\binom qj$ colours, since the earlier words at distance less than $q/4$ from a word are fewer than this sum, which counts the word itself (one colour suffices if $q=0$); and $\sum_{j<q/4}\binom qj\le\sum_j\binom qj3^{q/4-j}=3^{q/4}(4/3)^q\le2^{7q/8}$, because $(3(4/3)^4)^2\le2^7$. There are $\binom{s_B}q2^{s_B-q}$ classes with $|u|=q$, so the number of pairs of a class and a colour is at most
\begin{align*}
\sum_{7s_B/16\le q\le9s_B/16}\binom{s_B}q2^{s_B-q}\,2^{7q/8}&\le2^{s_B}\,2^{-7s_B/128}\sum_q\binom{s_B}q&&\text{($2^{-q/8}\le2^{-7s_B/128}$ for $q\ge7s_B/16$)}\\
&=B^{2-7/128}.
\end{align*}
Each colour of each class gives at most one matching with fewer than $r$ cells, which gives the bound on $|\mathfrak M|$. Finally, $\sum_{\mathcal M}|\mathcal M|(|\mathcal M|-1)\le(r-1)\sum_{\mathcal M}|\mathcal M|\le(r-1)B^2$.

(P4) Enumerate the $B^2$ cells, colour $\{0,1\}^q$ once for each $q\le s_B$ in $O(q4^q)$ steps, and sort.

(P5) The first two claims are (P2). If $s_B=0$, there are no cross pairs. Otherwise Hoeffding's inequality with $\varepsilon=5/64$ gives $|\mathcal E^+|\le B\cdot\#\{u:|u|\le27s_B/64\}\le B^2e^{-25s_B/2048}$, and $e^{-25/2048}\le2^{-1/64}$ since $\ln2<25/32$.
\end{proof}

In graph terms, take the rows and the columns of the grid as vertices and the non-exceptional cells as edges. A matching of a graph is \emph{induced} if no other edge joins two of its vertices, and a graph whose edges split into pairwise disjoint induced matchings, in the interesting cases large ones, is called a \emph{Ruzsa--Szemer\'edi graph}, after the construction of~\cite{RS78} (see~\cite[Sec.~1.1]{AMS12}). By (P2), the edges joining the vertices of a matching $\mathcal M\in\mathfrak M$ other than its own cells are cross pairs, which are exceptional; so every matching in $\mathfrak M$ is induced, and the graph of non-exceptional cells is a Ruzsa--Szemer\'edi graph.

Fix a cross pair $(x',y)$. The cross terms that belong to it, over all the matchings of one grid, are $Z_{R,b,y}P_{R,b,x',y'}$ for the columns $y'$ of a list; they share the row $x'$ and the factor $Z_{R,b,y}$. For $(x',y)\in\mathcal E$, the \emph{list} $L(x',y)$ is the set of columns $y'\in[B]$ such that $(x',y')$ lies in a matching in $\mathfrak M$ that contains a cell in column $y$, in increasing order. For a length $B'\ge1$ we cut $L(x',y)$ into $\lceil|L(x',y)|/B'\rceil$ consecutive \emph{segments} of $B'$ entries, padding the last segment by repeating its first entry (so that every segment lists columns of the grid); $L(x',y)_{z,y''}$ is the entry at place $y''\in[B']$ of segment $z$, and the places after the end of the list are \emph{padding places}.

\begin{lemma}[Lists]\label{lem:cross-lists}\leanref{lem:cross-lists}
The map $\bigl((x,y),(x',y')\bigr)\mapsto(x',y,y')$ is a bijection from the ordered pairs of distinct cells of a common matching in $\mathfrak M$ onto the triples $(x',y,y')$ with $(x',y)\in\mathcal E$ and $y'\in L(x',y)$. Hence $\sum_{(x,y)\in\mathcal E}|L(x,y)|=\sum_{\mathcal M\in\mathfrak M}|\mathcal M|(|\mathcal M|-1)\le(r-1)B^2$, and $\mathcal E^+$ is the set of exceptional cells with nonempty lists.
\end{lemma}

\begin{proof}
The map is well defined: $(x',y)$ is a cross pair, hence exceptional by (P2), and $y'\in L(x',y)$ by definition. It is injective: $(x',y')$ lies in the matching $\mathcal M(x',y')$, and $(x,y)$ is the only cell of $\mathcal M(x',y')$ in column $y$ by (P1). It is onto: for $(x',y)\in\mathcal E$ and $y'\in L(x',y)$, the matching $\mathcal M(x',y')$ contains a cell $(x,y)$, and $(x,y)\ne(x',y')$, since otherwise $(x',y)=(x',y')$ would be non-exceptional. The count follows with (P3), and the last claim is the definition of a cross pair.
\end{proof}

\subsection{The two children}\label{sec:bd-children}

For the rest of the round, fix a reduced state $\mathfrak S$ at round $\nu<k$ of width $B_\nu$, the partition $\mathcal P_\nu=\mathcal P(B_\nu,r_\nu)=(\mathcal E_\nu,\mathfrak M_\nu)$, applied alike to every grid, its cross pairs $\mathcal E^+_\nu$, and its lists $L_\nu$, cut into segments of length $B_{\nu+1}$. The cross terms of all the matchings form a state at round $\nu+1$, the subtraction child (\cref{lem:cross-descent}). Separately, \cref{sec:delegation} needs the products of the private sums with integer weights at the next level, and a round writes these as values of further states at round $\nu+1$, the weighted children (\cref{lem:weighted-descent}).

\begin{lemma}[Subtraction child]\label{lem:cross-descent}\leanref{lem:cross-descent}
Let $\mathfrak S^\times$ be the reduction of the following state at round $\nu+1$ of width $B_{\nu+1}$:
\begin{itemize}[nosep]
\item histories $\eta\cdot x$ for $\eta\in\mathcal H$ and $x\in[B_\nu]$, with rows $R_{\eta\cdot x}=\{i_{R,x}:R\in\Gamma_\eta\}$;
\item buckets $(b,x,y,z)$ of $\eta(b)\cdot x$, for $b\in\mathcal B$, $(x,y)\in\mathcal E_\nu$ and $z\in[\lceil|L_\nu(x,y)|/B_{\nu+1}\rceil]$;
\item multipliers $\zeta^\times_{i,(b,x,y,z)}=\zeta_{i,b}\,t^\nu_{b,y}(a_\nu(i))$;
\item tables $\mathbf t^{\times,q}_{(b,x,y,z),y''}=\mathbf t^q_{b,y'}$ with $y'=L_\nu(x,y)_{z,y''}$, for $q\in[\nu+1,k]$ and $y''\in[B_{\nu+1}]$.
\end{itemize}
Then the following hold.
\begin{enumerate}[label=(\alph*),nosep]
\item $\mathfrak S^\times$ is a reduced state at round $\nu+1$. If $\mathfrak S$ is a bit state, column-labelled or monomial, so is $\mathfrak S^\times$, and if $\mathfrak S$ satisfies $\Pop_\nu$, then $\mathfrak S^\times$ satisfies $\Pop_{\nu+1}$.
\item For a grid $(R,b)$ and distinct cells $(x,y)$ and $(x',y')$ of one matching in $\mathfrak M_\nu$, let
\[
\Phi\bigl(R,b,(x,y),(x',y')\bigr)=\bigl(i_{R,x'},\,(b,x',y,z),\,y''\bigr),
\]
where $(z,y'')$ is the place of $y'$ in $L_\nu(x',y)$. Then $\Phi$ is a bijection onto the cells of $\mathfrak S^\times$ that are not at padding places, and
\begin{equation}\label{eq:bd-cross}
Z_{R,b,y}\,P_{R,b,x',y'}=\val_{\mathfrak S^\times}\bigl(\Phi(R,b,(x,y),(x',y'))\bigr).
\end{equation}
\item $|\mathfrak S^\times|=|\mathcal G|\,B_{\nu+1}\sum_{(x,y)\in\mathcal E_\nu}\lceil|L_\nu(x,y)|/B_{\nu+1}\rceil\le|\mathcal G|\bigl((r_\nu-1)B_\nu^2+(B_{\nu+1}-1)|\mathcal E^+_\nu|\bigr)\le\bigl(r_\nu-1+B_{\nu+1}B_\nu^{-1/64}\bigr)|\mathfrak S|$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first check (a). The histories $\eta\cdot x$ are distinct. Their row sets are disjoint, since distinct places of a row group hold distinct rows, distinct row groups are disjoint, and distinct histories of $\mathfrak S$ have disjoint rows. The bucket names are distinct. The multiplier of $(b,x,y,z)$ is defined for every row of $\eta(b)\cdot x$, a subset of $R_{\eta(b)}$, and does not depend on the column $y''$. The tables depend only on $(b,x,y,z,y'')$, since $L_\nu$ depends only on the partition; so all rows of $\eta\cdot x$, whichever row group they come from, share them. Bit, column-labelled (with labels $J(b,y')$) and monomial states give states of the same kind, because $\zeta^\times$ is $\zeta$ times one table entry and the tables are copied. For $\Pop$, each class of $R_\eta$ by $a_\nu$ leaves fewer than $B_\nu$ rows and there are at most $m$ classes, so $|R_{\eta\cdot x}|=|\Gamma_\eta|\ge|R_\eta|/B_\nu-m$, and
\begin{align*}
|R_{\eta\cdot x}|\,\Pi_{\nu+1}&\ge|R_\eta|\,\Pi_\nu-m\Pi_{\nu+1}&&\text{($\Pi_{\nu+1}=\Pi_\nu B_\nu$, \cref{lem:bd-floors}(c))}\\
&\ge M-\textstyle\sum_{\nu'<\nu+1}m\Pi_{\nu'+1}&&\text{($\Pop_\nu$)}.
\end{align*}
Reduction deletes histories without cells and keeps all of this.

For (b), $(x',y)$ is exceptional by (P2), and $y'\in L_\nu(x',y)$ is at a place $(z,y'')$ that is not a padding place; so $(b,x',y,z)$ is a bucket of $\eta(b)\cdot x'$, whose rows include $i_{R,x'}$. Since $a_\nu(i_{R,x'})=a_R$ and $L_\nu(x',y)_{z,y''}=y'$,
\[
\val_{\mathfrak S^\times}\bigl(\Phi(R,b,(x,y),(x',y'))\bigr)=\zeta_{i_{R,x'},b}\,t^\nu_{b,y}(a_R)\prod_{q>\nu}t^q_{b,y'}\bigl(a_q(i_{R,x'})\bigr)=Z_{R,b,y}\,P_{R,b,x',y'}.
\]
The map $\Phi$ is injective: the row gives $(R,x')$, the bucket gives $(b,y,z)$, the place gives $y'$, and \cref{lem:cross-lists} gives $(x,y)$. It is onto the cells not at padding places: such a cell $(i_{R,x'},(b,x',y,z),y'')$ gives $y'=L_\nu(x',y)_{z,y''}\in L_\nu(x',y)$, hence a cell $(x,y)\ne(x',y')$ of $\mathcal M(x',y')$ (\cref{lem:cross-lists}).

For (c), the history $\eta\cdot x$ has $|\Gamma_\eta|$ rows, and each of its buckets has $B_{\nu+1}$ columns; summing over $\eta$ and $x$ gives the equality. The first inequality follows from $B'\lceil|L|/B'\rceil\le|L|+(B'-1)\mathbf 1[L\ne\emptyset]$, from $\sum_{\mathcal E_\nu}|L_\nu|\le(r_\nu-1)B_\nu^2$, and from the fact that the nonempty lists number $|\mathcal E^+_\nu|$ (\cref{lem:cross-lists}). For the second, $|\mathfrak S|=B_\nu\sum_\eta|R_\eta||\mathcal B_\eta|\ge B_\nu^2\sum_\eta|\Gamma_\eta||\mathcal B_\eta|=B_\nu^2|\mathcal G|$, and $|\mathcal E^+_\nu|\le B_\nu^{2-1/64}$ by (P5).
\end{proof}

In the weighted children, the row multipliers are multiplied by the bits of a weight $\varphi_{R,b}$ of the grid and the first remaining table by the bits of a weight $\psi_{\mathcal M}$ of the matching, so that the sum over a matching gives back $\varphi_{R,b}\psi_{\mathcal M}\Sigma_{R,b,\mathcal M}$. Bits keep the children bit states, which the next level needs (\cref{cor:descents}).

\begin{lemma}[Weighted children]\label{lem:weighted-descent}\leanref{lem:weighted-descent}
Assume that $B_{\nu+1}$ divides $B_\nu$, and that $\mathfrak S$ is a bit state. Let $n_{\mathsf{wt}}\ge1$, and let $\varphi_{R,b}\in[0,2^{n_{\mathsf{wt}}})$ for $(R,b)\in\mathcal G$ and $\psi_{\mathcal M}\in[0,2^{n_{\mathsf{wt}}})$ for $\mathcal M\in\mathfrak M_\nu$ be integers. Put $\psi_{(x,y)}=\psi_{\mathcal M(x,y)}$ for $(x,y)\notin\mathcal E_\nu$, $\psi_{(x,y)}=0$ for $(x,y)\in\mathcal E_\nu$, and $y(z,y'')=(z-1)B_{\nu+1}+y''$. Write $\bit_{\tilde s}(\varphi)$ for bit $\tilde s$ of the binary expansion of $\varphi$, bit $0$ being the least significant. For $\tilde s_1,\tilde s_2\in[0,n_{\mathsf{wt}})$, let $\mathfrak S^{\tilde s_1\tilde s_2}$ be the reduction of the following state at round $\nu+1$ of width $B_{\nu+1}$:
\begin{itemize}[nosep]
\item histories $\eta\cdot x$ with the rows $R_{\eta\cdot x}$ of \cref{lem:cross-descent};
\item buckets $(b,x,z)$ of $\eta(b)\cdot x$, for $b\in\mathcal B$, $x\in[B_\nu]$ and $z\in[B_\nu/B_{\nu+1}]$;
\item multipliers $\zeta_{i,b}\cdot\bit_{\tilde s_1}(\varphi_{R(i),b})$;
\item tables $\mathbf t^{\nu+1}_{b,y(z,y'')}\cdot\bit_{\tilde s_2}(\psi_{(x,y(z,y''))})$ for $q=\nu+1$, and $\mathbf t^q_{b,y(z,y'')}$ for $q\in[\nu+2,k]$, at column $y''$ of $(b,x,z)$.
\end{itemize}
Then every $\mathfrak S^{\tilde s_1\tilde s_2}$ is a reduced bit state, and it satisfies $\Pop_{\nu+1}$ if $\mathfrak S$ satisfies $\Pop_\nu$. All $n_{\mathsf{wt}}^2$ of them have the same shape, which depends neither on the weights nor on the entries, and each has $|\mathcal G|B_\nu^2\le|\mathfrak S|$ cells. For every grid $(R,b)$ and every matching $\mathcal M\in\mathfrak M_\nu$, as integers,
\begin{equation}\label{eq:bd-weighted}
\sum_{\tilde s_1,\tilde s_2=0}^{n_{\mathsf{wt}}-1}2^{\tilde s_1+\tilde s_2}\sum_{(x,y)\in\mathcal M}\val_{\mathfrak S^{\tilde s_1\tilde s_2}}\bigl(i_{R,x},(b,x,z),y''\bigr)=\varphi_{R,b}\,\psi_{\mathcal M}\,\Sigma_{R,b,\mathcal M},\qquad\text{where }y=y(z,y'').
\end{equation}
\end{lemma}

\begin{proof}
Since $B_{\nu+1}$ divides $B_\nu$, the map $(z,y'')\mapsto y(z,y'')$ is a bijection from $[B_\nu/B_{\nu+1}]\times[B_{\nu+1}]$ onto $[B_\nu]$. We check the axioms. The multiplier depends only on $i$ and $b$, since $R(i)$ is determined by $i$. The table at column $y''$ of $(b,x,z)$ depends only on $(b,x,z,y'')$, since $\psi_{(x,y)}$ is determined by the cell $(x,y)$. The table for $q=\nu+1$ exists because $\nu<k$, and all entries are bits. The rows are those of \cref{lem:cross-descent}, so $\Pop_{\nu+1}$ follows as there. Histories, rows and buckets are defined without the weights and the entries. The history $\eta\cdot x$ has $|\Gamma_\eta|$ rows and $|\mathcal B_\eta|B_\nu/B_{\nu+1}$ buckets of width $B_{\nu+1}$, so summing over $\eta$ and $x$ gives $B_\nu^2|\mathcal G|\le|\mathfrak S|$ cells. Finally, let $(x,y)\in\mathcal M$, $i=i_{R,x}$ and $y=y(z,y'')$. The value of $\mathfrak S^{\tilde s_1\tilde s_2}$ at $(i,(b,x,z),y'')$ is
\[
\zeta_{i,b}\,\bit_{\tilde s_1}(\varphi_{R,b})\,t^{\nu+1}_{b,y}(a_{\nu+1}(i))\,\bit_{\tilde s_2}(\psi_{\mathcal M})\prod_{q\ge\nu+2}t^q_{b,y}(a_q(i))=\bit_{\tilde s_1}(\varphi_{R,b})\,\bit_{\tilde s_2}(\psi_{\mathcal M})\,P_{R,b,x,y}.
\]
Summing over $(x,y)\in\mathcal M$ gives $\bit_{\tilde s_1}(\varphi_{R,b})\bit_{\tilde s_2}(\psi_{\mathcal M})\Sigma_{R,b,\mathcal M}$, and \eqref{eq:bd-weighted} follows from
\[
\sum_{\tilde s_1,\tilde s_2}2^{\tilde s_1+\tilde s_2}\bit_{\tilde s_1}(\varphi_{R,b})\,\bit_{\tilde s_2}(\psi_{\mathcal M})=\varphi_{R,b}\,\psi_{\mathcal M}.
\]
\end{proof}

\subsection{One round}\label{sec:bd-round}

The following theorem collects one round. Part~(0) is the last round; parts (i)--(iv) say how each cell at a round $\nu<k$ is written; parts (v) and~(vi) give the counts and the public shape.

\begin{theorem}[{Bilinear decomposition, one round; its matching identity adapted from~\cite[Sec.~2]{STD17}}]\label{lem:layer}\leanref{lem:layer}
Let $\mathfrak S$ be a reduced state at round $\nu$.
\begin{itemize}[nosep]
\item[(0)] \emph{Last round.} If $\nu=k$, then $\val_{\mathfrak S}(i,b,y)=t^k_{b,y}(a_k(i))\cdot\zeta_{i,b}$ at every width $w$; the stored numbers are the $|\mathfrak S|/w$ multipliers.
\end{itemize}
In (i)--(iv), (v)(a) and (v)(c), let $\nu<k$ and let $\mathfrak S$ have width $B_\nu$.
\begin{itemize}[nosep]
\item[(i)] \emph{Direct cells.} The cells whose row is leftover, and the exceptional cells $(x,y)\in\mathcal E_\nu$ of the grids, have their values stored directly, against the constant $1$.
\item[(ii)] \emph{Matching cells.} Every other cell is a cell $(x,y)$ of a grid $(R,b)$ with $(x,y)$ in a matching $\mathcal M\in\mathfrak M_\nu$, and satisfies \eqref{eq:bd-matching}. There are $|\mathcal G||\mathfrak M_\nu|$ private sums. If $\mathfrak S$ is a bit state, each of them lies in $[0,r_\nu]$, and $r_\nu\le M$ under (A); if $\mathfrak S$ is monomial, each is a sum of at most $r_\nu$ products of $k-1$ entries of the arrays.
\item[(iii)] \emph{Cross terms.} The cross terms in (ii) are, one for one, the values of the cells of $\mathfrak S^\times$ that are not at padding places (\cref{lem:cross-descent}), and $|\mathfrak S^\times|\le(r_\nu-1+B_{\nu+1}B_\nu^{-1/64})|\mathfrak S|$.
\item[(iv)] \emph{Weighted children.} If $B_{\nu+1}$ divides $B_\nu$ and $\mathfrak S$ is a bit state, then for all weights the weighted children of \cref{lem:weighted-descent} give the products $\varphi_{R,b}\psi_{\mathcal M}\Sigma_{R,b,\mathcal M}$ by \eqref{eq:bd-weighted}, and their shape does not depend on the weights.
\item[(v)] \emph{Counts.}
(a) The exceptional cells number $|\mathcal G||\mathcal E_\nu|\le2B_\nu^{-1/128}|\mathfrak S|$, the private sums number $|\mathcal G||\mathfrak M_\nu|\le(B_\nu^{-7/128}+1/r_\nu)|\mathfrak S|$, $|\mathcal G|\le|\mathfrak S|/B_\nu^2$, and the pairs of a row and a bucket number $|\mathfrak S|/B_\nu$.
(b) Let $\nu\le k$, let $\mathfrak S$ have width $B_\nu$ and satisfy $\Pop_\nu$, and assume (R). Then every history has $|R_\eta|\,\Pi_\nu\ge M/2$, and the table entries number $(k-\nu+1)m|\mathcal B|B_\nu\le(2(k-\nu+1)m\Pi_\nu/M)|\mathfrak S|$. If $\nu<k$, then every history has a row group and the leftover cells number at most $(2m\Pi_{\nu+1}/M)|\mathfrak S|$.
(c) Under the assumptions of (b) with $\nu<k$, the directly stored values and the private sums number at most $(2m\Pi_{\nu+1}/M+2B_\nu^{-1/128}+B_\nu^{-7/128}+1/r_\nu)|\mathfrak S|$ in all.
(d) If $\nu=k$, $\mathfrak S$ has width $B_k$ and $|\mathfrak S|>0$, then $|\mathfrak S|/B_k<2M^{-\beta_k}|\mathfrak S|$.
\item[(vi)] \emph{Public shape.} Assume (A). The row groups, the classes of cells in (i) and (ii), the shapes of $\mathfrak S^\times$ and of the weighted children, the map $\Phi$ and the index sets of \eqref{eq:bd-matching}, \eqref{eq:bd-cross} and \eqref{eq:bd-weighted} depend only on the shape of $\mathfrak S$, on $a_\nu$ and on $B_\nu$, $B_{\nu+1}$ and $r_\nu$, not on any entry or weight. Before reduction, the bucket names and table recipes of the children do not depend on the row groups (only their rows and multipliers do); reduction then deletes the children with no rows, which depends on the row groups and so only on the shape and $a_\nu$. All of this is computable in time polynomial in $|\mathfrak S|+M$.
\end{itemize}
\end{theorem}

\begin{proof}
Part (0) is \eqref{eq:bd-value} with the single table $q=k$. Part (i) is a definition: we put these values on the second list, opposite the constant $1$ on the first. For (ii), a cell that is neither leftover nor exceptional lies in exactly one matching by (P1); apply \cref{lem:matching-identity}, with $|\mathcal M|\le r_\nu$ and, under (A), $r_\nu\le M$ (\cref{lem:bd-floors}(b)). Parts (iii) and (iv) are \cref{lem:cross-descent}(b),(c) and \cref{lem:weighted-descent}.

(v)(a) Apply (P3) to the $B_\nu^2$ cells of each grid and use $|\mathfrak S|\ge B_\nu^2|\mathcal G|$ (proof of \cref{lem:cross-descent}(c)); every pair of a row and a bucket has $B_\nu$ cells.

(v)(b) Since $\Pi$ is nondecreasing, $\sum_{\nu'<\nu}m\Pi_{\nu'+1}\le(k-1)m\Pi_k\le(k-1)M/(2k)$ by (R), so $\Pop_\nu$ gives $|R_\eta|\Pi_\nu\ge M/2$. A history has $(k-\nu+1)m|\mathcal B_\eta|B_\nu$ table entries and $|R_\eta||\mathcal B_\eta|B_\nu$ cells, a ratio $(k-\nu+1)m/|R_\eta|\le2(k-\nu+1)m\Pi_\nu/M$; summing over the histories gives the bound (a reduced state has no history with buckets and no rows). For $\nu<k$, $|R_\eta|\ge M/(2\Pi_\nu)\ge mB_\nu$, because $m\Pi_{\nu+1}\le m\Pi_k\le M/2$; so one of the at most $m$ classes by $a_\nu$ has $B_\nu$ rows, and $\eta$ has a row group. A history has fewer than $mB_\nu$ leftover rows, a fraction less than $mB_\nu/|R_\eta|\le2m\Pi_{\nu+1}/M$ of its rows; since all rows of a history have the same buckets, this is also the fraction of its cells.

(v)(c) is the sum of (a) and (b), and (v)(d) is \cref{lem:bd-floors}(a).

(vi) Every construction above reads only the histories, rows and buckets, the values of $a_\nu$ on the rows and the partition $\mathcal P_\nu$ (the weighted children also the divisibility of $B_\nu$ by $B_{\nu+1}$, which (A) gives); the weights and the entries enter only the values. The partition costs time polynomial in $B_\nu$ by (P4), and $B_\nu\le|\mathfrak S|$ when $|\mathfrak S|>0$. A reduced state has at most $|\mathcal H|+\sum_\eta|R_\eta|+|\mathcal B|\le3|\mathfrak S|$ elements in its shape.
\end{proof}

\begin{remark}[One round and prior work]\label{rem:one-round}
One round of the decomposition adapts the induced-matching delivery of coded caching by Shanmugam, Tulino and Dimakis~\cite[Sec.~2]{STD17} to a partition in the style of Alon, Moitra and Sudakov~\cite[Sec.~2.2]{AMS12}.
\begin{itemize}[nosep]
\item In~\cite[Def.~4 and Thm.~1]{STD17}, one sum is sent for each induced matching of a graph, and each user cancels the other terms of its sum with packets that it stores for its non-edges. \Cref{lem:matching-identity} adapts this step: the sum is a private integer, multiplied by the column factor, and the cross pairs play the role of the non-edges. In~\cite[Sec.~2.1]{STD17} this delivery runs over the geometric Ruzsa--Szemer\'edi graphs of~\cite[Sec.~2.1]{AMS12}.
\item Our partition follows instead the coding construction of~\cite[Sec.~2.2]{AMS12}, which groups pairs of words by the coordinates where they differ and their common values, and splits each group by a binary code on the differing coordinates, so that every cross pair agrees in many coordinates~\cite[Defs.~2.14--2.15 and Lemma~2.20]{AMS12}. We use binary words, a two-sided band of distances in place of a one-sided threshold (the hypothesis $d/n\ge2/(C-1)$ of~\cite[Thm.~2.21]{AMS12} rules out a binary alphabet), a greedy colouring in place of the cosets of a linear code, and matchings of at most $r_\nu$ cells. Their theorem~\cite[Thm.~2.21]{AMS12}, made bipartite, could replace \cref{lem:matching-partition}, with other constants (it would need explicit bounds in place of its $o(1)$ terms, an explicit or public random code for a partition computable in polynomial time, and a schedule adjusted to its exponents).
\item A partition of the same kind, with this delivery step, is~\cite[Def.~1 and Construction~3]{WPC+26}, in the language of placement delivery arrays.
\end{itemize}
What no black-box use of these results gives is the recursion over addresses. In~\cite{STD17} the terms to cancel are stored in caches; here they are cross terms, which \cref{lem:cross-descent} turns into a state with one address fewer, and the last round stores one multiplier per row and bucket for the terms that reach it (\cref{lem:layer}(0)).
\end{remark}

\subsection{Iterating rounds}\label{sec:bd-recursion}

Iterating \cref{lem:layer} writes every value as a public bilinear form (\cref{cor:layer-realise}): the first list holds the constant~$1$ and the tables, the second list the stored values and the private sums. The construction also follows the weighted children, which start a new level; descent forests (\cref{def:descent-forest}) record both kinds of child. \Cref{lem:descent-terminates} gives their structure, \cref{lem:forest-count} their growth, and \cref{lem:costs} the number of list entries per node.

\begin{corollary}[Realisation]\label{cor:layer-realise}\leanref{cor:layer-realise}
Let $\mathfrak F$ be a finite family of reduced states, which may have different address maps, each of width $B_\nu$ if it is at a round $\nu<k$, that contains the subtraction child of each of its members at rounds below $k$ whenever that child is nonempty. The \emph{first-side entries} of a member at round $\nu$ are the constant $1$ and its tables of round $\nu$, $t^\nu_{b,y}(a)$; its \emph{second-side entries} are the constant $1$, its directly stored values ((0) and (i) of \cref{lem:layer}) and its private sums. Let $\mathbf l_1$ and $\mathbf l_2$ list the first-side and the second-side entries of all members, each member in its own range of coordinates. Then for every member $\mathfrak S$ and every cell $(i,b,y)$ of $\mathfrak S$,
\[
\val_{\mathfrak S}(i,b,y)=\mathbf l_1^\top\,\mF_{\mathfrak S,(i,b,y)}\,\mathbf l_2
\]
for an integer matrix $\mF_{\mathfrak S,(i,b,y)}$ that depends only on the shapes and the address maps of the members, the partitions $\mathcal P_\nu$ and the layout of the lists. Every term pairs one entry of $\mathbf l_1$ with one entry of $\mathbf l_2$ (the constants $1$ of the second side receive coefficient zero), and the expansion has at most $k-\nu$ nested steps and branching at most $r_\nu$ at round $\nu$.
\end{corollary}

\begin{proof}
By induction on $k-\nu$. At $\nu=k$, \cref{lem:layer}(0) writes the value as the table entry $t^k_{b,y}(a_k(i))$ times the multiplier $\zeta_{i,b}$, a first-side entry times a second-side entry. At $\nu<k$, the value of a direct cell is $1$ times a stored value. The value of a matching cell is, by \eqref{eq:bd-matching} and \eqref{eq:bd-cross}, the first-side entry $Z_{R,b,y}=t^\nu_{b,y}(a_R)$ times the second-side entry $\Sigma_{R,b,\mathcal M}$, minus $|\mathcal M|-1\le r_\nu-1$ values of cells of $\mathfrak S^\times\in\mathfrak F$, which has the address maps of $\mathfrak S$; these values have such expansions by induction. No value of $\mathfrak S^\times$ is multiplied by an entry of $\mathfrak S$. The coefficients are integers, and the index sets are public by \cref{lem:layer}(vi).
\end{proof}

\begin{definition}[Descent forests]\label{def:descent-forest}\leanref{def:descent-forest}
Fix a schedule satisfying (A) and an integer $n_{\mathsf{wt}}\ge1$. A \emph{descent forest} is a finite forest $\mathfrak T$ of nonempty reduced bit states, each with a round $\nu$ and a \emph{level} $t$, built as follows.
\begin{itemize}[nosep]
\item The roots are rebucketed roots $\mathfrak S_X^{(B_1)}$ (\cref{lem:rebucket}) of tuples $X=(\mathbf X^1,\dots,\mathbf X^k)$ of bit arrays in $\{0,1\}^{m\times M}$, each root with its own address maps, at round $1$ and level $0$; every node has the address maps of the root of its tree.
\item A node $\mathfrak S$ at round $\nu<k$ and level $t$ has as children its subtraction child, if it is nonempty, at round $\nu+1$ and level $t$; and, for each of $W(\mathfrak S)$ invocations of \cref{lem:weighted-descent} with bit length $n_{\mathsf{wt}}$, each with its own weights, the nonempty weighted children, at round $\nu+1$ and level $t+1$. Here $W(\mathfrak S)\ge0$ is an integer that is $0$ if $\mathfrak S$ has no private sums and otherwise depends only on the shape of $\mathfrak S$.
\item Nodes at round $k$ are leaves.
\end{itemize}
An edge of the forest is a \emph{descent}.
\end{definition}

\begin{lemma}[Structure of descent forests]\label{lem:descent-terminates}\leanref{lem:descent-terminates}
In a descent forest, every node is a reduced bit state at a round $\nu\le k$ and a level $t\le\nu-1$, and it satisfies $\Pop_\nu$. Every descent raises the round by one, so every path from a root has at most $k-1$ descents, and the levels lie in $\{0,\dots,k-1\}$. For each level $t$, the nodes at level $t$ form a family that contains the nonempty subtraction children of its members, so \cref{cor:layer-realise} applies to it. The shape of the forest, and the index sets of \eqref{eq:bd-matching}, \eqref{eq:bd-cross} and \eqref{eq:bd-weighted} at all its nodes, depend only on $M$, $m$, $k$, the schedule, the address maps of the roots, the number of roots, $n_{\mathsf{wt}}$ and the rule $W$, not on the entries of the roots or on the weights.
\end{lemma}

\begin{proof}
The rebucketed roots satisfy $\Pop_1$ (\cref{lem:rebucket}), and \cref{lem:cross-descent}(a) and \cref{lem:weighted-descent} keep reduced bit states and $\Pop$. Both kinds of child raise the round by one, and only weighted children raise the level, by one and only from rounds below $k$; so $t\le\nu-1\le k-1$ by induction on the round. The subtraction child of a node is at the node's level. All roots have the same shape, and whether a child is nonempty and the number $W(\mathfrak S)$ depend only on shapes and address maps, so the last claim follows from \cref{lem:layer}(vi), applied to each node with the address maps of its root, by induction on the round.
\end{proof}

\begin{lemma}[Growth of a descent forest]\label{lem:forest-count}\leanref{lem:forest-count}
In a descent forest with $\bar W\ge0$ and $W(\mathfrak S)\le\bar W r_\nu$ for every node $\mathfrak S$ at every round $\nu<k$, let $n^{\mathsf{cell}}_\nu$ be the total number of cells of the nodes at round $\nu$. Then
\[
n^{\mathsf{cell}}_{\nu+1}\le\bigl((1+2^{1/64})M^{\bar\rho_\nu}+\bar W n_{\mathsf{wt}}^2M^{\rho_\nu}\bigr)n^{\mathsf{cell}}_\nu\le(1+2^{1/64}+\bar W n_{\mathsf{wt}}^2)\,M^{\bar\rho_\nu}n^{\mathsf{cell}}_\nu,
\]
and hence $n^{\mathsf{cell}}_\nu\le(1+2^{1/64}+\bar W n_{\mathsf{wt}}^2)^{\nu-1}M^{\bar\rho_{<\nu}}n^{\mathsf{cell}}_1$.
\end{lemma}

\begin{proof}
Every node at round $\nu+1$ is a child of exactly one node at round $\nu$. A node $\mathfrak S$ at round $\nu$ has a subtraction child with at most $(r_\nu-1+B_{\nu+1}B_\nu^{-1/64})|\mathfrak S|<(M^{\rho_\nu}+2^{1/64}M^{\bar\rho_\nu})|\mathfrak S|\le(1+2^{1/64})M^{\bar\rho_\nu}|\mathfrak S|$ cells (\cref{lem:cross-descent}(c) and \cref{lem:bd-floors}(a),(d)). It has at most $W(\mathfrak S)n_{\mathsf{wt}}^2$ weighted children with at most $|\mathfrak S|$ cells each (\cref{lem:weighted-descent}), so at most $\bar W n_{\mathsf{wt}}^2r_\nu|\mathfrak S|\le \bar W n_{\mathsf{wt}}^2M^{\rho_\nu}|\mathfrak S|$ cells in all, and $\rho_\nu\le\bar\rho_\nu$. Summing over the nodes at round $\nu$ gives the first claim, and induction gives the second.
\end{proof}

The \emph{costs} of a node are the numbers of entries that it puts on the lists of \cref{cor:layer-realise} and, in the construction, on the lists of the next level. The following lemma bounds each of them by $M^{-\gamma_\nu}$ times the number of cells.

\begin{lemma}[Costs of a node]\label{lem:costs}\leanref{lem:costs}
Assume (A), (R) and (T). Let $\mathfrak S$ be a reduced state at round $\nu$, of width $B_\nu$, that satisfies $\Pop_\nu$ and has $|\mathfrak S|>0$. If $\nu<k$ and $D\le2M^{\rho_\nu/2}$, then:
\begin{itemize}[nosep]
\item the two constants $1$: $2<4M^{-\gamma_\nu}|\mathfrak S|$;
\item the table entries number at most $2(k-\nu+1)M^{-\gamma_\nu}|\mathfrak S|$;
\item the leftover cells number at most $2M^{-\gamma_\nu}|\mathfrak S|$;
\item the exceptional cells number less than $2^{1+1/128}M^{-\gamma_\nu}|\mathfrak S|$;
\item $D$ times the number of private sums is less than $(2^{1+7/128}M^{\rho_\nu/2-7\beta_\nu/128}+4M^{-\rho_\nu/2})|\mathfrak S|\le(2^{1+7/128}+4)M^{-\gamma_\nu}|\mathfrak S|$.
\end{itemize}
If $\nu=k$, then the two constants and the multipliers number $2+|\mathfrak S|/B_k<6M^{-\gamma_k}|\mathfrak S|$, and the table entries at most $2M^{-\gamma_k}|\mathfrak S|$.
\end{lemma}

\begin{proof}
The cells come in multiples of the width, so $|\mathfrak S|\ge B_\nu$ and $2\le2|\mathfrak S|/B_\nu<4M^{-\beta_\nu}|\mathfrak S|$ by \cref{lem:bd-floors}(a); and $\beta_\nu\ge\gamma_\nu$ by (T). By \cref{lem:layer}(v)(b), with $m\le M^{1-\alpha}$ and $\Pi_\nu\le M^{\beta_{<\nu}}$ (\cref{lem:bd-floors}(c)), the table entries number at most $2(k-\nu+1)M^{-(\alpha-\beta_{<\nu})}|\mathfrak S|$ and the leftover cells at most $2M^{-(\alpha-\beta_{<\nu+1})}|\mathfrak S|$, and $\alpha-\beta_{<\nu}\ge\alpha-\beta_{<\nu+1}\ge\gamma_\nu$ by (T). By \cref{lem:layer}(v)(a) and \cref{lem:bd-floors}(a), the exceptional cells number at most $2B_\nu^{-1/128}|\mathfrak S|<2^{1+1/128}M^{-\beta_\nu/128}|\mathfrak S|$, and $\beta_\nu/128\ge\gamma_\nu$. For the private sums, $B_\nu^{-7/128}<2^{7/128}M^{-7\beta_\nu/128}$ and $1/r_\nu<2M^{-\rho_\nu}$, so
\begin{align*}
D\,|\mathcal G||\mathfrak M_\nu|&<2M^{\rho_\nu/2}\bigl(2^{7/128}M^{-7\beta_\nu/128}+2M^{-\rho_\nu}\bigr)|\mathfrak S|&&\text{($D\le2M^{\rho_\nu/2}$, \cref{lem:layer}(v)(a))}\\
&=\bigl(2^{1+7/128}M^{\rho_\nu/2-7\beta_\nu/128}+4M^{-\rho_\nu/2}\bigr)|\mathfrak S|,
\end{align*}
and both exponents are at most $-\gamma_\nu$ by (T). At round $k$, $2+|\mathfrak S|/B_k\le3|\mathfrak S|/B_k<6M^{-\beta_k}|\mathfrak S|$, and the tables number at most $2M^{-(\alpha-\beta_{<k})}|\mathfrak S|$ by \cref{lem:layer}(v)(b); both bounds use $\gamma_k\le\min\{\beta_k,\alpha-\beta_{<k}\}$.
\end{proof}

\subsection{The schedule of the warm-up}\label{sec:bd-tile}

The warm-up (\cref{sec:warmup}) uses only subtraction children, on the schedule with geometrically falling exponents
\[
\beta_\nu=\tfrac{\alpha}{16}\,512^{1-\nu},\qquad\rho_\nu=\beta_k\,4^{\nu-k}/1024\quad(1\le\nu\le k),\qquad\gamma=\rho_1/2;
\]
here $\rho_k$ is defined although round $k$ has no matching, and we write $\rho_{<\nu}=\sum_{\nu'<\nu}\rho_{\nu'}$. On this schedule $\gamma$ is the length exponent of \cref{cor:tile}; condition (T) and the exponents $\gamma_\nu$ of \cref{def:schedule-general} are not used.

\begin{lemma}[The warm-up's schedule]\label{lem:tile-schedule}\leanref{lem:tile-schedule}
On this schedule, the following hold.
\begin{enumerate}[label=(\arabic*),nosep]
\item $\sum_{\nu\le k}\beta_\nu<\alpha/4$; hence $\Pi_\nu\le M^{\alpha/4}$ for $\nu\le k$, and $\alpha-\beta_{<k}>3\alpha/4$.
\item (A) holds, $B_{\nu+1}$ divides $B_\nu$, and $B_{\nu+1}\le2B_\nu^{1/128}$.
\item $\rho_{<\nu}=(\rho_\nu-\rho_1)/3$.
\item $\rho_\nu\le\beta_\nu/1024$; hence $B_\nu^{-1/128}\le1/r_\nu$ and $B_\nu^{-7/128}\le1/r_\nu$ for $\nu<k$.
\item $\gamma=\alpha\,2^{-11k-4}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\sum_{\nu\le k}\beta_\nu<\frac{\alpha}{16}\cdot\frac{512}{511}<\frac\alpha4$; then use \cref{lem:bd-floors}(c). (2) The sequence $\beta$ decreases, $\beta_1=\alpha/16<1$ and $\rho_\nu\le\beta_k/1024<1$; divisibility is \cref{lem:bd-floors}(b). Since $\beta_{\nu+1}\log M=\beta_\nu\log M/512<(\lfloor\beta_\nu\log M\rfloor+1)/512$, we get $B_{\nu+1}\le(2B_\nu)^{1/512}\le2B_\nu^{1/128}$. (3) $\rho_\nu=\rho_14^{\nu-1}$, a geometric sum. (4) $\rho_\nu\le\beta_k/1024\le\beta_\nu/1024$, so $\lfloor\beta_\nu\log M\rfloor\ge\lfloor1024\rho_\nu\log M\rfloor\ge1024\lfloor\rho_\nu\log M\rfloor$ and $B_\nu\ge r_\nu^{1024}$. (5) $\rho_1=\frac{\alpha}{16}\,512^{1-k}\,4^{1-k}/1024=\alpha2^{-11k-3}$.
\end{proof}

\begin{corollary}[Decoding and length on the warm-up's schedule]\label{cor:tile}\leanref{cor:tile}
Let $\mathbf X^1,\dots,\mathbf X^k\in\Z^{m\times M}$, use the schedule above with $\gamma=\alpha2^{-11k-4}$, and let $\mathbf l_1$ list the constant $1$ and the entries of $\mathbf X^1,\dots,\mathbf X^k$. There is a list $\mathbf l_2$ with the following properties.
\begin{enumerate}[label=(\arabic*),nosep]
\item For all $i,j\in[M]$, $X^1_{a_1(i),j}\cdots X^k_{a_k(i),j}=\mathbf l_1^\top\mF_{ij}\,\mathbf l_2$ for an integer matrix $\mF_{ij}$ that depends only on $M$, $m$, $k$, $\alpha$ and the addresses, and is computable from them in time polynomial in $M$ for fixed $k$.
\item Every entry of $\mathbf l_2$ is a product of at most $k$ entries of the arrays, or a sum of at most $M$ such products, and which entries enter depends only on $M$, $m$, $k$, $\alpha$ and the addresses, and is computable from them in time polynomial in $M$ for fixed $k$.
\item $|\mathbf l_1|+|\mathbf l_2|\le A_{k,\alpha}M^{2-\gamma}$, with $A_{k,\alpha}=4k+24\cdot10^k$.
\end{enumerate}
\end{corollary}

\begin{proof}
Suppose first that $kM^{-3\alpha/4}\le1/2$. Then (R) holds, since $km\Pi_k\le kM^{1-\alpha}M^{\alpha/4}\le M/2$ by \cref{lem:tile-schedule}(1). If $k=1$, let $\mathbf l_2$ list the $M$ multipliers of the root $\mathfrak S_X$, of width $M$ (\cref{lem:layer}(0)); then $|\mathbf l_1|+|\mathbf l_2|=1+mM+M\le3M^{2-\gamma}$. If $k\ge2$, let $\mathfrak S_1=\mathfrak S_X^{(B_1)}$ and $\mathfrak S_{\nu+1}=\mathfrak S_\nu^\times$ as long as this is nonempty, and let $\mathbf l_2$ list the directly stored values and the private sums of the $\mathfrak S_\nu$ with $\nu<k$ and the multipliers of $\mathfrak S_k$. By \cref{lem:rebucket} and \cref{lem:cross-descent}(a), every $\mathfrak S_\nu$ is monomial, column-labelled by $\mathbf X^\nu,\dots,\mathbf X^k$, and satisfies $\Pop_\nu$. So its first-side entries are $1$ or entries of the arrays, and \cref{cor:layer-realise}, with these entries read in $\mathbf l_1$ and with the constants $1$ of the second side left out (they receive coefficient zero), gives item~1; \cref{lem:layer}(0)--(ii) give item~2.

For item~3, first $|\mathbf l_1|\le1+kmM\le(1+k)M^{2-\gamma}$, as $\gamma<\alpha$. By \cref{lem:cross-descent}(c), with $|\mathcal E^+_\nu|\le|\mathcal E_\nu|\le2B_\nu^{2-1/128}$ (P3) and $B_{\nu+1}\le2B_\nu^{1/128}$,
\begin{align*}
|\mathfrak S_{\nu+1}|&\le|\mathcal G|B_\nu^2(r_\nu-1+4)&&\text{(\cref{lem:cross-descent}(c))}\\
&\le4r_\nu|\mathfrak S_\nu|\le4M^{\rho_\nu}|\mathfrak S_\nu|&&\text{($|\mathcal G|B_\nu^2\le|\mathfrak S_\nu|$, $r_\nu\ge1$, \cref{lem:bd-floors}(a))},
\end{align*}
so $|\mathfrak S_\nu|\le2\cdot4^{\nu-1}M^{2+\rho_{<\nu}}$, since $|\mathfrak S_1|\le2M^2$ (\cref{lem:rebucket}). At a round $\nu<k$, \cref{lem:layer}(v)(c) and \cref{lem:tile-schedule}(1),(4) bound the new entries of $\mathbf l_2$ by
\begin{align*}
&\Bigl(\frac{2m\Pi_{\nu+1}}M+\frac2{B_\nu^{1/128}}+\frac1{B_\nu^{7/128}}+\frac1{r_\nu}\Bigr)|\mathfrak S_\nu|\\
&\qquad\le\Bigl(2M^{-3\alpha/4}+\frac4{r_\nu}\Bigr)|\mathfrak S_\nu|&&\text{(\cref{lem:tile-schedule}(1),(4))}\\
&\qquad<10M^{-\rho_\nu}|\mathfrak S_\nu|&&\text{($M^{-3\alpha/4}\le M^{-\rho_\nu}$, $1/r_\nu<2M^{-\rho_\nu}$)}.
\end{align*}
By \cref{lem:tile-schedule}(3), $\rho_{<\nu}-\rho_\nu=-(2\rho_\nu+\rho_1)/3\le-2\gamma$, so round $\nu$ contributes at most $20\cdot4^{\nu-1}M^{2-\gamma}$. Round $k$ contributes $|\mathfrak S_k|/B_k<2M^{-\beta_k}|\mathfrak S_k|\le4^kM^{2+\rho_{<k}-\beta_k}\le4^kM^{2-\gamma}$, since $\rho_{<k}\le\rho_k/3=\beta_k/3072$ and $\gamma\le\rho_k/2$. In all,
\begin{align*}
|\mathbf l_1|+|\mathbf l_2|&\le\Bigl(1+k+\tfrac{20}3(4^{k-1}-1)+4^k\Bigr)M^{2-\gamma}&&\text{(the bounds above, summed over the rounds)}\\
&\le(k+3\cdot4^k)\,M^{2-\gamma}&&\text{(the bracket is $(8\cdot4^k+3k-17)/3$)}.
\end{align*}
If $kM^{-3\alpha/4}>1/2$, let $\mathbf l_2$ list the $M^2$ products themselves, each paired with the constant $1$. Then $M^\gamma\le M^{3\alpha/4}<2k$, so $|\mathbf l_1|+|\mathbf l_2|\le1+kM^{2-\alpha}+2kM^{2-\gamma}\le(1+3k)M^{2-\gamma}$. In both cases the bound is at most $(k+3\cdot4^k)M^{2-\gamma}\le A_{k,\alpha}M^{2-\gamma}$.

For the running time in items~1 and~2: in the direct case and for $k=1$ it is clear. Otherwise every $\mathfrak S_\nu$ has at most $2\cdot4^kM^3$ cells by the bound above, so \cref{lem:layer}(vi), with (A) from \cref{lem:tile-schedule}(2), computes all shapes, index sets and maps $\Phi$ in time polynomial in $M$ for fixed $k$; the column labels of the $\mathfrak S_\nu$, and with them the entries that enter each entry of $\mathbf l_2$, follow from the same data by the definitions in \cref{lem:rebucket,lem:cross-descent}. The expansion of \cref{cor:layer-realise} has at most $k-1$ nested steps with branching at most $M$, so each $\mF_{ij}$ is computed in time polynomial in $M$ for fixed $k$.
\end{proof}

\subsection{The construction's schedule}\label{sec:bd-descents}

The construction delegates each private sum to the next level (\cref{sec:delegation}). This costs a factor $D_{\mathfrak S}\approx\sqrt{r_\nu}$ per private sum (\cref{lem:node-costs}), and the matching exponents must then triple, not double, from one round to the next (\cref{sec:ov-crux}). The following schedule does this; each grid side is about the $64$th root of the previous one (about the $43$rd at the last step).

\begin{definition}[The construction's schedule]\label{def:schedule}\leanref{def:schedule}
Let $u_k=3^{k-1}$, $u_\nu=\max\{128\cdot3^{\nu-1},\ 64(u_{\nu+1}-2\cdot3^{\nu-1})\}$ for $\nu<k$, $u_{\le k}=\sum_{\nu=1}^ku_\nu$ and $\gamma=\alpha/u_{\le k}$. The \emph{construction's schedule} is
\[
\beta_\nu=\gamma u_\nu\quad(1\le\nu\le k),\qquad\rho_\nu=2\gamma\,3^{\nu-1}\quad(\nu<k),
\]
with this $\gamma$, and $B_\nu$, $r_\nu$, $\Pi_\nu$, $\beta_{<\nu}$, $\bar\rho_\nu$ and $\gamma_\nu$ as in \cref{def:schedule-general}; there is no matching at round $k$. The \emph{direct-branch test} is
\[
\Direct\quad:\Longleftrightarrow\quad kM^{-(\alpha-\beta_{<k})}>1/2 .
\]
In the construction, $k$ and $\alpha$ are those of \cref{def:params}.
\end{definition}

The saving exponent is tiny: $\log(\alpha/\gamma)=\log u_{\le k}$ is about $37.35$ at $k=6$ and about $219.39$ at $k=30$, the value of $k=6d$ for $d=5$ (\cref{rem:galactic}).

\begin{lemma}[Properties of the construction's schedule]\label{lem:schedule}\leanref{lem:schedule}
Let $k\ge1$ and $0<\alpha<1$. Then the following hold, the clauses that mention $\nu$ for every $1\le\nu<k$:
\begin{enumerate}[label=(\arabic*),nosep]
\item $u_{\nu+1}\ge3^\nu$, $u_\nu\ge128\cdot3^{\nu-1}$ and $u_\nu\ge\frac{64}3u_{\nu+1}$; hence $\beta_\nu>\beta_{\nu+1}$, $\rho_\nu\le\beta_\nu/64$, and $B_{\nu+1}$ divides $B_\nu$;
\item $\sum_{\nu'=1}^k\beta_{\nu'}=\alpha$, $\alpha-\beta_{<\nu+1}\ge\beta_{\nu+1}\ge3^\nu\gamma$, and $\alpha-\beta_{<k}=\beta_k=3^{k-1}\gamma$;
\item the schedule satisfies (A), and $\bar\rho_\nu=\rho_\nu$; hence $\bar\rho_{<\nu}=\gamma(3^{\nu-1}-1)$ and $\gamma_\nu=3^{\nu-1}\gamma$ for $1\le\nu\le k$;
\item the schedule satisfies (T): $\gamma_\nu=\rho_\nu/2$, $\gamma_\nu\le\beta_\nu/128$, $6\gamma_\nu\le7\beta_\nu/128-\rho_\nu/2$ and $3\gamma_\nu\le\alpha-\beta_{<\nu+1}$, and $\gamma_k=\beta_k=\alpha-\beta_{<k}$;
\item $\Direct$ fails if and only if $M^{3^{k-1}\gamma}\ge2k$, and then (R) holds.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $\nu+1=k$, then $u_{\nu+1}=3^\nu$; otherwise $u_{\nu+1}\ge128\cdot3^\nu$. The maximum gives $u_\nu\ge128\cdot3^{\nu-1}$, and since $2\cdot3^{\nu-1}\le\frac23u_{\nu+1}$, also $u_\nu\ge64(u_{\nu+1}-2\cdot3^{\nu-1})\ge\frac{64}3u_{\nu+1}$. Hence $\rho_\nu/\beta_\nu=2\cdot3^{\nu-1}/u_\nu\le1/64$, and divisibility follows from \cref{lem:bd-floors}(b) and~(3).
(2) $\sum\beta=\gamma u_{\le k}=\alpha$, and $\alpha-\beta_{<\nu+1}=\gamma\sum_{\nu'>\nu}u_{\nu'}\ge\gamma u_{\nu+1}$, with equality if $\nu+1=k$.
(3) $\beta_1\le\alpha<1$ and $\rho_\nu\le\beta_\nu/64<1$. Next, $\bar\rho_\nu=\rho_\nu$ means $\gamma u_{\nu+1}-\gamma u_\nu/64\le2\gamma3^{\nu-1}$, that is, $u_\nu\ge64(u_{\nu+1}-2\cdot3^{\nu-1})$, which the maximum gives. Then $\bar\rho_{<\nu}=\sum_{\nu'<\nu}2\gamma3^{\nu'-1}=\gamma(3^{\nu-1}-1)$.
(4) $\rho_\nu/2=3^{\nu-1}\gamma$; $\beta_\nu/128=\gamma u_\nu/128\ge3^{\nu-1}\gamma$; $7\beta_\nu/128-\rho_\nu/2\ge7\cdot3^{\nu-1}\gamma-3^{\nu-1}\gamma$; and $\alpha-\beta_{<\nu+1}\ge3^\nu\gamma$ by (2). The last round is (2) again.
(5) By (2), $\alpha-\beta_{<k}=3^{k-1}\gamma$, so $\Direct$ fails if and only if $kM^{-3^{k-1}\gamma}\le1/2$. Since $m\Pi_k\le M^{1-\alpha}M^{\beta_{<k}}$ (\cref{lem:bd-floors}(c)), this gives $km\Pi_k\le kM^{1-(\alpha-\beta_{<k})}\le M/2$, which is (R).
\end{proof}

\begin{lemma}[The direct-branch test]\label{lem:direct-test}\leanref{lem:direct-test}
Let $1/\alpha$ be an integer and $M$ a power of two. Then
\[
\Direct\iff M^{3^{k-1}}<(2k)^{u_{\le k}/\alpha}\iff\log M\le\lambda_{\mathsf{dir}},\qquad\lambda_{\mathsf{dir}}=\Bigl\lceil\frac{u_{\le k}\log(2k)}{\alpha\,3^{k-1}}\Bigr\rceil-1 .
\]
The test reads only $M$, $k$ and $\alpha$, which are public, and $\lambda_{\mathsf{dir}}$ depends only on $k$ and $\alpha$. If $2k$ is a power of two, $\lambda_{\mathsf{dir}}$ is computed from integers. Otherwise $u_{\le k}\log(2k)/(\alpha3^{k-1})$ is irrational, and any rational enclosure of $\log(2k)$ whose image under $x\mapsto u_{\le k}x/(\alpha3^{k-1})$ contains no integer determines $\lambda_{\mathsf{dir}}$. For $k=8$ and $\alpha=1/3$, $\lambda_{\mathsf{dir}}=35\,555\,718\,823\,260$.
\end{lemma}

\begin{proof}
By \cref{lem:schedule}(2), $\alpha-\beta_{<k}=3^{k-1}\gamma=3^{k-1}\alpha/u_{\le k}$, so $\Direct$ reads $M^{3^{k-1}\alpha/u_{\le k}}<2k$, that is, $M^{3^{k-1}}<(2k)^{u_{\le k}/\alpha}$, where $u_{\le k}/\alpha$ is an integer. Since $\log M$ is an integer, this is $\log M<\theta_{\mathsf{dir}}:=u_{\le k}\log(2k)/(\alpha3^{k-1})$, that is, $\log M\le\lceil\theta_{\mathsf{dir}}\rceil-1$. If $2k=2^{e}$, then $\theta_{\mathsf{dir}}=u_{\le k}e/(\alpha3^{k-1})$ is rational, and the test compares the integers $3^{k-1}\log M$ and $eu_{\le k}/\alpha$. Otherwise $\log(2k)$ is irrational (if $\log x=p'/q'$ for integers $p',q'$, then $x^{q'}=2^{p'}$, so $x$ is a power of two), hence so is $\theta_{\mathsf{dir}}$, and an enclosure of $\theta_{\mathsf{dir}}$ between two consecutive integers gives $\lceil\theta_{\mathsf{dir}}\rceil-1$. For $k=8$ and $\alpha=1/3$, $2k=16$, $u_{\le k}=6\,480\,029\,755\,539\,211$ and $\theta_{\mathsf{dir}}=12u_{\le k}/3^7$, which gives the value stated.
\end{proof}

For example, at $k=8$ the recursive branch starts only when $\log M$ exceeds about $3.6\cdot10^{13}$.

\paragraph{The construction's descent forest.} For the rest of this section, $M$ is a power of two and the schedule is that of \cref{def:schedule}. We use four numbers from other sections: the number $t_0$ of templates (\cref{lem:template-counts}); the bit length $P_p$ of field elements, where every group order $p$ of every level satisfies $4M<p<2^{P_p}$ (\cref{lem:group-params}); and the bounds $\ell_1=\ell_1(\kappa)$ and $\ell_2=\ell_2(\kappa)$ on the lengths of the encodings of the elements of the two source groups, at the group parameter $\kappa$ of \cref{lem:group-params} (\cref{def:pairing-group}). Every such $p$ also satisfies $2^{\lceil\log(2M+2)\rceil+1}\le p<2^{\ell_1+1}$: the $p$ elements of $\G_1$ have distinct encodings of at most $\ell_1$ bits, and $\log p\ge2W^{4j_p}\ge2W\ge\lceil\log(2M+2)\rceil+1$ for the group scale $W$ of \cref{lem:group-params}. Put
\[
n_{\mathsf{pay}}=\ell_2+2\ell_1+3,\qquad L=1+2n_{\mathsf{pay}},\qquad A_M=L,\qquad F_M=8+16A_MP_p^2 .
\]
Here $n_{\mathsf{pay}}$ is the number of bits of one element of $\G_2$ and two of $\G_1$, each written as its encoding, then a $1$, then zeros, to $\ell_2+1$ or $\ell_1+1$ bits (\cref{sec:delegation}); $L$ is the payload length.
In the recursive branch ($\Direct$ fails), the \emph{construction's descent forest} $\mathfrak T$ is the descent forest of \cref{def:descent-forest} with $n_{\mathsf{wt}}=P_p$ whose roots are the rebucketed roots of $t_02^k$ tuples of bit arrays (one for each template and each pattern in $\{0,1\}^k$; the $2^k$ roots of one template have that template's address maps, \cref{lem:pattern-forms}), and in which a node $\mathfrak S$ at round $\nu<k$ with $Z_{\mathfrak S}=|\mathcal G||\mathfrak M_\nu|>0$ private sums has $W(\mathfrak S)=4L_{\mathfrak S}D_{\mathfrak S}^2$ invocations of \cref{lem:weighted-descent}. Here $e_{\mathfrak S}$ is the least integer with $4^{e_{\mathfrak S}}\ge r_\nu+1$, $D_{\mathfrak S}=2^{e_{\mathfrak S}}$ and $L_{\mathfrak S}=L$, the same at every node. (Keyed column selection, \cref{sec:delegation}, writes each private sum in base $D_{\mathfrak S}$ and uses $L_{\mathfrak S}$ payload bits for each of the $D_{\mathfrak S}^2$ guesses of its two digits, a zero flag and two shares of $n_{\mathsf{pay}}$ bits, with four invocations for each guess and payload bit; it fixes the weights, and nothing below depends on them.)

\begin{lemma}[Digit parameters]\label{lem:digit-facts}\leanref{lem:digit-facts}
For a node $\mathfrak S$ of $\mathfrak T$ at round $\nu<k$ with private sums, $D_{\mathfrak S}\ge2$, $D_{\mathfrak S}^2\le4r_\nu$ (so $D_{\mathfrak S}\le2M^{\rho_\nu/2}$), and $2e_{\mathfrak S}<L_{\mathfrak S}\le A_M$.
\end{lemma}

\begin{proof}
We have $e_{\mathfrak S}\ge1$, as $4^0<r_\nu+1$. If $e_{\mathfrak S}\ge2$, then $4^{e_{\mathfrak S}-1}<r_\nu+1$, so $4^{e_{\mathfrak S}-1}\le r_\nu$ and $D_{\mathfrak S}^2\le4r_\nu$; if $e_{\mathfrak S}=1$, then $D_{\mathfrak S}^2=4\le4r_\nu$. Hence $D_{\mathfrak S}\le2\sqrt{r_\nu}\le2M^{\rho_\nu/2}$ (\cref{lem:bd-floors}(a)). Next, $L_{\mathfrak S}=L=A_M$. If $e_{\mathfrak S}\ge2$, then $4^{e_{\mathfrak S}-1}<r_\nu+1\le M+1$ (\cref{lem:bd-floors}(b) and \cref{lem:schedule}(3)), so $e_{\mathfrak S}<1+\frac12\log(M+1)\le\log(2M+2)$; if $e_{\mathfrak S}=1$, then $e_{\mathfrak S}<2\le\log(2M+2)$. In both cases $e_{\mathfrak S}\le\lceil\log(2M+2)\rceil$. Let $p$ be a group order of some level. The $p$ elements of the group $\G_1$ of that level have distinct encodings of at most $\ell_1$ bits, and there are fewer than $2^{\ell_1+1}$ such strings, so $\log p<\ell_1+1$; and $\log p\ge2W^{4j_p}\ge2W$ for the group scale $W=Y+\lceil\log(2M+2)\rceil$ of \cref{lem:group-params}. Hence $\ell_1>2W-1\ge W>\lceil\log(2M+2)\rceil\ge e_{\mathfrak S}$, and $2e_{\mathfrak S}<2\ell_1<1+2n_{\mathsf{pay}}=L_{\mathfrak S}$.
\end{proof}

\begin{lemma}[Cells of the construction's forest]\label{lem:count}\leanref{lem:count}
In the recursive branch, let $n^{\mathsf{cell}}_\nu$ be the total number of cells of the nodes of $\mathfrak T$ at round $\nu$. Then
\begin{equation}\label{eq:bd-count}
\begin{gathered}
n^{\mathsf{cell}}_1=t_02^kM^2\le2t_02^kM^2,\qquad n^{\mathsf{cell}}_{\nu+1}\le(1+2^{1/64}+16A_MP_p^2)\,M^{\rho_\nu}n^{\mathsf{cell}}_\nu\le F_MM^{\rho_\nu}n^{\mathsf{cell}}_\nu,\\
n^{\mathsf{cell}}_\nu\le2t_02^kF_M^{\nu-1}M^{2+\gamma(3^{\nu-1}-1)}.
\end{gathered}
\end{equation}
Every node $\mathfrak S$ at round $\nu<k$ with private sums has $W(\mathfrak S)=4L_{\mathfrak S}D_{\mathfrak S}^2\le16A_Mr_\nu$.
\end{lemma}

\begin{proof}
The value of $n^{\mathsf{cell}}_1$ is \cref{lem:rebucket}, as $M$ is a power of two. By \cref{lem:digit-facts}, $W(\mathfrak S)\le4A_M\cdot4r_\nu$. So \cref{lem:forest-count} applies with $\bar W=16A_M$ and $n_{\mathsf{wt}}=P_p$, and $\bar\rho_\nu=\rho_\nu$ by \cref{lem:schedule}(3); also $1+2^{1/64}<8$. The last bound follows by induction, with $\bar\rho_{<\nu}=\gamma(3^{\nu-1}-1)$.
\end{proof}

In this count, the $r_\nu-1$ cross terms of a matching cell and the at most $B_\nu^{2-1/64}$ partial segments of a grid (P5) give the term $(1+2^{1/64})M^{\rho_\nu}$, through $\beta_{\nu+1}-\beta_\nu/64\le\rho_\nu$, and the weighted children give the rest.

\begin{lemma}[History rows]\label{lem:history-rows}\leanref{lem:history-rows}
In the recursive branch, every history $\eta$ of every node of $\mathfrak T$ at round $\nu$ satisfies
\[
|R_\eta|\,\Pi_\nu\ \ge\ M-\sum_{\nu'<\nu}m\Pi_{\nu'+1}\ \ge\ M/2,\qquad\Pi_\nu\le M^{\beta_{<\nu}}.
\]
If $\nu<k$, then $\eta$ has a row group, and each child history $\eta\cdot x$ has exactly $|\Gamma_\eta|\ge|R_\eta|/B_\nu-m$ rows, one from each row group of $\eta$. A node with $|\mathfrak S|$ cells has at most $2M^{-(\alpha-\beta_{<\nu+1})}|\mathfrak S|$ leftover cells if $\nu<k$, at most $2(k-\nu+1)M^{-(\alpha-\beta_{<\nu})}|\mathfrak S|\le2kM^{-(\alpha-\beta_{<\nu})}|\mathfrak S|$ table entries, and at most $3|\mathfrak S|/B_\nu$ constants and (at round $k$) multipliers.
\end{lemma}

\begin{proof}
By \cref{lem:descent-terminates} every node satisfies $\Pop_\nu$, and by \cref{lem:schedule}(5) condition (R) holds. So \cref{lem:layer}(v)(b) applies, with $m\le M^{1-\alpha}$ and \cref{lem:bd-floors}(c). The child rows were counted in the proof of \cref{lem:cross-descent}(a). Finally $|\mathfrak S|\ge B_\nu$, so $2+|\mathfrak S|/B_\nu\le3|\mathfrak S|/B_\nu$. (Below round $k$ no multipliers are stored, so this last bound counts more than needed.)
\end{proof}

\paragraph{Lists of a node, and the list total.} A node $\mathfrak S$ of $\mathfrak T$ at round $\nu$ and level $t$ puts on the first list of level $t$ the constant $1$ and all its table entries $t^q_{b,y}(a)$, $q\in[\nu,k]$, and on the second list of level $t$ the constant $1$, its directly stored values and its private sums; at round $k$ the second list gets its multipliers. These lists contain the entries of \cref{cor:layer-realise}; of the tables, only those of round $\nu$ are read at $\mathfrak S$, and the others reappear in the children. Keyed column selection for a node with private sums adds at most $32L_{\mathfrak S}D_{\mathfrak S}Z_{\mathfrak S}$ entries to the lists of level $t+1$, and uses $2e_{\mathfrak S}Z_{\mathfrak S}$ shift bits, $3Z_{\mathfrak S}$ masks and $L_{\mathfrak S}D_{\mathfrak S}(4|\mathcal G|+2|\mathfrak M_\nu|)$ other random field elements (\cref{lem:selector-realization}); \cref{lem:public-work} counts the masks with the omissions. The \emph{list total} $\Lambda$ is the sum of the following costs over all nodes of $\mathfrak T$, plus $6k$ for padding each of the $2k$ lists of the $k$ levels to length at least three. A node at round $\nu<k$ costs $2$ for its constants, plus its table entries, its leftover cells and its exceptional cells, plus, if $Z_{\mathfrak S}>0$,
\[
D_{\mathfrak S}Z_{\mathfrak S}+32L_{\mathfrak S}D_{\mathfrak S}Z_{\mathfrak S}+2e_{\mathfrak S}Z_{\mathfrak S}+L_{\mathfrak S}D_{\mathfrak S}\bigl(4|\mathcal G|+2|\mathfrak M_\nu|\bigr),
\]
where each private sum is counted $D_{\mathfrak S}\ge1$ times. A node at round $k$ costs $2$, plus its table entries and its $|\mathfrak S|/B_k$ multipliers. So $\Lambda$ bounds the total length of the lists of all levels, together with the shift bits and the random field elements of keyed column selection. In the direct branch, the lists of level $0$ are $(1)$ and the $t_02^kM^2$ values of the roots, the other levels are empty, and $\Lambda$ is their total length after padding.

\begin{lemma}[Costs at the construction's nodes]\label{lem:node-costs}\leanref{lem:node-costs}
In the recursive branch, let $\mathfrak S$ be a node of $\mathfrak T$ at round $\nu$, with $|\mathfrak S|>0$. If $\nu<k$, then:
\begin{enumerate}[label=(\alph*),nosep]
\item its exceptional cells number at most $2B_\nu^{-1/128}|\mathfrak S|$, and $Z_{\mathfrak S}\le(B_\nu^{-7/128}+1/r_\nu)|\mathfrak S|$;
\item its constants cost less than $4M^{-\gamma_\nu}|\mathfrak S|$, its table entries at most $2(k-\nu+1)M^{-\gamma_\nu}|\mathfrak S|$, its leftover cells at most $2M^{-\gamma_\nu}|\mathfrak S|$, and its exceptional cells less than $2^{1+1/128}M^{-\gamma_\nu}|\mathfrak S|$;
\item if $Z_{\mathfrak S}>0$, then $D_{\mathfrak S}Z_{\mathfrak S}<(2^{1+7/128}M^{\rho_\nu/2-7\beta_\nu/128}+4M^{-\rho_\nu/2})|\mathfrak S|$, and the four costs displayed above total at most $39.5\,L_{\mathfrak S}D_{\mathfrak S}Z_{\mathfrak S}<39.5\,(2^{1+7/128}+4)\,A_MM^{-\gamma_\nu}|\mathfrak S|$.
\end{enumerate}
If $\nu=k$, its constants and multipliers cost less than $6M^{-\gamma_k}|\mathfrak S|$ and its table entries at most $2M^{-\gamma_k}|\mathfrak S|$. Here $\gamma_\nu=3^{\nu-1}\gamma$, and since $\gamma_\nu-\bar\rho_{<\nu}=\gamma$, the count \eqref{eq:bd-count} leaves $M^{2-\gamma}$ at every round.
\end{lemma}

\begin{proof}
Part (a) is \cref{lem:layer}(v)(a). The schedule satisfies (A), (R) and (T) (\cref{lem:schedule}), and the node satisfies $\Pop_\nu$ (\cref{lem:descent-terminates}); so \cref{lem:costs} gives (b), the bounds at round $k$, and the first bound in (c), with $D=D_{\mathfrak S}\le2M^{\rho_\nu/2}$ (\cref{lem:digit-facts}). For the rest of (c), $D_{\mathfrak S}Z_{\mathfrak S}\le L_{\mathfrak S}D_{\mathfrak S}Z_{\mathfrak S}$ and $2e_{\mathfrak S}Z_{\mathfrak S}<L_{\mathfrak S}Z_{\mathfrak S}\le\frac12L_{\mathfrak S}D_{\mathfrak S}Z_{\mathfrak S}$ by \cref{lem:digit-facts}; and since $Z_{\mathfrak S}>0$, both $|\mathcal G|$ and $|\mathfrak M_\nu|$ are at least $1$, so $4|\mathcal G|+2|\mathfrak M_\nu|\le6Z_{\mathfrak S}$. The four costs therefore total at most $(1+32+\frac12+6)L_{\mathfrak S}D_{\mathfrak S}Z_{\mathfrak S}$, and $L_{\mathfrak S}\le A_M$ together with the bound of \cref{lem:costs} on $D_{\mathfrak S}Z_{\mathfrak S}$ gives the last inequality. The values of $\gamma_\nu$ and $\bar\rho_{<\nu}$ are \cref{lem:schedule}(3).
\end{proof}

\begin{lemma}[List total]\label{lem:list-length}\leanref{lem:list-length}
In both branches,
\begin{equation}\label{eq:bd-list-length}
\Lambda\ \le\ 6k+K_k\,A_M\,t_0\,2^kF_M^{k-1}M^{2-\gamma},\qquad K_k=2k^2+500k-486\ \le\ 2k(k+250).
\end{equation}
\end{lemma}

\begin{proof}
Consider first the recursive branch. By \cref{lem:node-costs} and $A_M\ge1$, a node at round $\nu<k$ costs at most $(2(k-\nu+1)+249)A_MM^{-\gamma_\nu}|\mathfrak S|$, since $4+2+2^{1+1/128}+39.5(2^{1+7/128}+4)<249$ (by $2^{1/128}\le1.0055$ and $2^{7/128}\le1.039$); a node at round $k$ costs at most $8M^{-\gamma_k}|\mathfrak S|$. Summing over the nodes at round $\nu<k$ and using \eqref{eq:bd-count} and $\gamma_\nu=3^{\nu-1}\gamma$,
\begin{align*}
\sum_{\mathfrak S\text{ at round }\nu}\bigl(\text{costs of }\mathfrak S\bigr)&\le\bigl(2(k-\nu+1)+249\bigr)A_MM^{-\gamma_\nu}n^{\mathsf{cell}}_\nu&&\text{(\cref{lem:node-costs})}\\
&\le2\bigl(2(k-\nu+1)+249\bigr)A_Mt_02^kF_M^{\nu-1}M^{2-\gamma}&&\text{(\eqref{eq:bd-count}, $\gamma_\nu=3^{\nu-1}\gamma$)},
\end{align*}
and round $k$ contributes at most $16A_Mt_02^kF_M^{k-1}M^{2-\gamma}$ in the same way. Since $F_M\ge1$, the total is at most
\[
6k+2A_Mt_02^kF_M^{k-1}M^{2-\gamma}\Bigl(\sum_{\nu<k}\bigl(2(k-\nu+1)+249\bigr)+8\Bigr),
\]
and the bracket is $k^2+k-2+249(k-1)+8=k^2+250k-243$, which gives $K_k$. In the direct branch, $\Lambda\le t_02^kM^2+6k$, and $M^{3^{k-1}\gamma}<2k$ (\cref{lem:schedule}(5)) gives $M^\gamma<(2k)^{1/3^{k-1}}\le2k$, so $\Lambda<(2k)^{1/3^{k-1}}t_02^kM^{2-\gamma}+6k\le K_kA_Mt_02^kF_M^{k-1}M^{2-\gamma}+6k$, because $K_k-2k=2k^2+498k-486>0$.
\end{proof}

The next corollary collects what the rest of the paper uses: the public test, the structure of the forest, and the length.

\begin{corollary}[Descents on the construction's schedule]\label{cor:descents}\leanref{cor:descents}
Let $M$ be a power of two, use the schedule of \cref{def:schedule}, and fix as roots $t_02^k$ tuples of bit arrays in $\{0,1\}^{m\times M}$, $2^k$ for each of the $t_0$ templates, with that template's address maps. Whether the direct branch is taken depends only on $M$, $k$ and $\alpha$ (\cref{lem:direct-test}).
\begin{enumerate}[label=(\alph*),nosep]
\item \emph{Direct branch.} Storing every value of the roots against the constant $1$ writes all of them as bilinear forms in lists of total length $\Lambda\le t_02^kM^2+6k<(2k)^{1/3^{k-1}}t_02^kM^{2-\gamma}+6k$.
\item \emph{Recursive branch.} For every choice of the weights, the construction's descent forest $\mathfrak T$ has the following properties.
\begin{enumerate}[label=(\arabic*),nosep]
\item Every node is a reduced bit state at a round $\nu\le k$ and a level $t\le\nu-1$, and every path has at most $k-1$ descents.
\item At every node at a round $\nu<k$, \eqref{eq:bd-matching} holds over $\Z$, hence modulo every prime, and $0\le\Sigma_{R,b,\mathcal M}\le r_\nu\le M$.
\item For each level $t$, let $\mathbf l_{1,t}$ and $\mathbf l_{2,t}$ list the first-side and the second-side entries (\cref{cor:layer-realise}) of the nodes at level $t$. Every value of a cell of a node at level $t$ is $\mathbf l_{1,t}^\top\mF\,\mathbf l_{2,t}$ for a public integer matrix $\mF$, in which the cross terms of \eqref{eq:bd-matching} enter with coefficient $-1$.
\item Each invocation of \cref{lem:weighted-descent} at a node at round $\nu$ and level $t$ gives, for every grid $(R,b)$ and matching $\mathcal M\in\mathfrak M_\nu$,
\[
\varphi_{R,b}\,\psi_{\mathcal M}\,\Sigma_{R,b,\mathcal M}=\sum_{\tilde s_1,\tilde s_2=0}^{P_p-1}2^{\tilde s_1+\tilde s_2}\sum_{(x,y)\in\mathcal M}\mathbf l_{1,t+1}^\top\,\mF^{(\tilde s_1\tilde s_2)}_{x,y}\,\mathbf l_{2,t+1},
\]
where $\mF^{(\tilde s_1\tilde s_2)}_{x,y}$ is the matrix of \cref{cor:layer-realise} for the cell $(i_{R,x},(b,x,z),y'')$ of the child $\mathfrak S^{\tilde s_1\tilde s_2}$, with $z=\lceil y/B_{\nu+1}\rceil$ and $y''=y-(z-1)B_{\nu+1}$. This is an identity of integers below $2^{2P_p}r_\nu$, so it holds modulo the group order of level $t+1$.
\item The shape of $\mathfrak T$, and every index set and coefficient in (3) and (4), depend only on $M$, $m$, $k$, $\alpha$, $t_0$, $\ell_1$, $\ell_2$, $P_p$, the group orders and the address maps of the roots, not on the arrays or the weights.
\end{enumerate}
\item In both branches, $\Lambda\le6k+K_kA_Mt_02^kF_M^{k-1}M^{2-\gamma}$ with $K_k=2k^2+500k-486$, and in the recursive branch the counts of \cref{lem:count,lem:history-rows,lem:node-costs} hold.
\end{enumerate}
\end{corollary}

\begin{proof}
Part (a) is the direct case of \cref{lem:list-length} (the first list $(1)$, padded, and the $t_02^kM^2$ values). In (b), item (1) is \cref{lem:descent-terminates}. Item (2) is \cref{lem:layer}(ii), with (A) from \cref{lem:schedule}(3). Item (3) is \cref{cor:layer-realise} for the family of nodes at level $t$ (\cref{lem:descent-terminates}), with the signs of \eqref{eq:bd-matching}. For item (4), $B_{\nu+1}$ divides $B_\nu$ (\cref{lem:schedule}(1)), so \cref{lem:weighted-descent} gives \eqref{eq:bd-weighted}; the children are nonempty nodes at level $t+1$, and \cref{cor:layer-realise} for the level-$(t+1)$ family, which contains them and their subtraction descendants, expands each of their values. Both sides are integers below $2^{P_p}\cdot2^{P_p}\cdot r_\nu$, since $\Sigma_{R,b,\mathcal M}\le r_\nu$. Item (5) is \cref{lem:descent-terminates} with \cref{lem:layer}(vi). Part (c) is \cref{lem:list-length,lem:count,lem:history-rows,lem:node-costs}.
\end{proof}

\begin{remark}[Degree-two attacks]\label{rem:degree-two-attacks}
By~\cite[Lemma~4.4]{BBKK18}, the image of a normalised degree-two map $\bar p=(p_{i,j})_{i,j\in[M]}$ on $\{\pm1\}^{n_{\mathsf{var}}}$ can be refuted efficiently at uniform targets in $\{\pm1\}^{M^2}$ when $M^2>K\,s(\bar p)\,n_{\mathsf{var}}\log^2n_{\mathsf{var}}$, for an absolute constant $K$ and $s(\bar p)=M^{-2}\max_{\mathbf x}\sum_{i,j}p_{i,j}(\mathbf x)^2$ (at most the largest number of monomials of a $p_{i,j}$). The proof uses the normalisation (mean $0$ and mean square $1$ under uniform inputs) only through the mean, which removes the constant term of the objective before the integrality-gap bound~\cite[Thm.~A.3]{BBKK18}; for any degree-two map that term is $O(\sqrt{M^2s(\bar p)\log n_{\mathsf{var}}})$ with high probability, below the bound $O(\sqrt{n_{\mathsf{var}}M^2s(\bar p)})$ of~\cite[Lemma~4.6]{BBKK18}. So the same algorithm refutes the image of every degree-two map under a condition of the same form, with $\bar p$ and $s(\bar p)$ in the units of the targets; rescaling $\bar p$ would make the targets no longer values of the outputs.

Identity~\eqref{eq:ov-output-matrix}, on the schedule of \cref{def:schedule} with $k=d$, writes $M^2$ outputs as degree-two forms in $O_d(M^{2-\gamma})$ private entries (the descent forest of \cref{def:descent-forest} with $W=0$; \cref{lem:schedule,lem:descent-terminates,lem:forest-count,lem:costs}). This does not contradict~\cite{BBKK18}. First, we assume nothing about the identity beyond the security of $G_I$, and a refutation of its image would distinguish $G_I$ on $M$ seeds from uniform. Second, the condition fails when the entries are encoded separately. Let the seeds range over all of $\{0,1\}^m$ (as for a local PRG, \cref{cor:local-prg}), let no output be constant (a constant output would distinguish $G_I$ from uniform), let $d\ge2$, and let every output read $d$ distinct seed bits (padding with distinct addresses arranges this). Then all but a fraction $o(1)$ of the outputs lie in a matching of round~$1$ of the full size $r_1=2^{\lfloor2\gamma\log M\rfloor}>M^{2\gamma}/2$ whose private sum takes every value in $\{0,\dots,r_1\}$. Write each entry of $\vz_1$ and $\vz_2$ as an affine function of its own $\pm1$ variables, $n_{\mathsf{var}}$ in all, taking every value the entry takes as the seeds vary, and let $p_{i,j}=2(\vz_1\otimes\vz_2)^\top\mathbf f_{i,j}-1$, so that $\bar p$ maps the encoding of any $M$ seeds to their outputs written as $\pm1$, like the targets. Then $s(\bar p)\cdot n_{\mathsf{var}}\ge(1-o(1))\,r_1M^2/2$, whereas the condition needs $s(\bar p)\cdot n_{\mathsf{var}}<M^2/(K\log^2n_{\mathsf{var}})$; so it fails for all large $M$, whatever $K$. The attacks on block-wise locality two~\cite[Thm.~1.3]{BBKK18},~\cite[Thm.~1.1]{LV17} do not apply either. They are stated for Boolean-valued generators (\cite[Thm.~1.1]{LV17} moreover with one predicate and uniform seeds), which $\bar p$ is not for large $M$, and the size of the blocks rules them out in any case: almost every output depends on at least $r_1$ nonconstant entries of $\vz_2$, so if every output lies inside two blocks of variables, some block has at least $r_1/2$ variables, and these attacks then need at least about $2^{r_1/2}$ outputs, far more than $M^2$ for large $M$. All of this holds on the schedule of the warm-up (\cref{cor:tile}), with the $\gamma$ of that schedule, and so for the structured-seed PRG of \cref{lem:warmup-sprg} read over the integers: when its field has prime order above $M$, as in \cref{sec:warmup}, its private seed holds these entries, and its forms over that field are these forms taken modulo that order.
\end{remark}

%% file: obfuscation-pairings-local-prg-source/sec-warmup.tex
\section{Warm-up: \iO{} from bilinear maps, a local PRG and LWE}\label{sec:warmup}

This section shows how the bilinear decomposition of \cref{sec:bilinear} gives \iO{} once LWE is also assumed. Running a local PRG on many seeds under one public index gives a structured-seed PRG in the sense of~\cite{GJLS21} (\cref{lem:warmup-sprg}), but we know no linear-time seed sampler for it, which~\cite{GJLS21} need for fast encryption. The construction of~\cite{GJLS21}, with the quadratic scheme of \cref{def:quad-scheme} as its partially hiding FE, then gives FE with short ciphertexts whose encryptor is slow but shallow. LWE makes a shallow encryptor fast, and~\cite{BV15} finishes. LWE enters three times: in the one-key FE of~\cite[Thm.~7.2]{GJLS21}, in the homomorphic secret sharing of their amplification~\cite[Thm.~5.1]{GJLS21}, and in the step from short to fast. The idea of that step is from~\cite{LPST16a}; that the encryptor's depth is the obstacle, and that shallow encryptors avoid it, is observed in~\cite[App.~C]{BDGM22}. The two steps that are new, the structured-seed PRG and the use of the quadratic scheme, are given in more detail; the rest of the proof of \cref{thm:warmup} is only sketched. Our main construction (\cref{thm:main}) uses neither LWE nor the constructions of~\cite{GJLS21} and~\cite{GKPVZ13}.

A primitive or assumption with parameter $\kappa$ (for LWE, the dimension) is \emph{sub-exponentially secure} (for an assumption, \emph{hard}) if, for some constant $c>0$, every polynomial-size test has gap at most $2^{-\kappa^{c}}$ for all large $\kappa$ (cf.~\cite[p.~10]{BV15}).

\begin{lemma}[A structured-seed PRG without linear efficiency]\label{lem:warmup-sprg}
Let $G$ be a $k$-local PRG family with stretch $m\mapsto m^{1+\tau}$, fix a rational $0<\alpha<\tau/(1+\tau)$, and let $\gamma>0$ be the exponent of \cref{cor:tile} for $(k,\alpha)$. There is a constant $n_{\mathsf{sp},0}$ such that the following is a structured-seed PRG in the sense of~\cite[Defs.~6.1--6.3]{GJLS21}, for every length parameter $n_{\mathsf{sp}}$. Put $n^*_{\mathsf{sp}}=\max(n_{\mathsf{sp}},\lambda,n_{\mathsf{sp},0})$ and $M=\lceil (n^*_{\mathsf{sp}})^{1/(2-\gamma)}\rceil$. Sample one index of $G$ at seed length $\lfloor M^{1-\alpha}\rfloor$ and run $G$ on $M$ independent seeds. Encode the first $M$ outputs on each seed by the bilinear decomposition, with one copy per pattern of $k$ bits, and output the first $\lceil n_{\mathsf{sp}}^{2/(2-\gamma)}\rceil\le M^2$ of the $M^2$ bits. The resulting PRG works over any odd prime $p$ of $\poly(\lambda)$ bits independent of $n_{\mathsf{sp}}$, which its public parameters contain with $n_{\mathsf{sp}}$ and $M$; it has an empty public seed, a private seed in $\Z_p^{n_{\mathsf{sp}}\cdot\poly(\lambda)}$ (the two lists, padded with zeros to this fixed length), stretch $2/(2-\gamma)>1$ and complexity $(\mathsf{arith}\text{-}\NCz,\deg 2)$. If $G$ is sub-exponentially secure, so is the structured-seed PRG. With the public wiring compiled from the index, its seed sampler is a circuit of size polynomial in $M$ and, for $p>M$, of depth $O(\log k+\log M)$. We do not claim linear efficiency~\cite[Remark~6.3]{GJLS21}.
\end{lemma}

\begin{proof}[Proof sketch]
\emph{Decoding.} For each pattern $\mathbf{q}\in\{0,1\}^k$, apply \cref{cor:tile} to the $k$ arrays whose $j$th columns are the seed $\vsigma_j$ or its complement, according to the bits of $\mathbf{q}$. This writes the 0/1 indicator $\mathbf 1[\vsigma_j|_{\mathbf a(i)}=\mathbf{q}]$, where $\mathbf a(i)$ lists the $k$ addresses of output $i$, as $(\mathbf{l}_1^{\mathbf{q}})^\top\mathbf{F}^{\mathbf{q}}_{ij}\,\mathbf{l}_2^{\mathbf{q}}$ over $\Z$. Summing over the patterns accepted by the truth table of output $i$ writes $G(\vsigma_j)_i$ as one public bilinear form in the concatenated lists. Their length is $O(2^{k}A_{k,\alpha}M^{2-\gamma})=O(n^*_{\mathsf{sp}})$, at most $n_{\mathsf{sp}}\cdot\poly(\lambda)$ as $n^*_{\mathsf{sp}}\le n_{\mathsf{sp}}\lambda n_{\mathsf{sp},0}$, and the first list contains~$1$.

\emph{Pseudorandomness.} A hybrid over the $M$ seeds, each step one call to the security of $G$ under the public index, gives~\cite[Def.~6.2]{GJLS21}. The seed length of $G$ is at least $(n^*_{\mathsf{sp}})^{(1-\alpha)/(2-\gamma)}/2\ge\lambda^{\Omega(1)}$.

\emph{Depth.} Every entry of the second list is a sum of at most $M$ products of at most $k$ literals of seed bits (\cref{cor:tile}). This is an integer in $[0,M]$, computed by a tree of $\mathsf{AND}$ gates and a carry-save adder.
\end{proof}

\paragraph{Short ciphertexts.} Let $f\colon\{0,1\}^n\to\{0,1\}^o$ be a circuit of depth $d_f$ and size $s$. We use the construction of~\cite[Sec.~9 and Fig.~8]{GJLS21} with the structured-seed PRG of \cref{lem:warmup-sprg}, the one-key FE $\mathsf{1LGFE}$ of~\cite[Thm.~7.2]{GJLS21} from LWE, and, as its partially hiding FE, the quadratic scheme of \cref{def:quad-scheme}. All components run at the security parameter $\kappa:=\max(\lambda,\lceil C\log(2(n+1)(d_f+1)(s+1))\rceil)$, for a constant $C$ large enough that every group order that $\mathcal P(1^\kappa)$ outputs exceeds $M$ and four times the decoding radius of~\cite[Fig.~8]{GJLS21} plus one, so that the test there tells $0$ from~$1$. One group $\Gamma\leftarrow\mathcal P(1^\kappa)$ is drawn with the public parameters, and its order $p$ is the prime of all three components. The public seed is empty, so each function for which~\cite[Fig.~8]{GJLS21} issues a key is a quadratic form in the vector formed by the constant~$1$, the private seed and the master key of $\mathsf{1LGFE}$. We encrypt two copies of this vector; the key is that of \cref{def:quad-scheme} for the column of coefficients of the form, together with $\gp{\mA_1}{2}$, $\gp{\mA_2}{2}$ and the circuit, from which decryption recomputes the columns with the public parameters.

The proof of~\cite[Thm.~9.2]{GJLS21} uses a simulator for the partially hiding FE~\cite[Def.~4.3]{GJLS21}, whose outputs lie in $\G_T$, but only for key values that are known scalars: computed in the clear in Hybrids~1 and~2, and simulated keys of $\mathsf{1LGFE}$ in Hybrid~3. So \cref{lem:quad-instance} serves in its place, for all outputs at once, with these values encoded in $\G_2$ and all other data as auxiliary input. By \cref{lem:quad-instance} and the paragraph after it, this step costs $3\varepsilon+5/(p_{\min}(\kappa)-1)$, where $\varepsilon$ bounds the gap in \cref{asm:bilateral-2lin} of tests larger by a polynomial; no other group assumption is used.

\begin{theorem}[Warm-up]\label{thm:warmup}
Assume that bilateral 2-Lin (\cref{asm:bilateral-2lin}) is sub-exponentially hard, that a PRG of constant locality and polynomial stretch is sub-exponentially secure, and that, for some constant $0<\rho<1$, LWE in dimension $n_{\mathsf{lwe}}$, with discrete Gaussian noise of parameter $s_{\mathsf{lwe}}\ge\sqrt{n_{\mathsf{lwe}}}$ truncated to $[-\sqrt{n_{\mathsf{lwe}}}\,s_{\mathsf{lwe}},\sqrt{n_{\mathsf{lwe}}}\,s_{\mathsf{lwe}}]$, as in~\cite[Sec.~7.2]{GJLS21}, and modulus-to-noise ratio up to $2^{n_{\mathsf{lwe}}^{\rho}}$, is sub-exponentially hard. Then there is an indistinguishability obfuscator for all polynomial-size circuits.
\end{theorem}

\begin{proof}[Proof sketch]
\emph{Single-key FE with short ciphertexts.} By the proof of~\cite[Thm.~9.2]{GJLS21}, with the simulation security of $\mathsf{1LGFE}$ from LWE~\cite[Thm.~7.2]{GJLS21} and with \cref{lem:quad-instance} in place of the simulator of the partially hiding FE, this construction, with the key noise of $\mathsf{1LGFE}$ changed as said at the end of this proof, is a single-key FE scheme with the simulation security of~\cite[Def.~4.3]{GJLS21} for a constant parameter in $(0,1)$, and by the first sentence of~\cite[Thm.~9.1]{GJLS21} its ciphertexts are short. The amplification of~\cite[Thm.~5.1]{GJLS21}, with $\kappa$ shares and a homomorphic secret sharing from LWE~\cite{BGG18} (see~\cite[Sec.~5.1]{GJLS21}), turns it into a single-key, selectively secure FE scheme $\mathsf{FE}$ whose ciphertexts have $n_{\mathsf{ct}}\le o^{(2-\gamma)/2}\cdot\poly(\lambda,n,d_f,\log s)$ bits, where $2/(2-\gamma)$ is the stretch of \cref{lem:warmup-sprg}.

\emph{The encryptor is shallow.} Encryption in $\mathsf{FE}$ shares the input and then, for each share in parallel, runs the setup and the encryption of $\mathsf{1LGFE}$, the seed sampler and the encryption of \cref{def:quad-scheme}~\cite[Fig.~8 and Thm.~5.1]{GJLS21}. Sharing, within the efficiency that~\cite[Sec.~5.1]{GJLS21} require of the secret sharing, and the setup and the encryption of $\mathsf{1LGFE}$~\cite[Secs.~7.2 and~9]{GJLS21} are circuits of size $\poly(\kappa,n,d_f)$, the seed sampler has depth $O(\log k+\log M)$ as $p>M$ (\cref{lem:warmup-sprg}), and each group element of the quadratic ciphertext takes depth $\poly(\kappa)$. So the encryption circuit of $\mathsf{FE}$, which can be printed from the public key in polynomial time, has polynomial size and depth $\poly(\lambda,n,d_f,\log s)$. We bound its size only by a polynomial, not sublinearly in~$o$: we have no linear-time seed sampler, so the second sentence of~\cite[Thm.~9.1]{GJLS21} does not apply.

\emph{Fast encryption.} We follow~\cite[Fig.~5]{BV15}, with an $\mathsf{FE}$ ciphertext in place of a randomized encoding. Let $\mathsf{PRG}$ be the tree~\cite{GGM86} of applications of the local PRG; its depth is logarithmic in its output length. For each $i\in[n_{\mathsf{ct}}]$, setup generates an instance of the single-key FE of~\cite{GKPVZ13} from LWE~\cite[Thm.~4]{BDGM22}, with a key for the circuit that, on input $(\vx,\vr)$, outputs bit $i$ of $\mathsf{FE}.\Enc(\pk,\vx;\mathsf{PRG}(\vr))$, and, in a trapdoor mode that encryption does not use, bit $i$ of a hardwired string masked by $\mathsf{PRG}$, given the seed of the mask. To encrypt $\vx$, encrypt it with one short uniform $\vr$ under every instance. These circuits have $n+\poly(\lambda)$ inputs and depth $\poly(\lambda,n,d_f,\log s)$, and encryption in~\cite{GKPVZ13} takes time polynomial in $\lambda$, the number of inputs and the depth of the circuit, independent of its size~\cite[Sec.~3.1 and the proof of Claim~4.6]{GKPVZ13}. As $o\le s$, the encryption circuit has size at most $n_{\mathsf{ct}}\cdot\poly(\lambda,n,d_f,\log s)\le s^{1-\gamma/4}\,\Phi(n,d_f,\lambda)$ for a polynomial $\Phi$: the scheme is weakly depth-succinct~\cite[Def.~2.1]{BV15}. For security, the hybrids hardwire a masked encryption of the challenge message, switch the instances one at a time to the trapdoor mode, which leaves every output unchanged, replace $\mathsf{PRG}(\vr)$ by uniform coins, and use the security of $\mathsf{FE}$.

\emph{\iO{}.} By~\cite[Cor.~4.4]{BV15} the scheme becomes succinct, by~\cite[Thm.~3.2]{BV15} a succinct puncturable FE scheme, and by~\cite[Thm.~3.3 and Cor.~3.4]{BV15} an indistinguishability obfuscator. Sub-exponential security absorbs the loss $2^{n^2}$ of the last step for circuits with $n$ inputs, and the one-way functions that~\cite{BV15} use come from the local PRG.

A complete proof needs quantitative, sub-exponential versions of the cited LWE-based components at explicit parameters, correct on every tape as~\cite[Def.~2.1]{BV15} requires of FE (which is why the noise is truncated), in particular of the one-key FE of~\cite[Sec.~7]{GJLS21} with the encryption of its attribute by the predicate encryption of~\cite{GVW15}; we do not write these out. Three points need care in the one-key FE of~\cite[Sec.~7]{GJLS21}: its secret must have first entry~$1$, as~\cite[Sec.~7.1]{GJLS21} assume; the homomorphic encryption that hides its attribute inside the predicate encryption of~\cite{GVW15} must decrypt with a small error for both values of a bit; and its key noise must be uniform on an interval of integers whose length is a power of two, as the packing of~\cite[Fig.~8]{GJLS21} needs, while~\cite[Fig.~1]{GJLS21} use an interval of odd length. The proof of~\cite[Claim~7.2]{GJLS21} applies to any long enough interval; we do not write out the simulator for this noise.
\end{proof}

%% file: obfuscation-pairings-local-prg-source/sec-delegation.tex
\providecommand{\sh}[1]{\mathsf{sh}^{\mathsf{#1}}}
\providecommand{\npay}{n_{\mathsf{pay}}}
\section{Delegating the private sums}\label{sec:delegation}

In this section we give the full version of keyed column selection (\cref{sec:ov-delegate}): the decryptor obtains, from the ciphertext of level $t+1$, the entries of the ciphertext of level $t$ that depend on private sums, and the encryptor never computes these sums. \Cref{sec:dl-omitted} writes each private sum in two digits and names the entries of the ciphertext of level $t$ that depend on it (\cref{def:digits,lem:missing-entries}). These entries are affine in the private sum, so each is the product of two masked shares, one computed from each digit. \Cref{sec:dl-selection} gives the decryptor the shares at the two digits: it defines keyed column selection (\cref{def:selector}), writes its key columns as bilinear forms at level $t+1$, with the counts that \cref{sec:bilinear} uses (\cref{lem:selector-realization}), shows that the decryptor obtains the entries on every tape (\cref{lem:selector-correct}), and shows that, for uniform masks, the two shares at the digits are a uniform sharing of the entries (\cref{lem:masked-shares}). The security of keyed column selection is part of \cref{sec:fe-security} (\cref{lem:selector,lem:order}).

\paragraph{Setup.} Throughout this section we are in the recursive branch of \cref{cor:descents}, and $\mathfrak T$ is the construction's descent forest (\cref{sec:bd-descents}), with the weights that \cref{def:selector} fixes; in the direct branch no node has private sums, and nothing here is used. A node $\mathfrak S$ of $\mathfrak T$ at round $\nu<k$ has the grids $\mathcal G$ and the matchings $\mathfrak M_\nu$ of \cref{def:row-groups,def:partition}, and its $Z_{\mathfrak S}=|\mathcal G||\mathfrak M_\nu|$ private sums are $\Sigma_{R,b,\mathcal M}$ for $(R,b)\in\mathcal G$ and $\mathcal M\in\mathfrak M_\nu$. Each level $t\in\{0,\dots,k-1\}$ has its own pairing group, with description $\Gamma_t$ and prime order $p_t$, where $4M<p_t<2^{P_p}$ (\cref{lem:group-params}), and its own instance of the quadratic scheme of \cref{def:quad-scheme}, on two vectors $\vz_1,\vz_2$, the \emph{vectors of level $t$}. At levels $t\ge1$ these are the two lists of level $t$ (\cref{def:selector}), padded to length at least three; at level $0$, $\vz_2$ is the second list of level $0$ and $\vz_1$ is formed from the first (\cref{lem:pattern-forms}). The groups of all levels are drawn at the one group parameter $\kappa$ of \cref{lem:group-params}, so at every level the elements of $\G_1$ and of $\G_2$ have encodings of at most $\ell_1=\ell_1(\kappa)$ and $\ell_2=\ell_2(\kappa)$ bits (\cref{def:pairing-group}). In a payload, an element of $\G_s$ ($s\in\{1,2\}$) is given by its \emph{written form}: its encoding, then a $1$, then zeros, to $\ell_s+1$ bits. The written form determines the element, which is read off by deleting the trailing zeros and the last $1$. For a triple of elements, $\langle\cdot\rangle$ denotes the concatenation of their written forms.

\subsection{Digits and omitted entries}\label{sec:dl-omitted}

A private sum is a small integer, at most the size $r_\nu$ of its matching (\cref{cor:descents}(b)(2)), so two digits in a base of about $\sqrt{r_\nu}$ describe it, and a guess of both digits ranges over about $r_\nu$ values. The base and the number of payload bits were fixed in \cref{sec:bd-descents}, since the counts of \cref{lem:count,lem:node-costs} depend on them.

\begin{definition}[Digits]\label{def:digits}\leanref{def:digits}
Let $\mathfrak S$ be a node of $\mathfrak T$ at round $\nu<k$ with private sums. Its base $D_{\mathfrak S}=2^{e_{\mathfrak S}}$ and its payload length $L_{\mathfrak S}=L=1+2\npay$, with $\npay=\ell_2+2\ell_1+3$, are those of \cref{sec:bd-descents}, where $e_{\mathfrak S}$ is the least integer with $4^{e_{\mathfrak S}}\ge r_\nu+1$. The \emph{digits} of a private sum $\Sigma$ of $\mathfrak S$ are the integers $\Sigma^{\mathsf{hi}},\Sigma^{\mathsf{lo}}\in[0,D_{\mathfrak S})$ with $\Sigma=D_{\mathfrak S}\Sigma^{\mathsf{hi}}+\Sigma^{\mathsf{lo}}$, each written with $e_{\mathfrak S}$ bits, least significant first.
\end{definition}

The digits exist and are unique, since $0\le\Sigma\le r_\nu<4^{e_{\mathfrak S}}=D_{\mathfrak S}^2$. By \cref{lem:digit-facts}, \cref{lem:bd-floors}(b) (with (A), \cref{lem:schedule}(3)) and \cref{lem:group-params}, $D_{\mathfrak S}^2\le4r_\nu\le4M<p_t$ for every level $t$.

Recall the ciphertext of level $t$ (\cref{def:quad-scheme}). With coins $\mathbf r_0,\mathbf r_1,\mathbf r_2\in\F_{p_t}^2$, matrices $\mathbf A_0$, $\mathbf A_1$, $\mathbf A_2$ with two rows and $\mathbf W_0$ with three, and the vectors $\vz_1,\vz_2$ of level $t$, it is $\bigl(\gp{\mathbf c_0,\vy_1,\vy_0}{1},\gp{\vy_2}{2}\bigr)$, where
\[
\mathbf c_0^\top=\mathbf r_0^\top\mathbf A_0,\qquad \vy_1^\top=\mathbf r_1^\top\mathbf A_1+\vz_1^\top,\qquad \vy_2^\top=\mathbf r_2^\top\mathbf A_2+\vz_2^\top,\qquad \vy_0^\top=\mathbf c_0^\top\mathbf W_0+(\mathbf r_1\otimes\vz_2\,\|\,\vy_1\otimes\mathbf r_2)^\top,
\]
and the public key contains $\gp{\mathbf A_0,\mathbf A_0\mathbf W_0,\mathbf A_1}{1}$ and $\gp{\mathbf A_1,\mathbf A_2}{2}$. We index the part $\mathbf r_1\otimes\vz_2$ of $\vy_0$ by pairs $(\iota,j)\in\{1,2\}\times[|\vz_2|]$, so that its entry $(\iota,j)$ is $r_{1,\iota}z_{2,j}$.

\begin{lemma}[The omitted entries]\label{lem:missing-entries}\leanref{lem:missing-entries}
Let $t\in\{0,\dots,k-1\}$, and let $\Sigma$ be a private sum of a node at level $t$, at coordinate $j$ of $\vz_2$. In the ciphertext of level $t$, the three entries
\begin{equation}\label{eq:dl-omitted}
\gp{(\vy_2)_j}{2}=\gp{(\mathbf r_2^\top\mathbf A_2)_j+\Sigma}{2},\qquad \gp{(\vy_0)_{(\iota,j)}}{1}=\gp{(\mathbf r_0^\top\mathbf A_0\mathbf W_0)_{(\iota,j)}+r_{1,\iota}\Sigma}{1}\quad(\iota=1,2)
\end{equation}
are the only ones in which $\Sigma$ appears. Every other entry, in particular $\gp{\mathbf c_0}{1}$, all of $\gp{\vy_1}{1}$ and the last $2|\vz_1|$ entries of $\gp{\vy_0}{1}$, is computed by group operations from the public key, the coins and the entries of $\vz_1$ and $\vz_2$ that are not private sums. No node at level $k-1$ has private sums.
\end{lemma}

\begin{proof}
Private sums are second-side entries of the nodes (\cref{cor:layer-realise}), so they lie in $\vz_2$; the entries of $\vz_1$ are tables, constants and the entries of \cref{def:selector} at levels $t\ge1$, and at level $0$ they are formed from the first list and the shares of the input (\cref{lem:pattern-forms}). We go through the four fields. First, $\gp{\mathbf c_0}{1}=\mathbf r_0^\top\gp{\mathbf A_0}{1}$ involves no list. Second, $\gp{\vy_1}{1}=\mathbf r_1^\top\gp{\mathbf A_1}{1}+\gp{\vz_1}{1}$ involves only $\vz_1$. Third, the entry $j'$ of $\vy_2$ is $(\mathbf r_2^\top\mathbf A_2)_{j'}+z_{2,j'}$, which involves only coordinate $j'$ of $\vz_2$. Fourth, $\mathbf c_0^\top\mathbf W_0=\mathbf r_0^\top(\mathbf A_0\mathbf W_0)$ is computed from $\gp{\mathbf A_0\mathbf W_0}{1}$; the entry $(\iota,j')$ of $\mathbf r_1\otimes\vz_2$ adds $r_{1,\iota}z_{2,j'}$, which involves only coordinate $j'$; and the entries $y_{1,i}r_{2,\iota}$ of $\vy_1\otimes\mathbf r_2$ are computed from $\gp{\vy_1}{1}$ as $r_{2,\iota}\cdot\gp{y_{1,i}}{1}$. So $\Sigma=z_{2,j}$ enters exactly the entries \eqref{eq:dl-omitted}. Finally, a node at level $k-1$ is at a round $\nu\ge k$ by \cref{lem:descent-terminates}, hence at round $k$, where there are no private sums.
\end{proof}

The encryptor sends the ciphertext of every level with the entries \eqref{eq:dl-omitted} omitted, for every private sum of that level. By the last sentence of \cref{lem:missing-entries}, the ciphertext of level $k-1$ is sent complete. The encryptor does not compute the omitted entries, since it does not compute $\Sigma$. But their exponents are affine in $\Sigma=D_{\mathfrak S}\Sigma^{\mathsf{hi}}+\Sigma^{\mathsf{lo}}$, with known slopes and constant terms available in the exponent, so each entry is the product of a share computed from $\Sigma^{\mathsf{hi}}$ and a share computed from $\Sigma^{\mathsf{lo}}$, both masked by a fresh exponent drawn by \cref{lem:modp-draw}, statistically close to uniform (\cref{def:selector}).

\subsection{Keyed column selection}\label{sec:dl-selection}

Keyed column selection for a node at level $t$ is computed at level $t+1$. For every guess of the two digits, shifted by two secret integers, and every bit $b$ of a payload for that guess, a pair of key columns at level $t+1$ computes the vector of \eqref{eq:ov-selection}. Its first component is the payload bit at the right guess, and the first payload bit is a zero flag that singles out that guess. The product of the private sum with the random matrix and column is given at level $t+1$ by the weighted children of \cref{sec:bilinear} (\cref{lem:weighted-descent}); the other terms are products of entries that the encryptor computes. After the flag, the payload at a guess consists of the written forms of the shares at the two guessed digits.

\begin{definition}[Keyed column selection]\label{def:selector}\leanref{def:selector}
Let $\mathfrak S$ be a node of $\mathfrak T$ at round $\nu<k$ and level $t$ with $Z_{\mathfrak S}>0$, write $e=e_{\mathfrak S}$, $D=D_{\mathfrak S}$ and $L=L_{\mathfrak S}$, and let $p=p_{t+1}$. For integers $x,x'\in[0,D)$, $x\oplus x'\in[0,D)$ is the integer whose binary digits are the XORs of those of $x$ and $x'$. A \emph{triple} is a pair of a grid $(R,b)\in\mathcal G$ and a matching $\mathcal M\in\mathfrak M_\nu$; when we name the objects of one private sum we fix its triple and drop it from the notation, writing $\Sigma=\Sigma_{R,b,\mathcal M}$. \emph{Keyed column selection} at $\mathfrak S$ consists of the following data, which the encryptor draws independently of all its other randomness, and of the key columns below.
\begin{itemize}[nosep]
\item \textbf{Shifts.} For each triple, two uniform $e$-bit integers $\xi_1,\xi_2\in[0,D)$. (The shifts make the right guess uniform and independent of $\Sigma$; \cref{lem:selector} uses this.)
\item \textbf{Matrices and columns.} For each payload index $u\in[0,L)$, independently: for each grid $(R,b)$ and each $\hat\imath\in[0,D)$, a $2\times2$ matrix $\mathbf R^{(u)}_{R,b,\hat\imath}$ over $\F_p$, replaced by the identity matrix if it is singular; and for each matching $\mathcal M$ and each $\hat\jmath\in[0,D)$, a column $\mathbf q^{(u)}_{\mathcal M,\hat\jmath}\in\F_p^2$, replaced by $(1,0)^\top$ if it is zero. Each entry is drawn by \cref{lem:modp-draw}. For a fixed triple we write $\mathbf R^{(u)}_{\hat\imath}$ and $\mathbf q^{(u)}_{\hat\jmath}$ for the matrix of its grid and the column of its matching. (A matrix serves all the matchings of its grid and a column all the grids of its matching, so that their entries are weights of \cref{lem:weighted-descent}.)
\item \textbf{Masks and shares.} For each triple, with $\Sigma$ at coordinate $j$ of $\vz_2$ of level $t$, three independent \emph{masks} $\upsilon,\upsilon_1,\upsilon_2\in\F_{p_t}$, each drawn by \cref{lem:modp-draw}; the security proof replaces them by uniform masks, and \cref{lem:fe-selective} counts the difference. With the coins $\mathbf r_0,\mathbf r_1,\mathbf r_2$ and the matrices of the quadratic scheme of level $t$ (\cref{sec:dl-omitted}), the \emph{shares} of $\Sigma$ at $x\in[0,D)$ are the triples of elements of $\G_2,\G_1,\G_1$ of level $t$
\[
\begin{aligned}
\sh{hi}(x)&:=\bigl(\gp{(\mathbf r_2^\top\mathbf A_2)_j+Dx+\upsilon}{2},\ \gp{(\mathbf r_0^\top\mathbf A_0\mathbf W_0)_{(1,j)}+r_{1,1}Dx+\upsilon_1}{1},\\
&\phantom{{}:=\bigl(}\gp{(\mathbf r_0^\top\mathbf A_0\mathbf W_0)_{(2,j)}+r_{1,2}Dx+\upsilon_2}{1}\bigr),\\
\sh{lo}(x)&:=\bigl(\gp{x-\upsilon}{2},\ \gp{r_{1,1}x-\upsilon_1}{1},\ \gp{r_{1,2}x-\upsilon_2}{1}\bigr),
\end{aligned}
\]
with exponents in $\F_{p_t}$. The encryptor computes them from $\gp{\mathbf A_2}{2}$ and $\gp{\mathbf A_0\mathbf W_0}{1}$ in the public key of level $t$, its coins and the masks, and never computes $\Sigma$. (The masks hide the low digit, whose discrete logarithm is small; \cref{lem:masked-shares}.)
\item \textbf{Payloads.} For each triple and each \emph{guess} $(\hat\imath,\hat\jmath)\in[0,D)^2$, the \emph{payload} consists of the $L$ bits $b_0(\hat\imath,\hat\jmath),\dots,b_{L-1}(\hat\imath,\hat\jmath)$: the \emph{zero flag} $b_0(\hat\imath,\hat\jmath)=0$, followed by the written forms
\[
\bigl(b_1(\hat\imath,\hat\jmath),\dots,b_{L-1}(\hat\imath,\hat\jmath)\bigr)=\langle\sh{hi}(\hat\imath\oplus\xi_1)\rangle\,\|\,\langle\sh{lo}(\hat\jmath\oplus\xi_2)\rangle,
\]
$\npay$ bits for each share, so that $L-1=2\npay$. For $1\le u\le\npay$ the bit $b_u(\hat\imath,\hat\jmath)$ does not depend on $\hat\jmath$, and for $u>\npay$ it does not depend on $\hat\imath$. The payload at a guess is a function of $(\hat\imath\oplus\xi_1,\hat\jmath\oplus\xi_2)$, the masks, and the coins and public key of level $t$.
\item \textbf{Selection outputs.} For each triple, guess $(\hat\imath,\hat\jmath)$ and $u\in[0,L)$, the \emph{selection output} is
\begin{equation}\label{eq:dl-selection}
\mathbf w^{(u)}(\hat\imath,\hat\jmath)=\mathbf R^{(u)}_{\hat\imath}\,\mathbf q^{(u)}_{\hat\jmath}\,\bigl(\Sigma-D(\hat\imath\oplus\xi_1)-(\hat\jmath\oplus\xi_2)\bigr)+\bigl(b_u(\hat\imath,\hat\jmath),0\bigr)^\top\in\F_p^2 .
\end{equation}
\item \textbf{Weights.} For each guess $(\hat\imath,\hat\jmath)$, each $u\in[0,L)$ and each $\iota,\iota'\in\{1,2\}$, one of the $W(\mathfrak S)=4LD^2$ invocations of \cref{lem:weighted-descent} at $\mathfrak S$ in $\mathfrak T$ (\cref{sec:bd-descents}) has bit length $P_p$ and the weights $\varphi_{R,b}$ and $\psi_{\mathcal M}$, the canonical residues in $[0,p)$ of $(\mathbf R^{(u)}_{R,b,\hat\imath})_{\iota\iota'}$ and $(\mathbf q^{(u)}_{\mathcal M,\hat\jmath})_{\iota'}$, for all $(R,b)\in\mathcal G$ and $\mathcal M\in\mathfrak M_\nu$.
\item \textbf{Entries.} The node puts one constant $1$ on each list of level $t+1$, and the following elements of $\F_p$, each triple with its own copies and each element once for each value of its indices ($\hat\imath,\hat\jmath\in[0,D)$, $u\in[0,L)$, $\iota,\iota'\in\{1,2\}$):
on the first list, the entries $(\mathbf R^{(u)}_{\hat\imath})_{\iota\iota'}$ and $(\hat\imath\oplus\xi_1)(\mathbf R^{(u)}_{\hat\imath})_{\iota\iota'}$, and the payload bits $b_u(\hat\imath,\cdot)$ for $1\le u\le\npay$;
on the second list, the entries $(\mathbf q^{(u)}_{\hat\jmath})_{\iota'}$ and $(\hat\jmath\oplus\xi_2)(\mathbf q^{(u)}_{\hat\jmath})_{\iota'}$, and the payload bits $b_u(\cdot,\hat\jmath)$ for $u>\npay$.
We write $\mathbf l'_{1,t+1}$ and $\mathbf l'_{2,t+1}$ for these entries of all nodes at level $t$, in an order fixed by the shape. The \emph{lists of level $t+1$} are $\mathbf l_{1,t+1}\|\mathbf l'_{1,t+1}$ and $\mathbf l_{2,t+1}\|\mathbf l'_{2,t+1}$, with $\mathbf l_{1,t+1},\mathbf l_{2,t+1}$ as in \cref{cor:descents}(b)(3).
\item \textbf{Keys.} The functional key holds, at level $t+1$, the key of \cref{def:quad-scheme} for the column of each component of each selection output (\cref{lem:selector-realization}(d)), and no key for any other form built here.
\end{itemize}
\end{definition}

Computing the shares of one private sum takes $6D+6$ exponentiations: two for $\gp{(\mathbf r_2^\top\mathbf A_2)_j}{2}$, two for each $\gp{(\mathbf r_0^\top\mathbf A_0\mathbf W_0)_{(\iota,j)}}{1}$, and one for each of the six elements at each $x$.

The following lemma gives the counts that \cref{sec:bd-descents} uses for the list total $\Lambda$ and the number $W(\mathfrak S)$, and writes each selection output as a public bilinear form in the lists of level $t+1$. A bilinear form $\vx^\top\mF\vy$ equals $(\vx\otimes\vy)^\top\mathbf f$, where $\mathbf f$ lists the entries of $\mF$ row by row; this $\mathbf f$ is the \emph{column} of the form.

\begin{lemma}[Realisation of keyed column selection]\label{lem:selector-realization}\leanref{lem:selector-realization}
Let $\mathfrak S$ be a node of $\mathfrak T$ at round $\nu<k$ and level $t$ with $Z_{\mathfrak S}>0$, and let $p=p_{t+1}$. Keyed column selection at $\mathfrak S$ has the following properties.
\begin{enumerate}[label=(\alph*),nosep]
\item It writes each private sum in base $D_{\mathfrak S}=2^{e_{\mathfrak S}}$, with $e_{\mathfrak S}$ the least integer such that $4^{e_{\mathfrak S}}\ge r_\nu+1$, and it has $D_{\mathfrak S}^2$ guesses, each with $L_{\mathfrak S}=L=1+2\npay$ payload bits.
\item It uses exactly four invocations of \cref{lem:weighted-descent} for each guess and payload bit, so $W(\mathfrak S)=4L_{\mathfrak S}D_{\mathfrak S}^2$ in all, each with bit length $P_p$ and weights in $[0,2^{P_p})$.
\item It uses $2e_{\mathfrak S}Z_{\mathfrak S}$ shift bits, $3Z_{\mathfrak S}$ masks in $\F_{p_t}$ and $L_{\mathfrak S}D_{\mathfrak S}(4|\mathcal G|+2|\mathfrak M_\nu|)$ random elements of $\F_p$, and it puts at most $32L_{\mathfrak S}D_{\mathfrak S}Z_{\mathfrak S}$ entries on the lists of level $t+1$, each computed from its shifts, its matrices and columns and the shares of its private sums.
\item For every triple, guess $(\hat\imath,\hat\jmath)$, $u\in[0,L_{\mathfrak S})$ and $\iota\in\{1,2\}$,
\[
\bigl(\mathbf w^{(u)}(\hat\imath,\hat\jmath)\bigr)_\iota\equiv(\mathbf l_{1,t+1}\|\mathbf l'_{1,t+1})^\top\,\mF\,(\mathbf l_{2,t+1}\|\mathbf l'_{2,t+1})\pmod p
\]
for an integer matrix $\mF$ that depends only on $M$, $m$, $k$, $\alpha$, $t_0$, $\ell_1$, $\ell_2$, $P_p$, the group orders and the address maps of the roots, not on the arrays, the weights, the shifts, the draws or the masks. So the key for one public column gives each component; there are $2L_{\mathfrak S}D_{\mathfrak S}^2Z_{\mathfrak S}$ of them at $\mathfrak S$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $e=e_{\mathfrak S}$, $D=D_{\mathfrak S}$, $L=L_{\mathfrak S}$ and $Z=Z_{\mathfrak S}$. Part (a) is \cref{def:digits} with \cref{sec:bd-descents}. For (b), the invocations of \cref{def:selector} are indexed by $(\hat\imath,\hat\jmath,u,\iota,\iota')\in[0,D)^2\times[0,L)\times\{1,2\}^2$, four for each guess and payload bit; their weights are canonical residues modulo $p<2^{P_p}$ (\cref{lem:group-params}). They meet the hypotheses of \cref{lem:weighted-descent}, since $\mathfrak S$ is a bit state (\cref{lem:descent-terminates}) and $B_{\nu+1}$ divides $B_\nu$ (\cref{lem:schedule}(1)).

For (c), there are $2e$ shift bits and three masks for each of the $Z$ triples; four random entries for each of the $|\mathcal G|DL$ matrices and two for each of the $|\mathfrak M_\nu|DL$ columns (a repair draws nothing). The entries number
\begin{align*}
2+8LDZ+4LDZ+2\npay DZ&=12LDZ+(L-1)DZ+2&&\text{($L-1=2\npay$)}\\
&\le13LDZ\le32LDZ&&\text{($DZ\ge2$)},
\end{align*}
where $8LDZ$ counts the entries of the matrices and their products with the shifted guesses, $4LDZ$ the same for the columns, and $2\npay DZ$ the payload bits, $\npay$ for each triple and $\hat\imath$ on the first list and $\npay$ for each triple and $\hat\jmath$ on the second. The encryptor draws the masks and the coins of level $t$, so it computes every share and every payload (\cref{def:selector}).

We claim (d). Fix a triple, a guess $(\hat\imath,\hat\jmath)$, $u$ and $\iota$, and write $\mathbf R=\mathbf R^{(u)}_{\hat\imath}$ and $\mathbf q=\mathbf q^{(u)}_{\hat\jmath}$. Expanding \eqref{eq:dl-selection} in $\F_p$,
\[
\bigl(\mathbf w^{(u)}(\hat\imath,\hat\jmath)\bigr)_\iota=\sum_{\iota'}R_{\iota\iota'}q_{\iota'}\Sigma-D\sum_{\iota'}\bigl((\hat\imath\oplus\xi_1)R_{\iota\iota'}\bigr)q_{\iota'}-\sum_{\iota'}R_{\iota\iota'}\bigl((\hat\jmath\oplus\xi_2)q_{\iota'}\bigr)+\mathbf 1[\iota=1]\,b_u(\hat\imath,\hat\jmath).
\]
For each $\iota'$, the weights of the invocation $(\hat\imath,\hat\jmath,u,\iota,\iota')$ at this grid and matching are the canonical residues of $R_{\iota\iota'}$ and $q_{\iota'}$, and \cref{cor:descents}(b)(4) writes their product with $\Sigma$ as
\[
\sum_{\tilde s_1,\tilde s_2=0}^{P_p-1}2^{\tilde s_1+\tilde s_2}\sum_{(x,y)\in\mathcal M}\mathbf l_{1,t+1}^\top\mF^{(\tilde s_1\tilde s_2)}_{x,y}\mathbf l_{2,t+1},
\]
an identity of integers, hence modulo $p$. Each term of the second and the third sum is an entry of $\mathbf l'_{1,t+1}$ times an entry of $\mathbf l'_{2,t+1}$, with coefficient $-D$ or $-1$. The payload bit is $0$ if $u=0$; if $1\le u\le\npay$, it is an entry of $\mathbf l'_{1,t+1}$ (it does not depend on $\hat\jmath$) times the constant $1$ of $\mathbf l'_{2,t+1}$; and if $u>\npay$, the constant $1$ of $\mathbf l'_{1,t+1}$ times an entry of $\mathbf l'_{2,t+1}$. So $\mF$ is the sum of the matrices $2^{\tilde s_1+\tilde s_2}\mF^{(\tilde s_1\tilde s_2)}_{x,y}$ of the two invocations $(\hat\imath,\hat\jmath,u,\iota,1)$ and $(\hat\imath,\hat\jmath,u,\iota,2)$, summed over $\tilde s_1,\tilde s_2$ and $(x,y)\in\mathcal M$, placed on $(\mathbf l_{1,t+1},\mathbf l_{2,t+1})$, and of the coefficients $-D$, $-1$ and $1$ at coordinates of $(\mathbf l'_{1,t+1},\mathbf l'_{2,t+1})$. The former depend only on the data listed in (d), by \cref{cor:descents}(b)(5); the latter depend only on $\mathcal G$, $\mathfrak M_\nu$, $D$ and $L$, which are fixed by the shape and the address maps of $\mathfrak S$, and on $\npay$, which is fixed by $\ell_1$ and $\ell_2$. There are two components for each of the $ZD^2L$ choices of triple, guess and $u$.
\end{proof}

The count in (c) is at most $13L_{\mathfrak S}D_{\mathfrak S}Z_{\mathfrak S}$; the list total of \cref{sec:bd-descents} uses the bound $32L_{\mathfrak S}D_{\mathfrak S}Z_{\mathfrak S}$. Correctness of keyed column selection needs no condition on the draws.

\begin{lemma}[Correctness of keyed column selection]\label{lem:selector-correct}\leanref{lem:selector-correct}
Let $\mathfrak S$ be a node of $\mathfrak T$ at round $\nu<k$ and level $t$ with $Z_{\mathfrak S}>0$, fix a triple of $\mathfrak S$, with private sum $\Sigma$ at coordinate $j$ of $\vz_2$, shifts $\xi_1,\xi_2$, shares $\sh{hi},\sh{lo}$ and selection outputs $\mathbf w^{(u)}(\hat\imath,\hat\jmath)$, and write $D=D_{\mathfrak S}$. For every value of the shifts, the matrices and columns, the masks and the coins of level $t$:
\begin{enumerate}[label=(\alph*),nosep]
\item the flag output $\mathbf w^{(0)}(\hat\imath,\hat\jmath)$ is zero for exactly one guess, namely $(\hat\imath^*,\hat\jmath^*)=(\Sigma^{\mathsf{hi}}\oplus\xi_1,\Sigma^{\mathsf{lo}}\oplus\xi_2)$;
\item $\mathbf w^{(u)}(\hat\imath^*,\hat\jmath^*)=\bigl(b_u(\hat\imath^*,\hat\jmath^*),0\bigr)^\top$ for every $u$, and the payload bits $b_1(\hat\imath^*,\hat\jmath^*),\dots,b_{L_{\mathfrak S}-1}(\hat\imath^*,\hat\jmath^*)$ are $\langle\sh{hi}(\Sigma^{\mathsf{hi}})\rangle\,\|\,\langle\sh{lo}(\Sigma^{\mathsf{lo}})\rangle$;
\item given the elements $\gp{(\mathbf w^{(u)}(\hat\imath,\hat\jmath))_\iota}{T}$ of the target group of level $t+1$ for all guesses, all $u$ and $\iota=1,2$, the decryptor finds $(\hat\imath^*,\hat\jmath^*)$, reads these bits by comparisons with $\gp{0}{T}$ and $\gp{1}{T}$, and obtains the three entries \eqref{eq:dl-omitted} of $\Sigma$ as the componentwise products of the triples $\sh{hi}(\Sigma^{\mathsf{hi}})$ and $\sh{lo}(\Sigma^{\mathsf{lo}})$, by three group operations of level $t$. No discrete logarithm is computed.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $p=p_{t+1}$. For a guess $(\hat\imath,\hat\jmath)$, let $\Delta=\Sigma-D(\hat\imath\oplus\xi_1)-(\hat\jmath\oplus\xi_2)$, an integer. Then $\mathbf w^{(u)}(\hat\imath,\hat\jmath)=\Delta\,\mathbf R^{(u)}_{\hat\imath}\mathbf q^{(u)}_{\hat\jmath}+(b_u(\hat\imath,\hat\jmath),0)^\top$ by \eqref{eq:dl-selection}.

We claim that $\Delta\equiv0\pmod p$ only at $(\hat\imath^*,\hat\jmath^*)$. Since $0\le\Sigma\le r_\nu$ (\cref{cor:descents}(b)(2)) and $0\le D(\hat\imath\oplus\xi_1)+(\hat\jmath\oplus\xi_2)\le D^2-1$,
\begin{align*}
|\Delta|&\le\max\{r_\nu,\,D^2-1\}<D^2&&\text{($r_\nu<4^{e_{\mathfrak S}}=D^2$)}\\
&<p&&\text{(\cref{lem:digit-facts,lem:group-params})},
\end{align*}
so $\Delta\equiv0\pmod p$ if and only if $\Delta=0$, that is, $D(\hat\imath\oplus\xi_1)+(\hat\jmath\oplus\xi_2)=\Sigma$. Both $\hat\imath\oplus\xi_1$ and $\hat\jmath\oplus\xi_2$ lie in $[0,D)$, so by division with remainder this holds if and only if they are the digits of $\Sigma$, that is, $\hat\imath=\Sigma^{\mathsf{hi}}\oplus\xi_1$ and $\hat\jmath=\Sigma^{\mathsf{lo}}\oplus\xi_2$, since $x\mapsto x\oplus\xi$ is its own inverse on $[0,D)$.

For (a), the zero flag is $0$, so $\mathbf w^{(0)}(\hat\imath,\hat\jmath)=\Delta\,\mathbf R^{(0)}_{\hat\imath}\mathbf q^{(0)}_{\hat\jmath}$. After the repairs $\mathbf R^{(0)}_{\hat\imath}$ is invertible and $\mathbf q^{(0)}_{\hat\jmath}\ne\mathbf 0$, so their product is nonzero, and $\mathbf w^{(0)}(\hat\imath,\hat\jmath)=\mathbf 0$ if and only if $\Delta\equiv0\pmod p$. For (b), $\Delta=0$ at $(\hat\imath^*,\hat\jmath^*)$, so $\mathbf w^{(u)}=(b_u,0)^\top$; and $\hat\imath^*\oplus\xi_1=\Sigma^{\mathsf{hi}}$ and $\hat\jmath^*\oplus\xi_2=\Sigma^{\mathsf{lo}}$, so the payload bits after the flag are $\langle\sh{hi}(\Sigma^{\mathsf{hi}})\rangle\,\|\,\langle\sh{lo}(\Sigma^{\mathsf{lo}})\rangle$ by \cref{def:selector}. For (c), the map $a\mapsto\gp{a}{T}$ is injective on $\F_p$, since the target group has prime order $p$ and the pairing is nondegenerate (\cref{def:pairing-group}). So comparing both components of each flag output with $\gp{0}{T}$ finds $(\hat\imath^*,\hat\jmath^*)$ by (a), and at that guess comparing the first component with $\gp{0}{T}$ and $\gp{1}{T}$ gives each payload bit by (b). These bits are the written forms of the six elements of the two shares, which determine the elements (see the setup of this section); the decryptor multiplies the shares componentwise, with the group operations of level $t$ given by $\Gamma_t$. By \cref{def:selector} the masks cancel, and since $D\Sigma^{\mathsf{hi}}+\Sigma^{\mathsf{lo}}=\Sigma$ the exponents of the three products are, in $\F_{p_t}$,
\begin{align*}
(\mathbf r_2^\top\mathbf A_2)_j+D\Sigma^{\mathsf{hi}}+\upsilon+\Sigma^{\mathsf{lo}}-\upsilon&=(\mathbf r_2^\top\mathbf A_2)_j+\Sigma,\\
(\mathbf r_0^\top\mathbf A_0\mathbf W_0)_{(\iota,j)}+r_{1,\iota}D\Sigma^{\mathsf{hi}}+\upsilon_\iota+r_{1,\iota}\Sigma^{\mathsf{lo}}-\upsilon_\iota&=(\mathbf r_0^\top\mathbf A_0\mathbf W_0)_{(\iota,j)}+r_{1,\iota}\Sigma
\end{align*}
for $\iota=1,2$, which are those of \eqref{eq:dl-omitted}.
\end{proof}

\paragraph{Decryption, level by level.} The lemmas combine as follows; \cref{thm:fe-correct} uses this. Let $t\le k-2$, and suppose that the decryptor holds the ciphertext of level $t+1$ with all its entries. For every node at level $t$ with private sums, the correctness of the quadratic scheme (\cref{lem:quad-correct}) with \cref{lem:selector-realization}(d) gives the elements $\gp{(\mathbf w^{(u)}(\hat\imath,\hat\jmath))_\iota}{T}$ of each of its private sums, and \cref{lem:selector-correct} gives the entries \eqref{eq:dl-omitted} of each of them. Together with the entries that the encryptor sends (\cref{lem:missing-entries}), the decryptor then holds the ciphertext of level $t$ with all its entries. The ciphertext of level $k-1$ is sent with all its entries (\cref{lem:missing-entries}), so induction from $t=k-2$ down to $t=0$ completes every level, on every tape.

The security proof (\cref{lem:order}) uses one more property of the shares: for uniform masks, at the digits of a private sum they are a uniform additive sharing, in the exponent, of its omitted entries, whatever the other data are. This is where the masks are needed: without them, $\sh{lo}(\Sigma^{\mathsf{lo}})$ would contain $\gp{\Sigma^{\mathsf{lo}}}{2}$, whose discrete logarithm is less than $D_{\mathfrak S}$ and is found by trying every value.

\begin{lemma}[Masked shares]\label{lem:masked-shares}\leanref{lem:masked-shares}
Let $\mathfrak S$ be a node of $\mathfrak T$ at round $\nu<k$ and level $t$ with $Z_{\mathfrak S}>0$, and fix a triple of $\mathfrak S$, with private sum $\Sigma$ at coordinate $j$ of $\vz_2$, and the values of all data of the scheme other than its masks $\upsilon,\upsilon_1,\upsilon_2$. If the masks are independent and uniform on $\F_{p_t}$, then $\bigl(\sh{hi}(\Sigma^{\mathsf{hi}}),\sh{lo}(\Sigma^{\mathsf{lo}})\bigr)$ has the law of
\[
\Bigl(\bigl(\gp{(\vy_2)_j+\upsilon'}{2},\,\gp{(\vy_0)_{(1,j)}+\upsilon'_1}{1},\,\gp{(\vy_0)_{(2,j)}+\upsilon'_2}{1}\bigr),\ \bigl(\gp{-\upsilon'}{2},\,\gp{-\upsilon'_1}{1},\,\gp{-\upsilon'_2}{1}\bigr)\Bigr)
\]
for independent uniform $\upsilon',\upsilon'_1,\upsilon'_2\in\F_{p_t}$, where $\gp{(\vy_2)_j}{2}$, $\gp{(\vy_0)_{(1,j)}}{1}$ and $\gp{(\vy_0)_{(2,j)}}{1}$ are the entries \eqref{eq:dl-omitted} of $\Sigma$ in the ciphertext of level $t$.
\end{lemma}

So the share at the high digit is a uniform triple, independent of the fixed data, and the share at the low digit is the componentwise quotient of the entries \eqref{eq:dl-omitted} by it.

\begin{proof}
Put $\upsilon':=\upsilon-\Sigma^{\mathsf{lo}}$ and $\upsilon'_\iota:=\upsilon_\iota-r_{1,\iota}\Sigma^{\mathsf{lo}}$ for $\iota=1,2$, in $\F_{p_t}$. With the other data fixed, $(\upsilon,\upsilon_1,\upsilon_2)\mapsto(\upsilon',\upsilon'_1,\upsilon'_2)$ is a translation of $\F_{p_t}^3$, so $\upsilon',\upsilon'_1,\upsilon'_2$ are independent and uniform. Since $D_{\mathfrak S}\Sigma^{\mathsf{hi}}=\Sigma-\Sigma^{\mathsf{lo}}$, \cref{def:selector,lem:missing-entries} give the exponents of $\sh{hi}(\Sigma^{\mathsf{hi}})$ as
\begin{align*}
(\mathbf r_2^\top\mathbf A_2)_j+D_{\mathfrak S}\Sigma^{\mathsf{hi}}+\upsilon&=(\mathbf r_2^\top\mathbf A_2)_j+\Sigma+\upsilon'=(\vy_2)_j+\upsilon',\\
(\mathbf r_0^\top\mathbf A_0\mathbf W_0)_{(\iota,j)}+r_{1,\iota}D_{\mathfrak S}\Sigma^{\mathsf{hi}}+\upsilon_\iota&=(\mathbf r_0^\top\mathbf A_0\mathbf W_0)_{(\iota,j)}+r_{1,\iota}\Sigma+\upsilon'_\iota=(\vy_0)_{(\iota,j)}+\upsilon'_\iota,
\end{align*}
and those of $\sh{lo}(\Sigma^{\mathsf{lo}})$ as $\Sigma^{\mathsf{lo}}-\upsilon=-\upsilon'$ and $r_{1,\iota}\Sigma^{\mathsf{lo}}-\upsilon_\iota=-\upsilon'_\iota$.
\end{proof}

%% file: obfuscation-pairings-local-prg-source/sec-fe.tex
\providecommand{\lamfe}{\tilde\lambda}%
\providecommand{\sk}{\mathsf{sk}}
\providecommand{\ct}{\mathsf{ct}}
\providecommand{\Nfe}{\hat n}%
\providecommand{\xext}{\hat{\vx}}%
\providecommand{\ncol}{n^{\mathsf{col}}}
\section{The single-key FE scheme}\label{sec:fe}

In this section we build the single-key FE scheme of \cref{thm:fe-1key} and prove that it is correct and that its encryption is sublinear in the size of the functions; its security is proved in \cref{sec:fe-security}. The scheme puts together the pieces of the previous sections. The output matrix (\cref{def:output-matrix}) gives all the random bits of the encoded formulas, which compute the rows of a garbled circuit of the function with pads in the exponent (\cref{def:exp-garbling}). Every emitted bit is a public combination of products of seed bits, which the bilinear decomposition (\cref{cor:descents}) writes as bilinear forms in short lists, and the private sums on these lists are delegated level by level (\cref{sec:delegation}). \Cref{sec:fe-forms} turns the emitted bits into key columns of the quadratic scheme (\cref{lem:pattern-forms}), \cref{sec:fe-scheme} defines the scheme, \cref{sec:fe-correct} proves it correct, and \cref{sec:fe-work} bounds its lengths and the work of the encryptor, ending with \cref{thm:fe-sublinear,thm:fe-1key}.

\paragraph{Setup.} Throughout this section and the next, the structured-seed local PRG (arity $d$, stretch $\tau$, sampler exponent $e_0$), the group generator and the construction constants $\bar c$ and $j_p$ are fixed, with the derived constants of \cref{def:params}, among them $k=6d$, $\alpha$, $\gamma$ and $\delta=\gamma/4$. An instance of the scheme has a security parameter $\lamfe$, a message length $\Nfe$ and a size cap $\tau_f\ge1$; \cref{def:params} gives its scale $Y$, the number $h_{\mathsf s}=h=Y^5$ of shares, the side $M$ of the array of cells and the seed length $n_G$ of the output matrix, and \cref{lem:group-params} gives one group of prime order $p_t$ at each level $t\in\{0,\dots,k-1\}$, with $4M<p_t<2^{P_p}$, and the group scale $W$; we write $p$ for the order of the group at hand. We use the garbled circuit with pads in the exponent, with its matrix $\mB$, the extended message $\xext=(\vx,\mathsf{raw}(\mB))$ of $\Nfe+N_B$ bits and the $A_m$ scalars of each cell (\cref{def:exp-garbling}); the scalars $\varrho$ of each cell and their masks, $\omega=\sum_{v\le h_{\mathsf s}}\omega_v$ and $y=\varrho+\omega$ (\cref{def:open-power}); the encoded formulas with their sharing over the $h_{\mathsf s}$ shares and the \emph{emitted bits} of their connector trees (\cref{lem:formula,lem:formula-encoding,def:sharing,def:connector-trees}); and the $t_0=t_e+t_\omega$ templates of each cell, $t_e$ of them for emitted bits and $t_\omega$ for single bits of the words $\omega_v$ (\cref{lem:template-counts}). We write $\xext^{\oplus}\in\{0,1\}^{h_{\mathsf s}(\Nfe+N_B)}$ for the concatenation of the $h_{\mathsf s}$ shares of $\xext$.

\subsection{Pattern forms and key columns}\label{sec:fe-forms}

A template reads a few bits of the output matrix, each an output of the PRG on one seed. Over the patterns of the seed bits these outputs read, the template's value is a sum of products of seed bits, of the kind that \cref{sec:bilinear} rewrites.

\begin{lemma}[Pattern forms]\label{lem:pattern-forms}\leanref{lem:pattern-forms}
For each of the $t_0$ templates of a cell and each pattern $\mathbf q\in\{0,1\}^k$, the indicator, over the cells $(i,j)\in[M]^2$, that the $k$ seed bits read by the template at $(i,j)$ follow $\mathbf q$ is a product
\[
X^1_{a_1(i),j}\,X^2_{a_2(i),j}\cdots X^k_{a_k(i),j}
\]
as in \eqref{eq:bd-products}, with arrays $\mathbf X^1,\dots,\mathbf X^k\in\{0,1\}^{n_G\times M}$ whose columns are seeds of the output matrix or their complements, and public addresses $a_1,\dots,a_k\colon[M]\to[n_G]$; the addresses depend only on the template, and these $t_02^k$ tuples, each with the addresses of its template, are the roots of \cref{cor:descents}, with $m=n_G=M^{1-\alpha}$ (\cref{lem:dims}). Let $\mathbf l_{1,0},\mathbf l_{2,0}$ be the lists of level $0$ of \cref{cor:descents}, each padded with zeros to length at least three, and put
\[
\vz_{1,0}:=(1\|\xext^{\oplus})\otimes\mathbf l_{1,0},\qquad \vz_{2,0}:=\mathbf l_{2,0}.
\]
Then:
\begin{enumerate}[nosep,label=(\arabic*)]
\item for every emitted bit $\chi$ there is a public integer column $\mathbf f$ with $\chi=(\vz_{1,0}\otimes\vz_{2,0})^\top\mathbf f$;
\item for every scalar of every cell there is a public integer column $\mathbf f_\omega$, its \emph{aggregate column}, with $(\vz_{1,0}\otimes\vz_{2,0})^\top\mathbf f_\omega=\omega$ for its smudging word $\omega$.
\end{enumerate}
These $(t_e+A_m)M^2$ columns, the \emph{key columns of level~$0$}, depend only on the dimensions, the layout of the function, the compiled wirings of the output matrix, the addresses and the group orders; no column is given for a single pattern, for a single bit of a word $\omega_v$, or for $\mB$. The vector $\vz_{1,0}$ has length $(1+h_{\mathsf s}(\Nfe+N_B))|\mathbf l_{1,0}|$.
\end{lemma}

\begin{proof}
\emph{Roots.} A template reads at most six bits of the output matrix: an emitted bit at most six (three factors and three edges, \cref{def:connector-trees}), and a bit of a word $\omega_v$ one. We pad its reads to exactly six with reads of the first type of share~$1$ at its own cell, which its value ignores. It also reads at most one bit of $\xext^{\oplus}$ (\cref{def:sharing}). By \cref{lem:local-randomness}, the bit that the $\tilde r$th read gives at the cell $(i,j)$ is output $\mathsf{row}_{\tilde r}(i)$ of the PRG, under the index of its share, on the column seed $\mathsf{perm}_{\tilde r}(j)$ of its type, for a public map $\mathsf{row}_{\tilde r}$ of the rows and a public permutation $\mathsf{perm}_{\tilde r}$ of the columns, both fixed by the read's offset; this output applies a truth table to the seed bits at the $d$ addresses of row $\mathsf{row}_{\tilde r}(i)$. List the $6d=k$ addresses of the six reads as $a_1(i),\dots,a_k(i)$, and let $\mathbf X^q$ be the array of the corresponding seeds with columns permuted by $\mathsf{perm}_{\tilde r}$, complemented where $\mathbf q$ has a $0$. Then the product of the statement is $1$ exactly when the addressed seed bits follow $\mathbf q$.

\emph{(1).} An emitted bit is its initial bit, a product of three bits, one from a share of each of the three matrices of the encoding, XOR the bits on its incident edges (\cref{def:connector-trees}); it is a function of the six reads and, through the formal place $0$ of a middle entry (\cref{def:sharing}), at most one bit $x^\oplus$ of $\xext^{\oplus}$, in which $x^\oplus$ enters at most once. For a pattern $\mathbf q$ the six reads are fixed, so let $\chi_\beta(\mathbf q)\in\{0,1\}$ be the value of $\chi$ at $x^\oplus=\beta$. Exactly one pattern has indicator $1$, hence over the integers
\[
\chi=\sum_{\mathbf q}\chi_0(\mathbf q)\,\mathbf 1[\mathbf q]+x^\oplus\sum_{\mathbf q}\bigl(\chi_1(\mathbf q)-\chi_0(\mathbf q)\bigr)\mathbf 1[\mathbf q],
\]
with $\mathbf 1[\mathbf q]$ the indicator that the seed bits read at the cell follow $\mathbf q$. By \cref{cor:descents}(b)(3) (and (a) in the direct branch), every $\mathbf 1[\mathbf q]$ is $\mathbf l_{1,0}^\top\mF_{\mathbf q}\mathbf l_{2,0}=(\mathbf l_{1,0}\otimes\mathbf l_{2,0})^\top\mathbf f_{\mathbf q}$ for a public integer matrix $\mF_{\mathbf q}$ and its column $\mathbf f_{\mathbf q}$, which lists the entries of $\mF_{\mathbf q}$ row by row; padding by zeros does not change this. As $\vz_{1,0}\otimes\vz_{2,0}=(1\|\xext^\oplus)\otimes\mathbf l_{1,0}\otimes\mathbf l_{2,0}$, the column $\mathbf f$ has one block for each entry of $(1\|\xext^\oplus)$. Put $\sum_{\mathbf q}\chi_0(\mathbf q)\mathbf f_{\mathbf q}$ in the block of the entry $1$, and $\sum_{\mathbf q}(\chi_1(\mathbf q)-\chi_0(\mathbf q))\mathbf f_{\mathbf q}$ in the block of $x^\oplus$ (nothing there if there is no such bit). Then $(\vz_{1,0}\otimes\vz_{2,0})^\top\mathbf f=\chi$.

\emph{(2).} A template for a bit of a word $\omega_v$ reads that one bit, so the same argument with no bit of $\xext^\oplus$ gives a column $\mathbf f_{v,j'}$ for bit $j'$ of $\omega_v$. Put $\mathbf f_\omega:=\sum_{v\le h_{\mathsf s}}\sum_{j'}2^{j'}\mathbf f_{v,j'}$; then $(\vz_{1,0}\otimes\vz_{2,0})^\top\mathbf f_\omega=\sum_v\omega_v=\omega$.

There are $t_e$ emitted bits and $A_m$ scalars in each of the $M^2$ cells. The coefficients come from the truth tables of the templates, the layout and \cref{cor:descents}(b)(5).
\end{proof}

At the positive levels, $\vz_{1,t}:=\mathbf l_{1,t}\|\mathbf l'_{1,t}$ and $\vz_{2,t}:=\mathbf l_{2,t}\|\mathbf l'_{2,t}$, the lists of level $t$ (\cref{def:selector}; the primed parts are empty if no node at level $t-1$ has private sums), again padded with zeros to length at least three, and the key columns of level $t\ge1$ are those of keyed column selection for the nodes at level $t-1$ (\cref{lem:selector-realization}(d)), with zero coefficients at the padding coordinates. We pad to length at least three only to meet the hypothesis $n_1,n_2\ge3$ of \cref{def:quad-scheme,lem:quad-instance}, under which every width in \cref{lem:quad-instance} is at least the width three of \cref{asm:bilateral-2lin}. The scheme of~\cite[App.~A]{Wee20} has no lower bound on the lengths, and our proof needs none: \cref{lem:bilateral-width} covers every width $w\ge1$, and for $w\le2$ the two sides of its game differ only when the matrix has rank below $w$ (the assumption ``holds unconditionally'' there~\cite[Sec.~2.1]{Wee20}). The padding costs at most $6k$ list entries, the term $6k$ of \cref{lem:list-length}.

\subsection{The scheme}\label{sec:fe-scheme}

\begin{definition}[The single-key FE scheme]\label{def:fe-scheme}\leanref{def:fe-scheme}
The scheme has security parameter $\lamfe$, message length $\Nfe$ and size cap $\tau_f$, with the dimensions of the setup paragraph. Every element of $\F_p$ that setup or encryption draws for the quadratic scheme of a level, the matrices of \cref{def:quad-scheme} and its row coins included, is a uniform $\ell_p$-bit integer reduced modulo $p$ (\cref{lem:modp-draw}). If $f$ has no outputs, use the normal form with no active inputs, both constants, no gates and one output reading the constant $0$. Its demand count is $3\le M^2$, so \cref{lem:routing}(B) lays it out with the original parameters even when $\tau_f=1$. Store the requested output arity with the layout. Decryption discards the dummy bit when that arity is zero. The routed function then has the same value on every pair of FE messages, as required by the selective game.

\textbf{Setup.} On input $(1^{\lamfe},\Nfe,\tau_f)$ and a circuit $f$ of size at most $\tau_f$ on $\Nfe$ inputs:
\begin{enumerate}[nosep]
\item compute the dimensions; draw $h_{\mathsf s}$ independent indices $I_1,\dots,I_{h_{\mathsf s}}\leftarrow\IdSamp(1^{n_G})$ of the output matrix, one per share, and one group per level $t<k$ (\cref{lem:group-params});
\item lay out $f$ on the routing network (\cref{lem:routing}); build its formulas, their encodings, the sharing and the connector trees, and the templates;
\item build the descent forest of \cref{cor:descents} on the roots of \cref{lem:pattern-forms}, with the lists $\mathbf l_{1,t},\mathbf l_{2,t}$ of every level and the vectors $\vz_{1,t},\vz_{2,t}$ of \cref{sec:fe-forms}, and the key columns of every level (\cref{lem:pattern-forms,lem:selector-realization});
\item at every level $t$, run the setup of the quadratic scheme (\cref{def:quad-scheme}) for vectors of lengths $|\vz_{1,t}|$ and $|\vz_{2,t}|$, and its key generation on every key column of level $t$.
\end{enumerate}
The \emph{public key} $\pk$ holds the dimensions, the compiled wirings $\mathsf{cw}_M(I_1),\dots,\mathsf{cw}_M(I_{h_{\mathsf s}})$ at the length of the output matrix (\cref{def:compiled-wiring}), the instructions (\cref{def:instruction-list}) and the $k$ public keys of the quadratic scheme. The \emph{functional key} $\sk_f$ holds $\pk$, the layout with its truth tables and requested output arity, and the keys of all key columns.

\textbf{Encryption.} On input $\pk$ and $\vx\in\{0,1\}^{\Nfe}$:
\begin{enumerate}[nosep]
\item draw the $N_B$ bits of $\mB$ and send $\gp{\mB}{2}$ in the group of level $0$; draw $h_{\mathsf s}-1$ shares of $\xext$ uniformly, and the last share by XOR;
\item draw a tape of $q(n_G)$ bits for every share, type and column of the output matrix, and compute the seeds with the seed sampler of \cref{def:sprg}, from the public strings in the compiled wirings;
\item for $t=0,\dots,k-1$: draw the row coins of level $t$; compute the entries of $\vz_{1,t}$ and the entries of $\vz_{2,t}$ other than private sums (the \emph{easy entries}) by the instructions; form the ciphertext of level $t$ of \cref{def:quad-scheme}, with the fields of every private sum omitted (\cref{lem:missing-entries}); if $t<k-1$, draw the shifts, the weights and the masks of keyed column selection for the nodes at level $t$, and compute its shares from the masks and the row coins and public key of level $t$ (\cref{def:selector}); the lists of level $t+1$ use them.
\end{enumerate}

\textbf{Decryption.} On input $\sk_f$ and a ciphertext:
\begin{enumerate}[nosep]
\item for $t=k-1,\dots,1$: decrypt the key columns of level $t$ (\cref{lem:quad-correct}); for every private sum at level $t-1$, find the guess with a zero flag, read the two shares there and multiply them to obtain the omitted fields (\cref{lem:selector-correct}), and complete the ciphertext of level $t-1$;
\item at level $0$: decrypt every key column; read every emitted bit by comparison with $\gp0T$ and $\gp1T$ (\cref{lem:root-decode}); XOR the emitted bits of every entry of every encoded matrix $\mathbf Z_0$ (\cref{lem:share-correct}), solve the triangular systems (\cref{lem:formula-encoding}) to obtain the bits of $y$ for every scalar, and put $\gp{\varrho}{T}:=\gp{y}{T}/\gp{\omega}{T}$, with $\gp{\omega}{T}$ from its column;
\item evaluate the garbled circuit with pads in the exponent from the $\gp{\varrho}{T}$ and $\gp{\mB}{2}$ (\cref{lem:exp-garbling-correct}), and return its output list truncated to the requested arity.
\end{enumerate}
\end{definition}

The encryptor computes the seeds, never the arrays of the output matrix, and never a private sum, a masked word $y$, a wire of the garbled circuit of $f$ or a whole cell: it reads the compiled wirings and runs only the seed sampler's circuit, of size at most $n_G(\log(n_G+2))^{e_0}$, at the length of the output matrix. The private sums are what keyed column selection delegates.

\begin{definition}[Instructions]\label{def:instruction-list}\leanref{def:instruction-list}
The \emph{instructions} in the public key list, for every level $t$: for every entry of $\vz_{1,t}$ and every easy entry of $\vz_{2,t}$ that keyed column selection does not place, the seed bits, complements and weight bits of keyed column selection whose product it is, as at most $4(k+1)^2$ bit pointers, constants and masks included, and for an entry of $\vz_{1,0}$ also a pointer to its bit of $\xext^\oplus$; for an entry that keyed column selection places, pointers to its draws and shifts, and for a payload bit also to the masks, the row coins and the entries of the public key from which its share is computed; for every omission, its coordinate in the ciphertext of level $t$, its shifts, its masks and its keyed column selection; and the ranges of all draws. The root lists are made for all templates and patterns, irrespective of the coefficients. Setup computes the instructions from the dimensions, the compiled wirings and the group orders (\cref{cor:descents}(b)(5)); no address is selected by a private bit, and the requests of the encryptor and their number depend only on the public key.
\end{definition}

The bound $4(k+1)^2$ holds because every entry of a list that keyed column selection does not place is a literal times at most $k$ weight bits, a multiplier is a product of at most $k$ such entries and weight bits, and a value stored directly is a multiplier times at most $k$ further entries (\cref{lem:cross-descent,lem:weighted-descent}); so an entry needs at most $(k+1)+2k(k+1)\le4(k+1)^2$ pointers.

\subsection{Correctness}\label{sec:fe-correct}

\begin{theorem}[Correctness]\label{thm:fe-correct}\leanref{thm:fe-correct}
For every circuit $f$ of size at most $\tau_f$ on $\Nfe$ inputs, every $\vx\in\{0,1\}^{\Nfe}$ and all random tapes of setup and encryption, decryption outputs $f(\vx)$. No condition on the indices, the ranks of the matrices drawn or collisions of labels is needed.
\end{theorem}

\begin{proof}
We claim that for $t=k-1,\dots,0$, when decryption reaches level $t$, it holds the complete ciphertext of level $t$. For $t=k-1$ the ciphertext has no omission, since every node at level $k-1$ is at round $k$ and has no private sum (\cref{cor:descents}(b)(1), \cref{lem:missing-entries}). Let $t\ge1$ and assume the claim at $t$. By \cref{lem:quad-correct}, decrypting a key column $\mathbf f$ of level $t$ gives $\gp{(\vz_{1,t}\otimes\vz_{2,t})^\top\mathbf f}{T}$, which by \cref{lem:selector-realization}(d) is the component of a selection output \eqref{eq:dl-selection} that the column encodes. By \cref{lem:selector-correct}, for every private sum of level $t-1$ exactly one guess has a zero flag, and the componentwise product of the two shares read there is the triple of omitted fields of the sum, on every tape; so the ciphertext of level $t-1$ is complete. This proves the claim.

At level $0$, \cref{lem:quad-correct,lem:pattern-forms} give $\gp{\chi}{T}$ for every emitted bit $\chi$ and $\gp{\omega}{T}$ for every scalar, and \cref{lem:root-decode} gives every $\chi$. By \cref{lem:share-correct} the XOR of the emitted bits of an entry of an encoded matrix $\mathbf Z_0$ is that entry, and by \cref{lem:formula-encoding} the solution of each system gives one bit of $y$ (\cref{lem:formula}); so decryption obtains every $y=\varrho+\omega$ as an integer and $\gp{\varrho}{T}=\gp{y}{T}/\gp{\omega}{T}$. Finally \cref{lem:exp-garbling-correct} evaluates the garbled circuit of the layout on these powers (\cref{lem:routing}). Returning its outputs with the projection of \cref{def:fe-scheme} gives $f(\vx)$, including the empty string when $f$ has no outputs. Every step is an identity that holds on every tape.
\end{proof}

\subsection{Lengths and the work of the encryptor}\label{sec:fe-work}

A private sum whose fields are omitted is an \emph{omission}; let $\mathcal W_t$ be the set of omissions at level $t$ and $\mathcal W=\bigcup_t\mathcal W_t$. Let $\mathcal B$ be the set of nodes $\mathfrak S$ with $Z_{\mathfrak S}>0$ private sums, with $e_{\mathfrak S}$, $D_{\mathfrak S}$, $L_{\mathfrak S}$, $\mathcal G$ and $\mathfrak M_\nu$ as in \cref{sec:bd-descents}. The number of key columns at level $t$ is $\ncol_0=(t_e+A_m)M^2$ and, for $t\ge1$, $\ncol_t=\sum2L_{\mathfrak S}Z_{\mathfrak S}D_{\mathfrak S}^2$ over the nodes at level $t-1$ (\cref{lem:selector-realization}). Group descriptions and elements of the two source groups have lengths $\ell_\Gamma$, $\ell_1$ and $\ell_2$ (\cref{def:pairing-group}).

\begin{lemma}[Lengths]\label{lem:lengths}\leanref{lem:lengths}
Written with fixed-width fields, and with $|\langle\lamfe,\Nfe,\tau_f\rangle|$, $|\mathsf{ins}|$ and $|\langle f\rangle|$ the lengths of the framed parameters, the instructions and the layout (including the requested output arity),
\[
\begin{aligned}
|\pk|&\le|\langle\lamfe,\Nfe,\tau_f\rangle|+h_{\mathsf s}\Phi_t(n_G,M)+|\mathsf{ins}|\\
&\qquad+\textstyle\sum_{t<k}\bigl(\ell_\Gamma+(6+6|\vz_{1,t}|+4|\vz_{2,t}|)\ell_1+(2|\vz_{1,t}|+2|\vz_{2,t}|)\ell_2\bigr),\\
|\sk_f|&\le|\pk|+|\langle f\rangle|+3\ell_2\textstyle\sum_{t<k}\ncol_t,\\
|\mathsf{ct}|&\le2w_B\ell_2+\textstyle\sum_{t<k}\bigl((3+3|\vz_{1,t}|+2|\vz_{2,t}|-2|\mathcal W_t|)\ell_1+(|\vz_{2,t}|-|\mathcal W_t|)\ell_2\bigr),
\end{aligned}
\]
and the encryptor's tape has at most
\[
\begin{aligned}
&N_B+(h_{\mathsf s}-1)(\Nfe+N_B)+h_{\mathsf s}P_0M\,q(n_G)+6k\ell_p\\
&\qquad+3\ell_p|\mathcal W|+\textstyle\sum_{\mathfrak S\in\mathcal B}\bigl(2e_{\mathfrak S}Z_{\mathfrak S}+\ell_pL_{\mathfrak S}D_{\mathfrak S}(4|\mathcal G|+2|\mathfrak M_\nu|)\bigr)
\end{aligned}
\]
bits, where $P_0$ is the number of types per share (\cref{lem:template-counts}).
\end{lemma}

\begin{proof}
We go through \cref{def:fe-scheme}. The public key holds, besides the parameters and instructions, the $h_{\mathsf s}$ compiled wirings of $\Phi_t(n_G,M)$ bits each, and at every level the public key of \cref{def:quad-scheme}: the group, $\gp{\mathbf A_0}{1}$ (six entries), $\gp{\mathbf A_0\mathbf W_0}{1}$ ($4|\vz_{1,t}|+4|\vz_{2,t}|$ entries), $\gp{\mathbf A_1}{1}$ and $\gp{\mathbf A_1}{2}$ ($2|\vz_{1,t}|$ each) and $\gp{\mathbf A_2}{2}$ ($2|\vz_{2,t}|$). A key of the quadratic scheme has three elements of the second group per column. The ciphertext of level $t$ has $3+|\vz_{1,t}|+2(|\vz_{1,t}|+|\vz_{2,t}|)$ elements of the first group and $|\vz_{2,t}|$ of the second, and every omission removes two of the first and one of the second (\cref{lem:missing-entries}). The ciphertext also holds $\gp{\mB}{2}$, of $2w_B$ elements. The tape holds the bits of $\mB$, the $h_{\mathsf s}-1$ free shares of $\xext$, the $h_{\mathsf s}P_0M$ tapes of the output matrix, six row coins of $\ell_p$ bits per level, for every omission its three masks of $\ell_p$ bits (\cref{def:selector}), and for every node of $\mathcal B$ its $2Z_{\mathfrak S}$ shifts of $e_{\mathfrak S}$ bits and its $L_{\mathfrak S}D_{\mathfrak S}(4|\mathcal G|+2|\mathfrak M_\nu|)$ field elements of keyed column selection (\cref{lem:selector-realization}).
\end{proof}

The next lemma bounds the quantities that do not grow with $M$, as powers of $Y$. In $O_H(Y^E)$ the constant may depend on $H$ (and on the fixed data), but the exponent $E$ does not.

\begin{lemma}[Short side]\label{lem:short-side}\leanref{lem:short-side}
Put $E_l:=2^9j_p$. Then $W,n_{\mathsf{trk}}=O_H(Y)$; $\kappa$, $P_p$, $\ell_p$, $\ell_m$, $w_B$, the length of the smudging words, the length of $y$ and the auxiliary length $Z_{\mathsf{len}}$ of \cref{lem:formula} are $O_H(Y^{4j_p})$; $\Nfe+N_B=O_H(Y^{8j_p})$; $A_m=O_H(Y^{4j_p+1})$; the number $\nf$ of formulas per cell and the number $J_{\mathsf{loc}}$ of type-and-offset pairs of local variables are $O_H(Y^{8j_p+1})$; the order of the encodings satisfies $l\le2^{514}Z_{\mathsf{len}}^{128}=O_H(Y^{E_l})$; and $P_0$, $t_e$, $t_\omega$, $t_0=O_H(Y^{4E_l+16j_p+17})$. No exponent depends on the size or the depth of the seed sampler.
\end{lemma}

\begin{proof}
We use $M\le Y^H$ (\cref{lem:dims}), so $\log M\le H\log Y$, and $h_{\mathsf s}=Y^5\le Y^{4j_p}$, since $j_p\ge6$. Then $W=Y+\lceil\log(2M+2)\rceil$ and $n_{\mathsf{trk}}=1+8\log M$ are $O_H(Y)$ (\cref{lem:group-params,def:params}). So $\kappa=\kappa_0W^{4j_p}$, $P_p$ and $\ell_p$ (which add $2W^4\le2W^{4j_p}$), $\ell_m=2\ell_p+1$, $w_B=192\ell_m$, the smudging length $2\ell_p+2W^4+8$, the length of $y$ (which adds $\lceil\log(h_{\mathsf s}+1)\rceil$) and $Z_{\mathsf{len}}=2^{16}(1+L_y+h_{\mathsf s}+\ell_p)$ are $O_H(Y^{4j_p})$ (\cref{def:exp-garbling,def:open-power,lem:formula}). Next, $\Nfe\le Y$ and $N_B=2w_B\ell_p$; $A_m=n_{\mathsf{trk}}(65\ell_m+1)$; $\nf$ is $A_m$ times the length of $y$, and $J_{\mathsf{loc}}=(1+2\log M)n_{\mathsf{trk}}(4\ell_p+1)+A_m(2\ell_p+2W^4+8)$ (\cref{def:local-variables}). For $l=2s_0=2^{D_*+2}$ with $D_*=384+128\lceil\log Z_{\mathsf{len}}\rceil\le512+128\log Z_{\mathsf{len}}$, we get $l\le4\cdot2^{512}Z_{\mathsf{len}}^{128}=2^{514}Z_{\mathsf{len}}^{128}$, and $Z_{\mathsf{len}}^{128}=O_H(Y^{2^9j_p})$. Finally, by \cref{lem:template-counts}, with $J_l=(l-1)l<l^2$, $J'=J_l(1+J_{\mathsf{loc}})$ and $d_h=h_{\mathsf s}^3-(h_{\mathsf s}-1)^3\le3h_{\mathsf s}^2$, the counts $P_0\le n_{\mathsf{trk}}(4\ell_p+1)+A_mL_\omega+\nf(l^2+2J_l^2(1+J_{\mathsf{loc}})d_h)$ and $t_e\le\nf J_l^2(1+J_{\mathsf{loc}})\cdot4h_{\mathsf s}^3$ are $O_H(Y^{(8j_p+1)+4E_l+(8j_p+1)+15})$, and $t_\omega=A_mL_\omega h_{\mathsf s}$ is smaller. No term involves the seed sampler, which enters no formula.
\end{proof}

\begin{lemma}[Public work]\label{lem:public-work}\leanref{lem:public-work}
There are an integer $E_1$, independent of $H$, and a constant $C_H$ such that each of $|\pk|$, $|\mathsf{ct}|$, the length of the encryptor's tape and the size of the circuit $\Enc(\pk,\cdot)$ with $\pk$ wired in is at most $C_HY^{E_1}M^{2-\gamma}$, in both branches of \cref{cor:descents}. Encryption runs in time, and its circuit is printed in time, polynomial in $\lamfe+\Nfe+\tau_f$.
\end{lemma}

\begin{proof}
All four quantities are sums of terms of three kinds, by \cref{lem:lengths} and \cref{def:fe-scheme}.

\emph{The lists.} The total length of the lists of all levels, with the shift bits and the field elements of keyed column selection, is at most $\Lambda\le6k+K_kA_Mt_02^kF_M^{k-1}M^{2-\gamma}$ (\cref{lem:list-length}), where $A_M=L=1+2(\ell_2+2\ell_1+3)$ and $F_M=8+16A_MP_p^2$. Here $\ell_1$ and $\ell_2$ are fixed polynomials in $\kappa$ (\cref{def:pairing-group}), and $\kappa=O_H(Y^{4j_p})$ (\cref{lem:short-side}), so $A_M$ and $F_M$ are $O_H(Y^{E})$ for exponents $E$ independent of $H$, and so is $t_0$ (\cref{lem:short-side}). The vectors are the lists, the first one of level $0$ multiplied by $1+h_{\mathsf s}(\Nfe+N_B)$; every omission is a private sum, so $|\mathcal W|\le\Lambda$. Each entry of a vector costs at most $9\ell_1+3\ell_2$ bits of public key and ciphertext (\cref{lem:lengths}), $\ell_p$ bits of tape, and a circuit of size polynomial in $Y$, with degree independent of $H$, for its pointers, its product and its group exponentiations by $\ell_p$-bit scalars (\cref{def:instruction-list}); every omission at a node $\mathfrak S$ costs its three masks and the $6D_{\mathfrak S}+6\le9D_{\mathfrak S}$ exponentiations by $\ell_p$-bit scalars of its shares (\cref{def:selector}), each polynomial in $Y$ with degree independent of $H$, so the $Z_{\mathfrak S}$ omissions of $\mathfrak S$ cost at most a polynomial in $Y$ times the term $D_{\mathfrak S}Z_{\mathfrak S}$ of $\Lambda$ (\cref{sec:bd-descents}); and the instructions cost a factor polynomial in $k$ and in the widths of the pointers, which are $O(\log(M+P_0+t_0+\kappa))=O_H(Y)$.

\emph{The output matrix.} The tapes take $h_{\mathsf s}P_0M\,q(n_G)$ bits and the seed sampler's circuits at most as many gates (\cref{def:sprg}); the compiled wirings take $h_{\mathsf s}\Phi_t(n_G,M)=h_{\mathsf s}\bigl(E_s(n_G)+M(d\lceil\log(n_G+1)\rceil+2^d)\bigr)$ bits. Since $Mn_G=M^{2-\alpha}\le M^{2-\gamma}$ (\cref{lem:dims}) and $\lceil\log(n_G+2)\rceil^{e_0}\le((3+H)Y)^{e_0}$, these are $O_H(Y^{E})M^{2-\gamma}$ with $E$ independent of $H$.

\emph{The rest.} The parameters, the group descriptions, the six row coins per level, $\gp{\mB}{2}$ and the shares of $\xext$ are polynomial in $Y$ (\cref{lem:short-side}).

Let $E_1$ be the largest exponent of $Y$ in these bounds, after $\log M\le H\log Y$ and $3+H\log Y\le(3+H)Y$ are substituted, and $C_H$ the sum of the coefficients; $H$ enters only the coefficients. In the direct branch $\Lambda$ obeys the same bound. For the time: $Y$ and $M$ are polynomial in $\lamfe+\Nfe+\tau_f$ (\cref{def:params,lem:dims}), the seed sampler runs and is printed in polynomial time (\cref{def:sprg}), and everything else above is computed in time polynomial in its size.
\end{proof}

The constants $E_1$ and $C_H$ are not computed; \cref{rem:galactic} gives a lower bound on $E_1$. The exponent $H$ is fixed after $E_1$, which does not depend on it.

\begin{definition}[The exponent constants]\label{def:a-star}\leanref{def:a-star}
Put $E_*:=2+E_1+8\bar j(b+1)$ and $H:=\max\{H_{\min},\lceil4E_*/\gamma\rceil\}$, with $H_{\min}$ of \cref{def:params}. With $H$ fixed, replace $C_H$ by the integer $2^{2b+6}\lceil C_H\rceil$, and put
\[
\bar Y_0:=2(Y_0+36+k+\bar j+b),\qquad A_*:=2+E_*+\bigl\lceil\log\bigl(2+C_H\bar Y_0^{\,E_*}\bigr)\bigr\rceil .
\]
\end{definition}

\begin{theorem}[Sublinear encryption]\label{thm:fe-sublinear}\leanref{thm:fe-sublinear}
For every $\lamfe$, $\Nfe$ and $\tau_f\ge1$, with $J_0=2/\gamma$,
\[
C_HY^{E_*}\tau_f^{1-1/J_0}\le(\lamfe+\Nfe+2)^{A_*}\,\tau_f^{1-\delta},
\]
and so every natural number at most $C^\circ_HY^{E_1}M^{2-\gamma}$, with $C^\circ_H$ the constant of \cref{lem:public-work} before \cref{def:a-star} replaces it, is at most $(\lamfe+\Nfe+2)^{A_*}\tau_f^{1-\delta}$, with $\delta=\gamma/4$.
\end{theorem}

By \cref{lem:public-work}, this bounds each of its four quantities, in both branches of \cref{cor:descents}.

\begin{proof}
First, let $C^\circ_H$ be the constant of \cref{lem:public-work}, before \cref{def:a-star} replaces it by $2^{2b+6}\lceil C_H\rceil$. Let $x\le C^\circ_HY^{E_1}M^{2-\gamma}$ (by \cref{lem:public-work}, each of the four quantities is such an $x$); then $M^{2-\gamma}\le2^{2b+6}Y^{8\bar j(b+1)}\tau_f^{1-1/J_0}$ (\cref{lem:dims}); as $2^{2b+6}C^\circ_H\le C_H$ and $E_1+8\bar j(b+1)<E_*$, $x\le C_HY^{E_*}\tau_f^{1-1/J_0}$. It remains to prove the displayed inequality. We claim that $Y\le\bar Y_0(\lamfe+\Nfe+2)\tau_f^{1/H}$. Indeed $Y$ is the least power of two at least $Y_0+\lamfe+\Nfe+32+k+\bar j+b+\lceil\tau_f^{1/H}\rceil$ (\cref{def:params}), so it is less than twice this sum. With $X:=(\lamfe+\Nfe+2)\tau_f^{1/H}\ge1$, we have $Y_0+33+k+\bar j+b\le(Y_0+33+k+\bar j+b)X$, $\lamfe+\Nfe\le X$ and $\tau_f^{1/H}\le X$, so the sum is at most $(Y_0+35+k+\bar j+b)X$ and $Y<\bar Y_0X$. By \cref{def:a-star}, $E_*/H\le\gamma/4$ and $C_H\bar Y_0^{\,E_*}\le2^{A_*-E_*-2}$. Then
\begin{align*}
C_HY^{E_*}\tau_f^{1-1/J_0}&\le C_H\bar Y_0^{\,E_*}(\lamfe+\Nfe+2)^{E_*}\,\tau_f^{E_*/H+1-\gamma/2}&&\text{(the claim; $1/J_0=\gamma/2$)}\\
&\le2^{A_*-E_*-2}(\lamfe+\Nfe+2)^{E_*}\,\tau_f^{1-\gamma/4}&&\text{(\cref{def:a-star})}\\
&\le(\lamfe+\Nfe+2)^{A_*}\,\tau_f^{1-\delta}&&\text{($\lamfe+\Nfe+2\ge2$).}
\end{align*}
\end{proof}

\begin{theorem}[Single-key FE]\label{thm:fe-1key}\leanref{thm:fe-1key}
For every $\lamfe$, $\Nfe$ and $\tau_f\ge1$, the scheme of \cref{def:fe-scheme}, with the paddings below, is a public-key single-key FE scheme for all circuits of size at most $\tau_f$ on $\Nfe$ inputs, with the following properties.
\begin{enumerate}[nosep,label=(\roman*)]
\item \emph{Correctness:} decryption outputs $f(\vx)$ on every random tape.
\item \emph{Succinctness:} $|\pk|$, $|\mathsf{ct}|$ and the length of the encryptor's tape are each at most $(\lamfe+\Nfe+2)^{A_*}\tau_f^{1-\delta}$, and are padded to the integer part of this bound, so that they depend only on $(\lamfe,\Nfe,\tau_f)$; the circuit $\Enc(\pk,\cdot)$ with $\pk$ wired in, which reads the padded tape and outputs the padded ciphertext, has size at most $5(\lamfe+\Nfe+2)^{A_*}\tau_f^{1-\delta}$ and is padded with gates to the integer part of this bound, so that its size also depends only on $(\lamfe,\Nfe,\tau_f)$.
\item[(ii$'$)] \emph{The functional key:} its unpadded length depends on the random wirings of the output matrix, but it has a polynomial majorant $p_{\mathsf{sk}}(\lamfe,\Nfe,\tau_f)$; setup outputs a field of $\lceil\log(p_{\mathsf{sk}}+1)\rceil$ bits holding $|\sk_f|$, then $\sk_f$, then zeros, to the total length $p_{\mathsf{sk}}+\lceil\log(p_{\mathsf{sk}}+1)\rceil$, and decryption reads the field and removes the padding. The functional key is not claimed short.
\item[(iii)] \emph{Efficiency:} setup (which issues the one key), encryption and decryption run in time polynomial in $\lamfe+\Nfe+\tau_f$, and $\Enc(\pk,\cdot)$ is printed in polynomial time.
\item[(iv)] \emph{Security:} the selective security of \cref{lem:fe-selective}.
\end{enumerate}
This is the premise of~\cite[Def.~2.1]{BV15} (\cref{def:fe-1key}) when the size cap $\tau_f$ is the size $s$ of $f$, as in \cref{def:main-obfuscator}, with the exponent $\delta$ of \cref{def:fe-1key} (the $\varepsilon$ of~\cite{BV15}) and $\Phi(\Nfe,\lamfe)=5(\lamfe+\Nfe+2)^{A_*}$.
\end{theorem}

\begin{proof}
(i) is \cref{thm:fe-correct}, and the padding is undone by decryption. For (ii), \cref{thm:fe-sublinear} and the sentence after it bound the four quantities of \cref{lem:public-work}, unpadded, by $(\lamfe+\Nfe+2)^{A_*}\tau_f^{1-\delta}$, which is at least $4$, as $\lamfe,\Nfe\ge1$ (\cref{def:params}) and $\tau_f\ge1$; the padding of $\pk$ adds nothing to the circuit, as $\pk$ is wired in. Padding the tape and the ciphertext to the integer part of this bound adds to the circuit $\Enc(\pk,\cdot)$ at most that many input ports, that many output ports, one wire for each new output port and the constant $0$, so under \cref{conv:model} the circuit then has size at most $4(\lamfe+\Nfe+2)^{A_*}\tau_f^{1-\delta}+1$, which is less than the integer part of $5(\lamfe+\Nfe+2)^{A_*}\tau_f^{1-\delta}$ by more than $(\lamfe+\Nfe+2)^{A_*}\tau_f^{1-\delta}-2\ge2$. A gate of fan-in one that reads the constant $0$ adds $2$ to the size, and a gate of fan-in two that reads the constant $0$ and an input port adds $3$; as every integer at least $2$ is a sum of twos and threes, such gates pad the circuit to that integer part exactly. For (ii$'$), by \cref{lem:lengths} $|\sk_f|$ is at most $|\pk|$ plus the layout of $f$ plus $3\ell_2$ times the number of key columns; the number of key columns of positive levels depends on the nodes with private sums, which depend on the wirings drawn by setup, but each term is at most a polynomial in the dimensions by \cref{lem:count,lem:list-length} and \cref{lem:short-side}, so a polynomial $p_{\mathsf{sk}}$ exists. For (iii), setup and decryption expand every node of the descent forest, every formula and every key column, in time polynomial in $Y$ and $M$ by \cref{lem:count,lem:short-side} and \cref{cor:descents}(b)(5), and $Y,M$ are polynomial in $\lamfe+\Nfe+\tau_f$; encryption is \cref{lem:public-work}. Each padding is a deterministic public map applied to the output of the scheme, so correctness is unchanged and the selective security of \cref{lem:fe-selective} holds for the padded scheme, with its polynomial $q_{\mathsf{FE}}$ taken for the padded scheme (each reduction pads the view that it generates before the final test).
\end{proof}

%% file: obfuscation-pairings-local-prg-source/sec-fe-security.tex
\providecommand{\lamfe}{\tilde\lambda}
\providecommand{\sk}{\mathsf{sk}}
\providecommand{\ct}{\mathsf{ct}}
\providecommand{\Nfe}{\hat n}%
\providecommand{\xext}{\hat{\vx}}
\providecommand{\ncol}{n^{\mathsf{col}}}
\providecommand{\stat}{\mathsf{stat}}
\providecommand{\vI}{\boldsymbol{I}}%
\section{Security of the single-key scheme}\label{sec:fe-security}

In this section we prove that the scheme of \cref{sec:fe} is selectively secure, in concrete form (\cref{lem:fe-selective}). For each of the two inputs, a chain of hybrids leads from the real view to a law that depends only on the value of the function (after the weighted decomposition of \cref{lem:share-switch}). \Cref{sec:fs-levels} walks down the levels, from the deepest to level~$0$: at each level the quadratic scheme is switched to a simulation (\cref{lem:quad-instance}), keyed column selection is simulated from the payloads at the correct guesses (\cref{lem:selector}), and these payloads are generated from the omitted entries by an identity of laws (\cref{lem:masked-shares}); \cref{lem:order} states the order and what remains at the end. \Cref{sec:fs-matrix} then turns to the output matrix and the garbled circuit of the function: one share of the output matrix is made uniform, on a weighted partition by the first good index (\cref{lem:share-switch}); from that share alone the emitted bits are simulated from the powers of the garbled rows (\cref{lem:one-share-sim}); and the inactive labels are hidden by bilateral 2-Lin in the exponent (\cref{lem:exp-garbling-hybrid}). \Cref{sec:fs-count} counts the comparisons and the statistical changes and proves \cref{lem:fe-selective}.

\paragraph{Conventions.} A \emph{chain} from one law to another is a finite sequence of laws, each link of which is a comparison under the PRG (at a stated length, changing one fresh use of one index), a comparison under bilateral 2-Lin (at a stated level, width and source group), a statistical change of stated total variation, or an identity of laws. In a comparison, the reduction receives one instance of the assumption and generates the rest of the hybrid from it; its size is at most the size of the final test plus the full size of the reduction (ports, constants, gates and wires, \cref{conv:model,lem:post}). Independent coins of a test or a reduction are fixed by averaging the signed difference (\cref{lem:coinfix}), a deterministic map applied to both sides does not increase the gap (\cref{lem:post}), and the gaps of the links add up (\cref{lem:hybrid}). Group-dependent data are never advice for a challenge on the same group, and no comparison conditions on an event about a group. Field elements are exactly uniform throughout the chains; the bounded draws of the scheme (\cref{lem:modp-draw}) are counted in \cref{lem:fe-selective}. We keep the dimensions and notation of \cref{sec:fe}.

\begin{definition}[Selective game]\label{def:selective-game}\leanref{def:selective-game}
In the selective game of a single-key FE scheme, a circuit $f$ and inputs $\vx_0,\vx_1$ with $f(\vx_0)=f(\vx_1)$ are fixed before setup; the test receives the public key, the functional key of $f$ and one encryption of $\vx_\beta$, for $\beta\in\{0,1\}$. Its \emph{gap} is the difference of its acceptance probabilities for $\beta=0$ and $\beta=1$, in absolute value.
\end{definition}

\subsection{Down the levels}\label{sec:fs-levels}

At a positive level $t$, the key columns are those of keyed column selection for the nodes at level $t-1$ (\cref{sec:fe-forms}). Once the quadratic scheme of level $t$ is simulated from the powers of its key columns (\cref{lem:quad-instance}), these powers are all that remains of the private sums of level $t-1$, and the next lemma removes their dependence on the sums.

\begin{lemma}[Keyed column selection]\label{lem:selector}\leanref{lem:selector}
Let $t\ge1$ and let $\mathfrak S$ be a node at level $t-1$, at round $\nu$, with $Z_{\mathfrak S}=|\mathcal G||\mathfrak M_\nu|>0$ private sums, delegated to level $t$ by keyed column selection (\cref{def:selector}), and let $p=p_t$ be the order of the group of level $t$. Consider a view that depends on the shifts, matrices, columns and masks of $\mathfrak S$ only through the powers in the second source group of level $t$ of its selection outputs \eqref{eq:dl-selection}, all other data (which may depend on the private sums and on the data of level $t-1$) being generated, given that group, independently of these shifts, matrices, columns and masks. There is a chain from this view to a view in which the selection outputs of $\mathfrak S$ are generated from the payloads of its private sums at the correct guesses and fresh coins alone, with $2L_{\mathfrak S}|\mathcal G|D_{\mathfrak S}$ comparisons under bilateral 2-Lin on the group of level $t$, each in the second source group at width $|\mathfrak M_\nu|D_{\mathfrak S}$ (\cref{lem:bilateral-width}), and one statistical change of at most $L_{\mathfrak S}(2|\mathcal G|+|\mathfrak M_\nu|)D_{\mathfrak S}/p$.
\end{lemma}

\begin{proof}
Write $D=D_{\mathfrak S}$ and $L=L_{\mathfrak S}$. For each payload index $u<L$, keyed column selection draws a $2\times2$ matrix $\mathbf R^{(u)}_{R,b,\hat\imath}$ for every grid and guess $\hat\imath$ of the high digit, $|\mathcal G|D$ in all, and a column $\mathbf q^{(u)}_{\mathcal M,\hat\jmath}$ for every matching and guess $\hat\jmath$ of the low digit, $|\mathfrak M_\nu|D$ in all, with repairs; the selection output of a private sum at a guess is the product of its matrix and its column times the difference $\Delta=\Sigma-D(\hat\imath\oplus\xi_1)-(\hat\jmath\oplus\xi_2)$, plus $(b_u,0)^\top$ (\cref{def:selector}).

\emph{Repairs.} Draw the matrices and columns uniformly, without repair. A uniform $2\times2$ matrix is singular with probability less than $2/p$ and a uniform column is zero with probability $1/p^2$, so this changes the view by at most $(2|\mathcal G|+|\mathfrak M_\nu|)D/p$ for each $u$.

\emph{Row switches.} Fix $u$ and stack the $|\mathfrak M_\nu|D$ columns into a uniform $2\times|\mathfrak M_\nu|D$ matrix $\mathbf Q$. Each of the $2|\mathcal G|D$ rows $\mathbf r^\top$ of the matrices gives the product row $\mathbf r^\top\mathbf Q$, and every selection output is formed from two entries of such products: the reduction knows the differences, the shifts and the payload bits as numbers (it draws the masks and generates the data of level $t-1$ itself), so it forms the powers of the selection outputs from the powers of the products by exponentiation and multiplication. Replace the product rows by uniform rows one at a time. For the current row, the instance of \cref{lem:bilateral-width} at width $|\mathfrak M_\nu|D$ in the second source group gives $\gp{\mathbf Q}{2}$ and either $\gp{\mathbf r^\top\mathbf Q}{2}$ or a uniform row; the reduction computes the rows not yet switched from $\gp{\mathbf Q}{2}$ with known multipliers, and draws the switched ones uniformly. This is $2|\mathcal G|D$ comparisons for each $u$.

\emph{The end.} Now every product of a matrix and a column is an independent uniform vector. At an incorrect guess, $\Delta$ is a nonzero integer with $|\Delta|<D^2\le4M<p$ (\cref{def:digits,lem:digit-facts,lem:group-params}), so the selection output is an independent uniform vector. At the correct guess, $\Delta=0$ and the selection output is $(b_u,0)^\top$: the zero flag and the written forms of the shares at the two digits (\cref{lem:selector-correct}), which do not depend on the shifts (\cref{def:selector}). The correct guess is the pair of digits XOR the shifts, which are uniform and now enter nothing else, so it is uniform and independent of the rest, the payloads at the correct guesses included. So the view is generated by drawing, for every private sum, a uniform guess, placing its payload at the correct guess there, and uniform vectors elsewhere; this is the law of the last hybrid exactly, accidental zero flags included. It needs no digit and no payload at an incorrect guess.
\end{proof}

\begin{lemma}[Order of the hybrids]\label{lem:order}\leanref{lem:order}
Fix $(\lamfe,\Nfe,\tau_f)$, a circuit $f$ of size at most $\tau_f$ and an input $\vx$, and let $\vI=(I_1,\dots,I_{h_{\mathsf s}})$ be the indices of the output matrix. There is a chain from the view of the selective game on $\vx$ to a \emph{terminal view} of the form $A(\vI,\mathbf Y;\mathbf r)$, where $\mathbf Y$ lists the first $M$ outputs of every seed of the output matrix, $\mathbf r$ is independent of $\vI$ and of the tapes, and $A$ uses, besides public data computed from $f$, the groups and $\vI$, only $\gp{\mB}{2}$, the powers in the second source group of level $0$ of all emitted bits, and the powers $\gp{\omega}{2}$ of the smudging words of all scalars. Its links, level by level from $k-1$ down to $0$, are:
\begin{enumerate}[nosep,label=(\roman*)]
\item at every level, the three comparisons under bilateral 2-Lin on its group (at width $3$ in the first source group, at width $|\vz_{1,t}|$ in both, and at width $|\vz_{2,t}|$ in the second) and the abort, of probability at most $1/(p-1)$, in the proof of \cref{lem:quad-instance};
\item at every level $t\ge1$, the chain of \cref{lem:selector} for every node at level $t-1$ with private sums;
\item at every level $t\ge1$, for every omission at level $t-1$, the identity of laws of \cref{lem:masked-shares}.
\end{enumerate}
The links (ii) can be run with $\vI$ fixed as advice: their challenges, on the group of level $t$, are independent of $\vI$.
\end{lemma}

\begin{proof}
For a level $t$, let $\mathcal D_t$ consist of the public data, $\gp{\mB}{2}$, the public keys and the keys of the levels at most $t$, and the fields sent at the levels below $t$. We claim that after the links of the levels above $t$, the view is $P_t(\mathcal D_t,\mathsf{ct}^\circ_t)$, where $\mathsf{ct}^\circ_t$ is the complete ciphertext of level $t$ and $P_t$ is a randomized map whose coins are independent of the quadratic matrices and row coins of level $t$. For $t=k-1$ this holds with $P_{k-1}$ the public map that assembles the view of the selective game from $\mathcal D_{k-1}$ and $\mathsf{ct}^\circ_{k-1}$, since the ciphertext of level $k-1$ has no omission (\cref{cor:descents}(b)(1), \cref{lem:missing-entries}).

Assume the claim at level $t$. \emph{Step 1.} The vectors $\vz_{1,t},\vz_{2,t}$, the key columns of level $t$ and the part of $\mathcal D_t$ other than the public key and the keys of level $t$ are generated, given the group of level $t$, independently of its quadratic matrices and row coins: the vectors are made of seed bits, shares of $\xext$ (at level $0$), and the draws, shifts and payload bits of keyed column selection for level $t$; the payload bits are computed from the masks and from the public key and row coins of level $t-1$ (\cref{def:selector}); and $\gp{\mB}{2}$ is computed from the bits of $\mB$. Use that part of $\mathcal D_t$ and the coins of $P_t$ as $\aux$ in \cref{lem:quad-instance}. The simulator also needs the clear matrix of key columns. At level $0$, \cref{lem:pattern-forms} computes these coefficients from the function layout, templates, compiled wirings and group orders. At $t\ge1$, \cref{lem:selector-realization}(d) computes them from the dimensions, the group orders and the roots' addresses. These data are available in the hybrid before the call. Recomputing the columns reads neither the entries of $\mB$ nor the private digits, masks, or selection draws. The other simulator inputs are the level group and the powers of $(\vz_{1,t}\otimes\vz_{2,t})^\top\mathbf f$ for those columns $\mathbf f$. Applying $P_t$ to the returned view, and replacing $\bot$ by a fixed dummy view, therefore leaves precisely these evaluated powers to be processed below.

\emph{Step 2.} Let $t\ge1$. These powers are the selection outputs of the nodes at level $t-1$ (\cref{lem:selector-realization}(d)); no other column of level $t$ was keyed, and the shifts, matrices, columns and masks of these nodes have no other use: their entries on the lists of level $t$, the payload bits included, now enter only through these powers. Apply \cref{lem:selector} to the nodes one at a time; each node draws its own shifts, matrices, columns and masks. Afterwards the selection outputs are generated from the payloads at the correct guesses and fresh coins.

\emph{Step 3.} The masks of the omissions of level $t-1$ now enter only through their payloads at the correct guesses, which are the written forms of the shares at the digits. Apply \cref{lem:masked-shares} to the omissions one at a time, with all other variables of the hybrid fixed, as they are independent of the masks of that omission: each is an identity of laws, after which the shares at the digits are generated from the entries \eqref{eq:dl-omitted} of the omission and fresh coins. These entries are the omitted fields of level $t-1$, which, with the sent fields, form $\mathsf{ct}^\circ_{t-1}$. This is the claim at level $t-1$, as the new coins are independent of level $t-1$'s matrices and row coins.

At $t=0$, after step 1, the view uses only the public data, $\gp{\mB}{2}$ and the powers of the emitted bits and of the words $\omega$ (\cref{lem:pattern-forms}), functions of the output matrix and the shares of $\xext$; so it has the stated form. The key columns use $f$, the groups and the compiled wirings, and no entry of $\mB$. The challenges of step 2, on the group of level $t$, are independent of $\vI$.
\end{proof}

\subsection{The output matrix and the garbled circuit}\label{sec:fs-matrix}

The terminal view depends on the tapes of the output matrix only through $\mathbf Y$. Write $\mathbf Y=(\vy_{u,a})_{u\le h_{\mathsf s},\,a\le P_0M}$, with $\vy_{u,a}$ the first $M$ outputs of the tape generator $T_{I_u}$ on the $a$th tape of share $u$; every read of the output matrix, at any offset, reads one of these strings (\cref{lem:local-randomness}). For $v\le h_{\mathsf s}$ let $\mathbf Y^{(v)}$ be $\mathbf Y$ with the $P_0M$ strings of share $v$ replaced by independent uniform strings.

\begin{lemma}[Share switch]\label{lem:share-switch}\leanref{lem:share-switch}
For $\beta\in\{0,1\}$ let $A_\beta(\vI,\mathbf Y;\mathbf r_\beta)\in\{0,1\}$ be the terminal view of \cref{lem:order} on $\vx_\beta$ followed by the final test. Suppose that the PRG is $(t',\varepsilon_S)$-secure with mass $\theta$ at length $n_G$, with weight $g$, where $t'$ is at least the size of every $A_\beta(\cdot\,;\mathbf r)$ plus the size of a circuit that, on an index $I$ and a string of $\lfloor n_G^{1+\tau}\rfloor$ bits, outputs the $P_0M$ strings of one share, one of them the first $M$ bits of that string and the others hardwired or computed from $I$ and hardwired tapes (ports counted as in \cref{conv:model}). Put $\varphi_v(\vI):=g(I_v)\prod_{u<v}(1-g(I_u))$. Then
\[
\begin{aligned}
\bigl|\Pr[A_0=1]-\Pr[A_1=1]\bigr|&\le2h_{\mathsf s}P_0M\,\varepsilon_S+(1-\theta)^{h_{\mathsf s}}\\
&\quad+\Bigl|\sum_{v=1}^{h_{\mathsf s}}\E\bigl[\varphi_v(\vI)\bigl(A_0(\vI,\mathbf Y^{(v)};\mathbf r_0)-A_1(\vI,\mathbf Y^{(v)};\mathbf r_1)\bigr)\bigr]\Bigr|.
\end{aligned}
\]
No weight is evaluated.
\end{lemma}

\begin{proof}
By \cref{lem:first-good}, the densities $\varphi_v$ and $\varphi_\varnothing(\vI):=\prod_{u\le h_{\mathsf s}}(1-g(I_u))$ sum to one and $\E\,\varphi_\varnothing\le(1-\theta)^{h_{\mathsf s}}$. Fix $\beta$ and write $p_\beta=\Pr[A_\beta=1]=\sum_v\E[\varphi_vA_\beta(\mathbf Y)]+\E[\varphi_\varnothing A_\beta(\mathbf Y)]$. We claim that for each $v$,
\[
\bigl|\E[\varphi_vA_\beta(\vI,\mathbf Y;\mathbf r_\beta)]-\E[\varphi_vA_\beta(\vI,\mathbf Y^{(v)};\mathbf r_\beta)]\bigr|\le P_0M\,\varepsilon_S .
\]
Replace the strings $\vy_{v,1},\dots,\vy_{v,P_0M}$ by uniform strings one at a time; every hybrid has the same weight $\varphi_v$, so the differences telescope. The step at $\vy_{v,a}$ changes one fresh use of the index $I_v$: the other indices and shares, the strings $\vy_{v,a'}$ with $a'<a$ (already uniform), the tapes of $\vy_{v,a'}$ with $a'>a$ and $\mathbf r_\beta$ are advice independent of $I_v$ and the $a$th tape of share $v$, and the later strings are computed from the index $I_v$ itself through its public string, which the seed sampler reads with no other access to $I_v$ (\cref{def:sprg}). So, applying \eqref{eq:sprg-security} for each value of the advice (on which $\prod_{u<v}(1-g(I_u))$ is a constant in $[0,1]$), the step costs at most $\E[\prod_{u<v}(1-g(I_u))]\,\varepsilon_S\le\varepsilon_S$, with the weight never evaluated. This proves the claim. Summing over $v$ and both sides gives $2h_{\mathsf s}P_0M\varepsilon_S$. The two remaining terms $\E[\varphi_\varnothing A_\beta(\mathbf Y)]$ lie in $[0,(1-\theta)^{h_{\mathsf s}}]$, so their difference is at most $(1-\theta)^{h_{\mathsf s}}$, and what remains is the last term of the bound.
\end{proof}

On the piece $\varphi_v$, share $v$ of the output matrix is uniform. The next lemma uses this to generate all emitted bits from the powers of the garbled rows; it uses \emph{every} read of share $v$, at every offset, at once, which is why the whole share is switched before any simulation.

\begin{lemma}[Simulation from one uniform share]\label{lem:one-share-sim}\leanref{lem:one-share-sim}
Fix the indices of the output matrix, a share $u$ and all arrays of the other shares, and suppose that the output-matrix bits of share $u$ are independent fair bits, independent of $\xext$ and of the coins of the sharing. The randomized algorithm of the four steps in the proof below, given the public data, the fixed arrays, $\gp{\mB}{2}$ and the powers $\gp{\varrho}{2}$ of all scalars $\varrho$ of the garbled circuit, outputs all emitted bits and the powers $\gp{\omega}{2}$ of all smudging words; the joint law of these powers and its output is within $A_mM^2\cdot2^{-2W^4}$ of the joint law of the same powers, the true emitted bits and the true $\gp{\omega}{2}$. In particular, after \cref{lem:quad-instance} the message-dependent power $\gp{\omega}{2}$ of every aggregate column of \cref{lem:pattern-forms} is generated from $\gp{\varrho}{2}$.
\end{lemma}

\begin{proof}
The simulator works in four steps; we show after each that it reproduces the true joint law, except in step~2.

\emph{1. Shares of $\xext$.} Any $h_{\mathsf s}-1$ additive shares of $\xext$ are jointly uniform, independently of $\xext$, so the simulator draws all shares except share $u$ uniformly. Then every emitted bit of a vertex outside the connector tree of share $u$ of its entry is computable: its initial bit and edges involve only shares other than $u$, at whatever offset they are read (\cref{def:connector-trees}).

\emph{2. The words $y$.} For a scalar $\varrho$, let $C'=\sum_{v\ne u}\omega_v$, known from the fixed arrays. The true value is $y=C'+\varrho+\omega_u$, where $\omega_u$ is uniform on $[0,2^{L_\omega})$ for the smudging length $L_\omega$ and independent of everything that determines $\varrho$ and $C'$, since it is read from types of share $u$ used for nothing else. The simulator draws $y:=C'+U$ with $U$ uniform on $[0,2^{L_\omega})$ and outputs $\gp{\omega}{2}:=\gp{y}{2}/\gp{\varrho}{2}$, by group inversion. The two laws of $y$ differ by $\varrho/2^{L_\omega}\le2^{2\ell_p+4-L_\omega}\le2^{-2W^4}$ (\cref{lem:open-power-range,def:open-power}), given everything else; over the $A_mM^2$ scalars this costs $A_mM^22^{-2W^4}$, and with the true $y$ the output $\gp{y}{2}/\gp{\varrho}{2}$ is exactly the true $\gp{\omega}{2}$.

\emph{3. The encodings.} Each formula computes one bit of $y$ (\cref{lem:formula}). The free entries of its two masking matrices are XORs over the shares of output-matrix bits, among them fresh bits of share $u$, so they are uniform and independent of the variables. By \cref{lem:triangular-mask}, the encoded matrix then depends on the variables only through the formula's value, and the simulator draws it from the bit of $y$.

\emph{4. The tree of share $u$.} Fix an entry of an encoded matrix $\mathbf Z_0$. The edges of the tree of share $u$ hold fresh bits of share $u$, used nowhere else. The map from the edge bits of a tree to the parities at its vertices is injective (remove leaves one at a time), so its image, of dimension the number of edges, is the space of vertex vectors of even parity. Hence, whatever the initial bits and the edges of the other trees at its vertices, the emitted bits of the tree of share $u$ are uniform subject to one parity, which \cref{lem:share-correct} fixes: their XOR is the entry XOR the emitted bits outside the tree. The simulator draws them so. The laws multiply over the entries.

Steps 1, 3 and 4 use only the bits of $y$, the fixed arrays and fresh coins, and the true conditional laws given the bits of $y$ are those drawn; the only change is that of step 2.
\end{proof}

The proof uses neither the value $\omega_u$ nor $\varrho$ as a number: only $\gp{\varrho}{2}$ is needed from the garbled circuit, and $\gp{\mB}{2}$ is passed through. We now remove the dependence of these powers on the input.

\begin{lemma}[Hiding the inactive labels]\label{lem:exp-garbling-hybrid}\leanref{lem:exp-garbling-hybrid}
Fix $f$, an input $\vx$, the indices of the output matrix and a share number, and let the wire coins of the garbled circuit with pads in the exponent (\cref{def:exp-garbling}) be independent fair bits. Consider the law of $\gp{\mB}{2}$ and the powers $\gp{\varrho}{2}$ of all scalars, in the second source group of level $0$, under any processing that uses that group only through the group description~$\Gamma$ (\cref{def:pairing-group}), these powers and the group operations. There is a chain from this law to a law that depends only on $f(\vx)$ and the public specification, with $n_{\mathsf{trk}}M^2$ comparisons under bilateral 2-Lin on the group of level $0$, each in the second source group at width $w_B$ (\cref{lem:bilateral-width}), and statistical changes of total at most $(2w_B+2n_{\mathsf{trk}}M^2)\,2^{-2W^4}$.
\end{lemma}

\begin{proof}
\emph{The matrix.} Replace the entries of $\mB$, which are $\ell_p$-bit integers, by uniform field elements, at cost at most $2w_B2^{-2W^4}$ (\cref{lem:modp-draw}). Its raw bits are no longer needed: $\mB$ occurs only in powers.

\emph{Active labels.} Given the semantic values of the wires on $\vx$, the active vector and the colour of every wire are independent and uniform, and independent of the inactive vector; generate them so. This is an identity of laws.

\emph{Inactive vectors.} Process the wires in the public topological order of the layout. We keep the invariant that every row with an already processed inactive input has been replaced by independent uniform powers. For the current wire, its inactive vector is never sent as a source label; as the output of a gate it appears only in the gate's rows other than the all-active one, which all have a processed inactive input and are already uniform; and output masks contain no vector. So its only remaining use is the pad $\vv^\top\mB$ on the rows that use it as an input. First replace the two words of $\vv$ by uniform field elements, at cost $2\cdot2^{-2W^4}$. Then take an instance of \cref{lem:bilateral-width} at width $w_B$ in the second source group: it gives $\gp{\mB}{2}$ and either $\gp{\vv^\top\mB}{2}$ or a uniform row. The reduction uses $\gp{\mB}{2}$ everywhere, as the field of the ciphertext and for the pads of all other vectors, whose words it knows; it uses the given row for the current pad; and it forms every row by group operations, the label bits of the rows being known. With the real row this is the previous hybrid, and with a uniform row every row that uses this vector gets a summand used nowhere else, since the intervals of columns are disjoint for distinct uses (\cref{def:exp-garbling}: they are indexed by the use and the colours of the other inputs). So these rows are independent uniform powers, which restores the invariant. There are $n_{\mathsf{trk}}M^2$ wires.

\emph{The end.} Now every wire has independent uniform active words and colour, $\mB$ is uniform, the active row of each gate is computed by its formula from the active labels and pads, every other row is uniform, unused scalars are $\gp02$, and the mask of each designated output is its active colour XOR the corresponding bit of $f(\vx)$, a repeated output using one mask. This law depends only on $f(\vx)$ and the public specification.
\end{proof}

\subsection{The count and the concrete bound}\label{sec:fs-count}

The numbers of nodes with private sums and of omissions depend on the wirings of the output matrix, which setup draws. A choice $\varpi$ of these wirings fixes the descent forest, the set $\mathcal B$ of nodes with private sums and the set $\mathcal W$ of omissions.

Let $q_{\mathsf{FE}}(Y)$ be a polynomial in $Y$ with nonnegative integer coefficients, fixed by the data of \cref{sec:fe} and $H$, that bounds the size that the reduction adds (ports, constants, gates and wires, \cref{conv:model}) in every comparison of this section, beyond the final test (advice, sampling and compiling of all fields, the dense computations on the $M^2$ cells, the lists, the powers, the shares, the simulated descendants and the processing), and also $16(1+K_{\mathsf{FE}}+F_*)$, for the counts $K_{\mathsf{FE}}$ and $F_*$ of \cref{lem:fe-selective}. It exists because all dimensions are at most $Y^H$, all counts are bounded by \cref{lem:count,lem:list-length,lem:short-side}, and every reduction is built explicitly in \cref{lem:bilateral-width} and in the proofs of \cref{lem:quad-instance} and of this section, the terminal view of \cref{lem:order} included. Besides advice of length polynomial in $Y$, a reduction runs setup and encryption of the scheme and steps of these proofs, in time polynomial in $Y$. Its group computations are exponentiations by known scalars and group operations; unrolled with the group description as an input, they are circuits of size polynomial in $Y$, the same for every group (\cref{def:pairing-group,lem:short-side}). For the simulator of \cref{lem:one-share-sim}, which the comparisons of \cref{lem:exp-garbling-hybrid} run, see the proof of \cref{lem:fe-selective}.

\begin{lemma}[Selective security, concrete form]\label{lem:fe-selective}\leanref{lem:fe-selective}
For a choice $\varpi$, put
\[
\mathsf{cnt}^S(\varpi):=h_{\mathsf s}P_0M,\qquad \mathsf{cnt}^P(\varpi):=3k+\sum_{\mathfrak S\in\mathcal B}2L_{\mathfrak S}|\mathcal G|D_{\mathfrak S}+n_{\mathsf{trk}}M^2,
\]
and let $K_0^S$ and $K_0^P$ be their maxima over $\varpi$, taken separately (so $K_0^S=h_{\mathsf s}P_0M$), $K_{\mathsf{FE}}:=2\max_\varpi(\mathsf{cnt}^S(\varpi)+\mathsf{cnt}^P(\varpi))$ and
\[
\begin{aligned}
F_*:=2^{12}\max_\varpi\Bigl(1&+\sum_{t'<k}\bigl(1+|\vz_{1,t'}|+|\vz_{2,t'}|+\ncol_{t'}\bigr)\\
&+\sum_{\mathfrak S\in\mathcal B}L_{\mathfrak S}(1+|\mathcal G|D_{\mathfrak S})(3+|\mathfrak M_\nu|D_{\mathfrak S})+(1+w_B+A_m+n_{\mathsf{trk}})M^2\Bigr).
\end{aligned}
\]
Let $t\ge0$, $\theta\in(0,1]$ and $\varepsilon_S,\varepsilon_P\in[0,1]$. Suppose that the PRG is $(t+q_{\mathsf{FE}}(Y),\varepsilon_S)$-secure with mass $\theta$ at the length $n_G$, and that bilateral 2-Lin is $(t+q_{\mathsf{FE}}(Y),\varepsilon_P)$-hard at the group parameter of \cref{lem:group-params}. Then for every circuit $f$ of size at most $\tau_f$ and inputs $\vx_0,\vx_1$ with $f(\vx_0)=f(\vx_1)$, fixed before setup, every test of size at most $t$ has gap at most
\[
2K_0^S\varepsilon_S+2K_0^P\varepsilon_P+\varepsilon^{\mathsf{FE}}_{\stat}\le K_{\mathsf{FE}}(\varepsilon_S+\varepsilon_P)+\varepsilon^{\mathsf{FE}}_{\stat}
\]
in the selective game (\cref{def:selective-game}), where $\varepsilon^{\mathsf{FE}}_{\stat}:=(1-\theta)^{h_{\mathsf s}}+32(1+K_{\mathsf{FE}})(1+F_*)2^{-2W^4}$ and $h_{\mathsf s}=Y^5$. At the length $n_G$ one weight, the one for size $t+q_{\mathsf{FE}}(Y)$, serves every comparison and both inputs.
\end{lemma}

\begin{proof}
Fix the test. For $\beta\in\{0,1\}$, \cref{lem:order} leads from the view on $\vx_\beta$ to its terminal view, and \cref{lem:share-switch}, with $t'=t+q_{\mathsf{FE}}(Y)$, compares the two terminal views up to $2h_{\mathsf s}P_0M\varepsilon_S+(1-\theta)^{h_{\mathsf s}}$ and the sum over $v$ of the weighted differences. Fix $\vI$ and $v$. On share $v$ uniform, \cref{lem:one-share-sim} generates both terminal views from $\gp{\mB}{2}$ and the powers $\gp{\varrho}{2}$, at a cost of $A_mM^22^{-2W^4}$ per side, and \cref{lem:exp-garbling-hybrid} takes these powers, on either input, to the same law, since $f(\vx_0)=f(\vx_1)$, with $n_{\mathsf{trk}}M^2$ comparisons per side. These comparisons are made with $\vI$ fixed as advice, which is independent of the group of level $0$, so each costs $\varepsilon_P$ for every $\vI$; the bound is the same for every $\vI$ and $v$, and integrating it against the weights $\varphi_v$, of total mass at most one, costs no factor $h_{\mathsf s}$.

The simulator of \cref{lem:one-share-sim} used here is the map built in its proof. It reads the group $\Gamma$ of level~$0$, the arrays of the other shares, $\gp{\varrho}{2}$ and its own fair bits, and outputs the emitted bits and $\gp{\omega}{2}$; the other public data (the formulas, their encodings and the trees, fixed by $f$ and the dimensions) are wired in, $\gp{\mB}{2}$ is passed through, and the group is used only by group operations on $\gp12$ and $\gp{\varrho}{2}$, with no discrete logarithm. In the numbers of \cref{lem:template-counts}, with an XOR of two bits counted as four gates and a full adder as eleven (\cref{conv:model}): step~1 draws the $(h_{\mathsf s}-1)(\Nfe+N_B)$ bits of the other shares of $\xext$ and forms each emitted bit outside the tree of the uniform share from at most three factors and three edge bits, by at most $14$ gates; step~2, for each of the $A_mM^2$ scalars, adds at most $h_{\mathsf s}$ words of $L_y$ bits (the words $\omega$ of the other shares and $L_\omega$ fair bits) by at most $11h_{\mathsf s}L_y$ gates, and forms $\gp{y}{2}/\gp{\varrho}{2}$ by repeated squaring of $\gp12$, with at most $2L_y+2$ group operations of $\G_2$ and $L_y$ multiplexers on encodings of $\ell_2$ bits; step~3, for each of the $\nf M^2$ formulas, draws $\mathbf U_0\mathbf N$ and $\boldsymbol\epsilon+\boldsymbol\zeta$ (\cref{lem:triangular-mask}) from fewer than $l^2$ fair bits and the bit of $y$, and multiplies them by fewer than $3l^2$ gates; step~4 XORs each entry of an encoded matrix with the emitted bits outside the tree and draws those of the tree as fair bits except one, which the parity fixes, by fewer than four gates for each emitted bit of the entry. So the simulator draws no field element and fewer than $(h_{\mathsf s}-1)(\Nfe+N_B)+P_0M^2$ fair bits (steps~2--4 draw at most one for each type of the uniform share at each cell, \cref{lem:template-counts}), and, counted as in \cref{conv:model} with $A_m\le\nf$, its size is at most
\[
\ell_\Gamma+h_{\mathsf s}(\Nfe+N_B+P_0M^2)+2^6\bigl(t_e+\nf(h_{\mathsf s}+\ell_2+l^2)\bigr)M^2
\]
plus that of $2(L_y+1)A_mM^2$ group operations. A group operation reads $\Gamma$ and runs in polynomial time on at most $\ell_\Gamma+2\ell_2$ bits (\cref{def:pairing-group}), so, unrolled with $\Gamma$ as an input, it is a circuit of size at most a fixed polynomial in $\kappa$, the same for every group at $\kappa$. As $\ell_\Gamma$ and $\ell_2$ are polynomial in $\kappa$, and $\kappa$ and the counts above are polynomial in $Y$ (\cref{lem:short-side,lem:dims}), the simulator adds to each comparison of \cref{lem:exp-garbling-hybrid} at most a polynomial in $Y$ fixed by the data of \cref{sec:fe} and $H$, the same for every group, circuit $f$, indices, share number and arrays; $q_{\mathsf{FE}}(Y)$ bounds it with the rest of the reduction. Its fair bits are exact and are fixed with the other coins (\cref{lem:coinfix}), and its one statistical change, in step~2, is the term $A_mM^2$ for the words $y$ in the count of $F_*$ below.

Every link is now accounted for. The comparisons have reductions of size at most $t+q_{\mathsf{FE}}(Y)$, so the hypotheses apply to each, and the weight at the length $n_G$ for that size serves all of them and both sides; the steps of \cref{lem:first-good} need one weight for all tests, and the weight may depend on $t$. The links whose number depends on the choice $\varpi$ of the wirings, those of \cref{lem:order}(ii), are run with $\vI$ fixed as advice and come before the share switch, so for each $\vI$ the chain of each side has at most $\mathsf{cnt}^P(\varpi)\le K_0^P$ comparisons under bilateral 2-Lin; we pad it with dummy links, which join a hybrid to itself, to exactly $K_0^P$, and average over $\vI$. The links (iii) of \cref{lem:order} are identities of laws. The share switch, with its $h_{\mathsf s}P_0M=K_0^S$ comparisons under the PRG, and the garbled circuit have counts fixed by the dimensions. So the comparisons cost at most $2K_0^S\varepsilon_S+2K_0^P\varepsilon_P$. The only discarded mass is $(1-\theta)^{h_{\mathsf s}}$, once (\cref{lem:share-switch}), and the other statistical changes on both sides total at most $32(1+K_{\mathsf{FE}})(1+F_*)\,2^{-2W^4}$, as follows.

Every group order satisfies $\log p\ge2W^{4j_p}\ge2W^4+2$ (\cref{lem:group-params}), so $1/p$ and $2/(p-1)$ are at most $2^{-2W^4}$, and so is the distance of one bounded draw from uniform (\cref{lem:modp-draw}).

$F_*$ bounds the number of field draws in one hybrid, the number of repairs and the number of changes of a raw integer to a residue or of an interval. Indeed, a level $t'$ draws $12+8(|\vz_{1,t'}|+|\vz_{2,t'}|)$ field elements for its setup and row coins, and its simulation (\cref{lem:quad-instance}) at most $6(|\vz_{1,t'}|+|\vz_{2,t'}|)$ for its new fields, $3+4(|\vz_{1,t'}|+|\vz_{2,t'}|)$ for uniform rows and width matrices; a node of $\mathcal B$ draws $L_{\mathfrak S}D_{\mathfrak S}(4|\mathcal G|+2|\mathfrak M_\nu|)$ elements and $3Z_{\mathfrak S}$ masks (\cref{def:selector}), and its simulation at most $2L_{\mathfrak S}|\mathcal G||\mathfrak M_\nu|D_{\mathfrak S}^2$ switched products and $3|\mathfrak M_\nu|D_{\mathfrak S}$ entries of a width matrix (\cref{lem:selector}); the garbled circuit adds $2w_B$ entries of $\mB$, at most $3w_B$ for a width matrix, $2n_{\mathsf{trk}}M^2$ for the inactive vectors, at most $A_mM^2$ uniform row powers, $w_B$ for the uniform challenge row of the current comparison, and $A_mM^2$ for the words $y$ (\cref{lem:exp-garbling-hybrid,lem:one-share-sim}). Each of these sums is at most the corresponding term of $F_*$.

The costs are then: bounded draws at the two real endpoints and at both ends of every comparison, at most $(2+2K_{\mathsf{FE}})F_*2^{-2W^4}$, since there are at most $K_{\mathsf{FE}}$ comparisons over both sides (dummy links draw nothing); the changes of raw integers to residues and of intervals, at most $2F_*2^{-2W^4}$; the repairs, at most $2F_*2^{-2W^4}$; at every level and on each side, the abort of \cref{lem:quad-instance} and the rank failures of its two comparisons at widths $|\vz_{1,t'}|$ and $|\vz_{2,t'}|$, at most $5/(p_{\min}(\kappa)-1)\le3\cdot2^{-2W^4}$ (its width-three comparison is an instance of \cref{asm:bilateral-2lin} itself), so at most $6k\,2^{-2W^4}$ in all; and the rank failures of the comparisons of \cref{lem:selector,lem:exp-garbling-hybrid} (\cref{lem:bilateral-width}), at most $2/(p_{\min}(\kappa)-1)\le2^{-2W^4}$ each, so at most $K_{\mathsf{FE}}2^{-2W^4}$. As $\mathsf{cnt}^P\ge3k$, $6k\le K_{\mathsf{FE}}$, and the total is at most $\bigl((6+2K_{\mathsf{FE}})F_*+2K_{\mathsf{FE}}\bigr)2^{-2W^4}\le32(1+K_{\mathsf{FE}})(1+F_*)2^{-2W^4}$.

Finally $2K_0^S,2K_0^P\le K_{\mathsf{FE}}$: both counts are nonnegative, so each maximum is at most $\max_\varpi(\mathsf{cnt}^S+\mathsf{cnt}^P)$.
\end{proof}

The statistical term $\varepsilon^{\mathsf{FE}}_{\stat}$ is small once $Y\ge1/\theta$, as then $(1-\theta)^{Y^5}\le2^{-Y^4}$; the concrete statement does not need this. In the sub-exponential regime the lemma gives the form that~\cite{BV15} state for FE:

\begin{remark}[Asymptotic form]\label{rem:fe-onsets}
Suppose that the PRG is $(2^{m^{\bar c}},2^{-m^{\bar c}})$-secure with mass $\theta$ at every $m\ge n_{\mathsf{on}}$ and bilateral 2-Lin is $(2^{\kappa^{1/j_p}},2^{-\kappa^{1/j_p}})$-hard at every $\kappa\ge\kappa_{\mathsf{on}}$, and put
\[
Y_*:=\max\bigl\{32,\ \lceil1/\theta\rceil,\ 2+e_*(q_{\mathsf{FE}}),\ \lceil n_{\mathsf{on}}^{1/A}\rceil,\ \lceil\kappa_{\mathsf{on}}^{1/(4j_p)}\rceil\bigr\}.
\]
If $Y\ge Y_*$, then every test of size at most $2^{\lamfe^{1/4}}$ has gap at most $2^{-\lamfe^{1/4}}$ in the selective game.

Indeed, let $t=2^{\lamfe^{1/4}}$. As $\lamfe<Y$ and $\log q_{\mathsf{FE}}(Y)\le e_*(q_{\mathsf{FE}})\log Y\le Y^2$ (\cref{def:majorant-exp}), $t+q_{\mathsf{FE}}(Y)\le2^{Y^4}$. The length satisfies $n_G\ge Y^A\ge n_{\mathsf{on}}$ and $n_G^{\bar c}\ge Y^{A\bar c}\ge Y^4$, since $A\bar c=4b\,\bar j\bar c>8$ (\cref{def:params}); the group parameter satisfies $\kappa\ge W^{4j_p}\ge\kappa_{\mathsf{on}}$ and $\kappa^{1/j_p}\ge W^4\ge Y^4$. So \cref{lem:fe-selective} applies with $\varepsilon_S,\varepsilon_P\le2^{-Y^4}$, and $(1-\theta)^{Y^5}\le e^{-\theta Y^5}\le2^{-Y^4}$ since $Y\ge1/\theta$. With $S:=1+K_{\mathsf{FE}}+F_*$, the gap is at most $\bigl(2K_{\mathsf{FE}}+1+32(1+K_{\mathsf{FE}})(1+F_*)\bigr)2^{-Y^4}\le64S^2\,2^{-Y^4}$, using $W\ge Y$. As $16S\le q_{\mathsf{FE}}(Y)\le2^{Y^2}$, this is at most $2^{2Y^2-Y^4}\le2^{-Y}\le2^{-\lamfe^{1/4}}$, since $Y\ge32$.
\end{remark}

%% file: obfuscation-pairings-local-prg-source/sec-main-proof.tex
\providecommand{\lamfe}{\tilde\lambda}%
\providecommand{\sk}{\mathsf{sk}}
\providecommand{\ct}{\mathsf{ct}}
\providecommand{\Nfe}{\hat n}%
\providecommand{\Sbv}[1]{\mathsf{lev}(#1)}%
\providecommand{\stat}{\mathsf{stat}}
\providecommand{\vI}{\boldsymbol{I}}%
\section{From single-key FE to obfuscation}\label{sec:main-proof}

In this section we prove \cref{thm:main} and derive its two regimes. The passage from functional encryption to obfuscation is that of Bitansky and Vaikuntanathan~\cite{BV15}, which we restate and prove per test size (\cref{thm:bv15}). Besides the FE scheme, it needs a one-time symmetric encryption scheme and a puncturable PRF, which~\cite{BV15} obtain from one-way functions. \Cref{sec:mp-prims} obtains both from our hypothesis, through a fully secure PRG made by XOR over independent indices, and states their losses per test size, which~\cite{BV15} do not. \Cref{sec:mp-obf} fixes the obfuscator and its parameters and checks that it meets the syntax of~\cite{BV15} (\cref{lem:bv15-syntax}), and \cref{sec:mp-thm} states and proves \cref{thm:main}. \Cref{sec:mp-regimes} derives the sub-exponential and the polynomial regime (\cref{cor:main-subexp,cor:main-poly}), and \cref{rem:galactic} collects the numbers we have.

Throughout, a structured-seed local PRG with arity $d$, stretch $\tau$ and sampler exponent $e_0$ is fixed (\cref{def:sprg}), with tape length $q(m)$ and tape generator $T_I$ (\cref{def:tape-form}). Tests are circuits as in \cref{conv:model}, and $(t,\varepsilon)$-security is as in \cref{conv:concrete}.

\subsection{A fully secure PRG, one-time encryption and a puncturable PRF}\label{sec:mp-prims}

The hypothesis gives security only on average over the index, weighted by a function that the construction never evaluates. A PRG secure in the usual sense, on average over the index and with no weight, follows by XOR over independent indices inside one step.

\paragraph{The XOR generator.} Let $m,h,r\ge1$ be integers with $rh\ge2$ and $rh\,q(m)\le\lfloor m^{1+\tau}\rfloor$. The \emph{XOR generator} $G^\oplus$ at $(m,h,r)$ has as index a tuple $\vI=(I_1,\dots,I_h)$ of independent outputs of $\IdSamp(1^m)$, as seed an $h$-tuple $\vu=(\vu_1,\dots,\vu_h)$ of tapes of $q(m)$ bits each, and output
\[
G^\oplus_{\vI}(\vu):=\bigoplus_{v=1}^h T_{I_v}(\vu_v)_{[1,\,rh\,q(m)]}\in\{0,1\}^{r\cdot h\,q(m)},
\]
the XOR of the first $rh\,q(m)$ output bits of the $h$ tape generators. For $r=2$ the output is two seeds of $G^\oplus$, a \emph{left} and a \emph{right half}. We say that $G^\oplus$ is $(t,\varepsilon)$-secure if every test $F$ of size at most $t$ has $|\E F(\vI,G^\oplus_{\vI}(\vu))-\E F(\vI,\vu')|\le\varepsilon$, for uniform $\vu$ and $\vu'$: this is full security, with no weight, against tests that receive the index tuple.

\begin{lemma}[XOR generator]\label{lem:xor-generator}\leanref{lem:xor-generator}
There is a function $q_\oplus(m,h,r)$, bounded by a polynomial in $m$, $h$ and $r$, with the following property. For all $t\ge0$, $\varepsilon\in[0,1]$ and $\theta\in(0,1]$, if the PRG is $(t+q_\oplus(m,h,r),\varepsilon)$-secure with mass $\theta$ at length $m$, then $G^\oplus$ at $(m,h,r)$ is $(t,\min\{h,1/\theta\}\,\varepsilon+(1-\theta)^h)$-secure.
\end{lemma}

\begin{proof}
Put $q_\oplus(m,h,r):=3rh\,q(m)+\lfloor m^{1+\tau}\rfloor$, which is bounded by a polynomial in $m$, $h$ and $r$ (\cref{def:tape-form}). Let $F$ be a test of size at most $t$, and let $g$ be the weight of the PRG at length $m$ for size $t+q_\oplus(m,h,r)$, so $\E g(I)\ge\theta$. For an index tuple $\mathbf i=(i_1,\dots,i_h)$ let $\Psi(\mathbf i):=\E F(\mathbf i,G^\oplus_{\mathbf i}(\vu))-\E F(\mathbf i,\vu')$, the expectations over the uniform seeds $\vu$ and $\vu'$. Then $\E\Psi(\vI)$ is the gap to bound, and $|\Psi|\le1$. We apply \cref{lem:first-good}(ii) and the bound after it to $I_1,\dots,I_h$ with $g_v=g$, and claim that its hypothesis holds with $\varepsilon_v:=\varepsilon$; its conclusion is then the bound, since $(1-(1-\theta)^h)/\theta\le\min\{h,1/\theta\}$.

Fix $v$ and the indices $i_{v'}$ for $v'\ne v$. Fix also the tapes $\vu_{v'}$ for $v'\ne v$; they are independent of $I_v$ and of $\vu_v$, which keep their laws. Let $\mathbf w$ be the XOR of the strings $T_{i_{v'}}(\vu_{v'})_{[1,\,rh\,q(m)]}$ over $v'\ne v$, so that $G^\oplus_{\vI}(\vu)=T_{I_v}(\vu_v)_{[1,\,rh\,q(m)]}\oplus\mathbf w$. Let $F'$ be the test that, on an index $I$ and a string $\vz\in\{0,1\}^{\lfloor m^{1+\tau}\rfloor}$, outputs $F(i_1,\dots,i_{v-1},I,i_{v+1},\dots,i_h,\vz_{[1,\,rh\,q(m)]}\oplus\mathbf w)$, with the other indices and $\mathbf w$ hardwired. XOR with a fixed string costs at most one gate and one incidence per bit, so with the ports of $\vz$ and of the string passed to $F$, the size of $F'$ is at most $|F|+\lfloor m^{1+\tau}\rfloor+3rh\,q(m)\le t+q_\oplus(m,h,r)$. Let $U$ be a uniform string of $\lfloor m^{1+\tau}\rfloor$ bits, independent of $I_v$. As $rh\,q(m)\le\lfloor m^{1+\tau}\rfloor$ and XOR with $\mathbf w$ is a bijection, $U_{[1,\,rh\,q(m)]}\oplus\mathbf w$ is uniform. So, given the fixed tapes, the weighted difference
\[
\E\bigl[g(I_v)\bigl(F(\dots,I_v,\dots,G^\oplus_{\vI}(\vu))-F(\dots,I_v,\dots,\vu')\bigr)\bigr]=\E\bigl[g(I_v)\bigl(F'(I_v,T_{I_v}(\vu_v))-F'(I_v,U)\bigr)\bigr]
\]
has absolute value at most $\varepsilon$, by the security clause in tape form (\cref{def:tape-form}). Averaging over the fixed tapes (triangle inequality) gives $|\E_{I_v}[g(I_v)\Psi(i_{-v},I_v)]|\le\varepsilon$, which proves the claim. No weight is evaluated, and none remains in the conclusion: \cref{lem:first-good} discards the event that no index is good, at cost $(1-\theta)^h$.
\end{proof}

\begin{remark}[A fully secure PRG from the hypothesis]\label{rem:prg-from-hypothesis}\leanref{rem:prg-from-hypothesis}\footnote{The Lean statement does not include the remark's last sentence, on the two regimes for $G^\oplus$. The regimes it states are for the length-doubling generator of the Lean's compiler (see the footnote to \cref{thm:bv15}), built from $G^\oplus$ at one choice of $m$ and $h$ for each seed length.}
By \cref{lem:xor-generator}, the hypothesis alone gives a PRG with a public index and a uniform seed, secure on average over the index against every test, with no weight; for $r=2$ it doubles the length of $h$-tuples of tapes. This is how the hypothesis gives the two primitives of~\cite{BV15} besides FE (\cref{lem:sym-from-prg,lem:prf-from-prg}). \cite{BV15} take them from one-way functions~\cite[Fact~2.7 and Sec.~2.4]{BV15}, stated against polynomial-size adversaries only; we need their losses per test size. Combining fraction-secure generators by XOR inside FE is prior art~\cite[Sec.~2.3]{RVV24}, and so is running several FE instances, of which only some need be secure, and combining them, with an FE combiner~\cite[Remark~3.1]{JLS22} or by sharing the input among the instances~\cite[Sec.~8]{LM18}; here the XOR defining the auxiliary PRG is applied to the outputs of single steps, and inside no FE scheme. Both regimes pass to $G^\oplus$, since $(1-\theta)^h\le e^{-\theta h}$: for an exponent $c_{\mathsf S}>0$, if the PRG is $(2^{m^{c_{\mathsf S}}},2^{-m^{c_{\mathsf S}}})$-secure with mass $\theta$ at $m$, then $G^\oplus$ is $(2^{m^{c_{\mathsf S}}}-q_\oplus,h2^{-m^{c_{\mathsf S}}}+e^{-\theta h})$-secure; and if for every polynomial $Q$ it is $(Q(m),2^{-m^{c_{\mathsf S}}})$-secure with mass $\theta$ beyond an onset that depends on $Q$, then for every polynomial $Q$ the generator $G^\oplus$ is $(Q(m),h2^{-m^{c_{\mathsf S}}}+e^{-\theta h})$-secure beyond the onset of $Q+\hat q_\oplus$, for a polynomial majorant $\hat q_\oplus$ of $q_\oplus$ at $h=h(m)$ and $r=2$.
\end{remark}

For the next two lemmas, fix $(m,h)$ with $2h\,q(m)\le\lfloor m^{1+\tau}\rfloor$ and use $G^\oplus$ at $(m,h,2)$. A \emph{binary $G^\oplus$-tree} on a root seed $\vu$ applies $G^\oplus_{\vI}$, with one index tuple at every node, to the seed at each internal node and gives its two halves to the two children; its \emph{leaf stream} is the concatenation of the seeds at the leaves, from left to right. For a length $n'\ge1$, the binary tree of least height whose leaf stream has at least $n'$ bits has at most $2\lceil n'/(h\,q(m))\rceil-1$ internal nodes.

\begin{lemma}[One-time encryption from the hypothesis]\label{lem:sym-from-prg}\leanref{lem:sym-from-prg}
Fix the public message length $n'\ge1$ for encryption and bit decryption, and let $q_{\mathsf{Id}}$ be as in \cref{def:compiled-wiring}. For a key $\mathsf{SK}$ of at least $h\,(q_{\mathsf{Id}}(m)+q(m))$ bits, read its first $h\,(q_{\mathsf{Id}}(m)+q(m))$ bits as coins $\boldsymbol\rho_1,\dots,\boldsymbol\rho_h$ of $\IdSamp(1^m)$ and a root seed $\vu$, and let $\vI=(\IdSamp(1^m;\boldsymbol\rho_v))_{v\le h}$ and $\mathsf{Pad}_{n'}(\mathsf{SK})$ the first $n'$ bits of the leaf stream of the binary $G^\oplus$-tree on $\vu$ of least height with at least $n'$ leaf bits, which has $J_S\le2\lceil n'/(h\,q(m))\rceil-1$ internal nodes. Put $\mathsf{Sym}_{n'}.\Enc(\mathsf{SK},\vx)=\vx\oplus\mathsf{Pad}_{n'}(\mathsf{SK})$ for $\vx\in\{0,1\}^{n'}$, and let $\mathsf{Sym}_{n'}.\Dec(\mathsf{SK},\mathsf{CT}_j,j)$ be $\mathsf{CT}_j$ XOR bit $j$ of the pad, computed along one root-to-leaf path. Then:
\begin{enumerate}[nosep,label=(\roman*)]
\item both algorithms are deterministic, correct on every key, and run in time polynomial in $m$, $h$ and $n'$; decrypting all $n'$ bits takes a circuit of size $n'\cdot\poly(m,h)$;
\item there is a function $q_{\mathsf S}(m,h,n')$, bounded by a polynomial, such that, if $G^\oplus$ is $(t+q_{\mathsf S},\varepsilon_G)$-secure, then for every two messages $\vx_0,\vx_1\in\{0,1\}^{n'}$ and a uniform key, every test of size at most $t$ has gap at most $2J_S\varepsilon_G$ between $\mathsf{Sym}_{n'}.\Enc(\mathsf{SK},\vx_0)$ and $\mathsf{Sym}_{n'}.\Enc(\mathsf{SK},\vx_1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $q_{\mathsf{leaf}}:=hq(m)$, the number of bits in a leaf. The tree height is the least $d_0\ge0$ with $2^{d_0}q_{\mathsf{leaf}}\ge n'$. For bit $j$, the decryptor follows the $d_0$-bit representation of $\lfloor(j-1)/q_{\mathsf{leaf}}\rfloor$ and reads coordinate $1+((j-1)\bmod q_{\mathsf{leaf}})$ of that leaf. At height zero it reads the root. This is the very bit used in encryption, for every key. To decrypt all bits, compute the indices once and share the $J_S$ internal-node evaluations across the $n'$ outputs. By \cref{lem:tape-wiring} a node costs $\poly(m,h)$, giving the bound in (i).

For (ii), fix $\vx\in\{0,1\}^{n'}$. We claim that every test of size at most $t$ has gap at most $J_S\varepsilon_G$ between $(\vI,\mathsf{Pad}_{n'}(\mathsf{SK}))$ and $(\vI,\vu')$ with $\vu'$ uniform; the lemma follows, since $\vx\oplus\vu'$ is uniform and a test that receives only $\mathsf{Sym}_{n'}.\Enc(\mathsf{SK},\vx)$ is a test that receives $(\vI,\mathsf{Pad}_{n'})$ and ignores $\vI$, after one XOR with the constant $\vx$; the two messages cost $J_S\varepsilon_G$ each. For the claim we use the hybrid argument of~\cite{GGM86}. Order the internal nodes parents first, $\nu_1,\dots,\nu_{J_S}$, and let $\mathsf H_j$ be the experiment in which the outputs of $\nu_1,\dots,\nu_j$ are replaced by independent uniform strings, all other nodes being computed as before. In $\mathsf H_{j-1}$ the seed at $\nu_j$ is the uniform root or a half of a replaced output, so it is uniform and used only as the seed of $G^\oplus$ at $\nu_j$. A test of size $t$ that separates $\mathsf H_{j-1}$ from $\mathsf H_j$ therefore gives a test of $G^\oplus$: on input $(\vI,\vz)$ it hardwires the replaced outputs of $\nu_1,\dots,\nu_{j-1}$, uses $\vz$ as the output of $\nu_j$, computes the descendants with $\vI$, and runs the given test. Its size is $t$ plus $q_{\mathsf S}(m,h,n')$, bounded by a polynomial, for the compiled wirings (\cref{lem:tape-wiring}), at most $J_S$ node evaluations and the pad. So consecutive hybrids differ by at most $\varepsilon_G$, and $\mathsf H_{J_S}$ has a uniform pad. The hybrids' tests receive the index tuple $\vI$ and never the coins $\boldsymbol\rho_v$, as the security of $G^\oplus$ requires.
\end{proof}

\begin{lemma}[Puncturable PRF from the hypothesis]\label{lem:prf-from-prg}\leanref{lem:prf-from-prg}
Let $i,R\ge1$, and let $J_R\le2\lceil R/(h\,q(m))\rceil-1$ be the number of internal nodes of the binary $G^\oplus$-tree of least height whose leaf stream has at least $R$ bits. A key is a string $\mathsf K=(\vI,\mathsf{mode},\vx^*,\vu,\vu^{\mathsf s}_1,\dots,\vu^{\mathsf s}_i)$ of one fixed length: the index tuple, padded to a fixed length, a bit, a point of $\{0,1\}^i$, and $i+1$ seeds of $G^\oplus$, the root and the \emph{siblings}. Key generation draws $\vI$ and a uniform root seed $\vu$, and sets $\mathsf{mode}=0$, $\vx^*=\mathbf 0$ and $\vu^{\mathsf s}_1=\dots=\vu^{\mathsf s}_i=\mathbf 0$. On input $\vx\in\{0,1\}^i$, $\mathsf{Eval}(\mathsf K,\vx)$ puts $\vu_0:=\vu$ and, for $j=1,\dots,i$, lets $\vu_j$ be the half of $G^\oplus_{\vI}(\vu_{j-1})$ selected by $x_j$, except that $\vu_j:=\vu^{\mathsf s}_j$ if $\mathsf{mode}=1$ and $j$ is the first coordinate where $\vx$ differs from $\vx^*$; it outputs the first $R$ bits of the leaf stream of the binary $G^\oplus$-tree on $\vu_i$ with $J_R$ internal nodes. Puncturing at $\vx^*$ sets $\mathsf{Punc}(\mathsf K,\vx^*):=(\vI,1,\vx^*,\mathbf 0,\vu^{\mathsf s}_1,\dots,\vu^{\mathsf s}_i)$, where $\vu^{\mathsf s}_j$ is the half of $G^\oplus_{\vI}(\vu_{j-1})$ not selected by $x^*_j$, computed along the path to $\vx^*$ from the root seed of $\mathsf K$. Then:
\begin{enumerate}[nosep,label=(\roman*)]
\item plain and punctured keys have the same length, and $\mathsf{Eval}$ is one circuit, of a topology fixed by $(i,R,m,h)$ and of size at most $(i+J_R+1)\,q_{\mathsf{step}}(m,h)$ for a polynomial $q_{\mathsf{step}}$;
\item $\mathsf{Eval}(\mathsf{Punc}(\mathsf K,\vx^*),\vx)=\mathsf{Eval}(\mathsf K,\vx)$ for every key $\mathsf K$ of mode $0$ and every $\vx\ne\vx^*$;
\item there is a function $q_{\mathsf R}(m,h,i,R)$, bounded by a polynomial, such that, if $G^\oplus$ is $(t+q_{\mathsf R},\varepsilon_G)$-secure, then for every $\vx^*\in\{0,1\}^i$ every test of size at most $t$ has gap at most $(2i+J_R)\,\varepsilon_G$ between $(\mathsf{Punc}(\mathsf K,\vx^*),\mathsf{Eval}(\mathsf K,\vx^*))$ and $(\mathsf{Punc}(\mathsf K,\vx^*),\vu')$, for a key from key generation and a uniform $\vu'\in\{0,1\}^R$.
\end{enumerate}
\end{lemma}

The construction is the tree of~\cite{GGM86}, punctured as in~\cite{BW13,BGI14,KPTZ13}; (i) is the syntax that~\cite[Def.~2.3 and Remark~2.4]{BV15} ask for (keys of one size, one evaluation algorithm for both kinds of key). A key stores the indices themselves and never the coins of $\IdSamp$: the punctured key is given to the test in (iii), and the hypothesis lets its tests see the index only. The key of the one-time encryption of \cref{lem:sym-from-prg} does contain these coins, since~\cite[Def.~2.6]{BV15} asks for a uniform key; this is safe because the proof of~\cite{BV15} uses the security of $\mathsf{Sym}$ only for a key that is never revealed~\cite[pp.~16--17]{BV15}, and the tests of \cref{lem:sym-from-prg}(ii) receive $\vI$, not the coins.

\begin{proof}
(i) The fields have fixed lengths in both modes. The circuit runs $i$ steps, each one evaluation of $G^\oplus$ from the compiled wirings of $\vI$ (\cref{lem:tape-wiring}), a selection by $x_j$, and a selection by the flag $\mathsf{mode}\wedge[x_j\ne x^*_j]\wedge[\vx_{<j}=\vx^*_{<j}]$, kept with one running equality bit; then $J_R$ evaluations for the expansion.

(ii) Let $j_0$ be the first coordinate where $\vx\ne\vx^*$. The punctured key has $\vu_{j_0}=\vu^{\mathsf s}_{j_0}$, the half not selected by $x^*_{j_0}$ on the path to $\vx^*$; as $\vx$ agrees with $\vx^*$ before $j_0$, this is the node that $\mathsf K$ reaches on the path to $\vx$. From $j_0$ on both evaluations apply the same maps to the same node.

(iii) Let $\vu_0,\dots,\vu_i$ be the path to $\vx^*$ from the root seed of $\mathsf K$. Every step below replaces the output of one application of $G^\oplus_{\vI}$, whose seed is uniform and used nowhere else, by a uniform string; a test that separates the two sides of a step gives a test of $G^\oplus$ of size $t$ plus $q_{\mathsf R}$, bounded by a polynomial (compiled wirings, \cref{lem:tape-wiring}; the path and the expansion), as in the proof of \cref{lem:sym-from-prg}. \emph{Left chain.} For $j=1,\dots,i$ replace $G^\oplus_{\vI}(\vu_{j-1})$, that is $\vu^{\mathsf s}_j$ and $\vu_j$, by uniform strings: $\vu_0$ is the uniform root, which the punctured key does not contain, and each later $\vu_j$ is uniform once replaced. Then replace the $J_R$ outputs of the expansion of $\vu_i$, parents first. This reaches $(\vI,1,\vx^*,\mathbf 0,\vu^{\mathsf s}_1,\dots,\vu^{\mathsf s}_i,\vu')$ with all seeds uniform, after $i+J_R$ steps. \emph{Right chain.} From $(\mathsf{Punc}(\mathsf K,\vx^*),\vu')$, the same $i$ path steps reach the same law, since $\vu'$ is independent of the key. The gap is at most $(2i+J_R)\varepsilon_G$.
\end{proof}

\subsection{The obfuscator}\label{sec:mp-obf}

The obfuscator is that of~\cite{BV15}, run with our FE scheme at every tier and with the primitives of \cref{sec:mp-prims}, at a scale that grows with the circuit.

\begin{definition}[The obfuscator]\label{def:main-obfuscator}\leanvariant{def:main-obfuscator}\footnote{The Lean formalises this construction with the variant of the compiler described in the footnote to \cref{thm:bv15}.}
Fix integers $d\ge1$, $e_0\ge1$ and $j_p\ge6$, rationals $\tau>0$ and $\bar c>0$, a structured-seed local PRG with arity $d$, stretch $\tau$ and sampler exponent $e_0$ (the syntax and cost clauses of \cref{def:sprg}), and a group generator as in \cref{def:pairing-group}, each with fixed polynomial bounds on its running times and lengths. The constant $\bar c$ enters only through $\bar j$, and $j_p$ only through the group parameter (\cref{def:params,lem:group-params}). The derived constants are those of \cref{def:params} ($b$, $\bar j$, $A=4\bar jb$, $k=6d$, $\alpha$, $\gamma$, $\delta=\gamma/4$), $Y_0$ of \cref{lem:capacity}, $E_1$ of \cref{lem:public-work}, and $H$, $C_H$ (as replaced there), $E_*$ and $A_*$ of \cref{def:a-star}, the public tier padding of~\cite[Fig.~3]{BV15} and the fixed-length program encoding below, and
\[
w_0:=32+Y_0,\qquad D_\lambda:=\max\{16,e_*(q_{\mathsf{key}})\},
\]
where $q_{\mathsf{key}}$ is a nonnegative integer polynomial with $q_{\mathsf{key}}(w)\ge w^5\bigl(q_{\mathsf{Id}}(m)+q(m)\bigr)$ at $m=(2w^5)^A$ (the key length of \cref{lem:sym-from-prg} at the parameters below), and $e_*$ is as in \cref{def:majorant-exp}.

A circuit $C$ has \emph{shape} $\Xi=(\lambda,n,s,o)$ if it is obfuscated at security parameter $\lambda$ and has $n$ inputs, size $s$ and $o$ outputs (\cref{conv:model}). For a shape put
\[
w:=\lambda+n+s+o+w_0,\qquad \lambda':=\lambda+s+o,\qquad \lamfe:=w^{D_\lambda},\qquad h_\oplus:=w^5,\qquad m_\oplus:=(2w^5)^A .
\]
On input $1^\lambda$ and a circuit $C$ of shape $\Xi$, the obfuscator $\Obf$ does the following. If $n=0$, it outputs the canonical circuit with no inputs and the constant outputs of $C$; if $n=1$, the canonical circuit that selects between $C(0)$ and $C(1)$. If $n\ge2$, it runs the obfuscator $\iO{}_{\lamfe}(C,1^{\lambda'})$ of~\cite[Figs.~2--4]{BV15}, with the function $(n,\lambda')\mapsto(\lambda'+n+w_0)^{D_\lambda}=\lamfe$, on the puncturable FE scheme of~\cite[Fig.~1]{BV15} built from:
\begin{itemize}[nosep]
\item at each tier $i\in\{2,\dots,n\}$, the FE scheme of \cref{def:fe-scheme} at security parameter $\lamfe$, message length $\Nfe_i:=i+\lamfe+1$ and size cap $\tau_i:=|F_i|$, the size of the circuit $F$ of~\cite[Fig.~1]{BV15} at tier $i$, with its public fields and encryption circuit padded as in \cref{thm:fe-1key}(ii) and its functional key padded as in \cref{thm:fe-1key}(ii$'$);
\item the one-time encryption of \cref{lem:sym-from-prg} at the public program length $n'=L_i$ specified below, and the puncturable PRF of \cref{lem:prf-from-prg}, both on the XOR generator at $(m_\oplus,h_\oplus,2)$. At tier $i$ the PRF has input length $i$ and output length $R_i$, the padded length of the encryption tape of the tier-$i$ FE scheme.
\end{itemize}
The tier-$i$ program takes $i$ input bits, has $o_i$ outputs and has size at most $s_i$, with $(s_n,o_n)=(s,o)$. To encode it, take $M_i$ to be the least power of two with $M_i^2\ge16s_i$ and use the full routing layout of \cref{lem:routing} on this grid. Retain all $i$ input ports in their given order, including unused ports, which already count towards $s_i$; each unused port is read by one NOT gate whose value nothing reads, so that the program is in the normal form of \cref{conv:ttc-normalize} with $i$ input wires, and its demand count is at most $9s_i+2+2i\le16s_i\le M_i^2$ (\cref{lem:routing}(C), plus one input wire and one gate for each unused port). In the order $\prec_{M_i}$, store a six-input truth table for each wire, extending shorter tables by ignoring the extra arguments. Store zeros in the slots for the $i$ input wires. The description therefore has exactly
\[
L_i=64(1+4b_{M_i})M_i^2,\qquad b_{M_i}=2\log M_i.
\]
The evaluator reads the $i$ input wires from its input and evaluates each remaining table on its fixed list of predecessors. It returns the last $o_i$ computation wires. This also handles repeated output wires by the output copies in the layout. Each table lookup takes a constant number of gates. Thus encoding takes polynomial time, $L_i=O(s_i\log(s_i+2))$, and the universal evaluator has size $O(L_i+i+o_i)$. This grid encodes the program; the FE scheme chooses its own grid from $\tau_i$.

It outputs the Boolean circuit compiled deterministically from the output of~\cite{BV15} and the shape: the data are hardwired, the bounded decryptors are unrolled with padded halts and a fixed output on failed parsing, and the input bits select the path (\cref{lem:bv15-syntax}(v)).

The \emph{native lengths} and the \emph{group parameters} of a shape with $n\ge2$ are
\[
\Lambda(\Xi):=\{n_G(i):2\le i\le n\}\cup\{m_\oplus\},\qquad \mathcal K(\Xi):=\{\kappa(i):2\le i\le n\},
\]
where $n_G(i)$ (\cref{def:params}) and $\kappa(i)$ (\cref{lem:group-params}) are those of the tier-$i$ FE scheme; for $n\le1$ both sets are empty.
\end{definition}

The next lemma checks that the instantiation of \cref{def:main-obfuscator} meets the syntax that the proof of \cref{thm:bv15} uses. It refers to the scheme of \cref{sec:fe} and to the primitives of \cref{sec:mp-prims}, and a first reading can skip it.

\begin{lemma}[{Instantiating~\cite{BV15}}]\label{lem:bv15-syntax}
Let a circuit $C$ of shape $(\lambda,n,s,o)$ with $n\ge2$ be obfuscated as in \cref{def:main-obfuscator}: the fixed-length construction of \cref{thm:bv15} run at security parameter $\lambda':=\lambda+s+o$ with $\lamfe(n,\lambda'):=(\lambda'+n+w_0)^{D_\lambda}=w^{D_\lambda}$, where $w=\lambda+n+s+o+w_0$; the FE scheme at tier $i$ is that of \cref{thm:fe-1key} at $(\lamfe,i+\lamfe+1,\tau_i)$, with $\tau_i:=|F_i|$ the size of the circuit $F$ of~\cite[Fig.~1]{BV15} at tier $i$; and $\mathsf{Sym}$ and $\mathsf{PRF}$ are those of \cref{lem:sym-from-prg,lem:prf-from-prg}. Then:
\begin{enumerate}[nosep,label=(\roman*)]
\item $\lamfe\ge\lambda'$, and the key of $\mathsf{Sym}$ is a prefix of the uniform $\lamfe$-bit key of~\cite[Fig.~1]{BV15};
\item the tier sizes $s_i$, the advice lengths $\hat s_i$ of~\cite[Sec.~3]{BV15}, the description lengths $L_i$ and the topologies of the universal evaluators are functions of the public shape, computed from it in time polynomial in $w$, with $\hat s_i=\sum_{l=i+1}^n\bigl(p_{\mathsf{sk}}(\lamfe,l+\lamfe+1,\tau_l)+\lceil\log(p_{\mathsf{sk}}(\lamfe,l+\lamfe+1,\tau_l)+1)\rceil\bigr)$ for the bound $p_{\mathsf{sk}}$ on functional keys of \cref{thm:fe-1key}(ii$'$);
\item the PRF at tier $i$ outputs $R_i$ bits, the padded length of the encryption tape of the tier-$i$ FE scheme, and the puncturable FE scheme of~\cite[Fig.~1]{BV15} is succinct with exponent $\delta$ at every shape: $|\mathsf{PFE}.\Enc(\mathsf{EK},\cdot)|\le s_i^{1-\delta}\,\Phi_{\mathsf{PFE}}(i,\lamfe)$ for a polynomial $\Phi_{\mathsf{PFE}}$; moreover, at every tier, $s_i\le s\,\Phi_{\mathsf{pad}}(w)^{2/\delta}$, $L_i=O(s_i\log(s_i+2))$ and $\tau_i\le s_i\,\Phi_{\mathsf{Sym},U}(\lamfe)$, for polynomials $\Phi_{\mathsf{pad}}\ge1$ and $\Phi_{\mathsf{Sym},U}$ fixed by the data of \cref{def:main-obfuscator};
\item the PRF has keys of one length at each tier and one evaluation circuit for plain and punctured keys, so the encryption circuits of~\cite[Def.~3.1]{BV15} for plain, fake and punctured keys have equal size;
\item the output of the obfuscator of~\cite{BV15} is compiled deterministically, in polynomial time, into a Boolean circuit whose size is a function of the shape, and a test of size $t$ on the compiled circuit is a test of size $t+q_{\mathsf{cmp}}$ on that output, for a function $q_{\mathsf{cmp}}$ of the shape.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) As $D_\lambda\ge1$ and $w\ge\lambda'$, $\lamfe=w^{D_\lambda}\ge\lambda'$, which is the condition that~\cite[p.~19]{BV15} place on the function of their Fig.~2; the key of $\mathsf{Sym}$ has at most $q_{\mathsf{key}}(w)\le w^{e_*(q_{\mathsf{key}})}\le\lamfe$ bits by \cref{def:majorant-exp} ($w\ge2$) and the choice of $D_\lambda$ (\cref{def:main-obfuscator}).

(ii) Work down from $(s_n,o_n)=(s,o)$. The arities and $s_i$ first determine the encoder and $L_i$. In $F_i$, select one of two hardwired $L_i$-bit ciphertexts, decrypt its bits with $\mathsf{Sym}_{L_i}$ and run the universal evaluator. Use the same unsimplified circuit for all choices of hardwired bits, with both Boolean constants present. Its size $\tau_i$ is now fixed before setup. This determines the FE parameters, including the fixed ciphertext length and $R_i$; the PRF key and its evaluation circuit are then fixed in length and size by \cref{lem:prf-from-prg}(i). The next output arity $o_{i-1}$ is twice the padded FE ciphertext length.

One public linear padding bound suffices for all the child circuits. Each has two continuations and uses at most two calls to PFE encryption per continuation, a comparison on $i$ bits, a ciphertext constant, and bitwise selection. The comparison costs $O(i)$ and the remaining overhead is linear in the ciphertext length, which is already counted in the output ports of encryption. Take $s_{i-1}$ to be a fixed integer constant times the sum of $i+2$ and a common public size bound for one PFE encryption circuit, given in (iii). Choose the constant to cover these templates with at least two spare size units. Any difference of at least two can be filled by unused unary or binary gates, of sizes two and three including their input wires. This fixes the size, arities and hence $L_{i-1}$ for every child with $i-1\ge2$, independently of its keys, coins and puncture. The proof of~\cite{BV15} also treats a functional key as advice of a fixed length~\cite[pp.~21 and~25]{BV15}. The functional key of our scheme has a length that depends on the coins of its setup; padding it with a length field to $p_{\mathsf{sk}}+\lceil\log(p_{\mathsf{sk}}+1)\rceil$ bits (\cref{thm:fe-1key}(ii$'$)) gives the stated $\hat s_i$, and the decryptor removes the padding. Each of these quantities is obtained from the shape by at most $n$ evaluations of fixed polynomials and of the formula for $L_i$, so in time polynomial in $w$.

(iii) The construction of~\cite{BV15} uses $\mathsf{PRF}_{\mathsf K}(\cdot)$ only as the coins of the FE encryption, and their proof replaces it by uniform coins of the same length~\cite[p.~18]{BV15}; so an output of $R_i$ bits serves. The PRF circuit has size at most $(i+J_R+1)\,q_{\mathsf{step}}$, where $q_{\mathsf{step}}=q_{\mathsf{step}}(m_\oplus,h_\oplus)$ (\cref{lem:prf-from-prg}(i)) is at most a fixed polynomial in $w\le\lamfe$; moreover $J_R\le2R_i$ and $R_i\le(2\lamfe+i+3)^{A_*}\tau_i^{1-\delta}$ (\cref{thm:fe-1key}(ii), as $\lamfe+(i+\lamfe+1)+2=2\lamfe+i+3$). The padded FE encryption circuit has size at most five times the bound on $R_i$ (\cref{thm:fe-1key}(ii)), and the rest of $\mathsf{PFE}.\Enc$ has size $O(i+\lamfe)$. As $q_{\mathsf{step}}\ge1$ and $\tau_i\ge1$, $|\mathsf{PFE}.\Enc(\mathsf{EK},\cdot)|\le\bigl(i+2+7(2\lamfe+i+3)^{A_*}\bigr)q_{\mathsf{step}}\,\tau_i^{1-\delta}+O(i+\lamfe)$. For the integer padding schedule in (ii), one can use a fixed integer multiple of the sum of the padded FE encryptor size, $(i+2R_i+1)q_{\mathsf{step}}$ and $i+\lamfe+1$, taking $q_{\mathsf{step}}$ to be an integer polynomial majorant. Each term is computable from public parameters before setup. Selecting a ciphertext, sharing the decryption tree, and evaluating the program give
\[
 \tau_i\le L_i\,\poly(\lamfe)+O(i+o_i+\lamfe)
       \le s_i(1+\log(s_i+2))\,\poly(\lamfe).
\]
Here $i,o_i\le s_i$ and $m_\oplus,h_\oplus$ are polynomial in $\lamfe$. To bound all tiers without assuming a bound on $\log s_i$, use that $(1+\log(s_i+2))^{1-\delta}$ is at most a constant depending only on $\delta$ times $s_i^{\delta/2}$, for $s_i\ge1$. The public padding then gives $s_{i-1}\le\Phi_{\mathsf{pad}}(w)\,s_i^{1-\delta/2}$ for some fixed nondecreasing polynomial $\Phi_{\mathsf{pad}}\ge1$. Iterating and summing the geometric series gives $s_i\le s\,\Phi_{\mathsf{pad}}(w)^{2/\delta}$ for every tier. In particular $1+\log(s_i+2)$ is bounded by a polynomial in $\lamfe$ at every shape. Substitution into the preceding bound on $\tau_i$ yields $\tau_i\le s_i\Phi_{\mathsf{Sym},U}(\lamfe)$ for a polynomial $\Phi_{\mathsf{Sym},U}$. The PFE encryption bound above now has the claimed exponent $1-\delta$. The same bound applies to the public size used for padding, up to a fixed polynomial in $(i,\lamfe)$.

(iv) This is \cref{lem:prf-from-prg}(i), together with the padding of the FE scheme in (ii); it is the syntax of~\cite[Def.~2.3, Remark~2.4 and Def.~3.1(5)]{BV15}.

(v) The data output by~\cite{BV15} have a length fixed by the shape, by (ii). The compiler hard-wires them, unrolls the decryptors of~\cite[Fig.~4]{BV15} for their padded running times with a fixed output on a failed parse, and selects by the input bits. The compiler determines its topology from the public shape and retains the same gates for both values of every hardwired bit. This map is deterministic, so a test on its output, composed with it, is a test on its input with the same acceptance probabilities.
\end{proof}

The stretch condition of \cref{sec:mp-prims} holds at $(m_\oplus,h_\oplus,2)$: with $2w^5\ge Y_0$, \cref{lem:capacity} gives $2w^5\,q((2w^5)^A)\le\lfloor((2w^5)^A)^{1+\tau}\rfloor$, which is $2h_\oplus q(m_\oplus)\le\lfloor m_\oplus^{1+\tau}\rfloor$. The key of \cref{lem:sym-from-prg} fits into the $\lamfe$ bits of~\cite[Def.~2.6]{BV15}, since $\lamfe=w^{D_\lambda}\ge q_{\mathsf{key}}(w)$ by \cref{def:majorant-exp}; the scheme reads a prefix of its key. Running~\cite{BV15} at security parameter $\lambda'$ rather than $\lambda$ keeps their syntax, in which $\lamfe$ depends on the input length and the security parameter only, while letting the scale grow with the size of the circuit; two equivalent circuits have the same shape, hence the same $\lambda'$ and $\lamfe$. Every other point of the syntax of~\cite{BV15} that this instantiation must meet is \cref{lem:bv15-syntax}.

The constant $w_0$ serves only the stretch conditions: the construction has no hardness onset, and the onsets of the assumptions enter only the corollaries. The next lemma records the sizes that the corollaries use; in particular every native length is at least $w^{5A}$.

\begin{lemma}[Native lengths]\label{lem:native-lengths}\leanref{lem:native-lengths}
For every shape $\Xi$ with $n\ge2$ and scale $w$, and every tier $i$:
\begin{enumerate}[nosep,label=(\arabic*)]
\item the scale $Y_i$ of the tier-$i$ FE scheme (\cref{def:params}) and its group scale $W_i$ (\cref{lem:group-params}) satisfy $W_i\ge Y_i\ge w^{16}$;
\item every $m\in\Lambda(\Xi)$ satisfies $m\ge w^{5A}$;
\item every $\kappa\in\mathcal K(\Xi)$ satisfies $\kappa\ge W_i^{4j_p}\ge w^{64j_p}$ for its tier $i$;
\item $A\bar c>8$, so $m^{\bar c}\ge w^{40}$ for every $m\in\Lambda(\Xi)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $Y_i$ is at least the security parameter $\lamfe=w^{D_\lambda}\ge w^{16}$ of the tier-$i$ scheme (\cref{def:params}), and $W_i\ge Y_i$ (\cref{lem:group-params}). (2) By \cref{def:params}, $n_G(i)=w_G^b\ge Y_i^{4\bar jb}=Y_i^A\ge w^{16A}$, while $m_\oplus=(2w^5)^A\ge w^{5A}$. (3) $\kappa(i)=\kappa_0W_i^{4j_p}$ with $\kappa_0\ge1$ (\cref{lem:group-params}). (4) $A\bar c=4b\cdot \bar j\bar c$ with $b\ge2$ and $\bar j\bar c>1$, since $\bar j=\lfloor1/\bar c\rfloor+2>1/\bar c$; so $m^{\bar c}\ge w^{5A\bar c}\ge w^{40}$ by (2).
\end{proof}

\subsection{The main theorem}\label{sec:mp-thm}

The theorem is stated for every test size $t$, with parameters fixed before $t$. Its overheads are polynomials in the scale $w$, so that the corollaries can compare them with the hardness of the assumptions at the native lengths.

\begin{theorem}[Main theorem, concrete form]\label{thm:main}\leanref{thm:main}
Fix the data of \cref{def:main-obfuscator}: integers $d\ge1$, $e_0\ge1$ and $j_p\ge6$, rationals $\tau,\bar c>0$, a structured-seed local PRG with these constants, and a group generator, with fixed polynomial bounds on their running times and lengths. These fix one uniform probabilistic obfuscator $\Obf$. The mass $\theta$ is not among the data, and the theorem holds for every $\theta\in(0,1]$ at once.
\begin{enumerate}[label=(\alph*)]
\item \emph{Correctness and efficiency} (\cref{def:io}). For every shape $\Xi=(\lambda,n,s,o)$, every circuit $C$ of shape $\Xi$ and every random tape, $\Obf(1^\lambda,C)$ is a circuit with $n$ inputs and $o$ outputs that computes the same function as $C$. Its size and the time to print it are at most $q_{\Obf}(\lambda+s)$ for a fixed polynomial $q_{\Obf}$.
\item \emph{Security.} There are nondecreasing polynomials $q_{\mathsf B}$, $q_{\mathsf P}$, $q_{\mathsf L}$ and $q_{\stat}$, independent of $t$, $\theta$, $\varepsilon_S$ and $\varepsilon_P$, with the following property. Let $t\ge0$, let $\Xi=(\lambda,n,s,o)$ be a shape with scale $w$, let $\theta\in(0,1]$ and $\varepsilon_S,\varepsilon_P\in[0,1]$. Suppose that the PRG is $(t+q_{\mathsf B}(w),\varepsilon_S)$-secure with mass $\theta$ at every $m\in\Lambda(\Xi)$, with one weight per length, which may depend on $t$, and that bilateral 2-Lin is $(t+q_{\mathsf P}(w),\varepsilon_P)$-hard at every $\kappa\in\mathcal K(\Xi)$. Then for every two equivalent circuits of shape $\Xi$, every test of size at most $t$ (the same $t$) has gap at most
\[
2^{n^2}q_{\mathsf L}(w)\,(\varepsilon_S+\varepsilon_P)+\varepsilon_{\stat}(\Xi,\theta)
\]
between their obfuscations, where
\[
\varepsilon_{\stat}(\Xi,\theta):=2^{n^2}q_{\stat}(w)\bigl((1-\theta)^{h_\oplus}+2^{-2w^{64}}\bigr).
\]
For $n\le1$ the gap is $0$.
\end{enumerate}
\end{theorem}

The proof gives the gap
\[
\Sbv n\cdot\Bigl(\bar K_{\mathsf{FE}}(\Xi)(\varepsilon_S+\varepsilon_P)+\max_{2\le i\le n}\varepsilon^{\mathsf{FE}}_{\stat}(i)+J_{\mathsf{SP}}(\Xi)\bigl(h_\oplus\varepsilon_S+(1-\theta)^{h_\oplus}\bigr)\Bigr),
\]
with $\Sbv n\le2^{n^2}$ the factor of \cref{thm:bv15}. Here $\bar K_{\mathsf{FE}}(\Xi)=\max_iK_{\mathsf{FE}}(i)$ and $\varepsilon^{\mathsf{FE}}_{\stat}(i)$ are the comparison count and the statistical term of \cref{lem:fe-selective} for the tier-$i$ FE scheme, and $J_{\mathsf{SP}}(\Xi):=2n+J_R+2J_S$ counts the steps of \cref{lem:sym-from-prg,lem:prf-from-prg}, with $J_S$ taken at the encrypted program lengths $L_i$ and $J_R$ at the FE tape lengths $R_i$, maximized separately over the tiers. By \cref{lem:main-overheads} this is at most the bound in (b). By the averaging in \cref{def:io}, the same bound holds when a first stage chooses the two circuits of shape $\Xi$ and passes a state to the test, the state counted in the test's size.

The factor $\Sbv n\le2^{n^2}$, the leveraging over inputs of~\cite{BV15}, is the only exponential factor, and it does not depend on $t$. The passage of~\cite{BV15} adds no statistical term of its own; in the proof, the statistical terms of the FE scheme and of the XOR generator are multiplied by $\Sbv n$. The statement has no onset: it holds at every scale, and $\varepsilon_{\stat}$ is small once $w$ is large compared with $1/\theta$, which is where the corollaries start.

The overheads are majorants over the shapes of one scale, and the next lemma shows that they exist.

\begin{lemma}[The overheads]\label{lem:main-overheads}
There are nondecreasing polynomials $q_{\mathsf C}$, $q_{\mathsf P}$, $q_{\mathsf B}$, $q_{\mathsf L}$ and $q_{\stat}$ such that, for every shape $\Xi$ of scale $w$ with $n\ge2$,
\[
\begin{aligned}
q_{\mathsf C}(w)&\ge q_{\mathsf{BV}}+q_{\mathsf{cmp}}(\Xi), & q_{\mathsf P}(w)&\ge q_{\mathsf C}(w)+\max_iq_{\mathsf{FE}}(Y_i),\\
q_{\mathsf B}(w)&\ge\max\bigl\{q_{\mathsf P}(w),\ q_{\mathsf C}(w)+q_{\mathsf{SP}}(\Xi)+q_\oplus(m_\oplus,h_\oplus,2)\bigr\}, & q_{\mathsf L}(w)&\ge\bar K_{\mathsf{FE}}(\Xi)+J_{\mathsf{SP}}(\Xi)\,h_\oplus,\\
q_{\stat}(w)&\ge1+\max_i32\bigl(1+K_{\mathsf{FE}}(i)\bigr)\bigl(1+F_*(i)\bigr)+J_{\mathsf{SP}}(\Xi).
\end{aligned}
\]
Here $q_{\mathsf{BV}}$ is the polynomial $q(s,n,\lamfe)$ of \cref{thm:bv15}, $q_{\mathsf{cmp}}(\Xi)$ the size of the compilation step of \cref{def:main-obfuscator}, $q_{\mathsf{FE}}$ the overhead of \cref{lem:fe-selective}, $q_{\mathsf{SP}}(\Xi)$ the maximum over the tiers of the overheads $q_{\mathsf S}$ and $q_{\mathsf R}$ of \cref{lem:sym-from-prg,lem:prf-from-prg}, and $F_*(i)$ the count of \cref{lem:fe-selective} for the tier-$i$ scheme. Moreover, there is an integer $K_1\ge1$ such that, for all $w\ge2$ and all shapes of scale $w$, $q_{\mathsf B}(w),q_{\mathsf P}(w),q_{\mathsf L}(w),q_{\stat}(w)\le w^{K_1}$, and, for $n\ge2$ and every $\theta\in(0,1]$, $\Sbv n\bigl(\max_i\varepsilon^{\mathsf{FE}}_{\stat}(i)+J_{\mathsf{SP}}(\Xi)(1-\theta)^{h_\oplus}\bigr)\le\varepsilon_{\stat}(\Xi,\theta)$.
\end{lemma}

\begin{proof}
A scale $w$ has finitely many shapes, and $n,s\le w$. It therefore suffices that each quantity on the right is bounded by a polynomial in $w$. At tier $i$, $\lamfe=w^{D_\lambda}$ and $\Nfe_i=i+\lamfe+1$. By \cref{lem:bv15-syntax}(ii)--(iii) the tier sizes are polynomial in $w$, the description length is $L_i=O(s_i\log(s_i+2))$, and $\tau_i\le s_i\Phi_{\mathsf{Sym},U}(\lamfe)$. So $\tau_i\le\poly(w)$, hence $Y_i\le\poly(w)$ (\cref{def:params}), and every count of \cref{lem:fe-selective}, as well as $q_{\mathsf{FE}}(Y_i)$, is polynomial in $w$. So are $q_{\mathsf{BV}}$ (\cref{thm:bv15}), $q_{\mathsf{cmp}}$ (\cref{lem:bv15-syntax}(v)), $q_{\mathsf{SP}}$ and $q_\oplus$ (\cref{lem:xor-generator,lem:sym-from-prg,lem:prf-from-prg}), and $J_{\mathsf{SP}}$, since $J_S$ and $J_R$ are at most twice the lengths of the encrypted descriptions and of the encryption tapes. Taking sums and maxima of nonnegative-coefficient majorants keeps the polynomials nondecreasing.

For $q_{\stat}$ and $K_1$, let $q_{\mathsf{cnt}}(w)$ be a nonnegative integer polynomial bounding $1+\max_i32(1+K_{\mathsf{FE}}(i))(1+F_*(i))+J_{\mathsf{SP}}(\Xi)$ over the shapes of scale $w$, and put $q_{\stat}:=q_{\mathsf{cnt}}$. By \cref{lem:fe-selective}, $Y_i\ge w$ and $W_i\ge w^{16}$ (\cref{lem:native-lengths}(1)), $\Sbv n\bigl(\max_i\varepsilon^{\mathsf{FE}}_{\stat}(i)+J_{\mathsf{SP}}(\Xi)(1-\theta)^{h_\oplus}\bigr)\le\Sbv n\,q_{\mathsf{cnt}}(w)\bigl((1-\theta)^{w^5}+2^{-2w^{64}}\bigr)$, which is at most $\varepsilon_{\stat}(\Xi,\theta)$, as $h_\oplus=w^5$ and $\Sbv n\le2^{n^2}$. Let $K_1$ be the largest of the exponents $e_*$ (\cref{def:majorant-exp}) of integer majorants of $q_{\mathsf B}$, $q_{\mathsf P}$, $q_{\mathsf L}$ and $q_{\mathsf{cnt}}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
\emph{(a)} For $n\le1$ this is clear. For $n\ge2$, correctness of \cref{thm:fe-1key}(i) and the bit-decryption identity of $\mathsf{Sym}_{L_i}$ (\cref{lem:sym-from-prg}(i), as used in the proof of \cref{thm:bv15}) make each keyed circuit return its tier program's value. Figure~4 of~\cite{BV15} starts from the two stored base evaluations and selects the next prefix ciphertext at each step. Induction up the tiers gives $C$ on every input and every tape, with the programmed output projection at the top. For the running time, \cref{lem:bv15-syntax}(ii)--(iii) bounds every tier size by a polynomial in $w$. There are at most $n$ tiers and the encoders, FE algorithms, one-time encryption and PRF at each tier run in polynomial time (\cref{thm:fe-1key}(iii), \cref{lem:sym-from-prg,lem:prf-from-prg}). As $n+o\le s$ (\cref{conv:model} counts ports), $w\le\lambda+2s+w_0$, and the compilation is polynomial (\cref{lem:bv15-syntax}(v)).

\emph{(b)} For $n\le1$, equivalent circuits have the same canonical obfuscation. Let $n\ge2$, fix $\theta,t,\varepsilon_S,\varepsilon_P$ and equivalent circuits $C_0,C_1$ of shape $\Xi$, and put $t_{\mathsf C}:=t+q_{\mathsf C}(w)$, with the polynomials of \cref{lem:main-overheads}.
\begin{enumerate}[nosep,label=\arabic*.]
\item A test of size $t$ on the compiled circuit is a test of size $t+q_{\mathsf{cmp}}(\Xi)$ on the output of~\cite{BV15}, whose length is fixed by $\Xi$ (\cref{lem:bv15-syntax}(ii)), with the same acceptance probabilities.
\item By \cref{thm:bv15} at test size $t+q_{\mathsf{cmp}}(\Xi)$, whose overhead $q_{\mathsf{BV}}$ keeps it below $t_{\mathsf C}$, the gap is at most $\Sbv n\cdot(\varepsilon_{\mathsf{FE}}+\varepsilon_{\mathsf{PRF}}+\varepsilon_{\mathsf{Sym}})$, if at every tier the FE scheme is $(t_{\mathsf C},\varepsilon_{\mathsf{FE}})$-selectively secure, the one-time encryption is $(t_{\mathsf C},\varepsilon_{\mathsf{Sym}})$-secure and the PRF is $(t_{\mathsf C},\varepsilon_{\mathsf{PRF}})$-secure at punctured points (\cref{lem:bv15-syntax}(ii) and (iv) give the syntax that this needs).
\item \Cref{lem:fe-selective} at test size $t_{\mathsf C}$ needs the PRG at $n_G(i)$, and bilateral 2-Lin at $\kappa(i)$, at size $t_{\mathsf C}+q_{\mathsf{FE}}(Y_i)$, which is at most $t+q_{\mathsf P}(w)\le t+q_{\mathsf B}(w)$. Security at a size implies security at every smaller size with the same weight, so the weight given at each length for size $t+q_{\mathsf B}(w)$ serves every comparison there, and $\varepsilon_{\mathsf{FE}}\le\bar K_{\mathsf{FE}}(\Xi)(\varepsilon_S+\varepsilon_P)+\max_i\varepsilon^{\mathsf{FE}}_{\stat}(i)$.
\item The inputs of the PRF at tier $i$ have $i\le n$ bits. By \cref{lem:sym-from-prg,lem:prf-from-prg} at test size $t_{\mathsf C}$, if $G^\oplus$ at $(m_\oplus,h_\oplus,2)$ is $(t_{\mathsf C}+q_{\mathsf{SP}}(\Xi),\varepsilon_G)$-secure, then $\varepsilon_{\mathsf{Sym}}\le2J_S\varepsilon_G$ and $\varepsilon_{\mathsf{PRF}}\le(2n+J_R)\varepsilon_G$.
\item By \cref{lem:xor-generator}, with the PRG at $m_\oplus\in\Lambda(\Xi)$ at size $t_{\mathsf C}+q_{\mathsf{SP}}(\Xi)+q_\oplus\le t+q_{\mathsf B}(w)$, $\varepsilon_G\le h_\oplus\varepsilon_S+(1-\theta)^{h_\oplus}$.
\end{enumerate}
Adding up, the gap is at most
\[
\Sbv n\cdot\Bigl(\bar K_{\mathsf{FE}}(\Xi)(\varepsilon_S+\varepsilon_P)+\max_i\varepsilon^{\mathsf{FE}}_{\stat}(i)+J_{\mathsf{SP}}(\Xi)\bigl(h_\oplus\varepsilon_S+(1-\theta)^{h_\oplus}\bigr)\Bigr)\le 2^{n^2}q_{\mathsf L}(w)(\varepsilon_S+\varepsilon_P)+\varepsilon_{\stat}(\Xi,\theta),
\]
by \cref{lem:main-overheads} and $\Sbv n\le2^{n^2}$. The two-stage form after the theorem is the averaging in \cref{def:io}, with the single shape $\Xi$.
\end{proof}

\subsection{The two regimes}\label{sec:mp-regimes}

Both corollaries are proved in the same way: every native length is at least $w^{5A}$, so the hardness at these lengths beats the loss $2^{n^2}\poly(w)$ of \cref{thm:main} once $w$ is large (\cref{rem:fe-onsets} shows the same for one FE scheme, in the sub-exponential regime). We write $c_{\mathsf S}$ for the exponent of the PRG and $c_{\mathsf P}$ for that of bilateral 2-Lin.

\begin{corollary}[Sub-exponential security]\label{cor:main-subexp}\leanref{cor:main-subexp}
Suppose that there are $c_{\mathsf S},c_{\mathsf P}>0$, $\theta\in(0,1]$, $n_{\mathsf{on}}$ and $\kappa_{\mathsf{on}}$ such that the PRG is $(2^{m^{c_{\mathsf S}}},2^{-m^{c_{\mathsf S}}})$-secure with mass $\theta$ at every $m\ge n_{\mathsf{on}}$, and bilateral 2-Lin is $(2^{\kappa^{c_{\mathsf P}}},2^{-\kappa^{c_{\mathsf P}}})$-hard at every $\kappa\ge\kappa_{\mathsf{on}}$. Build $\Obf$ with a rational $\bar c\le c_{\mathsf S}$ and $j_p:=\max\{6,\lceil1/c_{\mathsf P}\rceil\}$. Then there is $\lambda_0$ such that for every $\lambda\ge\lambda_0$, every test of size at most $2^\lambda$, state included, has gap at most $2^{-\lambda}$ between the obfuscations of two equivalent circuits with security parameter $\lambda$, also when a first stage chooses them. In particular, for all real $K_2\ge1$ and integers $a'\ge1$, tests of size at most $K_2(\lambda+1)^{a'}$ have gap at most $2^{-\lambda}$ once $\lambda\ge\max\{\lambda_0,16,2\lceil\log K_2\rceil,16a'^2\}$.
\end{corollary}

The proof gives
\[
\lambda_0:=\max\bigl\{\lceil1/\theta\rceil,\ \lceil n_{\mathsf{on}}^{1/(5A)}\rceil,\ \lceil\kappa_{\mathsf{on}}^{1/(64j_p)}\rceil,\ w_A,\ 4\bigr\},
\]
where $w_A$ is the least integer with $w_A\ge\max\{K_1,4\}$ and $w^{K_1}\le2^w$ for all $w\ge w_A$, with $K_1$ as in \cref{lem:main-overheads}.

\begin{proof}
Let $\Xi$ be a shape with security parameter $\lambda\ge\lambda_0$ and $n\ge2$, and put $t:=2^\lambda$. Its scale satisfies $w\ge\lambda+w_0>\lambda_0$. By \cref{lem:native-lengths}, every $m\in\Lambda(\Xi)$ has $m\ge w^{5A}\ge n_{\mathsf{on}}$ and $m^{c_{\mathsf S}}\ge m^{\bar c}\ge w^{40}$, and every $\kappa\in\mathcal K(\Xi)$, at tier $i$, has $\kappa\ge\kappa_{\mathsf{on}}$ and $\kappa^{c_{\mathsf P}}\ge\kappa^{1/j_p}\ge W_i^4\ge w^{64}$. Since $w\ge w_A$, we get $t+q_{\mathsf B}(w)\le2^w+w^{K_1}\le2^{w+1}\le2^{w^{40}}\le2^{m^{c_{\mathsf S}}}$, and in the same way $t+q_{\mathsf P}(w)\le2^{\kappa^{c_{\mathsf P}}}$. Security at a size implies security at every smaller size with the same weight, so \cref{thm:main} applies with $\varepsilon_S:=2^{-w^{40}}$ and $\varepsilon_P:=2^{-w^{64}}$. As $w\ge\lceil1/\theta\rceil$, $(1-\theta)^{w^5}\le e^{-\theta w^5}\le2^{-w^4}$. With \cref{lem:main-overheads} and $n\le w$, the gap is at most
\[
2^{n^2}w^{K_1}\bigl(2^{-w^{40}}+2^{-w^{64}}+2^{-w^4}+2^{-2w^{64}}\bigr)\le2^{w^2+K_1\log w+2-w^4}\le2^{-w}\le2^{-\lambda},
\]
using $K_1\log w\le w^2$ (as $w\ge K_1$) and $2w^2+w+2\le w^4$ for $w\ge2$. For $n\le1$ the gap is $0$, and the averaging in \cref{def:io} gives the two-stage form. For the last sentence, $\log(\lambda+1)\le2\sqrt\lambda$, so $\log K_2+a'\log(\lambda+1)\le\lambda/2+2a'\sqrt\lambda\le\lambda$ under the stated conditions, and $K_2(\lambda+1)^{a'}\le2^\lambda$.
\end{proof}

In particular, for every $0<c\le1$ and $\lambda\ge\lambda_0$, tests of size at most $2^{\lambda^{c}}$ have gap at most $2^{-\lambda^{c}}$.

\begin{corollary}[Security against polynomial-size tests]\label{cor:main-poly}\leanref{cor:main-poly}
Suppose that there are $c_{\mathsf S},c_{\mathsf P}>0$ and $\theta\in(0,1]$, fixed before any polynomial, such that for every polynomial $Q$ there are onsets $n_Q$ and $\kappa_Q$ with the PRG $(Q(m),2^{-m^{c_{\mathsf S}}})$-secure with mass $\theta$ at every $m\ge n_Q$ (the weight may depend on $Q$) and bilateral 2-Lin $(Q(\kappa),2^{-\kappa^{c_{\mathsf P}}})$-hard at every $\kappa\ge\kappa_Q$. Build $\Obf$ with a rational $\bar c\le c_{\mathsf S}$ and $j_p:=\max\{6,\lceil1/c_{\mathsf P}\rceil\}$, before any polynomial. Then for every polynomial $Q$ there is $\lambda_Q$ such that for every $\lambda\ge\lambda_Q$, every test of size at most $Q(\lambda)$, state included, has gap at most $2^{-\lambda}$ between the obfuscations of two equivalent circuits with security parameter $\lambda$, also when a first stage chooses them.
\end{corollary}

One can take
\[
\lambda_Q:=\max\bigl\{\lceil1/\theta\rceil,\ \lceil n_{Q_1}^{1/(5A)}\rceil,\ \lceil\kappa_{Q_1}^{1/(64j_p)}\rceil,\ w_A,\ 4\bigr\},\qquad Q_1(x):=\hat Q(x)+x^{K_1},
\]
with $\hat Q$ a nondecreasing polynomial majorant of $Q$ and $w_A$, $K_1$ as after \cref{cor:main-subexp}.

The rate $2^{-\lambda}$ is the same for every polynomial; only the onset depends on it. This is the form that \cref{thm:intro-main} states.

\begin{proof}
Let $\Xi$ be a shape with security parameter $\lambda\ge\lambda_Q$ and $n\ge2$, with scale $w$, and put $t:=Q(\lambda)$. By \cref{lem:native-lengths}, every $m\in\Lambda(\Xi)$ has $m\ge w^{5A}\ge w\ge\lambda$, so $t+q_{\mathsf B}(w)\le\hat Q(\lambda)+w^{K_1}\le Q_1(m)$, and $m\ge n_{Q_1}$; likewise $t+q_{\mathsf P}(w)\le Q_1(\kappa)$ and $\kappa\ge\kappa_{Q_1}$ for every $\kappa\in\mathcal K(\Xi)$. Applying the hypothesis to the polynomial $Q_1$, \cref{thm:main} holds with $\varepsilon_S:=2^{-w^{40}}$ and $\varepsilon_P:=2^{-w^{64}}$, by \cref{lem:native-lengths}(3)--(4) as in the proof of \cref{cor:main-subexp}, and the rest of that proof applies verbatim.
\end{proof}

If the hypothesis of \cref{cor:main-poly} allows factors $r_Q,r'_Q\ge1$ that depend on $Q$ in the two advantage bounds, $r_Q2^{-m^{c_{\mathsf S}}}$ and $r'_Q2^{-\kappa^{c_{\mathsf P}}}$, the same proof works with the two further terms $\lceil(2\log r_{Q_1})^{1/40}\rceil$ and $\lceil(2\log r'_{Q_1})^{1/64}\rceil$ in $\lambda_Q$: then $w^{40}\ge2\log r_{Q_1}$, so $r_{Q_1}2^{-w^{40}}\le2^{-w^{40}/2}\le2^{-w^4}$, and likewise for 2-Lin.

\begin{remark}[Galactic constants]\label{rem:galactic}
The construction is a feasibility result, and its constants are galactic. We have not computed the onsets $\lambda_0$ and $\lambda_Q$ of \cref{cor:main-subexp,cor:main-poly}: they depend on the polynomials $q_{\mathsf{FE}}$, $q_{\mathsf{BV}}$, $q_{\mathsf{cmp}}$ and $q_{\mathsf{SP}}$ and on the constants $E_1$ and $C_H$ (\cref{lem:public-work}), which we bound only existentially. The numbers we have, for a PRG of arity $d=5$ and stretch $m^{1+\tau}$ with $\tau\in(1/2,1]$, so that $k=30$, $b=3$ and $\alpha=1/4$, are the following (computed exactly from \cref{def:schedule,lem:direct-test}).
\begin{itemize}[nosep]
\item $\log(\alpha/\gamma)\approx219.39$, so $\gamma\approx2^{-221.39}$ and the FE scheme's exponent of sublinearity is $\delta=\gamma/4<2^{-223}$ (\cref{thm:fe-sublinear}); in general $\log(\alpha/\gamma)\approx7+7.585(k-2)$.
\item The direct branch of \cref{cor:descents} is taken as long as $\log M\le\lambda_{\mathsf{dir}}$, and $\lambda_{\mathsf{dir}}$ has $178$ bits; so the bilinear decomposition saves anything only for $M>2^{\lambda_{\mathsf{dir}}}$.
\item With the procedure of \cref{lem:public-work}, $E_1$ is at least the degree $4E_l=2^{11}j_p$ of \cref{lem:short-side}, so $E_*>2^{11}j_p$ and $H\ge4E_*/\gamma>2^{236}$ (\cref{def:a-star}).
\end{itemize}
\end{remark}

%% file: obfuscation-pairings-local-prg-source/sec-instances.tex
\section{Constructions of structured-seed local PRGs}\label{sec:instances}

In this section we show that the local functions with noise (LFN) assumption of~\cite{RVV24}, with the uniform sampler of \cref{asm:lfn}, gives the hypothesis of \cref{thm:main}, and we derive the corollaries of \cref{sec:results}. \Cref{sec:inst-lfn} states LFN concretely, relates it to~\cite[Def.~8]{RVV24}, and states the two special cases, a local PRG and decision sparse LPN over~$\F_2$. \Cref{sec:inst-gen} builds a structured-seed local PRG from LFN (\cref{lem:lfn-to-sprg}). \Cref{sec:inst-cor} derives \iO{} from LFN (\cref{cor:lfn}), from a local PRG by using the generator itself (\cref{cor:local-prg}), and from decision sparse LPN through \cref{cor:lfn} (\cref{lem:dslpn-lfn,cor:decision-sparse-lpn}); each is stated concretely, and both regimes of \cref{sec:main-proof} follow by instantiation. \Cref{rem:local-prg-lfn} shows that \cref{cor:local-prg} also follows from \cref{cor:lfn}, with weaker parameters. \Cref{sec:inst-remarks} points to further constructions and to weaker generators, whose proofs are not included.

\subsection{Local functions with noise}\label{sec:inst-lfn}

A function $f\colon\{0,1\}^N\to\{0,1\}^{K}$ is \emph{$d'$-local} if each of its output bits depends on at most $d'$ input bits. LFN is due to~\cite{RVV24}, who credit the generalisation from sparse LPN to Jain, Lin and a TCC reviewer~\cite[fn.~5]{RVV24}. It says that a sampled local function of polynomial stretch, applied to a uniform input and perturbed by sparse Bernoulli noise, looks uniform to someone who knows the function, when the function comes from a good part of the sampler's law. We state it at a size bound $t$ and a gap $\varepsilon$, as \cref{def:sprg} states its security clause.

\begin{assumption}[{Local functions with noise, concrete form; adapted from~\cite[Def.~8]{RVV24}}]\label{asm:lfn}\leanref{asm:lfn}
Fix the following \emph{witnesses}: an integer $d'\ge1$ (the locality), reals $\rho>0$ and $\beta\in(0,1)$, with $K(N):=\lfloor N^{1+\rho}\rfloor$, and one uniform probabilistic algorithm $\mathsf{Eff}$ that on input $1^N$ runs in time polynomial in $N$ on every fair-coin tape and outputs a \emph{description} $X$ in address-and-table form: for each of the $K(N)$ outputs, $d'$ addresses $a\in[N]$, each written as $a-1$ in $\lceil\log N\rceil$ bits, and a truth table on $2^{d'}$ bits; $f_X\colon\{0,1\}^N\to\{0,1\}^{K(N)}$ is the $d'$-local function they define. Let $P_N$ be the law of $\mathsf{Eff}(1^N)$. For $t\ge0$, $\varepsilon\in[0,1]$ and $\mu\in(0,1]$, \emph{$\mathsf{LFN}_N(t,\varepsilon;\mu)$ holds} if there are distributions $\mathsf{Good}$ and $\mathsf{Bad}$ on descriptions, which may depend on $N$, $t$ and $\varepsilon$, such that $P_N=\mu\cdot\mathsf{Good}+(1-\mu)\cdot\mathsf{Bad}$ and every test of size at most $t$ has gap at most $\varepsilon$ between
\[
\bigl(X,\;f_X(\vs)\oplus\ve\bigr)\qquad\text{and}\qquad\bigl(X,\;U\bigr),
\]
where $X\leftarrow\mathsf{Good}$, $\vs$ is uniform on $\{0,1\}^N$, $\ve\leftarrow\Bern(N^{-\beta})^{K(N)}$ and $U$ is uniform on $\{0,1\}^{K(N)}$, all independent.
\end{assumption}

The security game is that of~\cite[Def.~8]{RVV24} at one input length $N$, with their locality $t$, sample exponent $\epsilon$ and noise exponent $\delta$ written $d'$, $\rho$ and $\beta$, and their $N^{1+\epsilon}$ samples read as $K(N)=\lfloor N^{1+\rho}\rfloor$. The definition fixes three points of reading. First, the generator of \cref{sec:inst-gen} runs the same sampler at every length, without advice. The outer law $P_N$ is exactly the law of this sampler. The convention of~\cite[Sec.~3.1]{RVV24} permits nonuniform probabilistic polynomial-time algorithms as well as nonuniform adversaries. Existence under that convention alone does not give our uniform witnesses. The tests here may still be nonuniform, and the proof never samples $\mathsf{Good}$ or $\mathsf{Bad}$. Second, a sampler whose descriptions are strings of a length that depends only on $N$, each evaluated in polynomial time as a $d'$-local function with between $\lfloor N^{1+\rho}\rfloor$ and $\lceil N^{1+\rho}\rceil$ outputs, gives one of this form if $K(N)$ is computable from $1^N$ in polynomial time, as it is when $\rho$ is rational or every description has exactly $K(N)$ outputs. \Cref{lem:canonical-description} computes the canonical description of its first $\lfloor N^{1+\rho}\rfloor$ outputs in polynomial time, and LFN for the original at size $t$ plus the size of a circuit for this computation, a polynomial in $N$, gives LFN for the new one at size $t$, with $\mathsf{Good}$ pushed forward. Third, $\mathsf{Good}$ and $\mathsf{Bad}$ may depend on $t$ and $\varepsilon$, as the weight of \cref{def:sprg} may. Nothing is assumed about $\mathsf{Bad}$, and every function in the support of $P_N$, not merely most, is $d'$-local. Since $\mu\cdot\mathsf{Good}\le P_N$ pointwise, $\mathsf{Good}$ is supported in the support of $P_N$; and a decomposition of mass $\mu'\ge\mu$ gives one of mass $\mu$, with $\mathsf{Bad}$ replaced by $((\mu'-\mu)\mathsf{Good}+(1-\mu')\mathsf{Bad})/(1-\mu)$ when $\mu<1$.

The construction of \cref{sec:inst-gen} and \cref{cor:local-prg} use the following description of a local function, obtained by probing it; it depends only on the function, not on how the function is given. The argument is the standard one for finding the relevant variables of a function of few variables by queries; we include it for completeness.

\begin{lemma}[Canonical description]\label{lem:canonical-description}\leanref{lem:canonical-description}
Let $d'\ge1$ and let $f\colon\{0,1\}^N\to\{0,1\}$ depend on at most $d'$ coordinates. Call $j\in[N]$ \emph{relevant} if $f(\vy)\neq f(\vy^{(j)})$ for some $\vy$, where $\vy^{(j)}$ is $\vy$ with bit $j$ flipped. Let $a_1<\dots<a_r$ be the relevant coordinates and $a_{r+1}=\dots=a_{d'}:=1$, and for $\vx\in\{0,1\}^{d'}$ let $\mathsf{tab}^{\circ}(\vx):=f(\vy_{\vx})$, where $\vy_{\vx}$ has bit $x(l)$ at $a_l$ for $l\le r$ and $0$ elsewhere. Then $r\le d'$ and
\[
f(\vy)=\mathsf{tab}^{\circ}\bigl(y(a_1),\dots,y(a_{d'})\bigr)\qquad\text{for every }\vy\in\{0,1\}^N .
\]
The \emph{canonical description} $(a_1,\dots,a_{d'},\mathsf{tab}^{\circ})$ depends only on $f$, and a deterministic algorithm computes it from at most $2N(N+1)^{d'}+2^{d'}$ evaluations of $f$; so for constant $d'$ and $f$ given by a polynomial-time evaluator it runs in polynomial time. The canonical description of a $d'$-local function with $K$ output bits is the list of the canonical descriptions of its output bits.
\end{lemma}

\begin{proof}
Let $S$ be the set of relevant coordinates and $S_0$ a set of at most $d'$ coordinates on which $f$ depends. Flipping a bit outside $S_0$ never changes $f$, so $S\subseteq S_0$ and $r=|S|\le d'$. Flipping a bit outside $S$ never changes $f$ either, by the definition of $S$; flipping such bits one at a time shows that $f(\vy)=f(\vy')$ whenever $\vy$ and $\vy'$ agree on $S$. Taking $\vy'=\vy_{\vx}$ with $x(l)=y(a_l)$ for $l\le r$ gives the identity (the padded inputs $x(l)$, $l>r$, are ignored).

We claim that relevance is witnessed at low weight: $j\in S$ if and only if $f(\vy)\neq f(\vy^{(j)})$ for some $\vy$ of Hamming weight at most $d'$. The ``if'' direction is the definition. Conversely, let $j\in S$ with witness $\vy$, and let $\vy'$ agree with $\vy$ on $S$ and be $0$ elsewhere. Then $f(\vy')=f(\vy)$, and $f(\vy'^{(j)})=f(\vy^{(j)})$, since $\vy'^{(j)}$ and $\vy^{(j)}$ agree on $S$ (as $j\in S$). So $\vy'$ is a witness, of weight at most $|S|\le d'$.

The algorithm decides relevance coordinate by coordinate: for each $j\in[N]$ it compares $f(\vy)$ with $f(\vy^{(j)})$ at the at most $\sum_{v\le d'}\binom Nv\le(N+1)^{d'}$ strings $\vy$ of weight at most $d'$, which takes at most $2N(N+1)^{d'}$ evaluations. It then evaluates $f$ at the $2^{r}\le2^{d'}$ points $\vy_{\vx}$, one for each value of $x(1),\dots,x(r)$, which give the table, since $\vy_{\vx}$ does not depend on $x(l)$ for $l>r$. Its output is determined by $S$ and by values of $f$, so it depends only on $f$.
\end{proof}

Run on a function that is not $d'$-local, the algorithm may find more than $d'$ relevant coordinates; it then stops and outputs the address $1$ repeated $d'$ times with the zero table.

\paragraph{Two readings.} The usual readings of sub-exponential hardness are instances of \cref{asm:lfn}. In both, the witnesses are fixed, there is for every $N$ a decomposition $P_N=\mu(N)\cdot\mathsf{Good}_N+(1-\mu(N))\cdot\mathsf{Bad}_N$, there are constants $\mu_0>0$ and $N_0$ with $\mu(N)\ge\mu_0$ for $N\ge N_0$ (this is the condition $\mu=\Omega(1)$ of~\cite{RVV24}), and there is a constant $c_{\mathsf L}\in(0,1]$ (no loss: either reading at $c_{\mathsf L}>1$ implies it at $c_{\mathsf L}=1$).
\begin{itemize}[nosep]
\item[(R1)] The security quantifiers of~\cite[Defs.~1 and~8]{RVV24}: for every non-uniform probabilistic polynomial-time adversary there is a threshold beyond which its gap on $\mathsf{Good}_N$ is at most $\exp(-N^{c_{\mathsf L}})$.
\item[(R2)] A size reading: there is $N_1\ge N_0$ such that $\mathsf{LFN}_N(2^{N^{c_{\mathsf L}}},2^{-N^{c_{\mathsf L}}};\mu(N))$ holds with $(\mathsf{Good}_N,\mathsf{Bad}_N)$ for every $N\ge N_1$.
\end{itemize}
\cite{RVV24} do not state (R2). In (R1) we read the sub-exponential clause of~\cite[Def.~1]{RVV24} with a threshold, as its negligible clause has one; the reading without a threshold is stronger and implies ours.

\begin{lemma}[LFN against polynomial-size tests]\label{lem:lfn-readings}
Assume (R1). For every polynomial $Q$ there is $N_Q\ge N_0$ such that $\mathsf{LFN}_N(Q(N),2^{-N^{c_{\mathsf L}}};\mu(N))$ holds with $(\mathsf{Good}_N,\mathsf{Bad}_N)$ for every $N\ge N_Q$. So, given the uniform sampler of \cref{asm:lfn}, the security clause of~\cite[Def.~8]{RVV24} under (R1) gives every instance of \cref{asm:lfn} at polynomial size that \cref{lem:lfn-regimes}(ii) uses, with one decomposition for all of them.
\end{lemma}

\begin{proof}
Since $\exp(-x)\le2^{-x}$ for $x\ge0$, it suffices to bound the gap by $\exp(-N^{c_{\mathsf L}})$. Suppose that this fails for a polynomial $Q$. Then there are infinitely many $N$, each with a circuit $C_N$ of size at most $Q(N)$ whose gap on $\mathsf{Good}_N$ exceeds $\exp(-N^{c_{\mathsf L}})$. The family that runs $C_N$ at these $N$, and a constant circuit at the other $N$, is a non-uniform polynomial-time adversary, whose advice is the description of $C_N$. Its gap exceeds $\exp(-N^{c_{\mathsf L}})$ at infinitely many $N$, contrary to (R1). Taking $N_Q\ge N_0$ makes $\mu(N)$ positive. The decomposition is that of (R1) for every $Q$, so it does not depend on $Q$; nothing is claimed about the converse.
\end{proof}

\cite{RVV24} instantiate decision sparse LPN with independent uniform rows~\cite[Sec.~3.4]{RVV24}. A sampler with fair coins and bounded running time draws such rows only up to a factor close to one; the next lemma shows that this costs nothing in the gap.

\begin{lemma}[Pointwise domination]\label{lem:lfn-dominate}\leanref{lem:lfn-dominate}
Let $P$ and $\tilde P$ be distributions on descriptions, with $\tilde P\ge\Upsilon\cdot P$ pointwise for some $\Upsilon\in(0,1]$, and let $P=\mu\cdot\mathsf{Good}+(1-\mu)\cdot\mathsf{Bad}$. Then $\tilde P=\Upsilon\mu\cdot\mathsf{Good}+(1-\Upsilon\mu)\cdot\mathsf{Bad}'$ for a distribution $\mathsf{Bad}'$ supported in the support of $\tilde P$. Hence, if $\tilde P$ is the exact output law of a uniform sampler that runs in polynomial time on every tape and outputs descriptions in the address-and-table form of \cref{asm:lfn}, and every test of size at most $t$ has gap at most $\varepsilon$ in the game of \cref{asm:lfn} on $\mathsf{Good}$, then $\mathsf{LFN}_N(t,\varepsilon;\Upsilon\mu)$ holds with this algorithm as $\mathsf{Eff}$ and with the same $\mathsf{Good}$. The law $P$ need not be samplable.
\end{lemma}

\begin{proof}
The measure $\tilde P-\Upsilon\mu\cdot\mathsf{Good}=\Upsilon(1-\mu)\cdot\mathsf{Bad}+(\tilde P-\Upsilon P)$ is a sum of two nonnegative measures, of total mass $1-\Upsilon\mu$. If $\Upsilon\mu<1$, put $\mathsf{Bad}':=(\tilde P-\Upsilon\mu\cdot\mathsf{Good})/(1-\Upsilon\mu)$; if $\Upsilon\mu=1$, then $\tilde P=\mathsf{Good}$, and put $\mathsf{Bad}':=\tilde P$. Since $\mathsf{Bad}'\le\tilde P/(1-\Upsilon\mu)$ in the first case and $\mathsf{Good}\le P/\mu\le\tilde P/(\Upsilon\mu)$, both are supported in the support of $\tilde P$. The game concerns $\mathsf{Good}$ only.
\end{proof}

The two special cases are stated in the same form.

\begin{assumption}[{Local PRG, concrete form; adapted from~\cite[Def.~5]{RVV24}}]\label{asm:local-prg}\leanref{asm:local-prg}
Let $d\ge1$ be an integer and $\tau'>0$ a real. A \emph{$d$-local generator family} with stretch $\tau'$ consists of a uniform probabilistic polynomial-time algorithm $\IdSamp(1^m)$, which outputs an index $I$ of a length that depends only on $m$, and a uniform deterministic polynomial-time algorithm $\mathsf{Eval}$ with $\mathsf{Eval}(I,\cdot)\colon\{0,1\}^m\to\{0,1\}^{K(m)}$ and $K(m)\ge\lfloor m^{1+\tau'}\rfloor$, such that for every index in the support each output bit of $\mathsf{Eval}(I,\cdot)$ depends on at most $d$ input bits. For $t\ge0$, $\varepsilon\in[0,1]$ and $\mu\in(0,1]$, \emph{$\mathsf{PRG}_m(t,\varepsilon;\mu)$ holds} if the law of $\IdSamp(1^m)$ is $\mu\cdot\mathsf{Good}+(1-\mu)\cdot\mathsf{Bad}$ for distributions that may depend on $m$, $t$ and $\varepsilon$, such that every test of size at most $t$ has gap at most $\varepsilon$ between $(I,\mathsf{Eval}(I,\vs))$ and $(I,U)$, where $I\leftarrow\mathsf{Good}$, $\vs$ is uniform on $\{0,1\}^m$ and $U$ is uniform on $\{0,1\}^{K(m)}$.
\end{assumption}

With $\mu=1$ this is the usual security of a PRG in $\NCz$, on average over the index; with $\mu<1$ it is the $\mu$-security of~\cite[Def.~5]{RVV24}, with uniform $\IdSamp$ and $\mathsf{Eval}$, read as for \cref{asm:lfn}.

\begin{assumption}[{Decision sparse LPN over $\F_2$, concrete form; adapted from~\cite[Def.~7]{RVV24}}]\label{asm:decision-sparse-lpn}\leanref{asm:decision-sparse-lpn}
Fix witnesses $d'$, $\rho$ and $\beta$ as in \cref{asm:lfn}, with $K(N):=\lfloor N^{1+\rho}\rfloor$, and a uniform probabilistic polynomial-time algorithm $\mathsf{Eff}$ that on input $1^N$ outputs a matrix $\mathbf A\in\F_2^{K(N)\times N}$ with exactly $d'$ nonzero entries in each row when $N\ge d'$. At $1\le N<d'$ use the matrix of all ones, of row weight $N$; this defines the sampler at every unary length. For $t\ge0$, $\varepsilon\in[0,1]$ and $\mu\in(0,1]$, \emph{$\mathsf{SLPN}_N(t,\varepsilon;\mu)$ holds} if the law of $\mathsf{Eff}(1^N)$ is $\mu\cdot\mathsf{Good}+(1-\mu)\cdot\mathsf{Bad}$ for distributions that may depend on $N$, $t$ and $\varepsilon$, such that every test of size at most $t$ has gap at most $\varepsilon$ between $(\mathbf A,\mathbf A\mathbf s+\mathbf e)$ and $(\mathbf A,U)$, where $\mathbf A\leftarrow\mathsf{Good}$, $\mathbf s$ is uniform on $\F_2^N$, $\mathbf e\leftarrow\Bern(N^{-\beta})^{K(N)}$ and $U$ is uniform on $\F_2^{K(N)}$.
\end{assumption}

For $N\ge d'$ this is~\cite[Def.~7]{RVV24} over $\Z_2$, at one input length, with the reading of \cref{asm:lfn}; their Definitions~7 and~8 have the same quantifiers and constants.

\begin{remark}[Goldreich's generator with noise]\label{rem:goldreich-noise}
The instance that motivates LFN is Goldreich's generator~\cite{Gol00} with Bernoulli noise, proposed in~\cite[Sec.~3.5]{RVV24}: for a fixed predicate $P\colon\{0,1\}^{d'}\to\{0,1\}$, the sampler draws $K(N)$ independent hyperedges $S_1,\dots,S_{K(N)}$, each a uniformly random ordered $d'$-tuple of distinct elements of $[N]$ (the ideal law; a sampler with fair coins draws it only up to a factor close to one, which by \cref{lem:lfn-dominate} changes only constants below), and $f(\vx)_i:=P(\vx|_{S_i})$. We make no security claim for it; two observations constrain how it can be stated, for every predicate. Write $K=K(N)$ and $\eta=N^{-\beta}$.

\emph{It needs $\mu<1$.} Two hyperedges coincide with probability at least $1-\exp(-K(K-1)/(2N^{d'}))\ge\min(1/2,K(K-1)/(4N^{d'}))$, which is inverse-polynomial (the birthday bound). The test that outputs $\mathbf 1[y_i=y_j]$ for the first coinciding pair $S_i=S_j$, and $0$ if there is none, then has gap this probability times $(1-2\eta)^2/2$ when $\mathsf{Good}$ is the whole law: on the real side $y_i\oplus y_j=e_i\oplus e_j$ is $0$ with probability $(1+(1-2\eta)^2)/2$, and on the uniform side with probability $1/2$. So the instance must be stated with $\mathsf{Good}$ a law on good hypergraphs and $\mu<1$, as~\cite[Sec.~3.4]{RVV24} do for sparse matrices, or with a sampler that avoids bad hypergraphs.

\emph{The predicate must be exactly balanced}, which sharpens the remark after~\cite[Def.~8]{RVV24}. The bias $\Pr_{\vx}[P(\vx)=1]-1/2$ is a multiple of $2^{-d'}$, so it is either $0$ or at least $2^{-d'}$ in absolute value. In the second case, compare the Hamming weight of $\vy$ with $K/2$ plus half its expected shift $K(1-2\eta)(\Pr_{\vx}[P(\vx)=1]-1/2)$. Outputs on disjoint hyperedges are independent, and under the hyperedge law an ordered pair of hyperedges intersects with probability at most $d'^2/N$, so under a $\mathsf{Good}$ of mass at least $\mu_0$ the expected number of intersecting pairs is at most $K^2d'^2/(\mu_0N)$. By Chebyshev's inequality the test errs on either side with probability at most $(1/K+d'^2/(\mu_0N))\cdot2^{2d'}/(1-2\eta)^2$, which tends to $0$; so its gap tends to $1$.
\end{remark}

\subsection{A structured-seed local PRG from LFN}\label{sec:inst-gen}

A function of constant locality cannot produce sparse Bernoulli noise from uniform bits~\cite[Secs.~1 and~2.2]{RVV24}, so our generator puts the noise into the seed in compressed form. The first outputs are split into \emph{bins}, each arranged as a square array of cells. A bin receives a random number of \emph{hits}, at most $A_{\mathsf L}$, and each hit is stored in the seed as two one-hot vectors, the row and the column of its cell. The noise bit of an output is the parity of the hits on its cell, a sum of products of a row bit and a column bit. So the noise of a bin is a binary matrix of rank at most $A_{\mathsf L}$, stored through its factors, in the spirit of the low-rank compression of sparse noise in~\cite{JLS21,JLS22} as used in~\cite{RVV24}; here the decompression has constant locality. The number of hits follows a truncated Poisson law, which makes the noise of a bin a Bernoulli product up to a signed correction of small norm (\cref{lem:bucket-kernel}).

\paragraph{Construction.} Fix the witnesses of \cref{asm:lfn} and an integer $A_{\mathsf L}\ge\max(\lceil13/\beta\rceil,\lceil2/\rho\rceil)$, so that $A_{\mathsf L}\beta\ge13$, $A_{\mathsf L}\rho\ge2$ and, as $\beta<1$, $A_{\mathsf L}\ge14$. Put $d:=d'+2A_{\mathsf L}$ and $\tau:=1/(2(A_{\mathsf L}+1))$. In this subsection the letters $r$, $z$, $Z$, $x$, $y$, $V_b$ and $J_b$ are local.
\begin{itemize}[nosep]
\item \textbf{Parameters.} For a seed length $m$, let $z=2^r$ be the largest power of two with $z^{A_{\mathsf L}+1}\le m$. Call $m$ \emph{active} if $r\ge2A_{\mathsf L}+3$, that is, if $m\ge2^{(2A_{\mathsf L}+3)(A_{\mathsf L}+1)}$. At active $m$ put $N:=z^{A_{\mathsf L}}$ (the LFN input length) and $Z:=z^{A_{\mathsf L}+2}$. The outputs $1,\dots,Z$ form $z^{A_{\mathsf L}-2}$ \emph{bins} of $z^4$ consecutive outputs; output $i$ of bin $b$ is the cell $(x(i),y(i))\in[z^2]^2$ of that bin, in row-major order. Let
\[
\Psi_j:=\frac{\sum_{j'\le j}z^{-8j'}/j'!}{\sum_{j'\le A_{\mathsf L}}z^{-8j'}/j'!}\qquad(0\le j\le A_{\mathsf L}),
\]
the distribution function of the Poisson law of mean $z^{-8}$ conditioned on at most $A_{\mathsf L}$; multiplying numerator and denominator by $A_{\mathsf L}!\,z^{8A_{\mathsf L}}$ makes it a ratio of integers.
\item \textbf{Index.} At active $m$, $\IdSamp(1^m)$ runs $\mathsf{Eff}(1^N)$, which outputs a description $X$, and outputs $I(X):=(1^m0,(a_1(i),\dots,a_{d'}(i),\mathsf{tab}^{\circ}_i)_{i\le Z})$, where $(a_1(i),\dots,a_{d'}(i),\mathsf{tab}^{\circ}_i)$ is the canonical description of output $i$ of $f_X$ (\cref{lem:canonical-description}): $a_1(i),\dots,a_{d'}(i)\in[N]$ are its relevant coordinates in increasing order, padded with the coordinate $1$, each written in binary on $\lceil\log(N+1)\rceil$ bits, and $\mathsf{tab}^{\circ}_i$ is its truth table on these $d'$ inputs, written on $2^{d'}$ bits; so the index has a length that depends only on $m$. The public string $\pi(I)$ is empty.
\item \textbf{Seed sampler.} At active $m$ the tape has $m$ bits. The sampler takes $\vs$, the first $N$ bits, and for each bin $b$ a uniform integer $V_b\in\{0,\dots,z^{4A_{\mathsf L}}-1\}$ and $A_{\mathsf L}$ uniform cells $(x_{b,\ell},y_{b,\ell})\in[z^2]^2$, $\ell=1,\dots,A_{\mathsf L}$, all from fresh tape bits. Hit $\ell$ of bin $b$ is \emph{enabled} if $V_b\ge\lfloor z^{4A_{\mathsf L}}\Psi_{\ell-1}\rfloor$. Let $\mathbf r_{b,\ell},\mathbf c_{b,\ell}\in\{0,1\}^{z^2}$ be the one-hot vectors of $x_{b,\ell}$ and of $y_{b,\ell}$ if hit $\ell$ is enabled, and zero otherwise. The seed is $\vsigma:=\vs\,\|\,(\mathbf r_{b,1},\mathbf c_{b,1},\dots,\mathbf r_{b,A_{\mathsf L}},\mathbf c_{b,A_{\mathsf L}})_{b<z^{A_{\mathsf L}-2}}\,\|\,0\cdots0$, padded with zeros to $m$ bits.
\item \textbf{Wiring.} For $i\le\lfloor m^{1+\tau}\rfloor$ in bin $b$, $\Wire(I,i)$ outputs the $d'$ addresses $a_1(i),\dots,a_{d'}(i)$, then for $\ell=1,\dots,A_{\mathsf L}$ the addresses in $\vsigma$ of entry $x(i)$ of $\mathbf r_{b,\ell}$ and of entry $y(i)$ of $\mathbf c_{b,\ell}$, and the table
\[
\mathsf{tab}_i(s'_1,\dots,s'_{d'},x'_1,y'_1,\dots,x'_{A_{\mathsf L}},y'_{A_{\mathsf L}}):=\mathsf{tab}^{\circ}_i(s'_1,\dots,s'_{d'})\oplus\bigoplus_{\ell=1}^{A_{\mathsf L}}(x'_\ell\wedge y'_\ell).
\]
\item \textbf{Inactive lengths and ill-formed indices.} At an inactive $m$, $\IdSamp(1^m)$ outputs $1^m0$ and the seed sampler outputs its $m$-bit tape. At an inactive $m$, and for an index that does not parse, $\Wire$ outputs the address $1$ repeated $d$ times and the zero table.
\end{itemize}

At active $m$, write $e^{\mathsf c}_i$ for the parity of the enabled hits of the bin of output $i$ that lie on its cell $(x(i),y(i))$, so that the noise of a bin is $\bigoplus_\ell\mathbf r_{b,\ell}\mathbf c_{b,\ell}^\top$, read as a $z^2\times z^2$ matrix of bits.

\Cref{lem:lfn-params,lem:lfn-generator} give the syntax, the costs and the exact form of the outputs; \cref{lem:poisson-walk,lem:bucket-kernel} express the bin noise through Bernoulli noise and a signed kernel; \cref{lem:lfn-to-sprg} combines them.

\begin{lemma}[Parameters of the construction]\label{lem:lfn-params}
Let $m$ be active. Then (1) $z^{A_{\mathsf L}+1}\le m<(2z)^{A_{\mathsf L}+1}$, so $N>m^{A_{\mathsf L}/(A_{\mathsf L}+1)}/2^{A_{\mathsf L}}$ and $m<2^{A_{\mathsf L}+1}N^2$; (2) $\lfloor m^{1+\tau}\rfloor\le Z\le K(N)$; (3) the seed layout has $(1+2A_{\mathsf L})N\le m$ bits; and (4) the sampler uses $N+8A_{\mathsf L}r\,z^{A_{\mathsf L}-2}\le m$ tape bits. Moreover $z^2\ge48A_{\mathsf L}+12$ and $13A_{\mathsf L}r\le z$.
\end{lemma}

\begin{proof}
(1) The first inequality is the choice of $z$, and the second holds because $2z$ is a larger power of two. So $z>m^{1/(A_{\mathsf L}+1)}/2$, which gives the bound on $N=z^{A_{\mathsf L}}$, and $m<2^{A_{\mathsf L}+1}z^{A_{\mathsf L}+1}=2^{A_{\mathsf L}+1}N^{(A_{\mathsf L}+1)/A_{\mathsf L}}\le2^{A_{\mathsf L}+1}N^2$.

(2) Since $(A_{\mathsf L}+1)(1+\tau)=A_{\mathsf L}+3/2$, (1) gives $m^{1+\tau}<(2z)^{A_{\mathsf L}+3/2}$, and $(2z)^{A_{\mathsf L}+3/2}\le z^{A_{\mathsf L}+2}$ holds if and only if $(r+1)(A_{\mathsf L}+3/2)\le r(A_{\mathsf L}+2)$, that is, $r\ge2A_{\mathsf L}+3$. So $\lfloor m^{1+\tau}\rfloor\le Z$. Also $Z=z^{A_{\mathsf L}+2}\le z^{A_{\mathsf L}(1+\rho)}=N^{1+\rho}$, as $A_{\mathsf L}\rho\ge2$, and $Z$ is an integer, so $Z\le\lfloor N^{1+\rho}\rfloor\le K(N)$.

(3) The seed holds $\vs$ and, for each of the $z^{A_{\mathsf L}-2}$ bins, $2A_{\mathsf L}$ vectors of $z^2$ bits, so $N+2A_{\mathsf L}z^{A_{\mathsf L}}=(1+2A_{\mathsf L})N$ bits; and $1+2A_{\mathsf L}<2^{2A_{\mathsf L}+3}\le z$, so $(1+2A_{\mathsf L})N<z^{A_{\mathsf L}+1}\le m$.

(4) Each bin uses $4A_{\mathsf L}r$ bits for $V_b$ (as $z^{4A_{\mathsf L}}=2^{4A_{\mathsf L}r}$) and $4A_{\mathsf L}r$ bits for its $A_{\mathsf L}$ cells, so the sampler uses $N+8A_{\mathsf L}rz^{A_{\mathsf L}-2}$ bits. Now $A_{\mathsf L}\le(r-3)/2<r$, so $8A_{\mathsf L}r<8r^2\le4^r=z^2$ (as $r\ge4$), and $N+8A_{\mathsf L}rz^{A_{\mathsf L}-2}\le2z^{A_{\mathsf L}}\le z^{A_{\mathsf L}+1}\le m$.

Finally, $z^2=4^r\ge4^{2A_{\mathsf L}+3}=64\cdot16^{A_{\mathsf L}}\ge64(1+15A_{\mathsf L})\ge48A_{\mathsf L}+12$ by Bernoulli's inequality, and $13A_{\mathsf L}r\le13r(r-3)/2\le2^r=z$, where the last step holds for every $r\ge9$ (at $r=9$ it reads $351\le512$, and the ratio of the right side to the left increases from $r$ to $r+1$ when $r^2-5r+2\ge0$); here $r\ge2A_{\mathsf L}+3\ge31$.
\end{proof}

\begin{lemma}[The generator]\label{lem:lfn-generator}
The construction is a structured-seed local PRG (\cref{def:sprg}) with arity $d=d'+2A_{\mathsf L}$, stretch $\tau=1/(2(A_{\mathsf L}+1))$, empty public string and sampler exponent $e_0=4$; its seed sampler has a tape of $m$ bits and a circuit of size at most $4m+2$ when each wire is counted once, at its head (at most $(17/3)m+2$ when both ends are counted). At every active $m$, for every description $X$ in the support of $P_N$, every tape $\vu$ and every $i\le\lfloor m^{1+\tau}\rfloor$, with $\vsigma$ the seed sampled on $\vu$ and $\vs$ the first $N$ bits of $\vu$,
\begin{equation}\label{eq:lfn-exact}
G_{I(X)}(\vsigma)_i=f_X(\vs)_i\oplus e^{\mathsf c}_i .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Syntax.} $\Wire(I,i)$ depends on $I$ and $i$ only, has exactly $d$ inputs on every branch, and its addresses lie in $[m]$: the addresses $a_1(i),\dots,a_{d'}(i)$ lie in $[N]$, and the vectors $\mathbf r_{b,\ell},\mathbf c_{b,\ell}$ lie inside the first $(1+2A_{\mathsf L})N\le m$ bits (\cref{lem:lfn-params}(3)). Every output $i\le\lfloor m^{1+\tau}\rfloor$ lies in a bin, by \cref{lem:lfn-params}(2). The outputs are bits and $G_I$ is defined for every $\vsigma$. At active $m$, $\IdSamp$ runs $\mathsf{Eff}(1^N)$ in time polynomial in $N\le m$ and computes $Z\le K(N)$ canonical descriptions, each in time polynomial in $N$ for constant $d'$ (\cref{lem:canonical-description}); $\Wire$ parses $I$, computes offsets and writes a table of $2^d$ entries. So both run in polynomial time.

\emph{Identity \eqref{eq:lfn-exact}.} The first $N$ bits of $\vsigma$ are $\vs$, so, by \cref{lem:canonical-description},
\[
\mathsf{tab}^{\circ}_i(\sigma(a_1(i)),\dots,\sigma(a_{d'}(i)))=\mathsf{tab}^{\circ}_i(s(a_1(i)),\dots,s(a_{d'}(i)))=f_X(\vs)_i .
\]
For hit $\ell$ of the bin of $i$, the product of the two addressed bits is $1$ if and only if hit $\ell$ is enabled and lies on the cell $(x(i),y(i))$; the parity of these products is $e^{\mathsf c}_i$.

\emph{Seed sampler.} The tape has $m$ bits (\cref{lem:lfn-params}(4); unused bits are ignored). At inactive $m$ the circuit copies its tape, with size $3m$. At active $m$, for each bin and each hit the enabling bit compares the $4A_{\mathsf L}r$-bit integer $V_b$ with a public constant, which a scan from the least significant bit does with at most $4\cdot4A_{\mathsf L}r$ gates; each of the two coordinates is decoded by $2r$ negations and, for each of the $z^2$ values, an $\mathsf{AND}$ of $2r$ literals; and $2z^2$ further gates combine the decoded bits with the enabling bit. This gives $\ngt:=z^{A_{\mathsf L}-2}\cdot A_{\mathsf L}\cdot(16A_{\mathsf L}r+4r+4rz^2)$ gates, and
\[
3\ngt=12A_{\mathsf L}r\,z^{A_{\mathsf L}}+A_{\mathsf L}r(48A_{\mathsf L}+12)z^{A_{\mathsf L}-2}\le13A_{\mathsf L}r\,z^{A_{\mathsf L}}\le z^{A_{\mathsf L}+1}\le m
\]
(by $z^2\ge48A_{\mathsf L}+12$ and $13A_{\mathsf L}r\le z$, \cref{lem:lfn-params}). The circuit has $m$ input ports, $m$ output ports, two constants and $\ngt$ gates, and at most $2\ngt+m$ wire incidences counted at their heads, so its size is at most $3m+2+3\ngt\le4m+2$; counting both ends adds at most $2\ngt+m$, which gives $(17/3)m+2$. The public string is empty. Every count here is at most $6m\le m(\log(m+2))^4$, as $(\log3)^4>6$ (for $(17/3)m+2$ this uses $m\ge6$, which holds at active $m$). The integer arithmetic on $O(\log m)$-bit numbers and the circuit, which has $O(m)$ nodes generated by nested loops, are computed and printed in polynomial time.
\end{proof}

The noise $\ve^{\mathsf c}$ is not Bernoulli. We relate it to Bernoulli noise by signed measures on the group $(\{0,1\}^n,\oplus)$. Write $\ast$ for convolution, $\delta_{\mathbf 0}$ for the point mass at $\mathbf 0$, $\|\cdot\|_1$ for the sum of absolute masses, and $\mathsf{mass}(\mathsf R)$ for the total mass of $\mathsf R$. We use that $\|\mathsf R\ast \mathsf S\|_1\le\|\mathsf R\|_1\|\mathsf S\|_1$, that mass is multiplicative under $\ast$ and $\otimes$ and $\|\cdot\|_1$ under $\otimes$, that $(\mathsf R_1\ast \mathsf S_1)\otimes(\mathsf R_2\ast \mathsf S_2)=(\mathsf R_1\otimes \mathsf R_2)\ast(\mathsf S_1\otimes \mathsf S_2)$, and that $\mathsf R$ is determined by its Fourier transform $\hat{\mathsf R}(\mathbf t)=\sum_{\mathbf w}\mathsf R(\mathbf w)(-1)^{\langle \mathbf t,\mathbf w\rangle}$, with $\widehat{\mathsf R\ast\mathsf S}=\hat{\mathsf R}\hat{\mathsf S}$. On $\{0,1\}^{z^4}$ let $\mathsf{Unit}$ be the uniform law on the $z^4$ unit vectors, $\mathsf{Unit}^{\ast0}:=\delta_{\mathbf 0}$, and for a real $v$
\[
\mathsf{Po}_v:=e^{-v}\sum_{j\ge0}\frac{v^j}{j!}\,\mathsf{Unit}^{\ast j}.
\]
For $v>0$ this is the law of the parity vector of a Poisson number, of mean $v$, of independent uniform unit vectors.

\begin{lemma}[The Poisson walk]\label{lem:poisson-walk}
For all reals $u,v$: $\mathsf{Po}_u\ast\mathsf{Po}_v=\mathsf{Po}_{u+v}$, $\mathsf{Po}_0=\delta_{\mathbf 0}$, $\mathsf{mass}(\mathsf{Po}_v)=1$ and $\|\mathsf{Po}_v\|_1\le e^{|v|-v}$. For $v\ge0$, $\mathsf{Po}_v=\Bern(p_v)^{\otimes z^4}$ with $p_v:=(1-e^{-2v/z^4})/2$.
\end{lemma}

\begin{proof}
The series converges absolutely, as $\|\mathsf{Unit}^{\ast j}\|_1=1$; this gives the bounds on the norm and the mass. Since $\widehat{\mathsf{Unit}}(\mathbf t)=1-2|\mathbf t|/z^4$, where $|\mathbf t|$ is the Hamming weight, $\widehat{\mathsf{Po}_v}(\mathbf t)=e^{-v}\exp(v(1-2|\mathbf t|/z^4))=\exp(-2v|\mathbf t|/z^4)$. This is multiplicative in $v$ and equals $1$ at $v=0$, which gives the first two identities. The transform of $\Bern(p)^{\otimes z^4}$ is $(1-2p)^{|\mathbf t|}$, which equals $\exp(-2v|\mathbf t|/z^4)$ for $p=p_v$.
\end{proof}

\begin{lemma}[A signed kernel for the noise]\label{lem:bucket-kernel}
Let $m$ be active and $\eta_0:=N^{-\beta}$. There is a signed measure $\mathsf{Ker}$ on $\{0,1\}^Z$ with $\mathsf{mass}(\mathsf{Ker})=1$ and $\|\mathsf{Ker}\|_1\le e^{1/2}<2$ such that $\ve^{\mathsf c}$ on the coordinates $1,\dots,Z$, for a uniform tape, has the law $\Bern(\eta_0)^{\otimes Z}\ast \mathsf{Ker}$, and is independent of $\vs$.
\end{lemma}

\begin{proof}
Put $\eta_1:=p_{z^{-8}}=(1-e^{-2z^{-12}})/2$ and $\Delta:=4z^{-8(A_{\mathsf L}+1)}+2A_{\mathsf L}\,z^{-4A_{\mathsf L}}$. The bins use disjoint tape bits, also disjoint from $\vs$, so $\ve^{\mathsf c}$ is independent of $\vs$ and its law is $\mathsf{Hit}^{\otimes z^{A_{\mathsf L}-2}}$, where $\mathsf{Hit}$ is the law of one bin.

\emph{The law of a bin.} The cells are uniform on $[z^2]^2$ (each coordinate is a uniform integer of $2r$ bits, plus one) and independent of $V_b$. The thresholds are nondecreasing, $\lfloor z^{4A_{\mathsf L}}\Psi_{A_{\mathsf L}}\rfloor=z^{4A_{\mathsf L}}$, and the number $J_b$ of enabled hits is the least $j$ with $V_b<\lfloor z^{4A_{\mathsf L}}\Psi_j\rfloor$, with $\nu_j:=\Pr[J_b=j]$. The noise of the bin is the parity of the unit vectors of its first $J_b$ cells, so $\mathsf{Hit}=\sum_{j\le A_{\mathsf L}}\nu_j\,\mathsf{Unit}^{\ast j}$.

\emph{Distance to the walk.} Let $\psi_j:=e^{-z^{-8}}z^{-8j}/j!$ be the Poisson probabilities and $\psi_{\le}:=\sum_{j\le A_{\mathsf L}}\psi_j$, so that $\Psi_j-\Psi_{j-1}=\psi_j/\psi_{\le}$ for $j\le A_{\mathsf L}$ (with $\Psi_{-1}:=0$); put $\psi_j/\psi_{\le}:=0$ for $j>A_{\mathsf L}$. Since $\|\mathsf{Unit}^{\ast j}\|_1=1$, $\|\mathsf{Hit}-\mathsf{Po}_{z^{-8}}\|_1\le\sum_j|\nu_j-\psi_j/\psi_{\le}|+\sum_j|\psi_j/\psi_{\le}-\psi_j|$. The second sum is $2(1-\psi_{\le})\le2\sum_{j>A_{\mathsf L}}z^{-8j}\le4z^{-8(A_{\mathsf L}+1)}$. In the first, $\nu_j-\psi_j/\psi_{\le}=\phi_{j-1}-\phi_j$ for the rounding errors $\phi_j:=\Psi_j-\lfloor z^{4A_{\mathsf L}}\Psi_j\rfloor/z^{4A_{\mathsf L}}\in[0,z^{-4A_{\mathsf L}})$, with $\phi_{A_{\mathsf L}}=\phi_{-1}=0$, so it is at most $2A_{\mathsf L}z^{-4A_{\mathsf L}}$. Hence $\|\mathsf{Hit}-\mathsf{Po}_{z^{-8}}\|_1\le\Delta$.

\emph{The kernel.} Let $\mathsf R:=\mathsf{Hit}\ast\mathsf{Po}_{-z^{-8}}=\delta_{\mathbf 0}+(\mathsf{Hit}-\mathsf{Po}_{z^{-8}})\ast\mathsf{Po}_{-z^{-8}}$ (\cref{lem:poisson-walk}). Then $\mathsf{Po}_{z^{-8}}\ast \mathsf R=\mathsf{Hit}$, $\mathsf{mass}(\mathsf R)=1$ and $\|\mathsf R\|_1\le1+\Delta e^{2z^{-8}}\le1+2\Delta$. Moreover
\[
2z^{A_{\mathsf L}-2}\Delta=8z^{-7A_{\mathsf L}-10}+4A_{\mathsf L}\,z^{-3A_{\mathsf L}-2}\le2^{-14}+A_{\mathsf L}\,2^{-3A_{\mathsf L}}<1/2,
\]
so $\|\mathsf R^{\otimes z^{A_{\mathsf L}-2}}\|_1\le(1+2\Delta)^{z^{A_{\mathsf L}-2}}\le e^{1/2}$.

\emph{From Bernoulli noise.} We have $\eta_0=z^{-A_{\mathsf L}\beta}\le z^{-13}\le z^{-12}/2\le\eta_1<1/2$, using $1-e^{-y}\ge y-y^2/2$. Put $\eta_2:=(\eta_1-\eta_0)/(1-2\eta_0)\in[0,1/2)$; the XOR of independent bits of rates $\eta_0$ and $\eta_2$ has rate $\eta_1$. With $\mathsf{Ker}:=\Bern(\eta_2)^{\otimes Z}\ast \mathsf R^{\otimes z^{A_{\mathsf L}-2}}$, which has mass $1$ and $\|\mathsf{Ker}\|_1\le e^{1/2}$, we get
\begin{align*}
\Bern(\eta_0)^{\otimes Z}\ast \mathsf{Ker}&=\Bern(\eta_1)^{\otimes Z}\ast \mathsf R^{\otimes z^{A_{\mathsf L}-2}} &&\text{(the rates $\eta_0$ and $\eta_2$ give $\eta_1$)}\\
&=(\mathsf{Po}_{z^{-8}}\ast \mathsf R)^{\otimes z^{A_{\mathsf L}-2}} &&\text{($\Bern(\eta_1)^{\otimes z^4}=\mathsf{Po}_{z^{-8}}$, \cref{lem:poisson-walk})}\\
&=\mathsf{Hit}^{\otimes z^{A_{\mathsf L}-2}} &&\text{($\mathsf{Po}_{z^{-8}}\ast \mathsf R=\mathsf{Hit}$).}\qedhere
\end{align*}
\end{proof}

We can now state and prove the main lemma of this section. Let $q_{\mathsf{idx}}(m)$ be the size of a circuit that computes the index $I(X)$ from a description $X$ of the fixed length $|X|$ at $N=N(m)$; it is bounded by a fixed polynomial in $m$, since $I(X)$ is computed in polynomial time (\cref{lem:canonical-description}). Put
\[
q_{\mathsf{red}}(m):=q_{\mathsf{idx}}(m)+|X|+K(N)+2\lfloor m^{1+\tau}\rfloor .
\]

\begin{lemma}[A structured-seed local PRG from LFN]\label{lem:lfn-to-sprg}\leanref{lem:lfn-to-sprg}
Fix the witnesses of \cref{asm:lfn} and an integer $A_{\mathsf L}\ge\max(\lceil13/\beta\rceil,\lceil2/\rho\rceil)$. The construction above is a structured-seed local PRG with arity $d=d'+2A_{\mathsf L}$, stretch $\tau=1/(2(A_{\mathsf L}+1))$, empty public string, tape length $m$ and a seed sampler circuit of size at most $4m+2$, counting each wire once at its head, so that $e_0=4$. Let $m\ge2^{(2A_{\mathsf L}+3)(A_{\mathsf L}+1)}$ and $N=N(m)$. If $\mathsf{LFN}_N(t+q_{\mathsf{red}}(m),\varepsilon;\mu)$ holds, then the generator is $(t,2\mu\varepsilon)$-secure with mass $\mu$ at length $m$ (indeed $(t,e^{1/2}\mu\varepsilon)$-secure), with the weight \eqref{eq:projected-weight} of the decomposition of $P_N$. Each advantage bound here is truncated at $1$ if it exceeds $1$.
\end{lemma}

\begin{proof}
The syntax and the costs are \cref{lem:lfn-generator}. Let $m$ be active, fix the decomposition $P_N=\mu\cdot\mathsf{Good}+(1-\mu)\cdot\mathsf{Bad}$, let $g$ be the weight \eqref{eq:projected-weight} for the map $X\mapsto I(X)$, and let $F$ be a test of size at most $t$. Write $n':=\lfloor m^{1+\tau}\rfloor$ and $\vy_{\le k}$ for the first $k$ bits of a string $\vy$. The seed sampler never reads the index, so the left side of \eqref{eq:sprg-security} is $|\E[g(I)\Phi(I)]|$ with $\Phi(I):=\E_{\vsigma} F(I,G_I(\vsigma))-\E F(I,U)$, and by \cref{rem:sprg-strength}
\begin{equation}\label{eq:lfn-projection}
\E[g(I)\Phi(I)]=\mu\cdot\E_{X\leftarrow\mathsf{Good}}[\Phi(I(X))].
\end{equation}

We claim that $\Phi(I(X))=\sum_{\mathbf w}\mathsf{Ker}(\mathbf w)\,\Delta_{\mathbf w}(X)$ for every $X$ in the support of $\mathsf{Good}$, where $\mathsf{Ker}$ is the kernel of \cref{lem:bucket-kernel}, $\mathbf w$ ranges over $\{0,1\}^Z$, and
\[
\Delta_{\mathbf w}(X):=\E_{\vs,\ve}F\bigl(I(X),(f_X(\vs)_{\le Z}\oplus\ve\oplus\mathbf w)_{\le n'}\bigr)-\E_{U'}F\bigl(I(X),(U'\oplus\mathbf w)_{\le n'}\bigr),
\]
with $\vs$ uniform on $\{0,1\}^N$, $\ve\leftarrow\Bern(\eta_0)^{\otimes Z}$ and $U'$ uniform on $\{0,1\}^Z$. Indeed, by \eqref{eq:lfn-exact} and \cref{lem:lfn-params}(2), $G_{I(X)}(\vsigma)=(f_X(\vs)_{\le Z}\oplus\ve^{\mathsf c})_{\le n'}$ with $\ve^{\mathsf c}$ independent of $\vs$, and by \cref{lem:bucket-kernel} $\E\varphi(\ve^{\mathsf c})=\sum_{\mathbf w}\mathsf{Ker}(\mathbf w)\E\varphi(\ve\oplus\mathbf w)$ for every function $\varphi$ on $\{0,1\}^Z$; this gives the first term. For the second, $(U'\oplus\mathbf w)_{\le n'}$ is uniform for every $\mathbf w$ and $\mathsf{mass}(\mathsf{Ker})=1$.

For each $\mathbf w$ let $F_{\mathbf w}(X,\vy):=F(I(X),(\vy_{\le Z}\oplus\mathbf w)_{\le n'})$, for $\vy\in\{0,1\}^{K(N)}$; this is defined since $Z\le K(N)$. It consists of a circuit for $I(X)$, at most $n'$ negations for the bits of $\mathbf w$, each with one incidence, the body of $F$, and $|X|+K(N)$ input ports, so its size is at most $t+q_{\mathsf{red}}(m)$. In the game of \cref{asm:lfn} on $\mathsf{Good}$, its real side is $(X,f_X(\vs)\oplus\ve')$ with $\ve'\leftarrow\Bern(\eta_0)^{K(N)}$ independent of $X$ and $\vs$, so $\ve'_{\le Z}$ has the law of $\ve$; its ideal side is $(X,U)$ with $U_{\le Z}$ uniform. So $\E_{X\leftarrow\mathsf{Good}}\Delta_{\mathbf w}(X)$ is the gap of $F_{\mathbf w}$, which is at most $\varepsilon$ in absolute value. Hence
\begin{align*}
|\E[g(I)\Phi(I)]|&=\mu\,\Bigl|\sum_{\mathbf w}\mathsf{Ker}(\mathbf w)\,\E_{X\leftarrow\mathsf{Good}}\Delta_{\mathbf w}(X)\Bigr| &&\text{(by \eqref{eq:lfn-projection} and the claim)}\\
&\le\mu\,\|\mathsf{Ker}\|_1\,\varepsilon\le e^{1/2}\mu\varepsilon &&\text{(\cref{lem:bucket-kernel}).}
\end{align*}
Finally $\E g(I)=\mu$ (\cref{rem:sprg-strength}).
\end{proof}

As $\E g(I)=\mu$ and $2\mu\varepsilon\le2\varepsilon$, the generator is then $(t,2\varepsilon)$-secure with mass $\theta$ for every $0<\theta\le\mu$.

The weight is never evaluated, and no test rejects an index: each $F_{\mathbf w}$ fixes the word $\mathbf w$ as advice. The proof uses about $f_X$ only that $I(X)$ determines it on the first $Z$ outputs, and about the decomposition only that $\mu\cdot\mathsf{Good}\le P_N$ and the game on $\mathsf{Good}$. At inactive lengths the generator is constant by design, so the security clause fails there; \cref{cor:lfn} uses only active lengths.

\subsection{Corollaries}\label{sec:inst-cor}

The regimes of LFN give the hypotheses of \cref{cor:main-subexp,cor:main-poly} for the generator of \cref{lem:lfn-to-sprg}. Let $\hat q$ be a nondecreasing polynomial with $\hat q\ge q_{\mathsf{red}}$.

\begin{lemma}[Regimes for the generator from LFN]\label{lem:lfn-regimes}
Assume (R1), (R2) or the conclusion of \cref{lem:lfn-readings}, with the decompositions $(\mathsf{Good}_N,\mathsf{Bad}_N)$ and the constants $\mu_0$, $N_0$ and $c_{\mathsf L}$ of the two readings, so that $\mu(N)\ge\mu_0$ for $N\ge N_0$, and let $\theta\in(0,\mu_0]$. At an active $m$ with $N(m)\ge N_0$ let $g_m$ be the weight \eqref{eq:projected-weight} of $(\mathsf{Good}_{N(m)},\mathsf{Bad}_{N(m)})$, and let $g_m\equiv1$ at every other $m$. Put $c_{\mathsf S}:=c_{\mathsf L}/2$.
\begin{enumerate}[nosep,label=(\roman*)]
\item Under (R2) there is $n_{\mathsf{on}}$ such that the generator is $(2^{m^{c_{\mathsf S}}},2^{-m^{c_{\mathsf S}}})$-secure with mass $\theta$, with the weight $g_m$, at every $m\ge n_{\mathsf{on}}$.
\item Under (R1), or under the conclusion of \cref{lem:lfn-readings}, for every polynomial $Q$ there is $n_Q$ such that the generator is $(Q(m),2^{-m^{c_{\mathsf S}}})$-secure with mass $\theta$, with the weight $g_m$, at every $m\ge n_Q$. The weight does not depend on $Q$.
\end{enumerate}
\end{lemma}

\begin{proof}
Every $g_m$ has mass at least $\theta$, and none depends on a size bound. We first show that if $\log m\ge2(A_{\mathsf L}+1)(A_{\mathsf L}+1/c_{\mathsf L})/(A_{\mathsf L}-1)$, then $N^{c_{\mathsf L}}\ge2m^{c_{\mathsf S}}$ for $N=N(m)$. By \cref{lem:lfn-params}(1), $N^{c_{\mathsf L}}>m^{c_{\mathsf L}A_{\mathsf L}/(A_{\mathsf L}+1)}2^{-c_{\mathsf L}A_{\mathsf L}}$, and $m^{c_{\mathsf L}(A_{\mathsf L}/(A_{\mathsf L}+1)-1/2)}\ge2^{c_{\mathsf L}A_{\mathsf L}+1}$ is equivalent to $\log m\ge2(A_{\mathsf L}+1)(c_{\mathsf L}A_{\mathsf L}+1)/(c_{\mathsf L}(A_{\mathsf L}-1))$, which is the assumption.

(i) Let $n_{\mathsf{on}}$ be such that every $m\ge n_{\mathsf{on}}$ is active, has $N(m)\ge N_1$ and $\log m\ge2(A_{\mathsf L}+1)(A_{\mathsf L}+1/c_{\mathsf L})/(A_{\mathsf L}-1)$, and satisfies $\hat q(m)\le2^{m^{c_{\mathsf S}}}$. Each condition holds for all large $m$, since $N(m)>m^{A_{\mathsf L}/(A_{\mathsf L}+1)}/2^{A_{\mathsf L}}$. At $m\ge n_{\mathsf{on}}$, with $t=2^{m^{c_{\mathsf S}}}$,
\begin{align*}
t+q_{\mathsf{red}}(m)&\le2\cdot2^{m^{c_{\mathsf S}}} &&\text{($\hat q(m)\le2^{m^{c_{\mathsf S}}}$)}\\
&\le2^{2m^{c_{\mathsf S}}}\le2^{N^{c_{\mathsf L}}} &&\text{($m^{c_{\mathsf S}}\ge1$, and $N^{c_{\mathsf L}}\ge2m^{c_{\mathsf S}}$),}
\end{align*}
so (R2) gives $\mathsf{LFN}_N(t+q_{\mathsf{red}}(m),2^{-N^{c_{\mathsf L}}};\mu(N))$, and \cref{lem:lfn-to-sprg} gives gap at most $2\mu(N)2^{-N^{c_{\mathsf L}}}\le2^{1-2m^{c_{\mathsf S}}}\le2^{-m^{c_{\mathsf S}}}$ with the weight $g_m$.

(ii) Let $\hat Q\ge Q$ be a nondecreasing polynomial and $Q_0(N):=\hat Q(2^{A_{\mathsf L}+1}N^2)+\hat q(2^{A_{\mathsf L}+1}N^2)$, so that $Q(m)+q_{\mathsf{red}}(m)\le Q_0(N(m))$ by \cref{lem:lfn-params}(1). Let $N_{Q_0}$ be given by the conclusion of \cref{lem:lfn-readings} (under (R1), by that lemma), and let $n_Q$ be such that every $m\ge n_Q$ is active, has $N(m)\ge N_{Q_0}$ and $\log m\ge2(A_{\mathsf L}+1)(A_{\mathsf L}+1/c_{\mathsf L})/(A_{\mathsf L}-1)$. At $m\ge n_Q$, that conclusion gives $\mathsf{LFN}_N(Q(m)+q_{\mathsf{red}}(m),2^{-N^{c_{\mathsf L}}};\mu(N))$ with $(\mathsf{Good}_N,\mathsf{Bad}_N)$, and \cref{lem:lfn-to-sprg} gives gap at most $2\mu(N)2^{-N^{c_{\mathsf L}}}\le2^{-m^{c_{\mathsf S}}}$ with the weight $g_m$, as in (i).
\end{proof}

In (ii) the exponent $c_{\mathsf S}$ depends only on $c_{\mathsf L}$, which is fixed before the polynomial; only the threshold $n_Q$ depends on it, and the bound $2^{-m^{c_{\mathsf S}}}$ is the same for every polynomial. Under (R1) nothing is asserted about tests of super-polynomial size.

For the corollaries, recall from \cref{thm:main} the native lengths $\Lambda(\Xi)$, the group parameters $\mathcal K(\Xi)$, the scale $w$ of a shape $\Xi$, the overheads $q_{\mathsf B}(w)$ and $q_{\mathsf P}(w)$, the loss $2^{n^2}q_{\mathsf L}(w)$ and the statistical term $\varepsilon_{\mathsf{stat}}(\Xi,\theta)$, and that every native length is at least $w^{5A}$, where $A$ is the exponent of \cref{def:params} (\cref{lem:native-lengths}(2)).

\begin{corollary}[\iO{} from LFN]\label{cor:lfn}\leanref{cor:lfn}
Fix witnesses of \cref{asm:lfn} and $A_{\mathsf L}$ as in \cref{lem:lfn-to-sprg}, and let $\Obf$ be the obfuscator of \cref{thm:main} built on the generator of \cref{lem:lfn-to-sprg}. Put $w_{\mathsf{act}}:=\lceil2^{(2A_{\mathsf L}+3)(A_{\mathsf L}+1)/(5A)}\rceil$. For every $t\ge0$, every shape $\Xi$ of scale $w\ge w_{\mathsf{act}}$, every $\theta\in(0,1]$ and all $\varepsilon,\varepsilon_P\in[0,1]$, suppose that at every $m\in\Lambda(\Xi)$ the assumption $\mathsf{LFN}_{N(m)}(t+q_{\mathsf B}(w)+q_{\mathsf{red}}(m),\varepsilon;\mu_m)$ holds for some $\mu_m\ge\theta$, and that bilateral 2-Lin is $(t+q_{\mathsf P}(w),\varepsilon_P)$-hard at every $\kappa\in\mathcal K(\Xi)$. Then every test of size at most $t$ distinguishes the obfuscations of two equivalent circuits of shape $\Xi$ with gap at most $2^{n^2}q_{\mathsf L}(w)(2\varepsilon+\varepsilon_P)+\varepsilon_{\mathsf{stat}}(\Xi,\theta)$.

Both regimes follow. Under (R2) the hypothesis on the PRG of \cref{cor:main-subexp} holds with $c_{\mathsf S}=c_{\mathsf L}/2$, and if, for every polynomial $Q$, $\mathsf{LFN}_N(Q(N),2^{-N^{c_{\mathsf L}}};\mu(N))$ holds with one decomposition $(\mathsf{Good}_N,\mathsf{Bad}_N)$ per length beyond a threshold that depends on $Q$, with $\mu(N)\ge\mu_0$ beyond $N_0$ (the conclusion of \cref{lem:lfn-readings}), that of \cref{cor:main-poly} holds with the same $c_{\mathsf S}$, fixed before any polynomial; in both, $\theta$ is any constant in $(0,\mu_0]$. So, with the hypothesis on bilateral 2-Lin of the respective corollary, \cref{cor:main-subexp} or \cref{cor:main-poly} applies to the obfuscator built on this generator with $\bar c\le c_{\mathsf S}$.
\end{corollary}

By the averaging in \cref{def:io}, the same bound holds when a first stage chooses the two circuits of shape $\Xi$, the state counted in the test's size. By \cref{lem:lfn-readings}, (R1) gives the hypothesis of the second regime.

\begin{proof}
Let $\Xi$ be a shape of scale $w\ge w_{\mathsf{act}}$. Every $m\in\Lambda(\Xi)$ satisfies $m\ge w^{5A}\ge2^{(2A_{\mathsf L}+3)(A_{\mathsf L}+1)}$, so it is active. By \cref{lem:lfn-to-sprg} and the sentence after it, at every such $m$ the generator is $(t+q_{\mathsf B}(w),2\varepsilon)$-secure with mass $\theta$, with one weight per length. \Cref{thm:main} with $\varepsilon_S:=\min\{1,2\varepsilon\}$ gives the bound.

For the regimes, \cref{lem:lfn-regimes} gives the hypothesis on the PRG of \cref{cor:main-subexp} under (R2), with $c_{\mathsf S}=c_{\mathsf L}/2$ and onset $n_{\mathsf{on}}$, and that of \cref{cor:main-poly} under the hypothesis of the second regime, by \cref{lem:lfn-regimes}(ii), with the same $c_{\mathsf S}$, fixed before any polynomial, and onsets $n_Q$. The activity condition is part of these onsets, and the corollaries absorb them into their thresholds in $\lambda$.
\end{proof}

The concrete statement is restricted to shapes with $w\ge w_{\mathsf{act}}$, a condition on the shape and never on $t$. Alternatively, one can raise the construction's constant $w_0$ of \cref{def:main-obfuscator} to at least $w_{\mathsf{act}}$; the statement then holds for every shape.

For a local PRG we use the generator itself; \cref{rem:local-prg-lfn} compares this with going through LFN.

\begin{corollary}[\iO{} from a local PRG]\label{cor:local-prg}\leanref{cor:local-prg}
Let $(\IdSamp,\mathsf{Eval})$ be a $d$-local generator family with stretch $\tau'$ (\cref{asm:local-prg}), and let $\tau\le\tau'$ be a positive rational. On $1^m$ sample $I\leftarrow\IdSamp(1^m)$ and output $\widehat I:=1^m0\|I$. From this prefix $\Wire(\widehat I,i)$ reads the seed length. It outputs the canonical description of the $i$th bit of $\mathsf{Eval}(I,\cdot)$ on $m$-bit seeds (\cref{lem:canonical-description}), padded to $d$ addresses with the address $1$. For malformed indices or failed probes, and if the procedure finds more than $d$ relevant coordinates, use $d$ copies of address $1$ and the zero table. Let $\pi(\widehat I)$ be empty and let the seed sampler output its $m$-bit tape. This is a structured-seed local PRG with arity $d$, stretch $\tau$ and sampler exponent $e_0=3$, counting each wire once at its head. If $\mathsf{PRG}_m(t+K(m)-\lfloor m^{1+\tau}\rfloor,\varepsilon;\mu)$ holds, it is $(t,\varepsilon)$-secure with mass $\mu$ at length $m$; for $\mu=1$ the weight is $g\equiv1$. With \cref{thm:main}, a local PRG and bilateral 2-Lin give \iO{}, in both regimes, with the hypothesis on bilateral 2-Lin of \cref{cor:main-subexp} in (a) and of \cref{cor:main-poly} in (b):
\begin{enumerate}[nosep,label=(\alph*)]
\item if there are $c_1>0$, $\mu_0>0$ and $m_1$ such that $\mathsf{PRG}_m(2^{m^{c_1}},2^{-m^{c_1}};\mu_0)$ holds at every $m\ge m_1$, then \cref{cor:main-subexp} applies with $\theta=\mu_0$ and any $c_{\mathsf S}<c_1$;
\item if there are $c_1>0$ and $\mu_0>0$, fixed before the polynomial, such that for every polynomial $Q$ there is $m_Q$ such that $\mathsf{PRG}_m(Q(m),2^{-m^{c_1}};\mu_0)$ holds at every $m\ge m_Q$, then \cref{cor:main-poly} applies with $\theta=\mu_0$ and $c_{\mathsf S}=c_1$.
\end{enumerate}
\end{corollary}

\begin{proof}
\emph{Syntax.} The unary prefix can be printed and read in linear time. It specifies the dimension for the probes even when the same raw $I$ occurs at several seed lengths. By \cref{lem:canonical-description}, $\Wire$ runs in polynomial time, as $d$ is constant and $\mathsf{Eval}$ runs in polynomial time, and its table applied to the addressed bits equals output $i$ of $\mathsf{Eval}(I,\vsigma)$ for every $\vsigma$. The outputs $i\le\lfloor m^{1+\tau}\rfloor\le K(m)$ are defined. The seed sampler has a tape of $m$ bits and a circuit of $m$ input ports, $m$ output ports and $m$ incidences, of size $3m\le m(\log3)^3\le m(\log(m+2))^3$, as $(\log3)^3>3$ (counting both ends, size $4m\le m(\log(m+2))^4$); it runs and is printed in linear time.

\emph{Security.} Put $k_m=\lfloor m^{1+\tau}\rfloor$. For a test $F$ on the tagged index and $k_m$ output bits, define $F'(I,\vy')=F(1^m0\|I,\vy'_{\le k_m})$ on $K(m)$ output bits. At this fixed $m$, replace the $m+1$ tag input ports of $F$ by at most two constant gates and redirect their incident wires. Since $m\ge1$, this does not increase the size. Adding $K(m)-k_m$ unused output-string input ports gives $|F'|\le |F|+K(m)-k_m$ under \cref{conv:model}. Its gap on $\mathsf{Good}$ is the gap of $F$ on the tagged good indices, hence is at most $\varepsilon$ in absolute value. The tag is injective. For raw index law $P$, set $g(1^m0\|I)=\mu\,\mathsf{Good}(I)/P(I)$ on the support. Its mean is $\mu$ and the absolute weighted gap is at most $\mu\varepsilon$ by \eqref{eq:projected-weight}. At $\mu=1$ we can take $g\equiv1$.

\emph{Regimes.} In (a), $2^{m^{c_{\mathsf S}}}+K(m)\le2^{m^{c_1}}$ for all large $m$, since $K(m)$ is bounded by a polynomial; so the family is $(2^{m^{c_{\mathsf S}}},\mu_02^{-m^{c_1}})$-secure with mass $\mu_0$, and $\mu_02^{-m^{c_1}}\le2^{-m^{c_{\mathsf S}}}$. In (b), apply the hypothesis to the polynomial $Q+\hat K$, where $\hat K\ge K$ is a polynomial. Then \cref{cor:main-subexp,cor:main-poly} apply.
\end{proof}

By \eqref{eq:projected-weight}, the family is in fact $(t,\mu\varepsilon)$-secure with mass $\mu$ at length $m$, as the proof shows. In (a) and (b), a larger mass at some lengths can be lowered to $\mu_0$, as noted after \cref{asm:lfn}.

In (b) the exponent $c_1$ must be fixed before the polynomial bound on the test size; we claim nothing for a reading of sub-exponential security that lets it depend on the test. If a family is given only at seed lengths $n(\lambda)$, for a polynomial $n$ indexed by a security parameter, using the generator at length $n(\lambda)$ for every seed length $m$ with $n(\lambda)\le m<n(\lambda+1)$, and ignoring the other seed bits, gives a family at every seed length, with the same locality, any stretch below $\tau'$ for large $m$ (as $n(\lambda+1)/n(\lambda)\to1$), and a smaller exponent in (a).

\begin{lemma}[Decision sparse LPN as LFN]\label{lem:dslpn-lfn}\leanref{lem:dslpn-lfn}
Fix $d'$, $\rho$ and $\beta$ as in \cref{asm:decision-sparse-lpn}, and let $N\ge d'$. There is a circuit $\mathsf{Desc}$, which depends only on $N$, $K(N)$ and $d'$ and so is fixed before every law, parameter and sampler, that maps every matrix $\mathbf A\in\F_2^{K(N)\times N}$ with exactly $d'$ nonzero entries in each row, given as a string of $K(N)\cdot N$ bits, to its address-and-table description (\cref{asm:lfn}): for each row, its support in increasing order and the parity table on $d'$ bits. The circuit that applies $\mathsf{Desc}$ to the matrix and passes $K(N)$ further bits through unchanged has size $q_{\mathsf{desc}}(N)\le64K(N)\bigl(Nd'(\lceil\log N\rceil+1)+2^{d'}\bigr)$, so $|\mathsf{Desc}|\le q_{\mathsf{desc}}(N)$. Let $\mathsf S$ be a circuit that maps a uniform tape to such matrices, with output law $\Lambda$. If $\mathsf{SLPN}_N(t+q_{\mathsf{desc}}(N),\varepsilon;\mu)$ holds for $\mathsf S$ in place of $\mathsf{Eff}(1^N)$, then $\mathsf{Desc}\circ\mathsf S$ is a sampler of size at most $|\mathsf S|+|\mathsf{Desc}|$ on the same tape, its output law is the push-forward of $\Lambda$ by $\mathsf{Desc}$, and $\mathsf{LFN}_N(t,\varepsilon;\mu)$ holds for it in place of $\mathsf{Eff}(1^N)$.
\end{lemma}

\begin{proof}
Each row of $\mathbf A$ has exactly $d'$ nonzero entries, so $f_{\mathbf A}(\mathbf s):=\mathbf A\mathbf s$ is $d'$-local, and its address-and-table description lists, for each row, the support in increasing order and the parity table on $d'$ bits, a constant string. For one row with entries $x_1,\dots,x_N$, let $h_{i,j}$ indicate that exactly $j$ of $x_1,\dots,x_i$ are $1$, for $0\le j\le d'$. Then $h_{i,j}=(h_{i-1,j}\wedge\neg x_i)\vee(h_{i-1,j-1}\wedge x_i)$, and bit $b$ of address $\ell$, written as $a-1$, is the OR of the terms $h_{i-1,\ell-1}\wedge x_i$ over the positions $i$ whose number $i-1$ has bit $b$ equal to $1$. This takes at most $N(3d'+4)+Nd'\lceil\log N\rceil$ gates for the row, each with at most two wires, and $d'\lceil\log N\rceil+2^{d'}$ output ports; with the $N$ input ports of the row and three units for one bit passed through, the row costs at most $24Nd'(\lceil\log N\rceil+1)+2^{d'+1}+9\le64\bigl(Nd'(\lceil\log N\rceil+1)+2^{d'}\bigr)$, which gives the bound on $q_{\mathsf{desc}}(N)$. As $f_{\mathbf A}(\mathbf s)\oplus\mathbf e=\mathbf A\mathbf s+\mathbf e$ over $\F_2$, a test of size at most $t$ of the game of \cref{asm:lfn} on the pushed-forward $\mathsf{Good}$, preceded by $\mathsf{Desc}$ with the labels passed through, is a test of size at most $t+q_{\mathsf{desc}}(N)$ of the game of \cref{asm:decision-sparse-lpn} on $\mathsf{Good}$, with the same gap (\cref{lem:post}); the law of the description is $\mu$ times the pushed-forward $\mathsf{Good}$ plus $1-\mu$ times the pushed-forward $\mathsf{Bad}$. Composing $\mathsf{Desc}$ with $\mathsf S$ as in the proof of \cref{lem:post} gives a circuit of size at most $|\mathsf S|+|\mathsf{Desc}|$ on the same tape, whose output law is the push-forward of $\Lambda$.
\end{proof}

Applied to the sampler $\mathsf{Eff}$ of \cref{asm:decision-sparse-lpn}, with $\mathsf S$ a circuit that computes $\mathsf{Eff}(1^N)$ from its tape, \cref{lem:dslpn-lfn} shows that, for $N\ge d'$, $\mathsf{SLPN}_N(t+q_{\mathsf{desc}}(N),\varepsilon;\mu)$ gives $\mathsf{LFN}_N(t,\varepsilon;\mu)$ for the sampler $\mathsf{Desc}\circ\mathsf{Eff}$, which outputs the address-and-table description of $\mathbf A$; here $\mathsf{Desc}\circ\mathsf{Eff}$, which runs $\mathsf{Eff}$ and computes the description, and at $N<d'$ outputs a fixed description, is a uniform polynomial-time sampler.

\begin{corollary}[\iO{} from decision sparse LPN]\label{cor:decision-sparse-lpn}\leanref{cor:decision-sparse-lpn}
Fix witnesses $d'$, $\rho$ and $\beta$ of \cref{asm:decision-sparse-lpn}. For $N\ge d'$, let $P_N$ be the law of $K(N)$ independent rows, each uniform among the vectors of weight $d'$ in $\F_2^N$, with $K$ computable from $1^N$ in polynomial time. There is a sampler $\widetilde{\mathsf{Eff}}$ as in \cref{asm:decision-sparse-lpn}, which at every $N\ge d'$ uses $2NK(N)$ fair bits and has law at least $(1-2^{-N})^{K(N)}P_N$ pointwise, such that at every $N\ge d'$: if $P_N=\mu\cdot\mathsf{Good}+(1-\mu)\cdot\mathsf{Bad}$ and every test of size at most $t$ has gap at most $\varepsilon$ in the game of \cref{asm:decision-sparse-lpn} on $\mathsf{Good}$, then $\mathsf{SLPN}_N(t,\varepsilon;(1-2^{-N})^{K(N)}\mu)$ holds for $\widetilde{\mathsf{Eff}}$, with the same $\mathsf{Good}$, and $(1-2^{-N})^{K(N)}\ge1-K(N)2^{-N}$.
\end{corollary}

\begin{proof}
The row count $K(N)$ must be computable in polynomial time from $1^N$; this is the hypothesis on $K$. Such a sampler exists: let $\widetilde{\mathsf{Eff}}$ draw each row by reducing a uniform $2N$-bit integer modulo $\binom{N}{d'}$ and unranking. Unranking a subset of fixed size $d'$ by its binomial counts and evaluating parity are uniform polynomial-time operations. At $N<d'$ the sampler outputs the fixed all-ones matrix of \cref{asm:decision-sparse-lpn}. The domination comparison is only for $N\ge d'$. Since $\binom{N}{d'}\le2^N$, each residue modulo $\binom{N}{d'}$ of a uniform $2N$-bit integer has probability at least $\lfloor2^{2N}/\binom{N}{d'}\rfloor2^{-2N}\ge(1-\binom{N}{d'}2^{-2N})/\binom{N}{d'}\ge(1-2^{-N})/\binom{N}{d'}$. So the law $\tilde P_N$ of $\widetilde{\mathsf{Eff}}(1^N)$ satisfies $\tilde P_N\ge(1-2^{-N})^{K(N)}P_N\ge(1-K(N)2^{-N})P_N$ pointwise, and its outputs have rows of weight $d'$. For every sampler with this domination, the argument of the first sentence of \cref{lem:lfn-dominate} gives the claim, as the game on $\mathsf{Good}$ does not change.
\end{proof}

The proof gives the conclusion of \cref{cor:decision-sparse-lpn} for every sampler as in \cref{asm:decision-sparse-lpn} whose law is at least $(1-2^{-N})^{K(N)}P_N$ pointwise.

So \cref{cor:lfn} applies to decision sparse LPN, concretely and in both regimes: (R1) and (R2) for decision sparse LPN, with either kind of sampler (one of \cref{asm:decision-sparse-lpn}, or $\widetilde{\mathsf{Eff}}$ of \cref{cor:decision-sparse-lpn} for independent uniform rows), give (R1) and (R2) for LFN, with $\mu_0$ replaced by any constant below it for $\widetilde{\mathsf{Eff}}$, and in (R2) with $c_{\mathsf L}$ replaced by any smaller constant. Indeed, after \cref{cor:decision-sparse-lpn} for $\widetilde{\mathsf{Eff}}$, \cref{lem:dslpn-lfn} and the sentence after it turn every instance of decision sparse LPN at a length $N\ge d'$ and size $t+q_{\mathsf{desc}}(N)$ into an instance of \cref{asm:lfn} at size $t$, with the same $\varepsilon$, with $\mathsf{Good}$ pushed forward by $\mathsf{Desc}$, and with the mass $\mu$ for a sampler of \cref{asm:decision-sparse-lpn} and $(1-2^{-N})^{K(N)}\mu\ge(1-K(N)2^{-N})\mu$ for $\widetilde{\mathsf{Eff}}$; for $\mu=\mu(N)$ the latter exceeds any constant below $\mu_0$ for all large $N$; and as $q_{\mathsf{desc}}$ is bounded by a polynomial, tests of polynomial size stay of polynomial size, and $2^{N^{c}}+q_{\mathsf{desc}}(N)\le2^{N^{c_{\mathsf L}}}$ for every $0<c<c_{\mathsf L}$ and all large $N$. So the hypothesis of \cref{cor:lfn} at each length $N\ge d'$, and (R1) and (R2), pass from decision sparse LPN to LFN, and \cref{cor:lfn} applies.

That sparse LPN over $\F_2$ is LFN with a linear predicate is the remark of~\cite[Sec.~3.5]{RVV24} after their Definition~8; \cref{lem:dslpn-lfn} makes it concrete, with the same $\varepsilon$ and $\mu$ and an overhead $q_{\mathsf{desc}}(N)$, bounded by a polynomial in $N$, in the test size. We make no claim about which reading of decision sparse LPN holds.

\begin{remark}[Local PRGs through LFN]\label{rem:local-prg-lfn}
\Cref{cor:local-prg} also follows from \cref{cor:lfn}, with weaker parameters, since adding noise turns a local PRG into LFN, by the same remark of~\cite{RVV24}. Fix a positive rational $\rho\le\tau'$, a real $\beta\in(0,1)$ and $k_N:=\lfloor N^{1+\rho}\rfloor$. With the locality $d$, $\rho$, $\beta$, $\IdSamp$ as $\mathsf{Eff}$ (its index is the description) and the first $k_N$ bits of $\mathsf{Eval}$ as the evaluator, $\mathsf{PRG}_N(t+2K(N),\varepsilon;\mu)$ implies $\mathsf{LFN}_N(t,\varepsilon;\mu)$ with the same decomposition. Indeed, for a test $F$ and $\ve\in\{0,1\}^{k_N}$, the test $F_{\ve}(I,\vy):=F(I,\vy_{\le k_N}\oplus\ve)$ on $\vy\in\{0,1\}^{K(N)}$ adds to $F$ at most $k_N$ negations, each with its wire, and $K(N)-k_N$ input ports; its gap in the game of \cref{asm:local-prg} is that of $F$ with the noise fixed to $\ve$, as $U'_{\le k_N}\oplus\ve$ is uniform for uniform $U'$; and the gap of $F$ is at most the average of these gaps over the noise. This is LFN with the index as a description of the general form noted after \cref{asm:lfn}; the conversion to the address-and-table form adds a polynomial in $N$ to the test size. So, as $K$ is bounded by a polynomial and the conversion adds only a polynomial, hypothesis~(a) of \cref{cor:local-prg} gives (R2) for every $c_{\mathsf L}<c_1$, and \cref{cor:lfn} applies with $\theta=\mu_0$ and any $c_{\mathsf S}<c_1/2$. In~(b) the decomposition may depend on the polynomial, but the hypothesis at $Q_0+2\hat K$ plus the conversion polynomial, with $Q_0$ as in the proof of \cref{lem:lfn-regimes}(ii) and a polynomial $\hat K\ge K$, gives $\mathsf{LFN}_N(Q_0(N),2^{-N^{c_1}};\mu)$ with some $\mu\ge\mu_0$ beyond an onset, which is all that the proof of \cref{lem:lfn-regimes}(ii) uses of (R1); so that proof gives the hypothesis of \cref{cor:main-poly} with $c_{\mathsf S}=c_1/2$ and a weight that depends on $Q$, which \cref{cor:main-poly} allows. The generator of \cref{lem:lfn-to-sprg} has arity $d+2A_{\mathsf L}\ge d+28$, stretch $1/(2(A_{\mathsf L}+1))\le1/30$, a structured seed and $e_0=4$, against arity $d$, any rational stretch $\tau\le\tau'$, a uniform seed and $e_0=3$ in \cref{cor:local-prg}.
\end{remark}

\subsection{Further constructions and weaker generators}\label{sec:inst-remarks}

The two remarks below point to results whose proofs are not included in this paper.

\begin{remark}[Further constructions]\label{rem:further-instances}
The decisional sparse-function assumption of~\cite[Assumption~8.1]{ABW10} concerns Goldreich's generator~\cite{Gol00} on a uniformly random hypergraph, for a fixed predicate on $d_{\mathsf D}$ bits, at a polynomial number $\lfloor N^{1+\rho_{\mathsf D}}\rfloor$ of hyperedges; in the reading we use, tests of size $2^{N^{a_{\mathsf D}}}$ distinguish its output from uniform with advantage at most a small constant ($1/10$). A constant advantage does not give the security clause of \cref{def:sprg}. A generator built from it with a random mask does: it has arity $d_{\mathsf D}+3$ and a uniform seed, and it is secure with mass $\theta\ge1/2$. With \cref{thm:main}, the assumption with bilateral 2-Lin therefore also gives \iO{}. We have a complete proof for $\rho_{\mathsf D}\ge1/10$ and only a sketch for smaller $\rho_{\mathsf D}$; neither is included here.
\end{remark}

\begin{remark}[Weakly pseudorandom generators]\label{rem:weak}
The security clause of \cref{def:sprg} can be weakened, at the cost of a different proof. Let $d\ge2$, and let $c_0$ be a rational with $0<c_0<1-\tau/(d-1)$. Each of the following, together with the syntax and cost clauses of \cref{def:sprg}, with the running time of the seed sampler and the time to print its circuit also at most $m(\log(m+2))^{e_0}$ (the form in which these results are proved), and the hypothesis of \cref{cor:main-subexp} on bilateral 2-Lin, gives \iO{} with the security of \cref{cor:main-subexp}:
\begin{itemize}[nosep]
\item[(W)] for a constant $C\ge1$ and all large $m$, every test of size at most $2^{m^{c_0}}$ distinguishes $(I,G_I(\vsigma))$ from $(I,U)$ with advantage at most $1-1/C$, over the whole index law and with no weight;
\item[(V)] for a constant $C\ge1$ and all large $m$, every test of size at most $2^{m^{c_0}}$ has advantage at most $1-1/C$ at a fixed index, for every index in a set that may depend on the test and whose probability is at least a fixed inverse polynomial in $m$.
\end{itemize}
XOR of independent copies alone cannot amplify an advantage of $1/2$ or more~\cite{MT10,ABG26}. The construction gets past this limit in two steps before it XORs. It first trims the real and the uniform laws to parts of mass $1/(4C)$ on which they are close, in the manner of the hardcore lemma~\cite{Imp95,Hol05} in its form for indistinguishability~\cite{MT10}. It then makes the trimmed part exactly uniform up to a small signed error, by a public random choice of one of at least $16C$ disjoint groups of outputs, a second-moment estimate. XOR over independent indices then shrinks the remainder geometrically, and the construction draws a fresh sharing for each column of the output matrix. Under (V) the good set is not fixed, and the construction conditions on one reused index before repeating for the index mass. To our knowledge, these amplification techniques have not been applied inside an \iO{} construction to a generator that is weak per output; we do not include the proofs.
\end{remark}

%% file: obfuscation-pairings-local-prg-source/sec-discussion.tex
\section{Discussion and open questions}\label{sec:discussion}

We have shown that \iO{} for all polynomial-size circuits follows from two sub-exponential assumptions, bilateral 2-Lin and a structured-seed local PRG with weighted security (\cref{def:sprg}) of some constant mass, with no LWE and no LPN over a large field. \Cref{thm:main} states this concretely, for every test size and every mass $\theta\in(0,1]$, and \cref{cor:main-subexp,cor:main-poly} derive the two usual regimes. LFN, in the reading of \cref{asm:lfn}, gives the hypothesis (\cref{lem:lfn-to-sprg,cor:lfn}), and so does its special case decision sparse LPN over $\F_2$ (\cref{cor:decision-sparse-lpn}); a local PRG with a uniform seed satisfies the hypothesis directly (\cref{cor:local-prg}). The construction rests on the bilinear decomposition (\cref{sec:bilinear}), an identity that uses no assumption and writes the outputs of one local PRG on many seeds under one public wiring as public bilinear forms in two short private vectors, and on the delegation of the private sums to the decryptor, one level of pairing groups at a time (\cref{sec:delegation}); together they form step~1 of \cref{fig:blocks}(b), and, informally, let a bilinear map do the work of a multilinear map of higher degree. \Cref{rem:degree-two-attacks} explains why the identity does not contradict the refutation of degree-two maps of~\cite[Lemma~4.4]{BBKK18}. XOR over independent indices removes the weight of the security clause (\cref{sec:tools-xor}), and step~2 removes any condition on the depth of the seed sampler (\cref{sec:ov-depth}). The following questions remain open.

\paragraph{The depth of the seed sampler.} Step~2, the routing layout and the pads in the exponent (\cref{sec:tools-routing,sec:tools-garbling}), is in the construction only so that the seed sampler may have any depth (\cref{sec:ov-depth}), although our proofs use it for every construction, a local PRG with a uniform seed included. Suppose instead that every output bit of the seed sampler is a formula of depth $o(\log m)$ in its tape, the public string being fixed. We expect that step~2 can then be dropped: the garbled circuit of the function would take its coins from trees of PRG applications evaluated inside the encoded formulas, which evaluate the seed sampler at every node, as \cref{sec:ov-depth} describes. We do not prove this. Every construction in this paper has such a sampler: the sampler of \cref{cor:local-prg} outputs its tape, and each output bit of the sampler of \cref{lem:lfn-generator}, which also serves \cref{cor:decision-sparse-lpn}, is a tape bit, the constant $0$, or the conjunction of a comparison and an equality test of $O(\log m)$ tape bits with public constants, so a formula of depth $O(\log\log m)$. We do not know a technique lighter than step~2 that allows samplers of every depth.

\paragraph{Concrete parameters.} The constants are galactic (\cref{rem:galactic}): for a PRG of arity $d=5$ and stretch $m^{1+\tau}$ with $\tau\in(1/2,1]$, $\log(\alpha/\gamma)\approx219.39$, and the exponent of sublinearity of the FE scheme is $\delta=\gamma/4<2^{-223}$. Each further address adds about $7.585\approx\log(64\cdot3)$ bits to $\log(\alpha/\gamma)$ (\cref{def:schedule}). The factor $64$ comes from the partition: each grid side is about the $64$th root of the previous one, which reflects the bound $|\mathcal E^+|\le B^{2-1/64}$ on the cross pairs of \cref{lem:matching-partition}. We have not optimised the constants of that lemma, and better partitions into induced matchings could reduce this factor; \cref{rem:one-round} names an alternative from~\cite[Thm.~2.21]{AMS12}, whose constants we have not computed. The factor $3$ comes from the matching exponents, which triple from one round to the next, as the delegation requires (\cref{sec:bd-descents}). Even the rough count of \cref{sec:ov-crux}, which ignores the delegation and does not depend on the partition, requires each matching to exceed the product of the earlier ones by a factor $M^{\gamma}$, so that the final lists need length at least $M^{2^{k-1}\gamma}$; since a list holds at most $M$ seeds, this gives $\gamma\le2^{1-k}$. So we expect that $\gamma$ of order $1/\poly(k)$ needs a recursion other than one address per round; the count is rough, and we do not prove that every recursion with one address per round has $\gamma\le2^{1-k}$. Finally, the factor $2^{n^2}$ of the passage from FE to \iO{} of~\cite{BV15} (\cref{thm:bv15}) is the only exponential factor in \cref{thm:main}, and the reason that the corollaries assume sub-exponential hardness (\cref{sec:ov-setting}). We do not know of a passage from single-key FE to \iO{} whose loss is polynomial in the input length $n$.

\paragraph{Full mass and a flatter scheme.} The single-key FE scheme combines $h=Y^5$ independent indices by XOR to remove the weight (\cref{sec:tools-xor}), and the random bits of the encoded formulas are XORs of $h$ shares, one from the output matrix of each index (\cref{sec:tools-formulas,sec:tools-sharing}). With mass $1$, the usual security of a PRG, the weight is $1$ with probability one (\cref{rem:sprg-mixtures}), and there is nothing to remove. Does a PRG secure with mass $1$ give a flatter single-key FE scheme, with one index, in which each row of the garbled circuit is revealed through key columns of level~$0$ (\cref{sec:fe-forms}) without the encoding and sharing of formulas? We do not know. A positive answer would cover only generators secure with mass $1$, such as the case $\mu=1$ of \cref{cor:local-prg}, and mass $1$ is a strong requirement. For Goldreich's generator~\cite{Gol00} with one predicate on a hypergraph whose hyperedges are independent uniform ordered $d$-tuples of addresses in $[m]$ (distinct or not; compare \cref{rem:goldreich-noise}), the first two hyperedges are equal, as ordered tuples, with probability at least $m^{-d}$, and the first two output bits are then equal. A polynomial-size test that accepts when both happen has advantage at least $m^{-d}/2$ on average over the index, so the generator is not secure with mass $1$ at any smaller advantage, and in particular not sub-exponentially.

\paragraph{Other constructions of structured-seed local PRGs.} Our results use sparse LPN only in its decision form (\cref{cor:decision-sparse-lpn}). We do not treat the search form; for it, a structured-seed local PRG built from search sparse LPN and sub-exponentially secure with some constant mass would suffice (\cref{cor:main-subexp,cor:main-poly}). For the decisional sparse-function assumption of~\cite{ABW10}, we have a complete proof of the claim of \cref{rem:further-instances} with $\lfloor N^{1.1}\rfloor$ or more rows on $N$ input bits and only a sketch with fewer (neither is included); what is missing is a complete proof with fewer rows. For the weakly pseudorandom generators of \cref{rem:weak}, the proofs, which we do not include, assume moreover that the seed sampler runs, and its circuit is printed, in time at most $m(\log(m+2))^{e_0}$; we have not checked whether the polynomial time that \cref{def:sprg} allows suffices.

\paragraph{Fewer assumptions.} Jain, Lin and Sahai ask which of their assumptions are essential~\cite[Sec.~1.4]{JLSICM}. Our main results (\cref{thm:main} and \cref{sec:instances}) do without LPN over a large field and, as already in~\cite{JLS22}, without LWE, but all our results on \iO{} assume bilateral 2-Lin and local pseudorandomness: the warm-up (\cref{thm:warmup}), which assumes LWE, also assumes a local PRG. We do not know whether bilateral 2-Lin and LWE alone, with no local PRG, give \iO{}.